\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=27mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{array}
\usepackage{booktabs}
\usepackage{etoolbox}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}

\definecolor{linkblue}{RGB}{31,78,140}

\hypersetup{
  pdftitle={Roughening transition for three-dimensional percolation},
  pdfauthor={Zhenhao Cai},
  pdfsubject={Probability, percolation, random interfaces}
}

\setlist[itemize]{topsep=3pt,itemsep=2pt,parsep=1pt}
\setlist[enumerate]{topsep=3pt,itemsep=2pt,parsep=1pt}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\makeatletter
\patchcmd{\l@section}{1.0em}{0.45em}{}{}
\patchcmd{\l@section}{1.5em}{2.0em}{}{}
\renewcommand*\l@subsection{\@dottedtocline{2}{2.0em}{2.7em}}
\patchcmd{\thebibliography}{\section*{\refname}}{\section*{\refname}\addcontentsline{toc}{section}{\refname}}{}{}
\makeatother
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\AtBeginEnvironment{proposition}{\crefalias{theorem}{proposition}}
\AtBeginEnvironment{lemma}{\crefalias{theorem}{lemma}}
\AtBeginEnvironment{corollary}{\crefalias{theorem}{corollary}}
\AtBeginEnvironment{definition}{\crefalias{theorem}{definition}}
\AtBeginEnvironment{remark}{\crefalias{theorem}{remark}}
\crefname{figure}{Figure}{Figures}
\crefformat{equation}{(#2#1#3)}
\crefrangeformat{equation}{(#3#1#4)--(#5#2#6)}
\crefmultiformat{equation}{(#2#1#3)}{ and~(#2#1#3)}{, (#2#1#3)}{ and~(#2#1#3)}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\TT}{\mathbb T}
\newcommand{\PP}{\mathbf P}
\newcommand{\EE}{\mathbf E}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\newcommand{\Bt}{\mathsf B}              
\newcommand{\Tp}{\mathsf T}              
\newcommand{\free}{\ast}                 
\newcommand{\Disc}{\mathcal D}           
\newcommand{\conn}{\leftrightarrow}
\newcommand{\nconn}{\nleftrightarrow}
\newcommand{\cost}{\preccurlyeq}         
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\dd}{\mathrm d}
\newcommand{\para}[1]{\medskip\noindent\textbf{#1}\quad}

\begin{document}

\title{\textbf{Roughening transition\\ for three-dimensional percolation}}
\author{Zhenhao Cai\thanks{Weizmann Institute of Science}}
\date{}
\maketitle
\thispagestyle{plain}

\begin{abstract}
\noindent In three dimensions, the interface between two supercritical clusters is expected to be flat at low temperatures and to become rough as the temperature approaches the critical point. The former has been established for many models. The latter is more challenging and has so far been proved only for some $(2+1)$-dimensional models, in which the interface is the graph of a function. We prove it for Bernoulli bond percolation on the cubic lattice, conditioned on the event that the lower and the upper half of the boundary of the box $[-N,N]^3$ are not connected: if $p$ is slightly larger than the critical probability, the variance of the height of the interface above the centre of the box is at least of order $\log N$, and the conditioned measures converge locally to ordinary percolation. Since Gielis and Grimmett proved that the interface is flat for $p$ close to one, it follows that percolation has a roughening transition. This solves a problem posed by Aizenman, Chayes, Chayes, Fr\"ohlich and Russo in 1983.

\medskip
\noindent\textbf{Keywords:} percolation, interface, roughening transition, delocalisation, local limit.

\smallskip
\noindent\textbf{Mathematics Subject Classification (2020):} 60K35, 82B43, 82B24.
\end{abstract}

{\small\tableofcontents}

\section{Introduction}\label{sec:introduction}

\subsection{Flat and rough interfaces}\label{sec:background}

Consider a three-dimensional model of statistical mechanics below its critical temperature, and suppose that the boundary conditions favour one phase in the lower half of a large box and another phase in the upper half. Then the two phases are separated by an \emph{interface}. The best known example is the Ising model with minus spins on the lower and plus spins on the upper half of the boundary. In percolation, and more generally in the random-cluster model, the two phases are two large supercritical clusters. One of them is attached to the lower half of the boundary and the other one to the upper half, and they are not connected with each other.

For many models with a continuous phase transition one expects the following picture. At low temperatures the interface is \emph{flat}, or \emph{rigid}: its height above a given point of the base stays bounded in probability when the box becomes larger. At temperatures close to the critical one it is \emph{rough}: its height is not localised, and the variance of the height is of the order of the logarithm of the side length of the box. The change from the first kind of behaviour to the second one is called the \emph{roughening transition}. It was predicted by Burton, Cabrera and Frank \cite{BCF51} for the surfaces of crystals. For the Ising model Weeks, Gilmer and Leamy \cite{WGL73} found evidence from series expansions that it takes place at a temperature strictly below the critical one. In bond percolation low temperatures correspond to an edge probability $p$ close to one, and the critical temperature corresponds to the critical probability $p_{\mathrm c}$.

\para{Flat interfaces.} The first half of this picture has been established for many models. Dobrushin \cite{Dobrushin72} proved that the interface of the three-dimensional Ising model is flat at low temperatures, and that consequently there are Gibbs states that are not invariant under translations. A short proof, which covers all temperatures below the critical temperature of the two-dimensional model, was given by van Beijeren \cite{vanBeijeren75}. Bricmont, Lebowitz, Pfister and Olivieri \cite{BLPO79} extended Dobrushin's method to lattice models of Widom--Rowlinson type, and Holick\'y, Koteck\'y and Zahradn\'ik \cite{HKZ88} proved the existence of rigid interfaces at low temperatures for a general class of lattice models. Shlosman and Vignaud \cite{ShlosmanVignaud07} found a different method, which is based on reflection positivity. In the Potts model with many states, and in the random-cluster model with a large cluster weight, the phase transition is discontinuous, and the interface between the ordered and the disordered phase is flat even at the transition point \cite{CernyKotecky03,MMRS91}. There are also results for quantum lattice models \cite{DMN00}. For random-cluster models whose cluster weight is at least one, and in particular for percolation, rigidity was proved by Gielis and Grimmett \cite{GielisGrimmett02} if the edge probability is close to one. The shape and the maximum of flat interfaces have been studied in detail by Gheissari and Lubetzky \cite{GheissariLubetzky21,GheissariLubetzky22} for the Ising model and by Chen and Lubetzky \cite{ChenLubetzky24} for Potts and random-cluster models.

\para{Rough interfaces.} The second half of the picture is more challenging. So far it has been established only for some \emph{$(2+1)$-dimensional} models, in which the interface is from the beginning the graph of an integer-valued function on $\Z^2$. Van Beijeren \cite{vanBeijeren77} found the roughening transition of the body-centred solid-on-solid model with the help of an exact solution. For the solid-on-solid model and the discrete Gaussian model Fr\"ohlich and Spencer \cite{FS81} proved that the height is delocalised at high temperatures, in their work on the Kosterlitz--Thouless transition; see also \cite{BEF86,KharashPeled17}. For dimer models the fluctuations of the height are known in great detail \cite{GMT17,Kenyon01,KOS06}. In recent years several new approaches have been found, and many of them use the general theory of Sheffield \cite{Sheffield05}. There are results for graph homomorphisms and the six-vertex model \cite{CPST21,DHLRR22,DKMO24,GlazmanLammers25,GlazmanPeled23,Lis21}, for Lipschitz functions \cite{GlazmanManolescu21}, for more general interactions \cite{AHPS21,vEngelenburgLis25,Lammers22,Lammers22b,LammersOtt24,OttSchweiger25}, for models with disorder or with non-convex interactions \cite{DvEG26}, and on the scaling limit of the discrete Gaussian model \cite{BPR24a,BPR24b}. In all these models the law of the heights is given by an explicit interaction. The proofs use special properties of this interaction, or a duality with spin systems.

For the interface of the three-dimensional Ising model the existence of a rough phase is an open problem; see \cite{Aizenman25}, and \cite{BFL82} for related inequalities. More is known if the interface is tilted: on a torus with positive slopes in both directions, Laslier and Lubetzky \cite{LaslierLubetzky26} recently obtained the Gaussian free field as the scaling limit at low temperatures. In dimension four and higher the Ising model has no roughening transition; see the recent work of Jiang and Lang \cite{JiangLang26}.

\para{Percolation.} For percolation the problem goes back to Aizenman, Chayes, Chayes, Fr\"ohlich and Russo \cite[Section~7]{ACCFR83}. In 1983 they considered bond percolation in a cube, conditioned on the event that the two halves of the boundary are not connected with each other. They used the dual language, in which every closed edge is represented by the plaquette that it crosses, so that the interface is a surface of plaquettes. In analogy with Dobrushin's theorem they expected that the interface is flat if $p$ is close to one. They stated it as an open problem to prove that there is a roughening transition, that is, that the interface becomes rough at a value of $p$ which is strictly larger than $p_{\mathrm c}$. In two dimensions there is no such transition: Campanino, Chayes and Chayes \cite{CCC91} proved that for every $p>p_{\mathrm c}$ the conditioned measures converge locally to the unconditioned one, so that the interface is always rough. For the cubic lattice Gielis and Grimmett \cite{GielisGrimmett02} proved that the interface is indeed flat for $p$ close to one. They called it a major open question whether this remains true for all $p>p_{\mathrm c}$; see also \cite{GrimmettKesten12}. They remarked that percolation may be a good case for the study of the roughening transition, because the conditioned measure comes from a product measure. For the flat phase it is important that we consider bond percolation. In site percolation on the cubic lattice, simulations by Franke \cite{Franke82} indicate that the surface of a large cluster is rough for all $p>p_{\mathrm c}$, even if $p$ is close to one. One can see a reason for this: if the points on the graph of a function on $\Z^2$ are closed, and if the values of the function at neighbouring points differ by at most one, these points separate the region below the graph from the region above it. All these surfaces have the same number of closed points, whereas in bond percolation every step costs an additional closed edge. A different aspect was studied by Cerf and Zhou \cite{CerfZhou21}, who coupled the conditioned configuration with an unconditioned one.

In this paper we solve the problem of \cite{ACCFR83}: we prove that the interface is rough if $p$ is larger than $p_{\mathrm c}$, but close to $p_{\mathrm c}$. So bond percolation on the cubic lattice has a roughening transition. As far as we know, the existence of such a transition had not been proved before for any model in which the interface is not the graph of a function.

\subsection{The model and the results}\label{sec:model}

Let every edge between nearest neighbours of the cubic lattice $\Z^3$ be open with probability $p$ and closed with probability $1-p$, independently of all other edges. We write $\PP_p$ for the law of this configuration and $p_{\mathrm c}\in(0,1)$ for the critical probability: for $p>p_{\mathrm c}$ there is almost surely an infinite open cluster, and it is unique \cite{BurtonKeane89}; for $p<p_{\mathrm c}$ there is none. General facts about percolation can be found in \cite{Grimmett99}.

Points of $\Z^3$ are written $(x,z)$ with $x\in\Z^2$ and a \emph{height} $z\in\Z$. Let $\Lambda_N=[-N,N]^3\cap\Z^3$, and let $\partial\Lambda_N$ be the set of points of $\Lambda_N$ for which at least one coordinate is $N$ or $-N$. We divide this boundary into a lower and an upper half,
\[
\partial^-\Lambda_N=\{(x,z)\in\partial\Lambda_N:z\le0\},\qquad\partial^+\Lambda_N=\{(x,z)\in\partial\Lambda_N:z\ge1\}.
\]
Let $\Disc_N$ be the event that no open path in $\Lambda_N$ joins $\partial^-\Lambda_N$ to $\partial^+\Lambda_N$. This event has positive probability, because all edges of $\Lambda_N$ may be closed. We study the conditioned measure
\[
\mu_N=\mu_{N,p}=\PP_p(\,\cdot\mid\Disc_N)
\]
for large $N$ and $p>p_{\mathrm c}$. Without the conditioning there is typically one large open cluster, which contains a positive proportion of the points of the box and is attached to all of its sides. Under $\mu_N$ the points that are joined to the lower half of the boundary and the points that are joined to the upper half form two disjoint sets, and these sets are separated by a surface all of whose edges are closed. This surface is the interface. In general there are several surfaces with this property, and we do not single out one of them. Their boundary is fixed: on the lateral sides of the box it lies between the heights $0$ and $1$.

To describe the position of the interface let $X$ be the set of all points of $\Lambda_N$ that are joined to $\partial^-\Lambda_N$ by open paths in $\Lambda_N$, and let $Y$ be the corresponding set for $\partial^+\Lambda_N$. We call $X$ and $Y$ the lower and the upper \emph{cluster}. Strictly speaking they are unions of clusters; each of them becomes a single cluster if the points of the corresponding half of the boundary are regarded as connected with each other. For $x\in Q_N:=[-N,N]^2\cap\Z^2$ define
\begin{equation}\label{eq:defbt}
b(x)=\max\{z:(x,z)\in X\},\qquad t(x)=\min\{z:(x,z)\in Y\};
\end{equation}
see \cref{fig:model}. A perfectly flat interface corresponds to $b(x)=0$ and $t(x)=1$ for all $x$. In general $b(x)$ may be larger or smaller than $t(x)$, since the interface may have overhangs, and there may be points between the two clusters that belong to neither of them. The reflection $z\mapsto1-z$ exchanges the two halves of the boundary, up to a shift of the box by one. So it does not matter much whether we look at $b$ or at $t$.

\begin{figure}[t]
\centering
\includegraphics{figures/model.pdf}
\caption{Vertical sections $\{x_2=0\}$ through two simulated configurations with $N=30$. Every small square is a point of $\Lambda_N$. The lower cluster $X$ is blue, the upper cluster $Y$ is orange, and points that belong to neither of them are white. At the sides of the box the interface is fixed between the heights $0$ and $1$. The marked squares are the highest point of $X$ and the lowest point of $Y$ above the origin. The configurations were obtained by $20000$ steps of a Markov chain that leaves $\mu_N$ invariant; in alternating steps all edges without endpoint in $X$, and all edges without endpoint in $Y$, are resampled. The chain was not started from $\mu_N$. So these are not exact samples, and the pictures are only an illustration. We do not know on which side of the transition these two values of $p$ lie.}
\label{fig:model}
\end{figure}

\para{Results.} Our main result concerns values of $p$ that are larger than $p_{\mathrm c}$, but close to $p_{\mathrm c}$. It says that then the height of the interface is not localised.

\begin{theorem}[Rough phase]\label{thm:main}
There is a number $p_1\in(p_{\mathrm c},1)$ with the following property. For $p_{\mathrm c}<p<p_1$ there are constants $c_p>0$ and $C_p<\infty$ such that for all $N\ge2$
\begin{equation}\label{eq:mainrough}
\sup_{j\in\Z}\mu_N\bigl(b(0)=j\bigr)\le\frac{C_p}{\sqrt{\log N}}\qquad\text{and}\qquad\Var_{\mu_N}\bigl(b(0)\bigr)\ge c_p\log N .
\end{equation}
The same is true for $t(0)$.
\end{theorem}

So the interface has no typical position above the origin: if an interval of heights contains it with a probability that stays away from zero, the length of this interval has to grow at least like $\sqrt{\log N}$.

The second theorem describes what one sees in a fixed region around the origin if $N$ is large. For $M\ge0$ let $\mathsf E_M$ be the set of all edges with both endpoints in $[-M,M]^3$, and let $\norm\cdot_{\mathrm{TV}}$ be the total variation distance of probability measures, that is, the supremum of the differences of the probabilities of an event. By $\mu_N|_{\mathsf E_M}$ we denote the joint law of the states of the edges in $\mathsf E_M$.

\begin{theorem}[Local limit]\label{thm:local}
Let $p_1$ be as in \cref{thm:main}. For $p_{\mathrm c}<p<p_1$ there is $C_p<\infty$ such that for all $N\ge2$ and $0\le M<N$
\begin{equation}\label{eq:local}
\bigl\|\mu_N|_{\mathsf E_M}-\PP_p|_{\mathsf E_M}\bigr\|_{\mathrm{TV}}\le C_p\,\frac{M+1}{\sqrt{\log N}} .
\end{equation}
In particular, $\mu_N$ converges locally to $\PP_p$ as $N\to\infty$. More generally the total variation distance in $[-M_N,M_N]^3$ tends to $0$ if $M_N=o(\sqrt{\log N})$.
\end{theorem}

Here the observer stays at the origin and does not move with the interface. In the rough phase the interface leaves every bounded region with a probability that tends to one, and then nothing is left of the conditioning. For percolation in two dimensions the local convergence to $\PP_p$ was proved in \cite{CCC91} for all $p>p_{\mathrm c}$.

\para{The rigid phase.} For $p$ close to one the interface behaves in a completely different way.

\begin{theorem}[Rigid phase; Gielis and Grimmett \cite{GielisGrimmett02}]\label{thm:known}
There is a number $p_2<1$ such that for $p_2<p<1$ there are constants $c_p>0$ and $C_p<\infty$ with
\begin{equation}\label{eq:mainrigid}
\mu_N\bigl(\abs{b(x)}\ge h\ \text{ or }\ \abs{t(x)-1}\ge h\bigr)\le C_p\,e^{-c_ph}
\end{equation}
for all $N\ge1$, all $x\in Q_N$ and all integers $h\ge1$. Moreover, for $h=1$ the left side tends to zero as $p\uparrow1$, uniformly in $N$ and $x$.
\end{theorem}

So in the rigid phase the interface is flat with a small density of local excitations, no matter how large the box is. Gielis and Grimmett proved this for all random-cluster models whose cluster weight is at least one; percolation is the case of cluster weight one. In their work the box is $[-N,N]^2\times\Z$ instead of $\Lambda_N$. This makes no difference: if the measure in the infinitely high box is conditioned on $\Disc_N$, one obtains $\mu_N$, and for $p$ close to one the event $\Disc_N$ has a probability close to one under this measure, because the interface typically does not reach the heights $\pm N$. The rate of the exponential decay was studied in detail by Chen and Lubetzky \cite{ChenLubetzky24}.

If $p$ is close to one, no subsequence of $(\mu_N)$ converges locally to $\PP_p$. Indeed, let $e_0$ be the edge between $(0,0)$ and $(0,1)$. If $b(0)=0$ and $t(0)=1$, then $(0,0)\in X$ and $(0,1)\in Y$, and $e_0$ is closed on $\Disc_N$. So $\mu_N(e_0\text{ is open})$ tends to zero as $p\uparrow1$, uniformly in $N$, whereas $\PP_p(e_0\text{ is open})=p$. This is also contained in \cite{GielisGrimmett02}. It is the analogue of Dobrushin's theorem on states that are not invariant under translations.

\para{The roughening transition.} \Cref{thm:main,thm:known} together show that the interface has a roughening transition. We have $p_1\le p_2$, because the variance of $b(0)$ tends to infinity as $N\to\infty$ if $p_{\mathrm c}<p<p_1$, and it is bounded if $p_2<p<1$.

Aizenman, Chayes, Chayes, Fr\"ohlich and Russo \cite{ACCFR83} formulated their problem in terms of an order parameter. For a fixed point $x\in\Z^3$ consider the difference $\mu_N(x\in Y)-\mu_N(x\in X)$ of the probabilities that $x$ is connected with the upper and with the lower half of the boundary. If $p$ is close to one, there are points $x$ for which this difference does not tend to zero: by \cref{thm:known} the point $(0,1)$ belongs to $Y$, and not to $X$, with a probability that is close to one, uniformly in $N$. In the rough phase the difference tends to zero for every $x$, although neither of the two probabilities does.

\begin{corollary}[Order parameter]\label{cor:order}
Let $p_1$ be as in \cref{thm:main}, and let $p_{\mathrm c}<p<p_1$. Then for every $x\in\Z^3$
\begin{equation}\label{eq:order}
\lim_{N\to\infty}\mu_N(x\in X)=\lim_{N\to\infty}\mu_N(x\in Y)=\frac{\theta(p)}2,
\end{equation}
where $\theta(p)$ is the probability that the origin belongs to an infinite open cluster.
\end{corollary}

So there is a roughening transition also in the sense of \cite{ACCFR83}. The corollary follows from \cref{thm:local} and a monotonicity argument; see \cref{sec:mainproof}.

\para{Why $p$ has to be close to $p_{\mathrm c}$ in the rough phase.} By \cref{thm:known}, the statement of \cref{thm:main} cannot be true for all $p>p_{\mathrm c}$. So every proof of \cref{thm:main} has to use in an essential way that $p$ is not too large. In our proof this happens at one place. We define a length $R(p)$ which tends to infinity as $p\downarrow p_{\mathrm c}$, and we show that the interface is rough if $R(p)$ is larger than a certain number $R_0$ that does not depend on $p$. Up to the scale $R(p)$ the configuration looks like a critical one, and a separating surface pays only a constant factor for every cube of side length $R(p)$ that it meets. So the surface tension, that is, the cost per unit area in the exponent, is of order $R(p)^{-2}$. If $R(p)$ is large, it turns out that, except at rare places, a piece of the interface can be moved up or down by a few lattice units almost for free, while the neighbouring pieces stay where they are. This is the property from which we deduce that the interface is rough. For $p$ close to one it is false. There every additional edge of the surface costs a factor of order $1-p$, and at a typical place no step is cheap (\cref{prop:nocheapstep}). We discuss this in detail in \cref{sec:ideapclose}.

\para{Difficulties.} The interface is not the graph of a function. There is no local energy for its height, since the weight of a surface is the result of a summation over all open clusters on both sides, and close to $p_{\mathrm c}$ these clusters have holes of all sizes up to the correlation length. Finally, we do not know any convexity. In the proof we therefore do not use properties of the interaction except two: after a suitable revelation of partial information the heights of large pieces of the interface have a law that is a product of \emph{local} factors, and, except at rare places, these factors change only little if a height is changed by a certain bounded number. The second property is the one that is lost if $p$ is close to one.

\para{Results that we build on.} The proof of \cref{thm:main} has become possible through the recent progress on critical percolation in three dimensions. We use two results. The first one is the theorem of Guo, Li and Zeng \cite{GLZ26b}, which is stated as \cref{thm:GLZ}. It says that the probability that the origin is connected to distance $n$ at $p_{\mathrm c}$ decays at most like $n^{-a}$ with an exponent $a<1$, in a form that compares two scales, and that the two-point function in a box has at least the corresponding order. The second one is that there is no infinite cluster at $p_{\mathrm c}$. This was one of the main open problems in the subject. Kozma and Nitzan \cite{KozmaNitzan24} reduced it to an inequality for connection probabilities on finite graphs. The inequality was proved in 2026, first by Leder \cite{Leder26} in the form of a formalisation in Lean, and shortly afterwards by OpenAI \cite{OpenAI26}. Expositions of the proof were written by Blanc-Renaudie \cite{BlancRenaudie26} and Gou\'er\'e \cite{Gouere26}. Wu and Yang \cite{WuYang26} found a different proof that there is no infinite cluster, and Feng \cite{Feng26} proved the stronger statement that the probability of a connection to distance $n$ at $p_{\mathrm c}$ decays at least as fast as a power of $n$. Further references can be found in the introduction of \cite{Feng26}. These results enter in \cref{sec:nearcritical}, where they lead to a length $R(p)$ with the properties in \cref{thm:scale}. The later sections use them only through \cref{thm:scale}.

We owe another important tool to Feng \cite[Theorem~2]{Feng26}. This is an inequality which says that an open path between two given sets can be chosen at random in such a way that it is almost as easy to hit as a fixed path. We need it in a slightly different form, which is proved in \cref{lem:path}. Moreover, we use the inequalities of Harris \cite{Harris60} and of van den Berg and Kesten \cite{BK85}, the four functions theorem \cite{AD78} with its consequences \cite{FKG71,Holley74}, Strassen's theorem on monotone couplings \cite{Strassen65}, and Khintchine's inequality.

\section{Ideas of the proof}\label{sec:idea}

This section explains the proofs of \cref{thm:main,thm:local} without technical details. The later sections do not depend on it. References show where the precise statements can be found.

\subsection{Energy against entropy}\label{sec:toy}

\para{A toy model.} Suppose for a moment that the interface were the graph of an integer-valued function $h=(h_x)_{x\in Q_N}$ that vanishes on the boundary of $Q_N$, and that the probability of $h$ were proportional to
\[
\prod_{x\sim y}\mathsf w(h_x-h_y),
\]
where the product extends over all pairs of neighbours and $\mathsf w$ is a positive even function on $\Z$ with $\sum_j\mathsf w(j)<\infty$. Two effects compete.

If $\mathsf w(j)$ decreases very quickly in $\abs j$, different heights at neighbouring points are expensive. A region whose height is raised has a boundary, and every edge of this boundary costs a small factor. We fill the holes of the region and keep only its outer boundary. There are at most $C^l$ regions without holes around a given point whose boundary has $l$ edges. So such regions are rare, and the interface is flat. This is Peierls' argument. The rigidity in \cref{thm:known} has the same reason, but its proof is much more involved; the method goes back to Dobrushin \cite{Dobrushin72}.

If on the other hand $\mathsf w$ changes only little from one integer to the next, the heights fluctuate. To see how much, consider the simplest model of this kind with real heights, the Gaussian one: the heights are real numbers that vanish on the boundary of $Q_N$, and their density is proportional to $\exp(-\frac12\sum_{x\sim y}(h_x-h_y)^2)$. Let $f:\Z^2\to[0,1]$ be a function with $f(0)=1$ and $f(x)=0$ for $\abs x\ge N$, and compare the law of $h$ with the law of $h+sf$, $s\in\R$. The relative entropy of the second law with respect to the first one is one half of the \emph{energy}
\begin{equation}\label{eq:toyenergy}
s^2\sum_{x\sim y}\bigl(f(x)-f(y)\bigr)^2 .
\end{equation}
In two dimensions the energy can be made small. Let $f(x)=1-\log(1+\abs x)/\log(1+N)$ for $\abs x\le N$ and $f(x)=0$ otherwise. Only the pairs of neighbours with $\abs x\ne\abs y$ contribute. At distance $r$ from the origin there are of order $r$ such pairs, and each of them contributes of order $(r\log N)^{-2}$. So the sum is of order $1/\log N$; see \cref{fig:tent}(a). Hence, by Pinsker's inequality, the laws of $h_0$ and $h_0+s$ are close to each other as long as $s$ is small compared with $\sqrt{\log N}$. Then the law of $h_0$ must be spread over an interval whose length is at least of order $\sqrt{\log N}$. This is what \cref{thm:main} says.

\begin{figure}[t]
\centering
\includegraphics{figures/tent.pdf}
\caption{Raising the height at the origin by one. (a) If the heights are real numbers, the change can be distributed over the whole square, and the energy \eqref{eq:toyenergy} is of order $1/\log N$. (b) If they are integers, there has to be a jump somewhere, and the energy is at least of order one.}
\label{fig:tent}
\end{figure}

For integer heights this argument breaks down, because $h+sf$ is not an integer-valued function. An integer-valued function that is equal to $1$ at the origin and to $0$ far away has a jump along a closed curve, and its energy is not small (\cref{fig:tent}(b)).

\para{Two tasks.} So for the rough phase of percolation two problems have to be solved.
\begin{itemize}
\item \emph{Local weights.} The interface is not the graph of a function, and there is no weight function $\mathsf w$. We have to find integer variables that describe the vertical position of pieces of the interface. We have to show that their law is a product of local weights, and that these weights change little if one of the variables is changed by a certain fixed number $t$. This is done in \cref{sec:nearcritical,sec:geometry,sec:gates,sec:weights}. It is the part of the proof where percolation is studied.
\item \emph{Integers.} The variables are integers. We have to replace the comparison of $h$ and $h+sf$ by something that makes sense for integers. This is done in \cref{sec:conclusion,sec:reconstruction}. The main step is a theorem about random fields on the circle, in which no percolation occurs.
\end{itemize}

\subsection{From the interface to local weights}\label{sec:idealocalweights}

We describe how the first task is carried out. There are four steps: we choose a length scale, control the shape of the interface on this scale, look for pieces of the interface that can be moved up and down, and find a step by which they can be moved at almost no cost.

\para{The length $R(p)$.} Let $p$ be slightly larger than $p_{\mathrm c}$. Up to a certain length the configuration looks like a critical one, with clusters and holes of all sizes. On much larger scales the infinite cluster is dense. We need a length $R=R(p)$ that separates the two regimes in the following precise sense (\cref{thm:scale}, \cref{fig:scale}).
\begin{itemize}
\item For every $n\le R$ the probability that no open path leads from the box of radius $n$ to the boundary of the box of radius $2n$ with the same centre is at least a positive constant that does not depend on $p$.
\item In a box of side length of order $R$ any two open paths of diameter at least $R/16$ are joined, with a probability close to one.
\end{itemize}

We define $R(p)$ as the first power of two for which $-\log$ of the probability in the first property reaches a certain large number $D$, which does not depend on $p$. The first property allows us to do surgery. In a region that is covered by $k$ cubes of side length $R$ we can remove all long open paths at the cost of a factor $e^{-Ck}$. The reason is Harris' inequality, because the absence of long paths and the event $\Disc_N$ are both decreasing. So a change of the interface in a region of bounded size, measured in units of $R$, costs only a constant factor. The second property says that on the scale $R$ there is no doubt which cluster one sees. Divide the space into cubes of side length $R$ and call a cube good if the second property holds around it. Near a good cube there is only one long cluster. Hence two long clusters, like $X$ and $Y$, can be separated only by bad cubes, and every cube is bad with a small probability.

\begin{figure}[t]
\centering
\includegraphics{figures/scale.pdf}
\caption{The length $R$. (a) On every scale up to $R$ there is a positive probability, uniformly in $p$, that an annulus is not crossed; then it contains a closed surface around the inner box (dashed). (b) On the scale $R$ long open paths are joined to each other. (c) The reason for (b): given one path $\gamma$, its cluster can be led to a given place $y$ by many small steps.}
\label{fig:scale}
\end{figure}

It is easy to find a length with the first property and another, possibly much larger, length with the second one. That the \emph{same} length has both properties is where the theorem of Guo, Li and Zeng is used. At $p_{\mathrm c}$ let $\pi(n)$ be the probability that the origin is connected to distance $n$. Their theorem says that $\pi(n)$ decays at most like $n^{-a}$ with some $a<1$, and that two points at distance $n$ are connected within a box of size of order $n$ with a probability of order $\pi(n)^2$. Consider two paths of diameter $n$ at distance $n$. Since $a<1$, the expected number of pairs of connected points on these paths is large, and a second moment computation shows that the paths are connected with a probability that is bounded from below (\cref{lem:connectpaths}). This is not yet a probability close to one. But if $D$ is large, then connections at distance $R$ are very likely, and by many small steps the cluster of the first path can be led to the second one (\cref{lem:steering}). We have to condition on what has been achieved in the previous steps, and for this we use an inequality of Feng about open paths that are chosen at random (\cref{lem:path}).

\para{The interface on the scale $R$.} By the two properties of $R$, a separating surface costs a factor between $e^{-C}$ and $e^{-c}$ for every cube of side length $R$ that it meets. So there is a surface tension, measured per cube, which lies between two positive constants for all $p$ close to $p_{\mathrm c}$ (\cref{lem:taubounds}). This rough information is enough to control the shape of the interface. Let $B_u$ be the height of the highest point of $X$, and $T_u$ the height of the lowest point of $Y$, over the square with side length $R$ and index $u\in\Z^2$, measured in units of a fixed multiple of $R$. \Cref{thm:geometry} says that
\[
\abs{B_u-B_v},\ \abs{T_u-T_v},\ \abs{B_u-T_v}\le4\ell_u+10\abs{u-v}
\]
with random numbers $\ell_u$ that have exponential tails. Moreover, the probability that there are large numbers of this kind at several distant places in the interior of the box is bounded by a product of such tails. So, seen from far away, the clusters $X$ and $Y$ look like the two sides of a surface with bounded slope.

The main case in the proof is the following. Suppose that in a box whose side length is of order $d$ a part of $X$ lies at a distance $d$ above a part of $Y$, and that both parts occupy a positive proportion of the volume of this box. Then a separating surface has to be folded, and its area exceeds the area of a flat surface by a multiple of $d^2$. This is shown in \cref{fig:wrongorder} on page~\pageref{fig:wrongorder}. The assumption on the volumes cannot be omitted, because a thin arm of $X$ can reach the height $d$ with an additional area that is only of order $d$. Such arms are treated separately. Of course there are many possible surfaces. So we do not choose one of them but divide the region into boxes, fix the clusters that are visible on the faces of the boxes, and estimate the probability of these boundary conditions for every box separately.

There is a further point. Besides the cost of the surface, the probability contains the sum over all configurations on its two sides, and this sum depends on the position of the surface. Here we use the inequalities for conditioned percolation in \cref{sec:tools}, which go back to the lattice inequality in \cref{lem:lattice}. For example, suppose that it is prescribed which heights over a square belong to $X$ and which ones to $Y$. Then the probability does not decrease if these heights are sorted such that $X$ lies below $Y$ (\cref{lem:sorting}).

\para{Movable pieces of the interface.} We now look for the variables that play the role of the heights in the toy model. The idea is to reveal a part $\sigma$ of the information about the configuration, called the \emph{record}, such that what remains random are essentially the heights of large pieces of the interface.

Divide the base into squares $\mathsf U(u)$, $u\in\Z^2$, whose side length is a large multiple of $R$. The set over such a square is called a \emph{large column}. Neighbouring large columns are separated by \emph{corridors} of width $2R$; what remains of $\mathsf U(u)$ is the inner zone $\mathsf Z(u)$. Starting from the boundary of the box we explore the region in which it is not clear which of the clusters one sees. It is called the \emph{shell}, and it separates $X$ from $Y$. Whether $\Disc_N$ occurs can be read from the configuration in and near the shell (\cref{lem:reading}).

The record contains the shell over every inner zone together with the configuration near it, but only \emph{relative} to the height $h_u$ of its lowest point. So over $\mathsf Z(u)$ we know a template that can be moved up and down; see \cref{fig:movable}. What happens in the corridors is not revealed. Given the record, a family of heights $(h_u)$ has a probability that is proportional to the probability that the edges in the corridors connect the templates, placed at these heights, in a way that is compatible with the record.

\begin{figure}[t]
\centering
\includegraphics{figures/movable.pdf}
\caption{Three large columns seen from the side. In every inner zone the shell, which separates $X$ from $Y$, and the configuration near it are known up to a vertical shift. The heights $h_u$ remain random. If $h_{u'}$ is replaced by $h_{u'}+t$, the template over $\mathsf Z(u')$ moves to the dashed position, and only connections through the neighbouring corridors are affected.}
\label{fig:movable}
\end{figure}

In order to get a \emph{product} of local weights we have to cut the corridors into pieces that do not influence each other. A \emph{gate} is a short segment of a corridor that is not crossed by long open paths. Each corridor contains many candidates for a gate, and by the first property of $R$ each of them is a gate with a probability that is bounded from below. So a corridor without gate is very unlikely (\cref{prop:sparse}). Two points need care. First, the height at which the interface passes through the corridor is random and depends on the configuration in the candidates; we compare it with a height that is independent of them. Secondly, the information that there is a gate should not create new dependencies between its two sides. We therefore test the two sides separately and accept a gate only with a certain probability, such that the probability of acceptance is exactly a product of two factors, one for each side (see \eqref{eq:split}).

After the gates have been removed, the corridors fall into zones, typically one around every crossing of corridors; see \cref{fig:corridors}(a). For the law without conditioning, and for a fixed position of the shell, the edges in different zones are independent. The information that is needed to see whether this is indeed the shell of the configuration, and whether $\Disc_N$ occurs, can be collected zone by zone. So the conditional law of the heights is
\begin{equation}\label{eq:ideaproduct}
\mu_N(h\mid\sigma)=c_\sigma\,\1\{h\text{ is possible for }\sigma\}\prod_CW_C(h),
\end{equation}
where $C$ runs through those zones that contain exactly one crossing and not too many long clusters, and the weight $W_C$ of such a zone depends only on the differences of the four heights $h_u$ around the crossing (\cref{prop:weights}). The other zones are rare. For them the differences of the heights are a part of the record.

We do this only near the origin. All heights $h_u$ with $\abs u>n$ are a part of the record, where $n$ is a small power of $N$. So only the heights $h_u$ with $\abs u\le n$ remain random. The formula \eqref{eq:ideaproduct} is used for records that are \emph{safe}. This means that, for all heights which are possible for the record, the part of the interface near these large columns stays away from the top and the bottom of the box (\cref{def:safe}). The record is safe with a probability that tends to one as $N\to\infty$ (\cref{lem:safe}).

\para{A step that changes almost nothing.} What happens to the weights if one of the four heights is moved by a number $t$? For $t=1$ we have no good argument that the weight changes only a little. For instance, we cannot exclude that it depends on the parity of a height. But there is a soft argument that some bounded number $t$ has this property, on average over the templates around the crossing (\cref{thm:period}).

Let $\mathsf A_1,\dots,\mathsf A_4$ be the four templates around a crossing, and regard $W_C$ as a function of two variables, $\mathsf A_1$ and $(\mathsf A_2,\mathsf A_3,\mathsf A_4)$. Every connection between the first template and the others crosses two bands in the corridors; see \cref{fig:recurrence}(a). With a probability close to one, such a band is crossed by only a bounded number of long clusters, where the bound does not depend on $R$. So the information that is exchanged through the bands can be described by a bounded number of parameters, and up to a small error
\[
W_C(\mathsf A_1,\dots,\mathsf A_4)=\sum_{j=1}^rf_j(\mathsf A_1)\,g_j(\mathsf A_2,\mathsf A_3,\mathsf A_4),
\]
where $r$ does not depend on $R$. On the other hand, $W_C$ does not change if all four templates are moved by the same amount. (In the proof the starting heights are restricted to intervals whose length is a multiple of $R$, and then this is true up to an error that is small if the amount is small compared with $R$.) So moving $\mathsf A_1$ up is the same as moving the other three templates down. From these two facts one can see that all functions which arise from $W_C$ by shifts of $\mathsf A_1$ are close to a certain space of dimension at most $r^2$. Their projections onto this space are points in a ball. If the number of shifts exceeds a certain bound, which does not depend on $R$, two of these points are close to each other, say those that belong to the shifts by $j_1<j_2$; see \cref{fig:recurrence}(b). Then the two functions are close to each other as well, and the shift by $t=j_2-j_1$ changes the weight only a little. Here it is essential that all possible values of $t$ are small compared with $R(p)$. This is the place where we need that $p$ is close to $p_{\mathrm c}$.

\begin{figure}[t]
\centering
\includegraphics{figures/recurrence.pdf}
\caption{The choice of the step $t$. (a) Two bands $\mathsf b_1,\mathsf b_2$ separate one template from the other three. Only a bounded number of long clusters cross the bands. (b) The functions that arise from a weight by successive shifts of one template are close to a space of bounded dimension. The dots are their projections onto this space, which lie in a ball. So two of the projections, with numbers $j_1<j_2$, are close to each other, and then the two functions are close to each other up to a small error.}
\label{fig:recurrence}
\end{figure}

Two further points are important. First, the shell near a given place is random, whereas the argument deals with fixed sets of cells. But up to a vertical shift there are only boundedly many possibilities for the cells near this place, and we can use the same number $t$ for all of them. Secondly, we need that the \emph{quotient} of the old and the new weight is close to one, and not only their difference. The weights may be extremely small, and then the quotient need not be close to one. Here it helps that a weight is itself a probability: given the templates, the connections that belong to a weight, together with the results of the tests at the gates, occur with a probability that is equal to this weight. So connections whose weight is small compared with the change of this weight are rarely observed (\cref{sec:exceptions}).

The conclusion is that, except at rare places, the conditional probability of $h$ changes by a factor close to one if a single height $h_u$ is replaced by $h_u\pm t$. There are two kinds of rare places. Near the places of the first kind a corridor has no gate, or the region that has been explored extends over an unusually large range of heights. This can be seen from the record, and we say that these places are \emph{marked as exceptional} in the record. They are rare by \cref{prop:sparse}. At all other places it depends on the heights as well whether a step is expensive. For $k$ given places $u$ with $\abs u\le n/2$ and with mutual distances larger than $40$, the probability that the record is safe, that none of these places is marked as exceptional in it, and that the step is expensive at all of them is at most the $k$-th power of a small number (\cref{prop:exceptions}). This completes the first task.

\subsection{Why \texorpdfstring{$p$}{p} has to be close to \texorpdfstring{$p_{\mathrm c}$}{pc}}\label{sec:ideapclose}

By \cref{thm:known} the interface is flat if $p$ is close to one. So the argument must fail there, and it should be possible to say where. In this subsection we explain which property of the interface is lost if $p$ becomes large, and at which place the proof uses that $p$ is close to $p_{\mathrm c}$. \Cref{tab:phases} gives a summary.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
\toprule
Step of the proof & $p$ close to $p_{\mathrm c}$ & $p$ close to one\\
\midrule
Comparison inequalities (\cref{sec:tools}) & true & true\\ \addlinespace[3pt]
Largest scale on which surgery has a bounded price (\cref{sec:nearcritical}) & $R(p)$, as large as we like & at most the lattice unit\\ \addlinespace[3pt]
Product of local weights (\cref{prop:weights}) & true & true\\ \addlinespace[3pt]
Probability that the record is safe, that the origin is not marked as exceptional in it, \emph{and} that moving the height there by $t$ and by $-t$ costs almost nothing & close to one for some $t\ge1$ (\cref{lem:safe,prop:sparse,prop:exceptions}) & small for every $t\ge1$ (\cref{thm:known,prop:nocheapstep})\\ \addlinespace[3pt]
If such steps cost almost nothing at most places, the interface is rough (\cref{sec:conclusion,sec:reconstruction}) & true & true, but the assumption is not satisfied\\
\bottomrule
\end{tabular}
\caption{The steps of the proof in the two regimes. The difference in the second row is the reason for the difference in the fourth row.}
\label{tab:phases}
\end{table}

\para{The property that distinguishes the phases.} A product formula like \eqref{eq:ideaproduct} is not a sign of a rough interface. Consider the toy model of \cref{sec:toy} with $\mathsf w(j)=e^{-\beta\abs j}$, which is called the solid-on-solid model. Its weights are local for every $\beta>0$. It is rough if $\beta$ is small \cite{FS81}, but it is flat if $\beta$ is large, by Peierls' argument. What matters is the property that we have just described: \emph{for some bounded number $t\ge1$, and except at rare places, one large column can be moved up or down by $t$ lattice units, while its neighbours stay where they are, and the probability is multiplied by a factor close to one.} In the solid-on-solid model this is true for small $\beta$ and false for large $\beta$. The words ``except at rare places'' are necessary. For large $\beta$ the neighbours of a point typically have all the same height as the point itself, and then a step is expensive. But if, for instance, the four neighbours have the heights $-t,-t,t,t$, the point can be moved between the heights $-t$, $0$ and $t$ without any cost, whatever $\beta$ is. In \cref{sec:ideacharges} we explain that this property, together with the product formula, implies that the interface is rough. In that part of the proof $p$ does not occur any more.

\para{The price of a step.} By the \emph{price} of an operation we mean $-\log$ of the factor by which the probability is multiplied. So a cheap operation changes the probability only a little. Let $\tau(p)$ be the price of a flat separating surface per unit area (\cref{sec:flat}). Let $m$ be the side length of a large column; it is a fixed multiple of $R(p)$. If one large column is moved up by $t$, the surface needs additional vertical walls with a total area of $4mt$; see \cref{fig:stepprice}(b) and~(c). So one expects that the price of this step is about
\begin{equation}\label{eq:stepprice}
4m\,\tau(p)\,t,
\end{equation}
as in a solid-on-solid model with $\beta=m\,\tau(p)$.
\begin{itemize}
\item \emph{Close to $p_{\mathrm c}$} a surface does not pay for every edge. It pays only a bounded price for every cube of side length $R(p)$ that it meets, since up to this scale the configuration looks like a critical one, and such a cube contains a closed separating surface with a probability that is bounded from below. So $\tau(p)$ is of order $R(p)^{-2}$ (\cref{lem:taubounds}), and since $m$ is a fixed multiple of $R(p)$, \eqref{eq:stepprice} is of order $t/R(p)$. A step is cheap if $t$ is small compared with $R(p)$.
\item \emph{Close to one} every additional edge has to be paid for. Here $\tau(p)$ differs from $\log\frac1{1-p}$ at most by a constant (\cref{rem:scales}), and \eqref{eq:stepprice} is large for every $t\ge1$ and for every choice of the side length $m$. That no step is cheap can also be deduced rigorously from the rigidity of the interface. For every $t\ge1$, the probability that the record is safe, that the origin is not marked as exceptional in it, and that the height at the origin can be moved by $t$ and by $-t$ at a small price is at most a constant times $\mu_N(\abs{b(0)}\ge t)$ (\cref{prop:nocheapstep}), and by \cref{thm:known} this is small if $p$ is close to one. So for $p$ close to one there is no step $t$ with the property above.
\end{itemize}
Close to $p_{\mathrm c}$ this computation is only a heuristic argument, because $\tau(p)$ describes the interface on scales larger than $R(p)$, whereas $t$ is much smaller than $R(p)$. For instance, it does not exclude that the weights depend on the parity of the heights. This is why the proof uses the compactness argument that has been described in \cref{sec:idealocalweights}.

\begin{figure}[t]
\centering
\includegraphics{figures/step-price.pdf}
\caption{Why $p$ has to be close to $p_{\mathrm c}$. (a) The price $d_p(n)$ of separating the cube $[-n,n]^3$ from the boundary of $[-2n,2n]^3$, as a function of $n$ (not to scale). The length $R(p)$ is the place where this price reaches the level $D$. The proof needs $R(p)\ge R_0$. Then the curve passes through the green region, where surgery has a bounded price and a block contains many lattice layers. For $p$ close to one the curve starts above the level $D$. (b),(c) One piece of the interface, with side length $m$, is moved up by $t$. Close to $p_{\mathrm c}$ the interface is irregular on all scales up to $R=R(p)$, and a step $t\ll R$ is hardly visible; the old position is drawn in grey. Close to one the additional walls (orange) consist of $4mt$ closed edges, and each of them has to be paid for. The prices under~(b) and~(c) are those of \eqref{eq:stepprice}. The corresponding rigorous statements are \cref{prop:exceptions,prop:nocheapstep}.}
\label{fig:stepprice}
\end{figure}

\para{Where the proof uses that $p$ is close to $p_{\mathrm c}$.} The compactness argument gives a number $t\in\{1,\dots,T\}$. The bound $T$ depends on the shape of the large columns, in units of $R(p)$, and on the precision that is required. It does not depend on $p$, because all estimates are uniform in $p$ if lengths are measured in units of $R(p)$. The argument works if a shift by $T$ lattice units is small compared with $R(p)$, that is, if $R(p)\ge R_0$, where $R_0$ is a large multiple of $T$. So first the shape of the columns and the precision are fixed, then $T$ and $R_0$ are determined, and only then do we choose $p$, so close to $p_{\mathrm c}$ that $R(p)\ge R_0$. This is possible because $R(p)\to\infty$ as $p\downarrow p_{\mathrm c}$. It is the only essential use of the assumption that $p$ is close to $p_{\mathrm c}$; the details can be found in \cref{sec:choices}. If $p$ is close to one, then $R(p)=1$ (\cref{rem:pbar}), and no step is small compared with $R(p)$.

\para{Larger blocks do not help.} For a given $p$ one could try to carry out our proof with blocks whose side length $n$ is much larger than $R(p)$, in order to have many lattice layers in every block. But then the first of the two properties of $R(p)$ in \cref{sec:idealocalweights} is lost. A surface around a cube of side length $n$ consists of at least $c(n/R(p))^2$ pieces of side length $R(p)$, and its price is at least $c(n/R(p))^2$ (\cref{rem:scales}). So surgery in a block does not have a bounded price any more. This matters for the following reason. The estimates that lead to $t$ are proved for ordinary percolation, where a typical configuration contains no interface, and then they are transferred to $\mu_N$ by surgery (\cref{lem:firstapproach}). If surgery has the price $s$, we need an error smaller than $e^{-s}$ in these estimates. The compactness argument is an application of the pigeonhole principle: two of the first $T$ shifts nearly agree if $T$ is larger than the number of small balls in a covering of a certain compact set. For an error $\delta$ the bound for this number that we use is at least of order $1/\delta$. So the number $T$ that our argument gives is at least of order $\exp(c(n/R(p))^2)$, and this grows much faster than $n$. Hence our sufficient condition, that $T$ is small compared with $n$, cannot be reached by increasing $n$. (This does not exclude that a suitable step can be found by other means.) For the same reason it does not help to increase the number $D$ in the definition of $R(p)$.

So our proof needs a length with two properties at the same time: surgery has a bounded price, and a block contains many lattice layers. Such a length exists only if $p$ is close to $p_{\mathrm c}$; see \cref{fig:stepprice}(a). It does not help either to let $N$ tend to infinity, because the price of a step does not depend on the size of the box. In particular, the argument does not prove too much: if $p$ is close to one, the only property of percolation from which we deduce that the interface is rough, namely the existence of a step that is cheap at most places, is not available.

\para{Values of $p$ in between.} If $p$ is neither close to $p_{\mathrm c}$ nor close to one, then $R(p)$ is a moderate number, and our argument gives no information. The number $R_0$ is extremely large, since it comes from a compactness argument. So the number $p_1$ that comes out of our proof is presumably much closer to $p_{\mathrm c}$ than the true place of the transition.

\subsection{From heights to charges, and the local limit}\label{sec:ideacharges}

We turn to the second task. Fix a safe record $\sigma$. Let $n$ be the small power of $N$ from \cref{sec:idealocalweights}, and let $\mathsf V_n=\{x\in\Z^2:\abs x\le n\}$. So the heights $h=(h_x)_{x\in\mathsf V_n}$ remain random. Let $\psi_\sigma(h)=\mu_N(h\mid\sigma)^{1/2}$. For a function $f:\Z^2\to\Z$ that vanishes outside $\mathsf V_n$ consider the overlap
\[
\chi_\sigma(f)=\sum_h\psi_\sigma(h)\,\psi_\sigma(h+tf).
\]
It is equal to one for $f=0$, and it is close to one if, given $\sigma$, the shift by $tf$ changes the law of $h$ only a little. As a function of $f$ it is positive definite. So it is a characteristic function: there are random variables $Q_x$, $x\in\mathsf V_n$, with values in the circle $\R/\Z$, such that
\[
\chi_\sigma(f)=\EE_\sigma\exp\Bigl(2\pi i\sum_xf(x)Q_x\Bigr).
\]
Here $\EE_\sigma$ is the expectation with respect to the law of these variables, which depends on $\sigma$. We call $Q_x$ the \emph{charge} at $x$. If the weights were Gaussian and the heights real numbers, the charges would be real numbers as well, namely the divergences of a family of independent random currents on the edges. In our case they have the following properties.

\para{Locality.} Let $f_1$ and $f_2$ be functions of this kind such that near every place at most one of them is not constant. Then $\chi_\sigma(f_1+f_2)=\chi_\sigma(f_1-f_2)$, because the weights are local and depend only on differences of heights. It follows that the signs of the two sums $\sum_xf_1(x)Q_x$ and $\sum_xf_2(x)Q_x$ can be changed independently without changing their joint law (\cref{lem:signs}). This symmetry is exact, and it is true for every single safe record.

\para{Smallness on average.} The second property is of a different kind. Typically one height can be moved by $t$ at almost no cost, but this is a statement about the joint law of the record and the heights, and it need not be true for every safe record. A safe record may even determine all heights. Then $\chi_\sigma(f)=0$ for all $f\ne0$, and the charges are independent and uniformly distributed on the circle; there is an example after \cref{lem:largecharges}. So we first choose the record at random, with its law under $\mu_N$ given that it is safe, and then the charges with the law that belongs to this record. For this joint law the charge $Q_x$ at a given place with $\abs x\le n/2$ is close to $0$ with a probability close to one. Moreover, for $k$ given places with $\abs x\le n/2$ and with mutual distances larger than $40$, the probability that none of them is marked as exceptional in the record and that the charges at all of them are large is at most twice the $k$-th power of a small number (\cref{lem:largecharges}); the factor two comes from the condition that the record is safe. This is the only property of the charges for which $p$ has to be close to $p_{\mathrm c}$. If steps are expensive, the argument gives no information about the size of the charges.

\para{What has to be shown.} Suppose that the charge at the origin can almost be computed from the other charges, in the sense that there is a function $g$ with $\abs g=1$ and
\begin{equation}\label{eq:ideaprediction}
\EE\,\bigl|g\bigl((Q_x)_{x\ne0}\bigr)-e^{4\pi iQ_0}\bigr|^2\le\epsilon ,
\end{equation}
where the expectation $\EE$ refers to this joint law and so includes the average over the safe records. For a fixed safe record $\sigma$ let $\epsilon(\sigma)$ be the same expression with $\EE_\sigma$ in the place of $\EE$. So the mean of $\epsilon(\sigma)$ is at most $\epsilon$. We translate this back to heights. Multiplication by $e^{4\pi iQ_0}$ corresponds to moving $h_0$ by $2t$, and multiplication by $g$ corresponds to an operation on $\psi_\sigma$ that involves only the other heights and does not change the law of $h_0$. So, given $\sigma$, the laws of $h_0$ and $h_0+2t$ differ by at most $2\sqrt{\epsilon(\sigma)}$, in the sense that their distribution functions have at most this distance. Therefore, given $\sigma$, every value of $h_0$ has a probability of at most $2\sqrt{\epsilon(\sigma)}$ (see \eqref{eq:atomsigma}). Since the record determines the difference $b(0)-h_0$, the same is true for $b(0)$. We take the average over the safe records. By the Cauchy--Schwarz inequality every value of $b(0)$ has a probability of at most $2\sqrt\epsilon$, up to the small probability that the record is not safe. In other words, if the charge at the origin is determined by the others, the height of the interface at the origin cannot be localised. Thus \cref{thm:main} follows if we prove \eqref{eq:ideaprediction} with $\epsilon=C/\log N$.

\para{If all charges were small.} Suppose first that all charges are so small that they can be represented by small real numbers $Y_x$ whose sums never become large. Let $f$ be the real function in \cref{fig:tent}(a). Using locality for functions with slopes in different annuli one can show that $\sum_xf(x)Y_x$ has a second moment of at most
\[
C\sum_{x\sim y}\bigl(f(x)-f(y)\bigr)^2\le\frac C{\log N}.
\]
Since $f(0)=1$, the number $-\sum_{x\ne0}f(x)Y_x$ is a prediction of the charge at the origin, with a mean square error of order $1/\log N$. This is how the problem of the integers is solved: the function $f$ is used again, but it is not applied to the heights, which are integers, but to the charges, which are typically small.

\para{Large charges and large sums.} The difficulty is that this assumption is not satisfied. There are rare places where the charge is not small. At such a place it is not clear which real number should represent the charge, and a wrong choice has a large effect on the sum. It may also happen that many small charges add up to a sum that is not small. In the proof we do not have to know which of the two reasons applies. We correct the representatives step by step on the scales $L_1<L_2<\dots$, where $L_{i+1}$ is about $L_i^{1.9}$. On each scale we look at the sums $Y(f)=\sum_xf(x)Y_x$ for plateau functions $f$, which are equal to $1$ on a square and decrease slowly to $0$ around it. Where $\abs{Y(f)}$ is not small, the representatives have to be corrected.

What is the right correction? Let $G_1,\dots,G_m$ be plateau functions around the same place with slopes in different annuli; see \cref{fig:signs}(a). With a high probability the numbers $Y(G_j)$ are all close to each other, because the contribution of the charges between two slopes is small. Let $\Theta_j\in\R/\Z$ be the value of $Y(G_j)$ modulo one. By locality the signs of $\Theta_1,\dots,\Theta_m$ can be changed independently, up to a very small error that is discussed below. Let $m$ independent coin flips decide which of the numbers are replaced by their negatives. Suppose that the numbers $\Theta_1,\dots,\Theta_m$ are close to each other, but not close to $0$ or $\frac12$. Then $\Theta_j$ and $-\Theta_j$ are far from each other. So after the coin flips the numbers are again close to each other only if almost all coins show the same side; see \cref{fig:signs}(b). In other words, away from $0$ and $\frac12$, such clustering after independent sign changes is exponentially unlikely in $m$. But the coin flips hardly change the joint law. So, if $m$ is a large multiple of $\log L_i$, the numbers $Y(G_j)$ are close to a multiple of $\frac12$, except for an event whose probability is a large negative power of $L_i$ (\cref{lem:halfintegers}). We subtract this multiple at one point near the centre, and the sum becomes small again. Since the corrections are multiples of $\frac12$, we can control the charges only up to such multiples. This is the reason why \eqref{eq:ideaprediction} contains $2Q_0$ and not $Q_0$.

\begin{figure}[t]
\centering
\includegraphics{figures/signs.pdf}
\caption{Finding the correction. (a) Four plateau functions around a place where the sum has to be corrected, drawn as functions of the logarithm of the distance. Near every place at most one of them is not constant. (b) The signs of the corresponding values $\Theta_j$ can be changed independently, up to a very small error. If the values are close to each other, but not close to one of the two points $0$ and $\frac12$, then after independent changes of signs they are close to each other only with a probability that is exponentially small in the number of the functions.}
\label{fig:signs}
\end{figure}

Two corrections in the same region are much less likely than one. If a place needs a correction on the scale $L_i$ with a probability of at most $L_i^{-A}$, then two distant places in a square of side length $L_{i+1}$ need one with a probability of about $L_i^{-2A}$, up to a fixed power of $L_i$. This is smaller than $L_{i+1}^{-A}=L_i^{-1.9A}$ if $A$ is large. In this way the induction over the scales is closed.

\para{What makes this technical.} The sums $Y(f)$ are estimated by high moments and by an interpolation argument (\cref{sec:moments,sec:probes}). Moreover, the corrections are functions of the charges. So after a change of signs they may be different, and then the exact symmetry is lost. We show that the resulting error is smaller than any power of the scale, because a correction can transport the effect of a change of signs only through long chains of rare events (\cref{sec:parity}).

\para{The local limit.} Consider a window $[-M,M]^3$ and reveal all edges that are not contained in it. If only one of the two clusters reaches the window from outside, then nothing that happens in the window can connect the two halves of the boundary. So the edges in the window are independent and open with probability $p$, as if there were no conditioning; see \cref{fig:local}. If both clusters reach the window, the height of the interface above the origin is in absolute value at most of order $M+1+\varrho$, where the random number $\varrho$ measures how much the interface fluctuates near the window; its second moment is at most of order $(M+1)^2$. So there are essentially only $C(M+1)$ possible values, and each of them has a probability of at most $C/\sqrt{\log N}$. Hence this event has a probability of at most $C(M+1)/\sqrt{\log N}$, with another constant $C$, and this is the estimate in \cref{thm:local}. In the rigid phase the second case is the typical one.

\begin{figure}[t]
\centering
\includegraphics{figures/local.pdf}
\caption{The local limit. (a) The interface does not come near the window, which is reached from outside by only one of the two clusters. Then the conditioning has no influence on the edges in the window. (b) Both clusters reach the window. This requires that the height of the interface above the origin lies in an interval whose length is of order $M+1$, up to random fluctuations of the interface near the window; see \eqref{eq:rhomoment} for the precise statement.}
\label{fig:local}
\end{figure}

\para{The structure of the proof.} \Cref{fig:dependencies} shows how the parts of the proof depend on each other. The results on critical percolation that we quoted in \cref{sec:model} enter through the length $R(p)$. The proof of the reconstruction theorem in \cref{sec:reconstruction} can be read separately.

\begin{figure}[!ht]
\centering
\includegraphics{figures/dependencies.pdf}
\caption{The structure of the proof. The box with the dashed frame contains the results on critical percolation that we quoted in \cref{sec:model}, and the orange boxes are our main results. The green part contains no percolation. The condition $R(p)\ge R_0$, that is, the assumption that $p$ is close to $p_{\mathrm c}$, is essential only for the choice of the step $t$. The proof of \cref{thm:local} also uses \cref{lem:reading} and \cref{lem:marks} directly.}
\label{fig:dependencies}
\end{figure}

\section{Inequalities for conditioned percolation}\label{sec:tools}

This section contains the general tools of the paper. \Cref{sec:labels,sec:sorting} concern independent percolation on a graph some of whose vertices carry one of two labels, conditioned on the event that no open path joins two different labels. \Cref{sec:explorations} contains two further tools, an inequality for explorations and a way of choosing an open path.

\subsection{Labels and the lattice inequality}\label{sec:labels}

We first fix some notation and recall two standard inequalities.

\para{Geometry.} Points of $\Z^3$ are written $v=(x,z)$ with \emph{horizontal position} $x\in\Z^2$ and \emph{height} $z\in\Z$. The set $\{x\}\times\Z$ is the \emph{column} of $x$. We write $\abs{\cdot}$ for the maximum norm on $\Z^d$ and $\R^d$; distances $\dist$ and diameters $\diam$ are taken in this norm. For $v\in\Z^3$ and an integer $r\ge0$ let
\[
B(v,r)=\{w\in\Z^3:\abs{w-v}\le r\},\qquad \partial B(v,r)=\{w:\abs{w-v}=r\},\qquad B(r)=B(0,r).
\]
If $r\ge0$ is not an integer, $B(v,r)$ is defined by the same formula, and $\partial B(v,r)=\partial B(v,\floor r)$. The same notation is used in $\Z^2$.
Two vertices of $\Z^d$ are \emph{neighbours} if their Euclidean distance is one, and \emph{$\star$-neighbours} if they are different and their maximum-norm distance is one. Unless another graph is mentioned, connectedness of a set of vertices refers to the nearest-neighbour graph. We call a set \emph{$\star$-connected} if it is connected with respect to $\star$-neighbours.

\para{Percolation.} Every graph is locally finite, and its edges are independently \emph{open} or \emph{closed}. A path may visit a vertex more than once; if this has to be excluded, we say that it has no repeated vertices. An \emph{open path} uses open edges only; a single vertex is an open path of length zero. For sets $U,V,W$ of vertices, $U\conn V$ means that an open path joins a vertex of $U$ to a vertex of $V$, and ``$U\conn V$ in $W$'' means that there is such a path all of whose vertices lie in $W$. The \emph{cluster} of a vertex is the set of all vertices joined to it by open paths. On $\Z^3$ with equal edge probabilities $p$ we write $\PP_p$ or simply $\PP$.

\para{Constants.} The letters $c,C$ denote positive finite constants, small and large respectively, which may change from line to line. On what they may depend is said where it matters; see in particular the end of \cref{sec:nearcritical}. A constant that is needed later carries an index. A statement ``for large $n$'' means for all $n$ larger than such a constant. Some other letters have different meanings in different sections. For example, $\sigma$ is the cost of a flat surface in \cref{sec:geometry} and a record from \cref{sec:weights} on, and $L$ is the side length $HR$ of a cell in \cref{sec:gates,sec:weights,sec:conclusion} and one of the scales $L_i$ in \cref{sec:reconstruction}.

\para{Two standard inequalities.} Events are \emph{increasing} if opening further edges cannot destroy them. Two increasing events $E_1,E_2$ satisfy Harris' inequality \cite{Harris60} $\PP(E_1\cap E_2)\ge\PP(E_1)\PP(E_2)$. The same holds for two decreasing events, and the reverse inequality holds if one of the events is increasing and the other one decreasing. We write $E_1\circ E_2$ for the event that $E_1$ and $E_2$ occur \emph{disjointly}, that is, that there are two disjoint sets of open edges such that the first one guarantees $E_1$ and the second one $E_2$. The van den Berg--Kesten inequality \cite{BK85} states $\PP(E_1\circ E_2)\le\PP(E_1)\PP(E_2)$ for increasing events that depend on finitely many edges.

\para{Labels.} Boundary conditions will be described by labels.

\begin{definition}[Labels]\label{def:labels}
Let $G$ be a graph with vertex set $V$, whose edges $e$ are open independently with probabilities $p_e\in[0,1]$; the law is denoted by $\PP$. A \emph{label} on $G$ is a map $f:V\to\{\Tp,\free,\Bt\}$; the symbol $\free$ means ``no label''. We order the symbols by $\Tp<\free<\Bt$ and labels pointwise; $f\wedge g$ and $f\vee g$ are the pointwise minimum and maximum. A label $f$ is \emph{compatible} (with the configuration of open edges) if no open path joins a vertex with label $\Bt$ to a vertex with label $\Tp$. Put
\[
Z(f)=Z_G(f)=\PP(f\text{ is compatible}),\qquad \PP_f=\PP(\,\cdot\mid f\text{ is compatible})\ \text{ if }Z(f)>0 .
\]
Let $X_f$ and $Y_f$ be the sets of vertices that are joined by open paths to some vertex with label $\Bt$ and with label $\Tp$, respectively. A vertex is \emph{neutral} (for $f$) if it belongs neither to $X_f$ nor to $Y_f$.
\end{definition}

An edge whose two endpoints carry the same label $\Bt$, or the same label $\Tp$, has no influence on compatibility. We may therefore add or remove such edges at will. In particular, all infinite graphs below reduce to finite ones, because their labels are constant $\Bt$ or constant $\Tp$ outside a finite set.

\begin{lemma}[Lattice inequality]\label{lem:lattice}
For all labels $f,g$ on a finite graph
\begin{equation}\label{eq:lattice}
Z(f)\,Z(g)\le Z(f\wedge g)\,Z(f\vee g).
\end{equation}
\end{lemma}

\begin{proof}
Both sides are polynomials in the numbers $p_e$. So we may assume $0<p_e<1$ for all $e$. Then $Z(f)>0$ for every $f$, because all edges may be closed.

\emph{Step 1. Exploring one side.} Let $X\supseteq f^{-1}(\Bt)$ be a set that contains no vertex with label $\Tp$. Whether $X_f=X$ is decided by the edges with at least one endpoint in $X$, and if $X_f=X$, then $f$ is compatible and all edges between $X$ and $V\setminus X$ are closed. Hence, under $\PP_f$ and given $X_f=X$, the edges with both endpoints in $V\setminus X$ are independent and have their original probabilities, and $Y_f$ is the set of vertices joined to $f^{-1}(\Tp)$ by open paths in $V\setminus X$. The same is true with the two labels interchanged.

\emph{Step 2. Monotonicity.} We claim that for $f\le g$ the set $X_f$ under $\PP_f$ is stochastically smaller than $X_g$ under $\PP_g$, and $Y_f$ is stochastically larger than $Y_g$. To see this, let $\eta_1,\eta_1',\eta_2,\eta_2',\dots$ be independent samples of all edges. Starting from $X^0=f^{-1}(\Bt)$, define alternately $Y^n$ as the set of vertices joined to $f^{-1}(\Tp)$ by $\eta_n$-open paths in $V\setminus X^{n-1}$, and $X^n$ as the set of vertices joined to $f^{-1}(\Bt)$ by $\eta'_n$-open paths in $V\setminus Y^n$. By Step~1 the joint law of $(X_f,Y_f)$ under $\PP_f$ is invariant for this Markov chain. If $\eta_n$ and $\eta_n'$ have no open edges, which has positive probability, then $(X^n,Y^n)=(f^{-1}(\Bt),f^{-1}(\Tp))$, whatever the past was. So the chain forgets its starting point, and $(X^n,Y^n)$ converges in law to $(X_f,Y_f)$. Run the chain for $g$ with the same samples. At the start the $\Bt$-set for $f$ is contained in that for $g$. If this holds for $X^{n-1}$, then the $\Tp$-set for $f$ has more sources and fewer obstacles than the one for $g$, so it is the larger one; and then the next $\Bt$-set for $f$ has fewer sources and more obstacles, so it is the smaller one. The inclusions are preserved for ever, and the claim follows by letting $n\to\infty$.

\emph{Step 3. Changing one symbol.} Let $f(v)=\free$, and let $f^{\Bt}$ and $f^{\Tp}$ be obtained from $f$ by putting $\Bt$ and $\Tp$ at $v$. Since $f^{\Bt}$ is compatible if and only if $f$ is compatible and $v\notin Y_f$,
\[
\frac{Z(f^{\Bt})}{Z(f)}=\PP_f(v\notin Y_f),\qquad \frac{Z(f)}{Z(f^{\Tp})}=\frac1{\PP_f(v\notin X_f)} .
\]
By Step~2 both quotients are nondecreasing functions of the other values of $f$. So the factor by which $Z$ is multiplied when the symbol at $v$ is raised by one step is the larger, the larger the label is elsewhere.

\emph{Step 4. Conclusion.} Let $U=\{v:f(v)>g(v)\}$. We obtain $f$ from $f\wedge g$, and $f\vee g$ from $g$, by raising the symbols at the vertices of $U$ from $g(v)$ to $f(v)$. We do this in the same order and one step at a time. At every stage the two current labels agree on $U$, and outside $U$ the first one equals $f$ and the second one equals $g\ge f$. By Step~3 each factor in the first procedure is at most the corresponding factor in the second one. Multiplication gives $Z(f)/Z(f\wedge g)\le Z(f\vee g)/Z(g)$.
\end{proof}

We shall often put several labels on the same graph, and then it matters that they are compared one by one.

\begin{definition}[Overlay]\label{def:overlay}
Labels $f_1,\dots,f_n$ on the same graph are \emph{consistent} if no vertex has label $\Bt$ in one of them and $\Tp$ in another one. In this case their \emph{overlay} $f_1\sqcup\dots\sqcup f_n$ has the symbol $\Bt$ where at least one $f_i$ has it, the symbol $\Tp$ where at least one $f_i$ has it, and $\free$ elsewhere. If the labels are not consistent we put $Z(f_1\sqcup\dots\sqcup f_n)=0$.
\end{definition}

\begin{lemma}[Lattice inequality for overlays]\label{lem:overlay}
For labels $f_1,\dots,f_n$ and $g_1,\dots,g_n$ on a finite graph
\begin{equation}\label{eq:overlay}
Z\Bigl(\bigsqcup_i f_i\Bigr)Z\Bigl(\bigsqcup_i g_i\Bigr)\le Z\Bigl(\bigsqcup_i (f_i\wedge g_i)\Bigr)Z\Bigl(\bigsqcup_i (f_i\vee g_i)\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
We may assume that $(f_i)$ and $(g_i)$ are consistent; let $f$ and $g$ be their overlays. Consider the labels $f_i\wedge g_i$ at a vertex $v$. Some of them equals $\Tp$ if and only if $f(v)=\Tp$ or $g(v)=\Tp$, that is, if $(f\wedge g)(v)=\Tp$. If some of them, say the one with index $i$, equals $\Bt$, then $f_i(v)=g_i(v)=\Bt$ and hence $f(v)=g(v)=\Bt$. So the labels $f_i\wedge g_i$ are consistent, and their overlay arises from $f\wedge g$ by replacing some symbols $\Bt$ by $\free$. Removing labels can only increase $Z$. In the same way $\bigsqcup_i(f_i\vee g_i)$ arises from $f\vee g$ by replacing some symbols $\Tp$ by $\free$. Now \eqref{eq:overlay} follows from \eqref{eq:lattice}.
\end{proof}

The first application is to sorting. Given $m$ families $(f^s_i)_{1\le i\le n}$, $s=1,\dots,m$, of labels, sort for every $i$ and every vertex $v$ the symbols $f^1_i(v),\dots,f^m_i(v)$ in increasing order, and let $f_i^{(r)}(v)$ be the symbol of rank $r$. Sorting can be carried out by finitely many steps in which two entries $s<s'$ are replaced by their minimum and their maximum, and the same sequence of steps can be used for all $i$ and $v$. So \eqref{eq:overlay} gives
\begin{equation}\label{eq:sorting}
\prod_{s=1}^m Z\Bigl(\bigsqcup_i f_i^s\Bigr)\le\prod_{r=1}^m Z\Bigl(\bigsqcup_i f_i^{(r)}\Bigr).
\end{equation}

\para{Log-supermodular weights.} A function $\Phi\ge0$ on $\Z^m$ is called \emph{log-supermodular} if $\Phi(g)\Phi(g')\le\Phi(g\wedge g')\Phi(g\vee g')$ for all $g,g'$. We use three standard facts about such functions; all sums below have finitely many nonzero terms.
\begin{enumerate}[label=(\alph*)]
\item If four functions $\Phi_1,\dots,\Phi_4\ge0$ satisfy $\Phi_1(g)\Phi_2(g')\le\Phi_3(g\wedge g')\Phi_4(g\vee g')$ for all $g,g'$, then the same inequality holds for the functions that arise by summation over one or several coordinates. This is the four functions theorem of Ahlswede and Daykin \cite{AD78}. In particular, marginals of log-supermodular functions are log-supermodular.
\item If $\Phi$ is log-supermodular and normalised to a probability distribution, then increasing functions are positively correlated \cite{FKG71}.
\item If $\Phi_1,\Phi_2$ are normalised and $\Phi_1(g)\Phi_2(g')\le\Phi_1(g\wedge g')\Phi_2(g\vee g')$, then $\Phi_1$ is stochastically smaller than $\Phi_2$ \cite{Holley74}.
\end{enumerate}
The functions $g\mapsto e^{-\kappa\abs{g_i-g_k}}$, $\kappa\ge0$, are log-supermodular, because $\abs{a\wedge a'-b\wedge b'}+\abs{a\vee a'-b\vee b'}\le\abs{a-b}+\abs{a'-b'}$. Products of log-supermodular functions are log-supermodular.

\para{The extended box.} Let $Q_N=[-N,N]^2\cap\Z^2$ and let $\partial Q_N=\{x\in Q_N:\abs x=N\}$. It is convenient to replace the cube $\Lambda_N=[-N,N]^3\cap\Z^3$ by the \emph{extended box} $Q_N\times\Z$ with its nearest-neighbour edges, and to describe the boundary condition by a label.

\begin{definition}[Physical label]\label{def:physical}
The \emph{physical label} $\alpha=\alpha_N$ on $Q_N\times\Z$ is
\[
\alpha(x,z)=\begin{cases}\Bt&\text{if }z\le-N,\text{ or }x\in\partial Q_N\text{ and }z\le0,\\ \Tp&\text{if }z\ge N,\text{ or }x\in\partial Q_N\text{ and }z\ge1,\\ \free&\text{otherwise.}\end{cases}
\]
The sets $\{z\le-N\}$ and $\{z\ge N\}$ are called the lower and the upper \emph{cap}, and the columns over $\partial Q_N$ the \emph{lateral} columns.
\end{definition}

\begin{lemma}[Extension]\label{lem:extension}
The event $\Disc_N$ that no open path in $\Lambda_N$ joins $\{(x,z)\in\partial\Lambda_N:z\le0\}$ to $\{(x,z)\in\partial\Lambda_N:z\ge1\}$ coincides with the event that $\alpha_N$ is compatible. On this event the sets of vertices of $\Lambda_N$ that are joined inside $\Lambda_N$ to these two sets are $X_\alpha\cap\Lambda_N$ and $Y_\alpha\cap\Lambda_N$.
\end{lemma}

\begin{proof}
On $\Lambda_N$ the label $\alpha$ is $\Bt$ on the first set, $\Tp$ on the second set, and $\free$ elsewhere. Every edge of $Q_N\times\Z$ that is not an edge of $\Lambda_N$ joins two vertices of the same cap. An open path in $Q_N\times\Z$ that joins two different labels contains a segment from a last vertex with label $\Bt$ to the next vertex with label $\Tp$, or conversely, and this segment stays in $\Lambda_N$. Likewise, a shortest open path from a vertex of $\Lambda_N$ to the set of vertices with a given label stays in $\Lambda_N$.
\end{proof}

From now on we work in the extended box. We write $\Disc=\Disc_N$, $\mu=\mu_N=\PP(\cdot\mid\Disc_N)=\PP_\alpha$ and $X=X_\alpha$, $Y=Y_\alpha$. On $\Disc$ let
\begin{equation}\label{eq:bt}
b(x)=\max\{z:(x,z)\in X\},\qquad t(x)=\min\{z:(x,z)\in Y\}\qquad(x\in Q_N).
\end{equation}
By \cref{lem:extension} this agrees with the definition in the introduction. We have $-N\le b(x)\le N-1$ and $-N+1\le t(x)\le N$. Some arguments use the graph $Q\times\Z$ with a subset $Q\subseteq Q_N$; the restriction of $\alpha$ to it is denoted by $\alpha$ again.

\para{Cuts.} We shall often use that the boundary of a connected set with connected complement is connected in a suitable sense. A \emph{closed walk} is a sequence of vertices in which successive vertices, and the last and the first one, are joined by edges; we count how often it uses an edge only modulo $2$, and add walks modulo $2$ accordingly.

\begin{lemma}[Cuts]\label{lem:cuts}
Let $\Gamma$ be a connected graph and let $\mathcal S$ be a family of closed walks such that every closed walk in $\Gamma$ is a finite sum of members of $\mathcal S$ modulo $2$. Let $A$ be a set of vertices such that $A$ and its complement are nonempty and connected, and let $\partial A$ be the set of edges between them. Call two edges of $\partial A$ adjacent if some member of $\mathcal S$ uses both of them. Then $\partial A$ is connected with respect to this relation.
\end{lemma}

\begin{proof}
Otherwise $\partial A$ is the disjoint union of two nonempty sets $K_1,K_2$ such that no member of $\mathcal S$ uses edges of both. Every closed walk crosses $\partial A$ an even number of times. So every member of $\mathcal S$ uses edges of $K_1$ an even number of times, and hence every closed walk does. Choose edges $a_1a_1'\in K_1$ and $a_2a_2'\in K_2$ with $a_1,a_2\in A$. Joining $a_1$ with $a_2$ inside $A$ and $a_1'$ with $a_2'$ inside the complement we obtain a closed walk that uses $K_1$ exactly once. This is a contradiction.
\end{proof}

In $\Z^d$, in a box of $\Z^d$, and in $Q_N\times\Z$ every closed walk is a sum of unit squares, that is, of closed walks around squares of side length one. If $\mathcal S$ consists of the unit squares, the endpoints in $A$ of two adjacent edges of $\partial A$ are equal or $\star$-neighbours, and so are their endpoints outside $A$.

We shall also count connected sets. In a graph in which every vertex has at most $\Delta\ge2$ neighbours, the number of connected sets of $n$ vertices that contain a given vertex is at most $\Delta^{2n}$: walk around a spanning tree.

\subsection{Labels on columns}\label{sec:sorting}

We now consider labels that are the same on all columns over a set of horizontal positions. Let $w$ be a positive even integer. We divide the heights into the \emph{blocks}
\begin{equation}\label{eq:blocks}
I_j=\{z\in\Z:jw-w/2<z\le jw+w/2\},\qquad j\in\Z .
\end{equation}
So $I_j=\{jw+1-w/2,\dots,jw+w/2\}$. Let $S\subseteq Q_N$. A \emph{block label} on $S$ is a map $F:\Z\to\{\Bt,\free,\Tp\}$ with $F(j)=\Bt$ for all sufficiently small $j$ and $F(j)=\Tp$ for all sufficiently large $j$; we identify it with the label on $S\times\Z$ that puts the symbol $F(j)$ at all vertices of $S\times I_j$. Define
\begin{equation}\label{eq:lg}
g(F)=\#\{j:F(j)=\free\},\qquad l(F)=\sum_{j\in\Z}\bigl(\1\{F(j)=\Bt\}-\1\{j\le0\}\bigr),
\end{equation}
and let $F^{\uparrow}$ be the block label with $F^{\uparrow}(j)=\Bt$ for $j\le l(F)$, $F^{\uparrow}(j)=\free$ for $l(F)<j\le l(F)+g(F)$, and $F^{\uparrow}(j)=\Tp$ for $j>l(F)+g(F)$. In words, $F^\uparrow$ has the same number of symbols of each kind, but sorted from bottom to top in the order $\Bt,\free,\Tp$.

\begin{lemma}[Sorting columns]\label{lem:sorting}
Let $Q\subseteq Q_N$, let the edge probabilities of $Q\times\Z$ be invariant under the shift by $w$, let $S_1,\dots,S_m$ be disjoint subsets of $Q$, and let $F_i$ be a block label on $S_i$. Then
\begin{equation}\label{eq:sortcol}
Z\bigl(\alpha\sqcup F_1\sqcup\dots\sqcup F_m\bigr)\le Z\bigl(\alpha\sqcup F_1^{\uparrow}\sqcup\dots\sqcup F_m^{\uparrow}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $f=\alpha\sqcup F_1\sqcup\dots\sqcup F_m$ be consistent. Choose $M$ such that $F_i(j)=\Bt$ for $j\le-M$ and $F_i(j)=\Tp$ for $j\ge M$, for all $i$; then $\abs{l(F_i)}\le M$. For $J>4M$ consider the $2J+1$ families that arise when $\alpha,F_1,\dots,F_m$ are shifted upwards by $sw$, $-J\le s\le J$. Each overlay has the same compatibility probability $Z(f)$. We sort these families as in \eqref{eq:sorting}.

In each column $\alpha$ is nonincreasing in the height. So the symbol of the shifted label at a fixed vertex is nondecreasing in $s$, and the sorted family of rank $r$ contains just the shift of $\alpha$ by $s=r-J-1$.

Now consider $F_i$ at a block $j$ with $\abs j\le J-M$. The symbols at this block are $F_i(j-s)$, $-J\le s\le J$. Among them there are $g(F_i)$ symbols $\free$ and
\[
\#\{k\in[j-J,j+J]:F_i(k)=\Bt\}=l(F_i)+\#\{k\in[j-J,j+J]:k\le0\}=l(F_i)+J-j+1
\]
symbols $\Bt$. Since $\Tp<\free<\Bt$, the symbol of rank $r$ is $\Bt$ if and only if $r>2J+1-(l(F_i)+J-j+1)$, that is, $j-(r-J-1)\le l(F_i)$; and it is $\Tp$ if and only if $j-(r-J-1)>l(F_i)+g(F_i)$. This is the symbol of $F_i^\uparrow$, shifted by $s=r-J-1$.

Finally let $4M<r\le2J+1-4M$, and let $j<-(J-M)$. At most $2M$ of the symbols $F_i(j-s)$ are different from $\Bt$, because this requires $-M<j-s\le j+J<M$. So the symbol of rank $r$ is $\Bt$. The shift of $F_i^{\uparrow}$ by $s=r-J-1$ has the symbol $\Bt$ there as well, because $j-s<-J+M-r+J+1\le-3M\le l(F_i)$. The case $j>J-M$ is symmetric.

So for $4M<r\le 2J+1-4M$ the sorted family of rank $r$ is the shift of $(\alpha,F_1^\uparrow,\dots,F_m^\uparrow)$ by $(r-J-1)w$. The other at most $8M$ factors on the right side of \eqref{eq:sorting} are at most one. Hence $Z(f)^{2J+1}\le Z(\alpha\sqcup F_1^\uparrow\sqcup\dots\sqcup F_m^\uparrow)^{2J+1-8M}$. Taking the $(2J+1)$-st root and letting $J\to\infty$ we get \eqref{eq:sortcol}.
\end{proof}

\para{Sums over windows.} Let $S\subseteq Q_N$, let $l$ be an integer and $q\ge0$ an integer. The \emph{window} $\omega^S_{l,q}$ is the block label on $S$ with $\omega_{l,q}^S(j)=\Bt$ for $j\le l$, $\omega^S_{l,q}(j)=\free$ for $l<j\le l+q$ and $\omega^S_{l,q}(j)=\Tp$ for $j>l+q$. We want to sum the probability that such a window is compatible over all positions $l$.

\begin{lemma}[Window sums]\label{lem:windows}
Let $f=\alpha\sqcup f'$ be a label on $Q\times\Z$, $Q\subseteq Q_N$, with $Z(f)>0$, let $S\subseteq Q$ be nonempty, and let $C_0,c_0>0$. Suppose that for all $l,q$ with $Z(f\sqcup\omega_{l,q}^S)>0$ and every set $J$ of $d\ge1$ consecutive integers
\begin{equation}\label{eq:neutralblocks}
\PP_{f\sqcup\omega_{l,q}^S}\Bigl(\text{all vertices of }S\times\bigcup_{j\in J}I_j\text{ are neutral}\Bigr)\le C_0e^{-c_0d}.
\end{equation}
Then, with a constant $C$ that depends only on $C_0$ and $c_0$,
\begin{equation}\label{eq:windowsum}
\sum_{l\in\Z}\PP_f\bigl(f\sqcup\omega_{l,q}^S\text{ is compatible}\bigr)\le C(1+q)\qquad(q\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Write $\omega_{l,q}$ for $\omega_{l,q}^S$ and let $K_q$ be the left side of \eqref{eq:windowsum}. If $\omega_{l,q}$ is consistent with the two caps, then $I_l$ does not lie in the upper cap and $I_{l+q+1}$ does not lie in the lower one. So there are at most $q+C_N$ possible values of $l$, where $C_N$ depends on $N$ and $w$, and $K_q\le q+C_N$.

Suppose that for the same configuration $f\sqcup\omega_{l,q}$ and $f\sqcup\omega_{l+j,q}$ are both compatible, where $j>q$. Then $f\sqcup\omega_{l,q+j}$ is compatible as well, because it arises from $f\sqcup\omega_{l,q}$ by removing labels. Consider a vertex $v$ in $S\times I_k$ with $l+q<k\le l+j$. It has label $\Tp$ in the first window, so it is not joined to a $\Bt$ of $f$ or to a $\Bt$ of $\omega_{l,q}$. It has label $\Bt$ in the second window, so it is not joined to a $\Tp$ of $f$ or to a $\Tp$ of $\omega_{l+j,q}$. Hence $v$ is neutral for $f\sqcup\omega_{l,q+j}$. By \eqref{eq:neutralblocks} the probability under $\PP_f$ of this situation is at most
\[
\PP_f(f\sqcup\omega_{l,q+j}\text{ is compatible})\,C_0e^{-c_0(j-q)} .
\]
Now let $q\ge1$. In every configuration for which some window of width $q$ is compatible let $l_0$ be the smallest position of such a window. There are at most $2q$ compatible positions in $[l_0,l_0+2q)$. Every other one is of the form $l_0+j$ with $j\ge2q$. Taking expectations and summing over the possible values of $l_0$ we get
\[
K_q\le2q+\sum_{j\ge2q}C_0e^{-c_0(j-q)}K_{q+j}\qquad(q\ge1).
\]
Let $q_0\ge1$ and $\Sigma=\sup_{q\ge q_0}K_q/q$, which is finite by the first paragraph. For $q\ge q_0$ we have
\[
\frac{K_q}q\le2+\Sigma\sum_{i\ge q}C_0e^{-c_0i}\,\frac{2q+i}{q}\le2+\frac\Sigma2,
\]
if $q_0$ is large enough, depending on $C_0$ and $c_0$. So $\Sigma\le4$. For $q<q_0$ we use $K_q\le K_{q_0}\le4q_0$; this holds because $\omega_{l,q_0}$ is compatible whenever $\omega_{l,q}$ is.
\end{proof}

\para{Differences of heights.} Consider disjoint nonempty sets $S_1,\dots,S_m\subseteq Q\setminus\partial Q_N$ and integers $a_1,\dots,a_m\ge0$. For $h\in\Z$ let $\lambda_i(h)$ be the label on $S_i\times\Z$ that is $\Bt$ on the blocks $j<h-a_i$, $\Tp$ on the blocks $j>h+a_i$, and $\free$ on the other blocks. We call it the \emph{window with centre $h$ and half-width $a_i$}. The following holds.
\begin{enumerate}[label=(\alph*)]
\item $\lambda_i(h)\le\lambda_i(h+1)$.
\item The shift of $\lambda_i(h)$ by $w$ upwards is $\lambda_i(h+1)$.
\item The reflection $z\mapsto1-z$ together with an exchange of the symbols $\Bt$ and $\Tp$ maps $\lambda_i(h)$ to $\lambda_i(-h)$, because it maps $I_j$ to $I_{-j}$.
\end{enumerate}
We also use the index $0$ for the lateral columns and put $h_0=0$. Let $\kappa_{ik}=\kappa_{ki}\ge0$ for $0\le i<k\le m$, and define
\begin{equation}\label{eq:heightlaw}
\mathsf w(h)=Z\bigl(\alpha\sqcup\lambda_1(h_1)\sqcup\dots\sqcup\lambda_m(h_m)\bigr)\exp\Bigl(-\sum_{0\le i<k\le m}\kappa_{ik}\abs{h_i-h_k}\Bigr),\qquad h\in\Z^m .
\end{equation}
Because of the caps, and since the sets $S_i$ are not empty, $\mathsf w(h)\ne0$ for finitely many $h$ only. Assume that $\mathsf w$ is not identically zero and let $\nu$ be the probability distribution on $\Z^m$ proportional to $\mathsf w$.

\begin{lemma}[Differences of heights]\label{lem:differences}
Suppose that the edge probabilities of $Q\times\Z$ do not depend on the height. For $0\le i,k,l\le m$ the following holds under $\nu$.
\begin{enumerate}[label=(\roman*)]
\item $\Var(h_i-h_k)\le\Var(h_i-h_l)+\Var(h_l-h_k)$ and $\abs{\EE_\nu(h_i-h_k)}\le\frac12$.
\item Let $i\ne k$ and $\phi(j)=\nu(h_i-h_k=j)$. Then
\begin{equation}\label{eq:logconcave}
\phi(a)\,\phi(b)\le\phi(a+1)\,\phi(b-1)\qquad\text{for all integers }a<b .
\end{equation}
In particular the set $\{\phi>0\}$ is an interval, and $\phi(j-1)\phi(j+1)\le\phi(j)^2$ for all $j$. Moreover $\phi(j)\le2\phi(j')$ whenever $0\le j'\le j$ or $j\le j'\le0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1. A translation invariant weight.} For $g=(g_0,g_1,\dots,g_m)\in\Z^{m+1}$ let
\[
\Phi(g)=Z\bigl(\alpha^{(g_0)}\sqcup\lambda_1(g_1)\sqcup\dots\sqcup\lambda_m(g_m)\bigr)\exp\Bigl(-\sum_{i<k}\kappa_{ik}\abs{g_i-g_k}\Bigr),
\]
where $\alpha^{(s)}$ is the physical label shifted upwards by $sw$. By (b) the function $\Phi$ does not change if the same integer is added to all coordinates, and $\Phi(0,h)=\mathsf w(h)$. Hence, for every $k\in\{0,\dots,m\}$, the distribution proportional to $\Phi$ on $\{g:g_k=0\}$ is the law of $(h_i-h_k)_{0\le i\le m}$ under $\nu$. The labels $\alpha^{(s)}$ are nondecreasing in $s$, because $\alpha$ is nonincreasing in the height. By (a) and \eqref{eq:overlay}, $\Phi$ is log-supermodular.

\emph{Step 2. Variances.} On $\{g:g_l=0\}$ the function $\Phi$ is log-supermodular in the remaining coordinates. So the coordinates $g_i$ and $g_k$ are positively correlated, that is, $\Cov(h_i-h_l,h_k-h_l)\ge0$. This gives the first statement in (i).

\emph{Step 3. Log-concavity.} By fact (a) in \cref{sec:labels} the function $\Psi(a,b)=\sum_{g:\,g_i=a,g_k=b}\Phi(g)$ is log-supermodular. It depends only on $a-b$ and is a multiple of $\phi(a-b)$. Let $a<b$. Since $a\le b-1$, a comparison of the points $(a,0)$ and $(b-1,-1)$ gives $\Psi(a,0)\Psi(b-1,-1)\le\Psi(a,-1)\Psi(b-1,0)$, and this is \eqref{eq:logconcave}. If $\phi(a)>0$ and $\phi(b)>0$, where $a<b$, then also $\phi(a+1)>0$ and $\phi(b-1)>0$, and by induction $\phi$ is positive at all integers between $a$ and $b$. So $\{\phi>0\}$ is an interval. This does not follow from the inequality for three successive integers alone. The latter is the case $a=j-1$, $b=j+1$ of \eqref{eq:logconcave}.

\emph{Step 4. Comparison with the reflected law.} Let $\alpha'$ be the label that arises from $\alpha$ if both caps are raised by one and the lateral columns are left as they are: $\alpha'$ is $\Bt$ for $z\le-N+1$ and $\Tp$ for $z\ge N+1$, and on the lateral columns it is $\Bt$ for $z\le0$ and $\Tp$ for $z\ge1$. Then
\[
\alpha\le\alpha'\le\alpha^{(1)}.
\]
Let $\nu',\nu^{(1)}$ be defined like $\nu$, but with $\alpha'$ and $h_0=0$, and with $\alpha^{(1)}$ and $h_0=1$, respectively. By (b), $\nu^{(1)}$ is the image of $\nu$ under the addition of one to all coordinates. The reflection $z\mapsto1-z$ with exchange of $\Bt$ and $\Tp$ maps $\alpha'$ to $\alpha$. So by (c), $\nu'$ is the image of $\nu$ under $h\mapsto-h$.

Write $\mathsf w_0,\mathsf w_1,\mathsf w_2$ for the weights that belong to $\nu,\nu',\nu^{(1)}$. By \eqref{eq:overlay} we have $\mathsf w_n(g)\mathsf w_{n'}(g')\le\mathsf w_n(g\wedge g')\mathsf w_{n'}(g\vee g')$ for $n\le n'$. By fact (a) the same is true for the marginals of two coordinates. We deduce two things from fact (c): the laws of a single coordinate $g_k$ increase stochastically with $n$; and if $b\le b'$, the conditional law of $g_i$ given $g_k=b$ for the index $n$ is stochastically smaller than the conditional law of $g_i$ given $g_k=b'$ for the index $n'$.

Let first $i,k\ge1$. Sample $g_k$ for $n=0,1,2$ as quantiles with the same uniform variable. The value for $n=2$ is the value for $n=0$ plus one. So the value for $n=1$ exceeds the one for $n=0$ by $0$ or $1$. Given these three values, sample $g_i$ from the three conditional laws, again with a common uniform variable. The conditional law for $n=2$ is that for $n=0$ shifted by one. So again the value for $n=1$ exceeds the one for $n=0$ by $0$ or $1$. In this way we obtain variables $\Delta$ and $\Delta'$ with the laws of $h_i-h_k$ and of $-(h_i-h_k)$ under $\nu$, such that $\abs{\Delta-\Delta'}\le1$. If $i=0$ or $k=0$, the same follows from the first sampling alone.

\emph{Step 5. Conclusion.} Taking expectations we get $2\abs{\EE_\nu(h_i-h_k)}=\abs{\EE(\Delta'-\Delta)}\le1$. Moreover $\PP(\Delta\ge1)\le\PP(\Delta'\ge0)=\PP(\Delta\le0)$, and likewise $\PP(\Delta\le-1)\le\PP(\Delta\ge0)$, that is,
\begin{equation}\label{eq:median}
\sum_{j>0}\phi(j)\le\sum_{j\le0}\phi(j),\qquad \sum_{j<0}\phi(j)\le\sum_{j\ge0}\phi(j).
\end{equation}
By Step~3 the set $\{\phi>0\}$ is an interval, on which $\phi$ is log-concave, and by \eqref{eq:median} it contains $0$. Let $j>0$ and suppose that $\phi(j)>\phi(0)$. Put $u=(\phi(j)/\phi(0))^{1/j}>1$. By log-concavity $\phi(n)\ge u^n\phi(0)$ for $0\le n\le j$ and $\phi(n)\le u^n\phi(0)$ for $n\le0$. Inserting this into \eqref{eq:median} we find
\[
\frac{u(u^j-1)}{u-1}=\sum_{n=1}^ju^n\le\sum_{n\le0}u^n=\frac u{u-1},
\]
hence $u^j\le2$. So $\phi(j)\le2\phi(0)$ in all cases. If $0\le j'\le j$, then $\phi(j')\ge\min(\phi(0),\phi(j))\ge\phi(j)/2$ by log-concavity. Negative $j$ are treated in the same way.
\end{proof}

\subsection{Explorations and the choice of an open path}\label{sec:explorations}

Both main results of this subsection are proved by the same entropy argument. \Cref{lem:exploration} bounds the probability of an event about unlabelled clusters under the conditional law $\PP_f$ by a power of its probability without any conditioning. \Cref{lem:path} says that an open path between two given sets can be chosen in such a way that, seen from elsewhere, it is almost as easy to hit as a fixed path. The second result is a version of an inequality of Feng \cite[Theorem~2]{Feng26}. There it is proved with the exponent $\frac13$, which is better than our exponent $\frac19$; the value is not important for us.

Steps~1--3 in the proof of \cref{lem:path}, that is, the splitting of the vertices, the random choice of the path and the colours, follow \cite{Feng26}. The comparison in Step~4 is obtained in \cite{Feng26} by an induction over the edges. We use relative entropy instead, because then the argument is the same as for \cref{lem:exploration}.

\para{An inequality for one edge.} For $r\in[0,1]$ and $p\in(0,1)$ let
\[
D(r\,\|\,p)=r\log\frac rp+(1-r)\log\frac{1-r}{1-p}\ \ge0
\]
be the relative entropy of two coin flips, with $0\log0=0$. It is convex in $r$. For $r\le w\le1$ put $G(w)=w\,D(r/w\,\|\,p)$, and $G(0)=0$ if $r=w=0$. So $G(1)=D(r\,\|\,p)$.

\begin{lemma}\label{lem:oneedge}
Let $r\in[0,1]$ and $p\in(0,1)$.
\begin{enumerate}[label=(\alph*)]
\item If $s,s'\ge0$ and $r+s+s'\le1$, then $G(1-s)+G(1-s')+G(1-s-s')\ge\frac13G(1)$.
\item If $0\le s'\le s/2$ and $r+s\le1$, then $\frac13G(1-s)+\frac23G(1-s')\ge\frac19G(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
A computation gives $G'(w)=\log\frac{1-r/w}{1-p}$ for $r<w\le1$. If $r\ge p$, then $G'\le0$ on $(r,1]$, so $G(w)\ge G(1)$, and both claims hold. Let $r<p$ and $\zeta=r/p\in[0,1)$. We claim that
\begin{equation}\label{eq:Gquad}
G(w)\ge\Bigl(\frac{w-\zeta}{1-\zeta}\Bigr)^2G(1)\qquad(r\le w\le1).
\end{equation}
If $r=0$, then $\zeta=0$ and $G(w)=w\,G(1)\ge w^2G(1)$. Let $r>0$. Then $\zeta\in(r,1)$, $G(\zeta)=G'(\zeta)=0$, and $G''(w)=\frac r{w(w-r)}$ is decreasing in $w$. Taylor's formula with integral remainder gives for $r<w\le1$
\[
\frac{G(w)}{(w-\zeta)^2}=\int_0^1(1-u)\,G''\bigl(\zeta+u(w-\zeta)\bigr)\dd u\ge\int_0^1(1-u)\,G''\bigl(\zeta+u(1-\zeta)\bigr)\dd u=\frac{G(1)}{(1-\zeta)^2},
\]
with the obvious interpretation for $w=\zeta$; the value $w=r$ follows by continuity. This is \eqref{eq:Gquad}.

(a) Put $u=s/(1-\zeta)$ and $u'=s'/(1-\zeta)$. By \eqref{eq:Gquad} the left side is at least $G(1)$ times $(1-u)^2+(1-u')^2+(1-u-u')^2$. Since $1=(1-u)+(1-u')-(1-u-u')$, the Cauchy--Schwarz inequality shows that this sum of three squares is at least $\frac13$.

(b) Put $u=s/(1-\zeta)$ and $u'=s'/(1-\zeta)\le u/2$. By \eqref{eq:Gquad} it is enough to show $\frac13(1-u)^2+\frac23(1-u')^2\ge\frac19$. If $u\ge2$, the first term is at least $\frac13$. If $u<2$, then $1-u'\ge1-u/2>0$, and from $1=2(1-u/2)-(1-u)$ and the Cauchy--Schwarz inequality we get
\[
1\le\Bigl(\frac{4}{2/3}+\frac1{1/3}\Bigr)\Bigl(\frac23(1-u/2)^2+\frac13(1-u)^2\Bigr)=9\Bigl(\frac23(1-u/2)^2+\frac13(1-u)^2\Bigr).\qedhere
\]
\end{proof}

\para{Relative entropy.} For probability measures $\QQ,\PP$ on a finite set with $\QQ\ll\PP$ let $H(\QQ\,|\,\PP)=\sum_\omega\QQ(\omega)\log\frac{\QQ(\omega)}{\PP(\omega)}$. We use three facts. First, $H(\QQ\,|\,\PP)\ge0$, and passing to the laws of a random variable can only decrease $H$. Second, the \emph{chain rule}: if the law of $(\xi,\eta)$ is considered, $H$ is the relative entropy of the laws of $\xi$ plus the $\QQ$-expectation of the relative entropy of the conditional laws of $\eta$ given $\xi$. Third, if $\QQ(F)=1$, then
\begin{equation}\label{eq:entropyF}
H(\QQ\,|\,\PP)\ge\log\frac1{\PP(F)},\qquad\text{with equality if }\QQ=\PP(\cdot\mid F).
\end{equation}

\para{Explorations.} We shall often reveal the clusters of a given set of vertices edge by edge.

\begin{definition}[Exploration]\label{def:exploration}
Let $W$ be a set of vertices of a finite graph. An \emph{exploration from $W$} reveals the states of the edges one after the other. The next edge is determined by what has been revealed before, and it has at least one endpoint that is already known to be joined to $W$ by an open path. The exploration ends when all edges with an endpoint in the union $\mathcal C(W)$ of the clusters that meet $W$ have been revealed. The list of the revealed edges and their states is the \emph{record}. It determines $\mathcal C(W)$.
\end{definition}

\begin{lemma}[Exploration inequality]\label{lem:exploration}
Let $f$ be a label on a finite graph with $Z(f)>0$, and let $W$ be a set of vertices. Let $F$ be an event that is determined by the record of an exploration from $W$, and suppose that on $F$ the set $\mathcal C(W)$ contains no vertex with label $\Bt$ or $\Tp$. Then
\begin{equation}\label{eq:exploration}
\PP_f(F)\le\PP(F)^{1/9}.
\end{equation}
\end{lemma}

The edge probabilities may be different, and the values $0$ and $1$ are allowed. So the inequality also holds conditionally on the states of a fixed set of edges, as long as $f$ is compatible with positive conditional probability.

\begin{proof}
Let $\PP_f(F)>0$ and $\QQ=\PP_f(\cdot\mid F)$. By \eqref{eq:entropyF}, $\log(1/\PP_f(F))=H(\QQ\,|\,\PP_f)$. We estimate this entropy from below in three ways. First we reveal one of the three objects $X_f$, $Y_f$, $(X_f,Y_f)$; then we reveal the record of the exploration, edge by edge. By the chain rule, $H(\QQ\,|\,\PP_f)$ is at least the expected sum of the entropies of the single steps of the exploration.

Consider one step. Let $\mathfrak h$ be the history of the exploration up to this step, without the object that was revealed first, and let $\QQ(\mathfrak h)>0$. Let $e$ be the next edge, $v$ an endpoint of $e$ that is known to be joined to $W$, and $v'$ the other endpoint. We may assume $0<p_e<1$, because an edge with $p_e\in\{0,1\}$ has the same state under both laws. Put
\[
r=\QQ(e\text{ is open}\mid\mathfrak h),\qquad s=\QQ(v'\in X_f\mid\mathfrak h),\qquad s'=\QQ(v'\in Y_f\mid\mathfrak h).
\]
Under $\QQ$ the vertex $v$ is neutral. If $e$ is open, then $v'$ is neutral as well; and $X_f\cap Y_f=\emptyset$. So $r+s+s'\le1$.

Suppose that $X_f$ has been revealed first. By Step~1 in the proof of \cref{lem:lattice}, under $\PP_f$ and given $X_f$ the edges with both endpoints outside $X_f$ are independent with their original probabilities, and the edges that leave $X_f$ are closed. All edges revealed so far have an endpoint outside $X_f$. Hence, given $X_f$ and $\mathfrak h$, the edge $e$ is open under $\PP_f$ with probability $p_e\1\{v'\notin X_f\}$. So the conditional expectation given $\mathfrak h$ of the entropy of this step is
\[
\EE_{\QQ}\Bigl[\1\{v'\notin X_f\}\,D\bigl(\QQ(e\text{ is open}\mid\mathfrak h,X_f)\,\big\|\,p_e\bigr)\Bigm|\mathfrak h\Bigr]\ge(1-s)\,D\Bigl(\frac r{1-s}\,\Big\|\,p_e\Bigr)=G(1-s)
\]
by Jensen's inequality. In the same way we obtain $G(1-s')$ if $Y_f$ is revealed first, and $G(1-s-s')$ if $(X_f,Y_f)$ is revealed first. By \cref{lem:oneedge}(a) the mean of the three numbers is at least $\frac19D(r\,\|\,p_e)$.

We take the mean of the three lower bounds for $H(\QQ\,|\,\PP_f)$. It is at least $\frac19$ times the $\QQ$-expectation of the sum of the numbers $D(r\,\|\,p_e)$ over all steps. Under the product law $\PP$ the edge $e$ is open with probability $p_e$ given $\mathfrak h$. So by the chain rule this expectation is the relative entropy of the law of the record under $\QQ$ with respect to its law under $\PP$. Since the record determines $F$ and $\QQ(F)=1$, it is at least $\log(1/\PP(F))$ by \eqref{eq:entropyF}. This proves $\log(1/\PP_f(F))\ge\frac19\log(1/\PP(F))$.
\end{proof}

\para{Choosing an open path.} Let $G$ be a finite graph with independent edges, and let $H$ be a subgraph of $G$ with the same vertices. For a vertex $x$ and a set $U$ of vertices let $E=\{x\conn U\text{ by an open path in }H\}$. If $E$ occurs we want to choose an open path $\gamma$ in $H$ from $x$ to $U$, possibly with the help of additional randomness that is independent of everything else. Let $V(\gamma)$ be the set of vertices of $\gamma$.

\begin{lemma}[Choice of a path, after Feng \cite{Feng26}]\label{lem:path}
There is a rule for the choice of $\gamma$ that depends only on the graph $H$ and on $x$ and $U$, and not on the edge probabilities or on the other edges of $G$. It chooses $\gamma$ as a function of the states of the edges of $H$ and of additional randomness, such that for every path $\gamma_0$ that is chosen with positive probability and every set $S$ of vertices
\begin{equation}\label{eq:path}
\PP\bigl(S\nconn V(\gamma_0)\bigm|E,\ \gamma=\gamma_0\bigr)\le\PP\bigl(S\nconn V(\gamma_0)\bigr)^{1/9}.
\end{equation}
In particular, if $\PP(S\nconn V(\gamma_0))\le\varepsilon$ for all such paths, then $\PP(E,\ S\nconn x)\le\varepsilon^{1/9}\PP(E)$.
\end{lemma}

On the left side of \eqref{eq:path} the path $\gamma_0$ is open and $x\in V(\gamma_0)$. On the right side only the position of the path is given, and all edges, including those of $\gamma_0$, are sampled afresh. The second statement follows from the first one by averaging over $\gamma_0$, because $S\nconn x$ is the same as $S\nconn V(\gamma)$ if $\gamma$ is open. The edge probabilities are arbitrary numbers in $[0,1]$.

\begin{proof}
If $x\in U$, we choose $\gamma=(x)$, and there is nothing to prove. Let $x\notin U$.

\emph{Step 1. Splitting the vertices.} We replace every vertex $v$ by a finite path, called the \emph{comb} of $v$, whose edges are always open. If $e_1,\dots,e_n$ are the edges of $H$ at $v$, the comb has vertices $v_0,v_1,\dots,v_n$, and the edge $e_i$ is attached to $v_i$. All edges of $G$ at $v$ that are not in $H$ are attached to $v_0$. We attach a further vertex $\hat x$ to $x_0$ and, for every $u\in U$, a further vertex $\hat u$ to $u_0$, by edges that are always open. Let $\widehat G$ be the resulting graph, and let $\widehat H$ be its subgraph that consists of the combs, the edges of $H$ and the edges to $\hat x$ and the \emph{target leaves} $\hat u$. Every vertex of $\widehat H$ has at most three neighbours in $\widehat H$; the vertices $\hat x$ and $\hat u$ have one. The connections between the combs are the same as the connections between the vertices of $G$.

\emph{Step 2. The choice.} Suppose that $E$ occurs. Start at $\hat x$. After the vertices $y_0=\hat x,y_1,\dots,y_i$ have been chosen and $y_i$ is not a target leaf, consider all neighbours $y'$ of $y_i$ in $\widehat H$ with the following property: the edge $y_iy'$ is open, and there is an open path in $\widehat H$ from $y'$ to a target leaf that avoids $y_0,\dots,y_i$. There is at least one such neighbour. Choose $y_{i+1}$ uniformly among them. The construction ends at a target leaf $y_n$ and gives an open path $\pi=(y_0,\dots,y_n)$ without repeated vertices. The combs visited by $\pi$, in their order, form an open path $\gamma$ in $H$ from $x$ to $U$. It may visit a vertex of $G$ more than once, if $\pi$ contains several pieces of a comb. Only its set of vertices matters. Since $y_i$ has at most three neighbours and $y_{i-1}$ is one of them, there are at most two possibilities in each step.

Fix $\pi$, let $\mathsf W=\{y_0,\dots,y_{n-1}\}$, and let $\widehat H\setminus\pi$ and $\widehat G\setminus\pi$ be the graphs without the edges of $\pi$. For a configuration in which $\pi$ is open, $\pi$ is chosen with probability $2^{-k}$, where $k$ is the number of steps with two possibilities. We claim that
\begin{equation}\label{eq:numberofchoices}
k=\abs{\mathsf W}-\mathsf b,
\end{equation}
where $\mathsf b$ is the number of clusters of $\widehat H\setminus\pi$ that meet $\mathsf W$ and contain no target leaf.

To prove this, note that every vertex of $\mathsf W$ has at most one neighbour in $\widehat H\setminus\pi$, and that $y_n$ and $\hat x$ have none. So a path \emph{without repeated vertices} in $\widehat H\setminus\pi$ can visit $\mathsf W$ only at its two ends. Let $K$ be the cluster of $y_i\in\mathsf W$ in $\widehat H\setminus\pi$. Suppose that $K$ contains a target leaf, or a vertex $y_j\in\mathsf W$ with $j>i$. Choose an open path without repeated vertices in $K$ from $y_i$ to the target leaf, or to $y_j$. Apart from its ends it does not visit $\mathsf W$. So there is a second possibility at $y_i$: follow this path and, in the second case, go on along $\pi$. Conversely, suppose that there is a second possibility, and follow the corresponding path from $y_i$ until it uses an edge of $\pi$ for the first time or ends. In the second case $K$ contains a target leaf. In the first case the path has arrived at a vertex $y_j$ with $j>i$, because it avoids $y_0,\dots,y_i$ after the start, and $j\ne n$; so $K$ contains $y_j$. Therefore, in a cluster that contains a target leaf there is a second possibility at every vertex of $\mathsf W$, and in any other cluster that meets $\mathsf W$ there is one at all vertices of $\mathsf W$ except the last one in the order of $\pi$. This proves \eqref{eq:numberofchoices}.

Hence, given that $\pi$ is chosen, the states $\omega$ of the edges of $\widehat G\setminus\pi$ have a law $\QQ_\pi$ whose density with respect to the product law is proportional to $2^{\mathsf b(\omega)}$.

\emph{Step 3. Colours.} Colour the vertices of $\mathsf W$ red and blue in such a way that vertices in the same cluster of $\widehat H\setminus\pi$ have the same colour and that all clusters with a target leaf are red. For given $\omega$ there are $2^{\mathsf b(\omega)}$ such colourings. Let $\widehat\QQ$ be the law of a pair $(\omega,\chi)$ with an admissible colouring $\chi$ whose probability is proportional to the product probability of $\omega$. Then $\omega$ has the law $\QQ_\pi$, and given $\omega$ the clusters counted by $\mathsf b(\omega)$ are independently red or blue with probability $\frac12$.

Let $J$ be the union of all clusters of $\widehat H\setminus\pi$ that meet $\mathsf W$, and $J_{\mathrm b}$ the union of the blue ones. We use the following fact. Under $\widehat\QQ$ and given $J$, the edges of $\widehat H\setminus\pi$ that leave $J$ are closed, and the edges of $\widehat H\setminus\pi$ with both endpoints outside $J$ are independent and have their original probabilities. The same holds for $J_{\mathrm b}$ instead of $J$: whether $J_{\mathrm b}$ is a given set, with given blue vertices, is decided by the edges with an endpoint in this set, and then the red vertices outside impose no restriction. The edges of $G$ that are not in $H$ are independent of $(J,J_{\mathrm b})$ and of all other edges, with their original probabilities.

\emph{Step 4. Entropy.} Let $S$ be given and let $F$ be the event that no open path of $\widehat G\setminus\pi$ joins a comb of a vertex of $S$ to $\mathsf W$. After the removal of the edges of $\pi$, every piece of a comb that is visited by $\pi$ still contains a vertex of $\mathsf W$. So $F$ is the event $S\nconn V(\gamma)$, and its probability under the product law is the right side of \eqref{eq:path} without the exponent. Suppose that $\QQ_\pi(F)>0$ and put $\QQ'=\widehat\QQ(\cdot\mid F)$. Then $\log(1/\QQ_\pi(F))=H(\QQ'\,|\,\widehat\QQ)$.

We explore $\widehat G\setminus\pi$ from the combs of $S$, as in \cref{def:exploration}, and reveal before the exploration either $J$, or $J_{\mathrm b}$ together with the blue vertices. Consider one step with history $\mathfrak h$. Let $e$ be the next edge, $v$ an endpoint that has been reached and $v'$ the other one; again we may assume $0<p_e<1$. On $F$ no vertex of $J$ is reached. Put
\[
r=\QQ'(e\text{ is open}\mid\mathfrak h),\qquad s=\QQ'(v'\in J\mid\mathfrak h),\qquad s'=\QQ'(v'\in J_{\mathrm b}\mid\mathfrak h).
\]
Since $F$ and $\mathfrak h$ depend only on $\omega$, and since a cluster is blue with conditional probability at most $\frac12$ given $\omega$, we have $s'\le s/2$.

If $e$ belongs to $\widehat H$ and is open, then $v'\notin J$, so $r+s\le1$. By the fact in Step~3 and Jensen's inequality, as in the proof of \cref{lem:exploration}, the conditional expectation of the entropy of this step is at least $G(1-s)$ if $J$ has been revealed first, and at least $G(1-s')$ if $J_{\mathrm b}$ has been revealed first. By \cref{lem:oneedge}(b) the weighted mean with weights $\frac13$ and $\frac23$ is at least $\frac19D(r\,\|\,p_e)$. If $e$ is not in $\widehat H$, then $e$ is open under $\widehat\QQ$ with probability $p_e$, whatever has been revealed before, and the entropy is at least $D(r\,\|\,p_e)$ in both cases.

Therefore $\log(1/\QQ_\pi(F))$ is at least $\frac19$ times the relative entropy of the law of the record under $\QQ'$ with respect to its law under the product measure, and by \eqref{eq:entropyF} the latter is at least $\log(1/\PP(F))$. So we have proved the bound in \eqref{eq:path} for the conditional law given that $\pi$ is chosen. The right side depends on $\pi$ only through the set $V(\gamma_0)$. So we may average over all $\pi$ that belong to the same path $\gamma_0$, and \eqref{eq:path} follows.
\end{proof}

\begin{lemma}[Two paths]\label{lem:twopaths}
Let $H_1,H_2$ be subgraphs of $G$ without common edges, let $x_1,x_2$ be vertices and $U_1,U_2$ sets of vertices, and let $E_i=\{x_i\conn U_i\text{ in }H_i\}$. Suppose that $\PP(V(\gamma_1)\nconn V(\gamma_2))\le\varepsilon$ for every path $\gamma_1$ in $H_1$ from $x_1$ to $U_1$ and every path $\gamma_2$ in $H_2$ from $x_2$ to $U_2$. Then
\begin{equation}\label{eq:twopaths}
\PP\bigl(E_1\cap E_2\cap\{x_1\nconn x_2\}\bigr)\le\PP(E_1)\,\PP(E_2)\,\varepsilon^{1/81}.
\end{equation}
\end{lemma}

\begin{proof}
The events $E_1$ and $E_2$ are independent. We condition on both of them. Choose $\gamma_1$ in $H_1$ by \cref{lem:path}, and fix the states $\omega_2$ of the edges of $H_2$. The rule for the choice of $\gamma_1$ does not depend on $\omega_2$. We apply \eqref{eq:path} to the graph $G$ in which the edges of $H_2$ have these fixed states, with $S=\{x_2\}$. Given $\gamma_1$ and $\omega_2$, the probability of $x_1\nconn x_2$ is at most $\PP(x_2\nconn V(\gamma_1)\mid\omega_2)^{1/9}$. Now we average over $\omega_2$, which has the law of the states in $H_2$ given $E_2$. By Jensen's inequality the average is at most $\PP(x_2\nconn V(\gamma_1)\mid E_2)^{1/9}$. Here only the position of $\gamma_1$ is given. A second application of \cref{lem:path}, now in $H_2$ with $S=V(\gamma_1)$, shows that the last conditional probability is at most $\varepsilon^{1/9}$.
\end{proof}

\section{Percolation slightly above the critical point}\label{sec:nearcritical}

From now on we consider values of $p$ that are slightly larger than $p_{\mathrm c}$. In this section we find a length $R=R(p)$ with two properties. Below the scale $R$ there is a positive probability that no open path runs through an annulus. At the scale $R$ all long open paths of a box are joined to each other with a probability close to one. It is essential that the \emph{same} length has both properties, with constants that do not depend on $p$. This is where the theorem of Guo, Li and Zeng is used.

\subsection{Critical percolation and the length \texorpdfstring{$R(p)$}{R(p)}}\label{sec:scaleresult}

For $n\ge0$ let
\[
\pi_p(n)=\PP_p(0\conn\partial B(n)),\qquad \theta(p)=\PP_p(0\conn\infty),
\]
and $\pi=\pi_{p_{\mathrm c}}$. For $n\ge1$ let
\begin{equation}\label{eq:dpn}
d_p(n)=-\log\PP_p\bigl(B(n)\nconn\partial B(2n)\bigr).
\end{equation}

\begin{theorem}[Guo, Li and Zeng \cite{GLZ26b}]\label{thm:GLZ}
There are constants $a<1$, $c>0$ and $K_0<\infty$ such that for $1\le n\le m$
\begin{equation}\label{eq:GLZ1}
\frac{\pi(m)}{\pi(n)}\ge c\Bigl(\frac nm\Bigr)^{a},
\end{equation}
and for all $v\in\Z^3$ with $n\le\abs v\le2n$
\begin{equation}\label{eq:GLZ2}
\PP_{p_{\mathrm c}}\bigl(0\conn v\text{ in }B(K_0n)\bigr)\ge c\,\pi(n)^2 .
\end{equation}
\end{theorem}

Both estimates are contained in \cite[Theorem~1.1]{GLZ26b}, where distances are measured in the maximum norm as well; the second one is the lower bound for the two-point function in a box. An ingredient of the proof is an estimate for annuli from the companion paper \cite[Theorem~0.2]{GLZ26c}. We also need that there is no infinite cluster at the critical point,
\begin{equation}\label{eq:critzero}
\theta(p_{\mathrm c})=0 .
\end{equation}
The history of this result is described in \cref{sec:model}. In the stronger form $\pi(n)\le Cn^{-\alpha}$, with some $\alpha>0$, it was proved by Feng \cite[Theorem~1]{Feng26}. That the exponent $a$ is smaller than one is used several times, always in the form
\begin{equation}\label{eq:asum}
\sum_{k=1}^n\pi(\ceil{k/2})\le C\,n\,\pi(n).
\end{equation}
The same is true, with another constant, if the sum starts with $k=0$, because $\pi(0)=1$ and $n\,\pi(n)\ge c\,n^{1-a}\ge c$.

\begin{theorem}[The scale $R(p)$]\label{thm:scale}
Let $\bar p\in(p_{\mathrm c},1)$. For every $\eta\in(0,1)$ there are $D<\infty$ and $c>0$ such that for $p_{\mathrm c}<p\le\bar p$ the number
\begin{equation}\label{eq:defR}
R=R(p)=\min\{2^j:j\ge0,\ d_p(2^j)\ge D\}
\end{equation}
is finite, and the following holds.
\begin{enumerate}[label=(\alph*)]
\item $d_p(2^j)\le D$ for all $j\ge0$ with $2^j<R$.
\item For every $v\in\Z^3$, with probability at least $1-\eta$ any two open paths in $B(v,10R)$ of diameter at least $R/16$ are joined by an open path in $B(v,20R)$, and there is an open path from $B(v,\floor{R/8})$ to $\partial B(v,4R)$.
\item For every finite connected set $S\subset\Z^3$
\begin{equation}\label{eq:setinfinity}
\PP_p(S\nconn\infty)\le\exp\Bigl(-c\,\frac{\diam S}R\Bigr).
\end{equation}
\end{enumerate}
Moreover $R(p)\to\infty$ as $p\downarrow p_{\mathrm c}$.
\end{theorem}

\begin{remark}[The role of $p$]\label{rem:pbar}
For the properties (a)--(c) it is not necessary that $p$ is close to $p_{\mathrm c}$. They hold on every interval $(p_{\mathrm c},\bar p]$, with constants that depend on $\bar p$, and $\bar p$ may even lie in the rigid phase. So they do not distinguish between the two phases. What is special close to $p_{\mathrm c}$ is the last statement: $R(p)$ becomes large, while $D$ is fixed. If, on the other hand, $D$ is fixed and $p$ is close to one, then $R(p)=1$. Indeed, $B(1)\nconn\partial B(2)$ means that the $54$ edges between $B(1)$ and its complement are closed. So $d_p(1)=54\log\frac1{1-p}$, and this is larger than $D$ if $p$ is close to one.
\end{remark}

\para{Plan of the proof.} By the theorem of Guo, Li and Zeng two long paths in fixed positions are joined at criticality with a probability that is bounded from below (\cref{lem:connectpaths}). If $d_p(R)$ is large, this probability can be raised to a value close to one: we steer the cluster of one path towards the other one by many small steps (\cref{lem:steering}). \Cref{lem:path} allows us to condition on what has been achieved so far. For two paths that are \emph{not} given in advance we need in addition that every vertex with a long arm is joined to many others; this is shown in \cref{lem:volume}. Part (c) follows by a comparison with a planar block model.

Throughout the section $p_{\mathrm c}\le p\le\bar p$. The constants may depend on $\bar p$, but not on $p$. Since $\PP_p(B(n)\nconn\partial B(2n))\ge(1-\bar p)^{C n^3}$, for every $n_0$ there is a $D_0$ such that
\begin{equation}\label{eq:dlarge}
d_p(n)\ge D_0\quad\text{implies}\quad n\ge n_0 .
\end{equation}
If a \emph{path} is mentioned without the word open, its position is fixed and its edges may be open or closed; only its set of vertices matters.

\subsection{Connecting two given paths}\label{sec:positive}

We first show that two long paths in given positions are joined with a probability that is bounded from below. Afterwards we raise this probability to a value close to one.

\begin{lemma}[Two arms]\label{lem:twoarms}
Let $u,v\in\Z^3$, $k=\abs{u-v}$, and let $W$ be a set such that $\abs{w-u}\ge m$ and $\abs{w-v}\ge m$ for all $w\in W$, where $m\ge k/2$. Then $\PP_p(u\conn W,\ v\conn W)\le3\,\pi_p(\ceil{k/2})\,\pi_p(m)$.
\end{lemma}

\begin{proof}
Let $\gamma_u$ and $\gamma_v$ be open paths without repeated vertices from $u$ and $v$ to $W$. If they have no common vertex, $u$ and $v$ have disjoint arms to distance $m$. Otherwise let $w$ be the first vertex of $\gamma_v$ on $\gamma_u$. Either $\abs{w-v}\ge k/2$, and the part of $\gamma_v$ before $w$ is an arm of $v$ to distance $\ceil{k/2}$ that is disjoint from the arm $\gamma_u$ of $u$. Or $\abs{w-u}\ge k/2$; then the part of $\gamma_u$ before $w$ is an arm of $u$ to distance $\ceil{k/2}$, and it is disjoint from the arm of $v$ to $W$ that follows $\gamma_v$ up to $w$ and then $\gamma_u$. Now use the van den Berg--Kesten inequality in the three cases.
\end{proof}

\begin{lemma}[Arms at larger $p$]\label{lem:armratio}
There is $c>0$ such that $\pi_p(m)\ge c\,(n/m)^a\,\pi_p(n)$ for $1\le n\le m$. Consequently \eqref{eq:asum} holds with $\pi_p$ instead of $\pi$.
\end{lemma}

\begin{proof}
Let $\gamma_0$ be a path in $B(n)$ from $0$ to $\partial B(n)$. In one of the three coordinates, up to the sign, its vertices take all values $0,1,\dots,n$; choose vertices $y_0,\dots,y_n$ of $\gamma_0$ with these values, so that $\abs{y_i-y_k}\ge\abs{i-k}$. Let $L$ be the number of $i$ with $y_i\conn\partial B(3m)$. At $p_{\mathrm c}$ we have $\EE L\ge(n+1)\pi(4m)\ge cn\pi(m)$ by \eqref{eq:GLZ1}, and \cref{lem:twoarms} and \eqref{eq:asum} give
\[
\EE L^2\le C\,n\,\pi(m)\sum_{k=0}^n\pi(\ceil{k/2})\le C\,n^2\,\pi(m)\,\pi(n).
\]
So $\PP_{p_{\mathrm c}}(V(\gamma_0)\conn\partial B(3m))\ge(\EE L)^2/\EE L^2\ge c\,\pi(m)/\pi(n)=:\varrho$, and by monotonicity the same bound holds for all $p\ge p_{\mathrm c}$. Apply \cref{lem:path} in $B(3m)$, where $H$ consists of the edges of $B(n)$, $x=0$, $U=\partial B(n)$ and $S=\partial B(3m)$. Given $0\conn\partial B(n)$, the probability of $0\nconn\partial B(3m)$ is at most $(1-\varrho)^{1/9}\le1-\varrho/9$. Hence $\pi_p(m)\ge\pi_p(3m)\ge\frac\varrho9\pi_p(n)$, and \eqref{eq:GLZ1} gives the claim.
\end{proof}

\begin{lemma}\label{lem:connectpaths}
For every $b\ge1$ there are $K_b<\infty$ and $c_b>0$ such that for all $m\ge1$ and any two paths $\gamma,\lambda$ in $B(bm)$ of diameter at least $m$
\begin{equation}\label{eq:connectpaths}
\PP_p\bigl(\gamma\conn\lambda\text{ in }B(K_bm)\bigr)\ge c_b .
\end{equation}
\end{lemma}

\begin{proof}
By monotonicity it is enough to consider $p=p_{\mathrm c}$. For bounded $m$ we open a fixed path that joins $\gamma$ to $\lambda$. So let $m$ be large. Choose $u\in\gamma$ and then $v\in\lambda$ with $\abs{u-v}\ge m/2$. Let $r=\floor{m/20}$. The path $\gamma$ contains a path $\gamma'$ from $u$ to $\partial B(u,r)$ in $B(u,r)$, and $\lambda$ contains a path $\lambda'$ from $v$ to $\partial B(v,r)$ in $B(v,r)$. As in the last proof we choose vertices $x_0,\dots,x_r$ of $\gamma'$ and $y_0,\dots,y_r$ of $\lambda'$ with $\abs{x_i-x_k}\ge\abs{i-k}$ and $\abs{y_i-y_k}\ge\abs{i-k}$. Let $L$ be the number of pairs $(i,k)$ such that $x_i\conn y_k$ in $B(K_bm)$, where $K_b=b+2bK_0$. Since $m/3\le\abs{x_i-y_k}\le2bm$, \eqref{eq:GLZ2} and \eqref{eq:GLZ1} give $\EE L\ge c_bm^2\pi(m)^2$.

If $x_i\conn y_k$ and $x_{i'}\conn y_{k'}$, then $x_i$ and $x_{i'}$ are joined to $\partial B(u,\floor{m/8})$ inside $B(u,\floor{m/8})$, and $y_k,y_{k'}$ to $\partial B(v,\floor{m/8})$ inside $B(v,\floor{m/8})$. These two boxes are disjoint, so the two events are independent. By \cref{lem:twoarms,lem:armratio}
\[
\EE L^2\le\Bigl(C\pi(m)\sum_{i,i'=0}^r\pi(\ceil{\abs{i-i'}/2})\Bigr)^2\le C m^4\pi(m)^4 .
\]
So $\PP(L>0)\ge(\EE L)^2/\EE L^2\ge c_b$.
\end{proof}

We often combine this with \cref{lem:path}. The source is then a path $\gamma$ in a fixed position. We add to the graph a vertex $\hat x$ that is joined to all vertices of $\gamma$ by edges that are always open, and count these edges to $H$. If $\hat x$ is joined to a set $U$ and $\zeta$ is the chosen path, then the vertices of $\gamma$ and the lattice points on $\zeta$ together form a connected set in $\Z^3$, and hitting any vertex of $\gamma$ counts as hitting $V(\zeta)$. If only connections inside a given region are considered, the graph is the one induced on this region, and $\hat x$ is joined only to those vertices of $\gamma$ that belong to the region; $\gamma$ itself need not be contained in it.

\begin{lemma}[Chains of boxes]\label{lem:chains}
There are $K<\infty$ and $c>0$ such that the following holds for $s\ge2$. Let $w_0,\dots,w_n\in\Z^3$ with $\abs{w_i-w_{i-1}}\le2s$, and let $\gamma\subset B(w_0,s)$ and $\lambda\subset B(w_n,s)$ be paths of diameter at least $s/2$. Then $\PP_p\bigl(\gamma\conn\lambda\text{ in }\bigcup_iB(w_i,Ks)\bigr)\ge c^{\,n+1}$.
\end{lemma}

\begin{proof}
Let $E_i$ be the event that $\gamma\conn B(w_i,s)$ in $\bigcup_{k\le i}B(w_k,Ks)$. Then $E_0$ is certain. Suppose that $E_i$ occurs, and choose an open path $\zeta$ from $\hat x$ to $B(w_i,s)$ as in \cref{lem:path}. The set $V(\zeta)\cup\gamma$ is connected, has diameter at least $s/2$ and contains a vertex $y\in B(w_i,s)$. So it contains a path from $y$ to $\partial B(y,\floor{s/4})$ that stays in $B(y,\floor{s/4})$. By \cref{lem:connectpaths}, for fresh edges this path is joined to a given straight segment of length $\floor{s/4}$ in $B(w_{i+1},s)$ with probability at least some $c'>0$, inside $B(w_{i+1},Ks)$ if $K$ is large. By \cref{lem:path}, $\PP(E_{i+1}\mid E_i)\ge1-(1-c')^{1/9}\ge c'/9$. The last step, from $B(w_n,s)$ to $\lambda$, is of the same kind. Here we have assumed $s\ge4$. For $2\le s<4$ the event in question occurs if all edges of $\bigcup_iB(w_i,Ks)$ are open. Successive boxes intersect, and there are at most $C(n+1)$ such edges.
\end{proof}

\begin{lemma}[Many annuli]\label{lem:annuli}
There are $C$ and $\alpha>0$ such that for $0\le h<l$ and any two paths $\gamma,\lambda$ that start in $B(v,h)$ and end at $\partial B(v,l)$
\begin{equation}\label{eq:annuli}
\PP_p\bigl(\gamma\nconn\lambda\text{ in }B(v,l)\bigr)\le C\Bigl(\frac{h+1}l\Bigr)^\alpha .
\end{equation}
\end{lemma}

\begin{proof}
Let $u$ be larger than a constant and $h\le u\le l/2$. We show that $\gamma$ and $\lambda$ are joined inside the annulus $\{w:u<\abs{w-v}<2u\}$ with probability at least $c$. Let $M=16K$ with $K$ from \cref{lem:chains} and $s=\floor{u/M}$. Let $g$ and $g'$ be the first vertices of $\gamma$ and $\lambda$ at distance $\floor{3u/2}$ from $v$. The paths contain paths of diameter at least $s/2$ that end at $g$ and $g'$ and stay in $B(g,s)$ and $B(g',s)$. We can go from $g$ to $g'$ on the sphere $\partial B(v,\floor{3u/2})$ by at most $C$ steps of length at most $2s$. Since $Ks\le u/16$, all boxes in \cref{lem:chains} lie in the annulus. This proves the claim. Now use the values $u=4^i(h+C)$, $i\ge0$, with $2u\le l$. The corresponding annuli have no common edges, so the events are independent, and there are at least $c\log(l/(h+1))-C$ of them.
\end{proof}

\para{Steering a cluster.} From now on we use that $d_p(R)$ is large. Here $R\ge1$ is any integer; the definition \eqref{eq:defR} is not used before the proof of \cref{thm:scale}. Denote the Euclidean norm by $\abs{\cdot}_2$ and the scalar product by $\langle\cdot,\cdot\rangle$.

\begin{lemma}[A step in a given direction]\label{lem:direction}
For every $\varepsilon>0$ there is $D_0$ such that the following holds if $d_p(n)\ge D_0$. For every $y\in\Z^3$, every vector $e$ with $\abs e_2=1$ and every path $\gamma$ from $y$ to $\partial B(y,n)$
\begin{equation}\label{eq:direction}
\PP_p\Bigl(\gamma\nconn\{w:\langle e,w-y\rangle\ge n/4\}\text{ in }B(y,6n)\Bigr)\le\varepsilon .
\end{equation}
\end{lemma}

\begin{proof}
Let $0<\lambda\le\frac1{100}$. By \eqref{eq:dlarge} we may assume that $\lambda n$ is large. Cover $\partial B(n)$ and $\partial B(2n)$ by at most $C_\lambda$ boxes of radius $\floor{\lambda n}$ with centres on these sets. If no box of the first kind is joined in $B(2n)$ to a box of the second kind, then $B(n)\nconn\partial B(2n)$. By Harris' inequality there are two boxes, with centres $v\in\partial B(n)$ and $v'\in\partial B(2n)$, that are not joined in $B(2n)$ with probability at most $\exp(-d_p(n)/C_\lambda^2)$. We have $\abs{v'-v}\ge n$. By a permutation of the coordinates and changes of signs we can achieve that all three products $e_i(v'-v)_i$ are nonnegative and that $\langle e,v'-v\rangle\ge n/\sqrt3$: the largest coordinate of $v'-v$ is put where $\abs{e_i}$ is largest. Move $v$ to $y$. So for some $y'$ with $\langle e,y'-y\rangle\ge n/\sqrt3$ the boxes $B(y,\floor{\lambda n})$ and $B(y',\floor{\lambda n})$ are joined in $B(y,4n)$, except with probability $\exp(-d_p(n)/C_\lambda^2)$. The second box is contained in the half-space $T=\{w:\langle e,w-y\rangle\ge n/4\}$.

Let $E$ be the event that $T$ is joined to $B(y,\floor{\lambda n})$ in $B(y,6n)$. If $E$ occurs, choose an open path $\zeta$ from $T$ to $B(y,\floor{\lambda n})$ by \cref{lem:path}, where all vertices of $T\cap B(y,6n)$ are joined to one additional vertex. Points of $T$ have distance at least $n/(4\sqrt3)>n/10$ from $y$. So $\zeta$ contains a path from $B(y,\floor{\lambda n})$ to $\partial B(y,\floor{n/10})$, and so does $\gamma$. By \cref{lem:annuli} these two paths are not joined with probability at most $C\lambda^\alpha$ for fresh edges. \Cref{lem:path} gives
\[
\PP_p(\gamma\nconn T\text{ in }B(y,6n))\le\exp\bigl(-d_p(n)/C_\lambda^2\bigr)+(C\lambda^\alpha)^{1/9}.
\]
Choose first $\lambda$ and then $D_0$.
\end{proof}

\begin{lemma}\label{lem:doubling}
For $0<c_0\le\frac12$ there is $c>0$ such that $d_p(n)\ge c\,d_p(R)$ if $c_0R\le n\le R/2$.
\end{lemma}

\begin{proof}
Cover $\partial B(R)$ by at most $C$ boxes of radius $n$ with centres on this set. A path from $\partial B(R)$ to $\partial B(2R)$ starts in one of these boxes and reaches the boundary of the box of radius $2n\le R$ with the same centre. So $\exp(-d_p(R))\ge\exp(-Cd_p(n))$ by Harris' inequality.
\end{proof}

\begin{lemma}[Steering]\label{lem:steering}
Let $0<b\le1$, $0<\rho\le b/100$, $C'\ge1$ and $\varepsilon>0$. There is $D$ such that the following holds if $d_p(R)\ge D$. Let $\gamma$ be a path of diameter at least $bR$, let $x\in\gamma$ and $y\in\Z^3$ with $\abs{x-y}\le C'R$. Then
\begin{equation}\label{eq:steering}
\PP_p\Bigl(\gamma\nconn\{w:\abs{w-y}_2\le\rho R\}\ \text{in}\ \bigl\{w:\dist(w,[x,y])\le2\rho R\bigr\}\Bigr)\le\varepsilon,
\end{equation}
where $[x,y]$ is the segment between $x$ and $y$ in $\R^3$.
\end{lemma}

\begin{proof}
Let $\mathbb T$ be the set on the right side of \eqref{eq:steering}, and let $n=\floor{\rho R/300}$, which is large if $D$ is large. Choose points $x=c_0,c_1,\dots,c_m=y$ on the segment with $\abs{c_i-c_{i-1}}_2\le n/32$ and $m\le C_{\rho,C'}$, and put $\mathbb B_i=\{w\in\Z^3:\abs{w-c_i}_2\le\rho R\}$. Then $B(w,6n)\subset\mathbb T$ for all $w\in\mathbb B_i$. Let $E_i$ be the event that $\gamma$ is joined to $\mathbb B_i$ in $\mathbb T$. Then $E_0$ is certain.

Suppose that $E_i$ occurs, and choose an open path $\zeta$ from $\hat x$ to $\mathbb B_i$ in $\mathbb T$ by \cref{lem:path}, where $\hat x$ is joined to the vertices of $\gamma$ in $\mathbb T$. Let $w\in\mathbb B_i$ be its endpoint. If $w\in\mathbb B_{i+1}$, then $E_{i+1}$ occurs. Otherwise $\tau:=\abs{w-c_i}_2$ lies between $\rho R-n/32$ and $\rho R$. The vertices of $\gamma$ and the lattice points on $\zeta$ form a connected set of diameter at least $bR$. So this set contains a path from $w$ to $\partial B(w,n)$ in $B(w,n)$. The path is contained in $\mathbb T$, and hitting one of its vertices counts as hitting $V(\zeta)$. Let $e=(c_i-w)/\tau$. By \cref{lem:direction}, for fresh edges this path is joined in $B(w,6n)$ to a vertex $w'$ with $\langle e,w'-w\rangle\ge n/4$, except with probability $\delta$. For such $w'$
\[
\abs{w'-c_i}_2^2=\tau^2-2\tau\langle e,w'-w\rangle+\abs{w'-w}_2^2\le\tau^2-\tfrac12\tau n+108n^2\le\bigl(\rho R-\tfrac n{16}\bigr)^2 .
\]
For the last step note that $\tau^2-\frac12\tau n$ increases in $\tau\ge n$ and that $108n^2\le\frac38\rho Rn$. So $\abs{w'-c_{i+1}}_2\le\rho R-\frac n{16}+\frac n{32}<\rho R$, that is, $w'\in\mathbb B_{i+1}$. By \cref{lem:path} we get $\PP(E_i\setminus E_{i+1})\le\delta^{1/9}$. Hence the left side of \eqref{eq:steering} is at most $C_{\rho,C'}\,\delta^{1/9}$. We choose $\delta$ such that this is at most $\varepsilon$. By \cref{lem:doubling}, $d_p(n)$ is as large as required in \cref{lem:direction} if $D$ is large.
\end{proof}

\begin{corollary}\label{cor:macro}
Let $0<b\le1$, $C'\ge1$ and $\varepsilon>0$. There is $D$ such that the following holds if $d_p(R)\ge D$.
\begin{enumerate}[label=(\alph*)]
\item If $\gamma,\lambda$ are paths in $B(C'R)$ of diameter at least $bR$, then $\PP_p(\gamma\nconn\lambda\text{ in }B((C'+b)R))\le\varepsilon$.
\item If $\gamma$ is a path in $B(C'R)$ of diameter at least $bR$, then $\PP_p(\gamma\nconn\partial B(\floor{2C'R}))\le\varepsilon$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Choose $x\in\gamma$, $y\in\lambda$ and a small $\rho$. By \cref{lem:steering} the path $\gamma$ is joined to the ball of radius $\rho R$ around $y$ with probability at least $1-\varepsilon/2$. Choose the open path $\zeta$ by \cref{lem:path}. The connected set $V(\zeta)\cup\gamma$ contains a path from $B(y,\ceil{\rho R})$ to $\partial B(y,\floor{bR/8})$, because its diameter is at least $bR$, and so does $\lambda$. By \cref{lem:annuli} these two paths are not joined in $B(y,\floor{bR/8})$ with probability at most $C(\rho/b)^\alpha$ for fresh edges. By \cref{lem:path} the probability in question is at most $\frac\varepsilon2+(C(\rho/b)^\alpha)^{1/9}$. Choose $\rho$ small. (b) Apply \cref{lem:steering} with the point $y=(\ceil{2C'R}+R)(1,0,0)$.
\end{proof}

\subsection{Long arms and the proof of \texorpdfstring{\cref{thm:scale}}{the theorem}}\label{sec:volume}

So far the positions of the two paths were given in advance. In order to treat paths that depend on the configuration, we show that a vertex with a long arm is typically joined to many other vertices. For $x\in\Z^3$ and $n\ge1$ let $V_n(x)$ be the number of vertices in $B(x,n)$ that are joined to $x$ in $B(x,n)$, and let $M_p(n)=n^3\pi_p(n)$.

\begin{lemma}\label{lem:volume}
There are $c,C>0$ such that for all $n\ge1$ and $\lambda\ge1$
\begin{equation}\label{eq:volume}
\PP_p\bigl(V_n(0)\le M_p(n)/\lambda\bigm|0\conn\partial B(n)\bigr)\le C\exp(-c\lambda^{1/3}).
\end{equation}
\end{lemma}

\begin{proof}
We may assume that $\lambda$ is large. If $\lambda>M_p(n)$, the event is empty, because $V_n(0)\ge1$. So let $\lambda\le M_p(n)\le n^3$. Mark every vertex of $B(n)$ independently with probability $1-\exp(-\lambda/M_p(n))$. This amounts to adding to the graph a vertex $\hat\infty$ that is joined to every vertex of $B(n)$ by an edge which is open with this probability. Given $0\conn\partial B(n)$ we choose an open path $\gamma$ from $0$ to $\partial B(n)$ in $B(n)$ by \cref{lem:path}. Then
\begin{equation}\label{eq:laplace}
\EE_p\bigl[e^{-\lambda V_n(0)/M_p(n)}\bigm|0\conn\partial B(n)\bigr]\le\max_\gamma\PP_p\bigl(V(\gamma)\nconn\hat\infty\bigr)^{1/9}.
\end{equation}
Fix a path $\gamma$ from $0$ to $\partial B(n)$ and put $s=\ceil{n\lambda^{-1/3}}\le2n\lambda^{-1/3}$. Let $C_1$ be a large constant. In one of the coordinates, up to the sign, the part of $\gamma$ up to its first visit to $\partial B(\floor{n/2})$ takes all values from $0$ to $\floor{n/2}$. So it contains vertices $y_1,\dots,y_m$, $m\ge c\lambda^{1/3}$, such that the boxes $B(y_i,C_1s)$ are disjoint and contained in $B(n)$. Since $\gamma$ leads to $\partial B(n)$, it contains a path $\gamma_i\subset B(y_i,s)$ from $y_i$ to $\partial B(y_i,s)$.

Fix $i$ and let $L$ be the number of vertices $w$ in the box $B(y_i+(5s,0,0),s)$ that are joined to $\gamma_i$ in $B(y_i,C_1s)$. A given $w$ is joined to $\partial B(w,s)$ with probability $\pi_p(s)$, and an open path from $w$ to $\partial B(w,s)$ that is chosen by \cref{lem:path} is joined to $\gamma_i$ for fresh edges with probability at least $c$ by \cref{lem:connectpaths}. So $\EE L\ge cs^3\pi_p(s)$. On the other hand, points of $\gamma_i$ have distance at least $3s$ from $w$ and $w'$. So \cref{lem:twoarms,lem:armratio} give
\[
\EE L^2\le C\pi_p(s)\sum_{w,w'}\pi_p(\ceil{\abs{w-w'}/2})\le C\pi_p(s)\,s^3\sum_{k=0}^{2s}(k+1)^2\,\pi_p(\ceil{k/2})\le C\bigl(s^3\pi_p(s)\bigr)^2 .
\]
Hence $L\ge cs^3\pi_p(s)$ with probability at least $c$. If this happens, one of these $L$ vertices is marked with probability at least $1-\exp(-\lambda cs^3\pi_p(s)/M_p(n))\ge1-e^{-c}$, because $\lambda s^3\ge n^3$ and $\pi_p(s)\ge\pi_p(n)$. So for every $i$ the path $\gamma_i$ is joined to a marked vertex inside $B(y_i,C_1s)$ with probability at least $c$. These events are independent. Therefore the right side of \eqref{eq:laplace} is at most $C\exp(-c\lambda^{1/3})$. Since $e^{-\lambda V_n(0)/M_p(n)}\ge e^{-1}$ if $V_n(0)\le M_p(n)/\lambda$, the lemma follows.
\end{proof}

\begin{lemma}\label{lem:allvolume}
Let $0<b\le1$, $C'\ge1$ and $\nu>0$. There is $t>0$ such that for $R\ge1/b$ and $l=\floor{bR}$, except with probability $\nu$, every $x\in B(C'R)$ with $x\conn\partial B(x,l)$ satisfies $V_l(x)\ge t\,M_p(l)$.
\end{lemma}

A union bound over $x$ would not work, because there are of order $R^3$ vertices. The point of the proof is that one bad vertex produces many bad vertices on a smaller scale.

\begin{proof}
Let $l_j=\floor{2^{-j}l}$ and $t_j=2^{-j}t$ with $t<10^{-4}$. Suppose that $x\conn\partial B(x,l)$ and $V_l(x)<tM_p(l)$. Since $V_{l_j}(x)\ge1$ and $t_jM_p(l_j)<1$ if $l_j\le20$, there is an index $j$ with $l_j>20$ and
\[
V_{l_j}(x)<t_jM_p(l_j),\qquad V_{l_{j+1}}(x)\ge t_{j+1}M_p(l_{j+1}).
\]
Put $h=\floor{l_j/4}$. Let $y\in B(x,l_{j+1})$ be joined to $x$ in $B(x,l_{j+1})$. Since $x\conn\partial B(x,l)$, the cluster of $y$ contains a vertex at distance at least $l_j-l_{j+1}\ge h$ from $y$. Since $B(y,h)\subset B(x,l_j)$,
\[
V_h(y)\le V_{l_j}(x)<t_jM_p(l_j)\le Ct_jM_p(h).
\]
So there are at least $t_{j+1}M_p(l_{j+1})$ vertices $y\in B((C'+1)R)$ with $y\conn\partial B(y,h)$ and $V_h(y)\le Ct_jM_p(h)$. By \cref{lem:volume} the expected number of such vertices is at most $CR^3\pi_p(h)\exp(-ct_j^{-1/3})$. By Markov's inequality and \cref{lem:armratio} this happens for a given $j$ with probability at most
\[
\frac{CR^3\pi_p(h)\exp(-ct_j^{-1/3})}{t_{j+1}\,l_{j+1}^3\,\pi_p(l_{j+1})}\le C_b\,2^{3j}\,t_{j+1}^{-1}\exp(-ct_j^{-1/3}).
\]
The sum over $j\ge0$ tends to zero as $t\to0$.
\end{proof}

\begin{proposition}[Uniqueness at the same scale]\label{prop:uniqueness}
Let $0<b\le1$, $C'\ge1$ and $\varepsilon>0$. There is $D$ such that, if $d_p(R)\ge D$, then with probability at least $1-\varepsilon$ any two open paths in $B(C'R)$ of diameter at least $bR$ are joined by an open path in $B(2C'R)$.
\end{proposition}

\begin{proof}
Let $\gamma,\lambda$ be two open paths in $B(C'R)$ of diameter at least $bR$ that are not joined in $B(2C'R)$. Choose $x\in\gamma$ and then $y\in\lambda$ with $\abs{x-y}\ge bR/2$. Both are joined to vertices at distance at least $bR/2$. Let $l=\floor{bR/32}$ and $h=\floor{bR/10}$. Except with probability $\varepsilon/2$, \cref{lem:allvolume} gives at least $(tM_p(l))^2$ pairs $(x',y')$ with the following properties: $x'\in B(x,l)$, $y'\in B(y,l)$, $x'\conn\partial B(x',h)$, $y'\conn\partial B(y',h)$, and $x',y'$ are not joined in $B(2C'R)$. The boxes $B(x',h)$ and $B(y',h)$ are disjoint. By \cref{cor:macro}(a), applied with $b/16$ and $C'+b/4$ in place of $b$ and $C'$, any two paths from $x'$ to $\partial B(x',h)$ and from $y'$ to $\partial B(y',h)$ are not joined in $B(2C'R)$ with probability at most $\delta$, where $\delta$ is as small as we like if $D$ is large. So for a given pair these properties have probability at most $\pi_p(h)^2\delta^{1/81}$ by \cref{lem:twopaths}. By Markov's inequality the probability in question is at most
\[
\frac\varepsilon2+\frac{CR^6\pi_p(h)^2\delta^{1/81}}{t^2M_p(l)^2}\le\frac\varepsilon2+C_bt^{-2}\delta^{1/81}.
\]
We choose first $t$, then $\delta$, and then $D$.
\end{proof}

\begin{proof}[Proof of \cref{thm:scale}]
Let $\eta\in(0,1)$. We may assume that $\eta$ is smaller than an absolute constant $\eta_0$.

\emph{Property (b).} By \cref{prop:uniqueness} and \cref{cor:macro}(b) there is $D(\eta)$ such that (b) holds for every integer $R\ge1$ with $d_p(R)\ge D(\eta)$ and every $p\in[p_{\mathrm c},\bar p]$. We may also require the following for such $R$.
\begin{enumerate}
\item[(b$'$)] For every $v\in\Z^3$ and every path $\gamma$ from $v$ to $\partial B(v,\floor{R/4})$, with probability at least $1-\eta$ there is an open path from $\gamma$ to $\partial B(v,4R)$.
\end{enumerate}

\emph{Good blocks.} For $k\in\Z^3$ and $v\in\Z^3$ we call the block $k$ of the grid $v+R\Z^3$ \emph{good} if the event in (b) occurs for the centre $v+Rk$. Then we choose, by a fixed rule, an open path from $B(v+Rk,\floor{R/8})$ to $\partial B(v+Rk,4R)$ and stop it at its first visit of $\partial B(v+Rk,4R)$. So it is contained in $B(v+Rk,4R)$. It is called the \emph{core}. If $k$ and $k'$ are neighbours and both are good, their cores are joined: the core of $k$ contains an open path in $B(v+Rk',10R)$ of diameter at least $R/16$. Whether a block is good depends on the edges in a box of radius $20R$. So any $j$ different blocks fail simultaneously with probability at most $\eta^{j/C}$. By Peierls' argument, in the planar grid of all blocks $k$ with a given $i$-th coordinate, the block $k$ belongs to an infinite connected set of good blocks with probability at least $\frac34$, if $\eta_0$ is small enough. The cores of these blocks belong to one infinite cluster of the open graph that is induced on the slab $\{w:\abs{w_i-(v+Rk)_i}\le20R\}$. (The cluster in $\Z^3$ may leave the slab.)

\emph{The length $R(p)$.} Put $D=D(\eta)$. If $d_{p_{\mathrm c}}(R)\ge D$ for some $R$, the last paragraph would give $\theta(p_{\mathrm c})>0$, which contradicts \eqref{eq:critzero}. So $d_{p_{\mathrm c}}(2^j)<D$ for all $j$. For fixed $j$ the function $p\mapsto d_p(2^j)$ is continuous. Hence for every $J$ we have $d_p(2^j)<D$ for all $j\le J$ if $p$ is close to $p_{\mathrm c}$, and $R(p)\to\infty$ as $p\downarrow p_{\mathrm c}$. For $p>p_{\mathrm c}$ we have $\theta(p)>0$, so $\PP_p(B(n)\conn\infty)\to1$ and $d_p(n)\to\infty$ as $n\to\infty$. So $R(p)<\infty$. Property (a) holds by definition.

\emph{Property (c).} Let first $\diam S\ge R$. Let $i$ be a coordinate in which $S$ takes all values of an interval of length $\diam S$. Choose vertices $v_1,\dots,v_m$ of $S$, $m\ge c(1+\diam S/R)$, whose $i$-th coordinates differ by more than $50R$ from each other. For each $v_k$ consider the grid $v_k+R\Z^3$ in the slab $\{w:\abs{w_i-(v_k)_i}\le20R\}$. With probability at least $\frac34-\eta\ge\frac12$ the block with centre $v_k$ belongs to an infinite connected planar set of good blocks, and moreover the event in (b$'$) occurs for a path in $S$ from $v_k$ to $\partial B(v_k,\floor{R/4})$. We stop the path in $S$ at its first visit of $\partial B(v_k,\floor{R/4})$, and the open path in (b$'$) at its first visit of $\partial B(v_k,4R)$. It is joined to the core of the block inside the slab. So $S\conn\infty$. All these events are determined by the edges in the slabs, and the slabs for different $k$ are disjoint. Hence $\PP_p(S\nconn\infty)\le2^{-m}$.

Now let $1\le\diam S<R$. Let $i$ be a coordinate in which $S$ has the extent $\diam S$. Put $S_1=S$, and let $S_{k+1}$ be the mirror image of $S_k$ at the plane $\{w:w_i=\max_{w'\in S_k}w'_i\}$. Then $S_k$ and $S_{k+1}$ have a common vertex. So for $n=\ceil{R/\diam S}$ the union $S_1\cup\dots\cup S_n$ is connected and has diameter at least $R$. By Harris' inequality and symmetry
\[
\PP_p(S\nconn\infty)^n\le\PP_p\Bigl(\bigcup_kS_k\nconn\infty\Bigr)\le e^{-c},
\]
and $n\le2R/\diam S$. This proves \eqref{eq:setinfinity}.
\end{proof}

\para{Fixing the parameters.} In \cref{sec:geometry} we shall require that the failure probability $\eta$ in \cref{thm:scale} is smaller than a certain absolute constant. \emph{From now on $\eta$ is fixed in this way, $\bar p=\frac12(1+p_{\mathrm c})$, $D$ is the corresponding number, $p_{\mathrm c}<p\le\bar p$, and $R=R(p)$.} Up to \cref{sec:conclusion} all constants may depend on $\eta$ and $D$, but not on $p$, unless the contrary is said. Since $R(p)\to\infty$ as $p\downarrow p_{\mathrm c}$, a condition of the form ``$R$ is larger than a constant'' means that $p$ is close to $p_{\mathrm c}$. Only a few remarks deal with other values of $p$, and this is said there explicitly; see \cref{rem:pbar,rem:scales} and the end of \cref{sec:choices}. We call the three properties in \cref{thm:scale} the \emph{basic inputs}:
\begin{enumerate}[label=(I\arabic*)]
\item\label{I1} $d_p(2^j)\le D$ for $2^j<R$;
\item\label{I2} local uniqueness and crossings at scale $R$, with failure probability at most $\eta$ per block;
\item\label{I3} the bound \eqref{eq:setinfinity}.
\end{enumerate}

\section{The geometry of the interface}\label{sec:geometry}

The two clusters $X$ and $Y$ are complicated sets, and in a single column they can alternate many times. The main result of this section, \cref{thm:geometry}, says that on a large scale they nevertheless behave like the two sides of a surface with bounded slope: the highest point of $X$ and the lowest point of $Y$ over squares of side length $R$ satisfy a cone condition, with a random constant that has an exponential tail. We also need that the probability that the cone condition is violated at several distant places is bounded by a product of small numbers.

The proof is based on a study of ordinary percolation at the scale $R$ in \cref{sec:flat,sec:flux}. We show how to glue compatible configurations, how to compare the cost of a tilted or irregular separating surface with that of a flat one, and that the cost per area of a flat surface can be computed, up to a small relative error, in a slab whose thickness is a large multiple of $R$. The point is that all estimates are uniform in $p$ if lengths are measured in units of $R$. Since $R$ is large, we may assume that $R=2^j$ is even.

\subsection{The cost of a flat surface}\label{sec:flat}

Two lemmas allow us to change a configuration in a bounded region. The first one gives a lower bound for the probability that long open paths are absent, and the second one says how configurations in overlapping regions can be glued.

\begin{lemma}[No long arms]\label{lem:noarms}
Let $0<b\le1$ and $C_*\ge1$. For a set $U\subset\Z^3$ let $\mathcal N_b(U)$ be the event that no open path leads from a vertex $u\in U$ to a vertex at distance at least $bR$ from $u$. There is a constant $C$, which depends on $b$ and $C_*$, such that for $R\ge4/b$
\[
\PP(\mathcal N_b(U))\ge e^{-Ck}
\]
for every set $U$ that is covered by $k$ cubes of side length $C_*R$. So the lower bound for $R$ depends on $b$ only, and not on $C_*$. This is also true in quotients of $\Z^3$ by translations whose length is larger than $2R$, and in all subgraphs of $\Z^3$ and of these quotients.
\end{lemma}

\begin{proof}
Since $bR/4\ge1$, we can choose $n=2^j$, $j\ge0$, with $bR/8\le n\le bR/4$. Cover $U$ by at most $Ck$ boxes of radius $n$. If none of these boxes is joined to the boundary of the box of radius $2n$ with the same centre, then $\mathcal N_b(U)$ occurs. By \ref{I1} and Harris' inequality this has probability at least $e^{-DCk}$. Removing edges can only increase the probability.
\end{proof}

\begin{lemma}[Gluing]\label{lem:gluing}
Let $\Gamma$ be a subgraph of $\Z^3$, or of a quotient as in \cref{lem:noarms}, whose vertex set is the union of sets $A_1,\dots,A_n$ such that every path in $\Gamma$ of diameter less than $R/2$ is contained in one of the sets $A_i$. Let $f_i$ be a label on the subgraph of $\Gamma$ induced by $A_i$. Let $f$ be a label on $\Gamma$ such that $f(v)\ne\free$ implies $f_i(v)=f(v)$ for all $i$ with $v\in A_i$. Let $O'$ be the set of all vertices $v$ that belong to at least two of the sets $A_i$ and for which the symbols $f_i(v)$, $A_i\ni v$, are not all equal to $\Bt$ and not all equal to $\Tp$. If $O'$ is covered by $k$ cubes of side length $C_*R$, then
\begin{equation}\label{eq:gluing}
Z_\Gamma(f)\ge e^{-Ck}\prod_{i=1}^nZ_{A_i}(f_i),
\end{equation}
where $C$ depends on $C_*$ only.
\end{lemma}

\begin{proof}
Suppose that every $f_i$ is compatible in $A_i$ and that $\mathcal N_{1/4}(O')$ occurs. All these events are decreasing. So by Harris' inequality and \cref{lem:noarms} it is enough to show that then $f$ is compatible.

Let $\tilde f(v)$ be the common value of the symbols $f_i(v)$, $A_i\ni v$, if they are all equal, and $\tilde f(v)=\free$ otherwise. Since $\tilde f=f$ where $f\ne\free$, it is enough to show that $\tilde f$ is compatible. If not, there is an open path between a vertex with $\tilde f=\Bt$ and a vertex with $\tilde f=\Tp$, all of whose interior vertices satisfy $\tilde f=\free$. If its diameter is less than $R/2$, it is contained in some $A_i$, which contradicts the compatibility of $f_i$. So let the diameter be at least $R/2$. Every interior vertex is joined by the path to a vertex at distance at least $R/4$. Hence no interior vertex belongs to $O'$. Since $\tilde f=\free$ at the interior vertices, each of them belongs to exactly one of the sets $A_i$. Two successive vertices of the path are contained in a common set $A_i$. So all vertices of the path, including the endpoints, are contained in the same $A_i$. This again contradicts the compatibility of $f_i$.
\end{proof}

The sets $A_i$ have to overlap. If two regions were glued along a single layer of edges, a very short open path could join two opposite labels across the layer, and \cref{lem:noarms} says nothing about short paths.

\para{Good blocks.} For $k\in\Z^3$ let $\mathsf B_k=\{w\in\Z^3:Rk_i-R/2<w_i\le Rk_i+R/2,\ i=1,2,3\}$. These \emph{blocks} are cubes with $R^3$ vertices, and they form a partition of $\Z^3$. A block is \emph{good} if the event in \cref{thm:scale}(b) occurs for $v=Rk$; otherwise it is \emph{bad}. For a good block let the \emph{core} be an open path from $B(Rk,\floor{R/8})$ to $\partial B(Rk,4R)$, chosen by a fixed rule and stopped at its first visit of $\partial B(Rk,4R)$. We use the following properties.
\begin{enumerate}[label=(B\arabic*)]
\item\label{B1} The core of a good block meets this block. If $\mathsf B_k$ and $\mathsf B_{k'}$ are good and $\abs{k-k'}\le1$, then their cores are joined by an open path in $B(Rk,20R)$.
\item\label{B2} If a cluster of diameter at least $R/4$ meets a good block, it contains the core of this block. Indeed, the cluster contains an open path of diameter at least $R/16$ in $B(Rk,10R)$ that starts in the block. The same is true for the cluster in any subgraph that contains $B(Rk,20R)$.
\item\label{B3} Whether a block is good depends only on the edges in $B(Rk,20R)$. So any $j$ given blocks are all bad with probability at most $\eta^{j/C}$ with an absolute constant $C$.
\end{enumerate}
We also use blocks in quotients of $\Z^3$ by groups of translations. Then we always assume that all components of these translations are multiples of $R$ and that the translations different from the identity have lengths larger than $50R$. So the partition into blocks is well defined in the quotient, the box $B(Rk,20R)$ with its edges is the same as in $\Z^3$, and the three properties are true.

In a slab, and in the quotient of a slab by horizontal translations, the situation is different near the bottom and the top: there a part of the box $B(Rk,20R)$ is missing, however long the translations are. In this case we add the missing vertices and edges, with independent states, and define good and bad blocks by means of the larger graph, that is, of $\Z^3$ or its quotient. Then \ref{B3} is true for all blocks. But \ref{B1} and \ref{B2} are used only for blocks for which $B(Rk,20R)$, with all its edges, is contained in the slab. The other blocks have to be treated as exceptional.

\begin{lemma}[Finite clusters]\label{lem:finiteclusters}
If $\eta$ is smaller than an absolute constant, the following holds. Let $a,n\ge0$. With probability at least $1-C\exp(-c(a+n^{2/3}))$, the cluster of the vertex $0$ in $\Z^3$ is infinite, or the indices of the blocks that it meets have a diameter less than $a$, or it meets fewer than $n$ blocks. The same bound, with other constants, holds conditionally on the states of all edges in a cube of side length $C_*R$.
\end{lemma}

\begin{proof}
Let $\mathcal C$ be the cluster of $0$, and let $V$ be the set of indices $k$ with $\mathcal C\cap\mathsf B_k\ne\emptyset$. Suppose that $V$ is finite, has diameter at least $a$ and at least $n$ elements. We may assume that $a$ or $n$ is larger than a constant, so that $\mathcal C$ has diameter at least $R/4$. The set $V$ is connected. Let $\widehat V$ be the union of $V$ and the finite components of $\Z^3\setminus V$. Then $\widehat V$ and its complement are connected. If $k\in\widehat V$ and $k'\notin\widehat V$ are neighbours, then $k\in V$ and $k'\notin V$. They cannot both be good, because $\mathcal C$ would contain the cores of $\mathsf B_k$ and of $\mathsf B_{k'}$, by \ref{B2} and \ref{B1}, and then $\mathcal C$ would meet $\mathsf B_{k'}$.

Let $j$ be the number of such pairs $\{k,k'\}$. By the isoperimetric inequality and by counting in planes perpendicular to the direction in which $\widehat V$ is longest, $j\ge c(a+n^{2/3})$. By \cref{lem:cuts} the pairs form a connected set if two pairs are called adjacent when they lie in a common unit square. Since $\widehat V$ contains the index of the block of $0$ and has diameter at most $j$, one of the pairs is at distance at most $j$ from this index. So there are at most $C^j$ possibilities for the set of pairs, and $2^j$ possibilities to choose a bad endpoint in each of them. These are at least $j/6$ different blocks. By \ref{B3} the probability is at most $\sum_{j\ge c(a+n^{2/3})}C^j\eta^{j/C}$, which proves the claim for small $\eta$. If the edges in a cube are given, we use only the blocks whose state does not depend on them; a bounded number of blocks is lost.
\end{proof}

\para{Consistent colourings.} Let $\Gamma$ be a subgraph of $\Z^3$ or of a quotient of $\Z^3$ as above, with a compatible label $f$. A \emph{colouring} of $\Gamma$ assigns to every vertex one of the two symbols $\Bt,\Tp$. It is \emph{consistent with $f$} if it is constant on every cluster and agrees with $f$ where $f\ne\free$.

\begin{lemma}[Colouring good blocks]\label{lem:colouring}
Let $f$ be compatible. There is a colouring that is consistent with $f$ and has the following property. Let $\mathcal G$ be the set of all good blocks $\mathsf B_k$ for which $B(Rk,20R)$, with all its edges, is contained in $\Gamma$ and contains no vertex $v$ with $f(v)\ne\free$. Then every block in $\mathcal G$ has only one colour, and two blocks $\mathsf B_k,\mathsf B_{k'}\in\mathcal G$ with $\abs{k-k'}\le1$ have the same colour.
\end{lemma}

\begin{proof}
Clusters that contain a labelled vertex get the colour of the label. All other clusters that contain the core of a block in $\mathcal G$ get the colour $\Bt$. Consider a cluster $\mathcal C$ that contains neither a labelled vertex nor such a core, but meets a block $\mathsf B_k\in\mathcal G$. By \ref{B2} its diameter is less than $R/4$. So all blocks in $\mathcal G$ that it meets have indices of distance at most one, and by \ref{B1} their cores belong to one cluster. We give $\mathcal C$ the colour of this cluster. The remaining clusters get the colour $\Bt$. All vertices of a block in $\mathcal G$ have the colour of its core, because every cluster that meets the block is of one of the kinds considered, and labelled clusters that meet it have diameter at least $R/4$.
\end{proof}

\para{Flat surfaces.} For integers $a,b,H\ge1$ let $P(a,b;H)$ be the probability that no open path in the box $\{1,\dots,a\}\times\{1,\dots,b\}\times\{0,\dots,H\}$ joins the bottom $\{z=0\}$ to the top $\{z=H\}$. If the base is divided into smaller rectangles, every one of the smaller boxes has to be free of crossings. So $-\log P(a,b;H)$ is superadditive in the base, and the limit
\begin{equation}\label{eq:tauH}
\tau(H)=\lim_{a,b\to\infty}\frac{-\log P(a,b;H)}{ab}=\sup_{a,b}\frac{-\log P(a,b;H)}{ab}
\end{equation}
exists. A crossing of a higher box contains a crossing of a lower one, so $\tau(H)$ is nonincreasing in $H$. Let
\[
\tau=\lim_{H\to\infty}\tau(H)=\inf_H\tau(H),\qquad\sigma=R^2\tau .
\]
This is the cost per area of a horizontal separating surface. By symmetry it is the same for all coordinate directions.

\begin{lemma}\label{lem:taubounds}
If $\eta$ is smaller than an absolute constant, then $c\le R^2\tau\le R^2\tau(4R)\le C$.
\end{lemma}

\begin{proof}
\emph{Upper bound.} If no open path leads from the layer $\{z=2R\}$ to a vertex at distance at least $R$, there is no crossing of a box of height $4R$. So $P(a,b;4R)\ge\exp(-C(a/R+1)(b/R+1))$ by \cref{lem:noarms}, and we let $a,b\to\infty$.

\emph{Lower bound.} Since $\tau(H)$ is the supremum in \eqref{eq:tauH} and nonincreasing in $H$, it is enough to show that $P(LR,LR;LR)\le e^{-cL^2}$ for all large integers $L$. Let $\Pi$ be the box in question, embedded in $\Z^3$ with independent edges. Consider the blocks whose horizontal indices lie in the middle half of the base and whose heights range from $-40R$ to $(L+40)R$. We declare the lowest and the highest layer of these blocks to be available, together with all good blocks. Suppose that there is a path of neighbouring available blocks from the lowest to the highest layer. By \ref{B1} the cores of the successive good blocks are joined, by open paths that stay within distance $20R$ of these blocks. This gives an open path from a height below $0$ to a height above $LR$ which does not leave the base of $\Pi$, and hence a crossing of $\Pi$. So if $\Pi$ is not crossed, no such path of blocks exists. Let $V_0$ be the set of blocks that can be reached from the lowest layer by paths of available blocks, and let $V$ be the complement of that component of the complement of $V_0$ which contains the highest layer. For neighbouring blocks $k\in V$ and $k'\notin V$ we have $k\in V_0$, $k'\notin V_0$, so $k'$ is bad. By \cref{lem:cuts} these bad blocks $k'$ form a $\star$-connected set. This set meets every vertical column of blocks, so it has at least $cL^2$ elements, and a given column contains at most $L+81$ possible positions of one element. Counting $\star$-connected sets and using \ref{B3} we find the bound $\sum_{s\ge cL^2}CL\,C^s\eta^{s/C}\le e^{-cL^2}$.
\end{proof}

\begin{remark}[Larger scales and larger $p$]\label{rem:scales}
The following facts are not used in the proofs. They belong to the discussion in \cref{sec:ideapclose}.

(a) Up to a constant factor, $R$ is the largest length on which a separating surface has a bounded price: for $n\ge R$
\begin{equation}\label{eq:dlargescale}
c\Bigl(\frac nR\Bigr)^2-C\le d_p(n)\le C\Bigl(\frac nR\Bigr)^2 .
\end{equation}
For the upper bound we apply \cref{lem:noarms} to $U=\partial B(\floor{3n/2})$ and $b=\frac14$; if no open path leads from a vertex of $U$ to distance $R/4$, then $B(n)\nconn\partial B(2n)$. For the lower bound let $n\ge100R$, and suppose that $B(n)\nconn\partial B(2n)$. Consider a path of neighbouring blocks that leads from a block that meets $B(\floor{n/2})$ to a block that is not contained in $B(3n)$. As in the proof of \cref{lem:taubounds} we see that not all blocks between its two ends are good. So the two families of blocks are separated by a $\star$-connected set of at least $c(n/R)^2$ bad blocks. One of these blocks lies on a fixed straight line of blocks that leads from the first family to the second one, and there are at most $Cn/R$ possibilities for it. So by \ref{B3} the probability of this is at most $C\frac nR\sum_{s\ge c(n/R)^2}C^s\eta^{s/C}\le C\exp(-c(n/R)^2)$. In particular, if $D$ is replaced by a larger number $D'$ in \eqref{eq:defR}, then $R(p)$ is multiplied by at most $C\sqrt{D'}$.

(b) The definition of $\tau$ makes sense for every $p\in(0,1)$, and
\begin{equation}\label{eq:tauone}
\log\frac1{1-p}-C\le\tau\le\log\frac1{1-p} .
\end{equation}
The upper bound holds because a box is not crossed if all edges between two of its layers are closed. If a box of height $H$ over a base with $ab$ points is not crossed, then by \cref{lem:cuts} there is a set of closed edges which is connected with respect to common unit squares, separates the top from the bottom and contains an edge in every vertical column. So it has $s\ge ab$ elements, and there are at most $H\,C^s$ sets of this kind. Hence $P(a,b;H)\le2H\,(C(1-p))^{ab}$ if $C(1-p)\le\frac12$, and this gives the lower bound. For other values of $p$ the lower bound is trivial, because $\tau\ge0$.
\end{remark}

\subsection{Flux and slabs of finite thickness}\label{sec:flux}

We now estimate the probability that the boundary of a box carries prescribed labels. For a surface that separates $\Bt$ from $\Tp$ the relevant quantity is the flux, that is, the difference of the numbers of labels $\Tp$ on opposite faces.

Let $r=(r_1,r_2,r_3)=(R,R,w)$ with $w\in\{R,\Lambda R\}$, where $\Lambda$ is a fixed positive integer. For $u\in\Z^2$ let
\begin{equation}\label{eq:coarse}
Q(u)=\{x\in\Z^2:Ru_i-R/2<x_i\le Ru_i+R/2,\ i=1,2\}.
\end{equation}
We divide $\Z^3$ into the \emph{cells} $Q(u)\times I_j$, where $I_j$ are the intervals \eqref{eq:blocks} of length $w$. Let $\Pi$ be a box that consists of cells. Fix a coordinate direction $i$ and let $j,k$ be the two other directions. Let $H_i$ be the distance between the two \emph{end faces} of $\Pi$ that are perpendicular to the direction $i$. Each end face is divided into \emph{units}, one for every row of cells in the direction $i$. The \emph{lateral cells} are those that touch one of the four other faces.

Every lateral cell and every cell at an end face carries one of the symbols $\Bt,\Tp,\free$ at all of its vertices. In addition an end face may be \emph{prescribed}, which means that all its vertices carry the same label $\Bt$, or all carry the same label $\Tp$. Let $\mathcal K_\Pi$ be the event that these labels are compatible in $\Pi$; if they contradict each other at some vertex, we put $\mathcal K_\Pi=\emptyset$, and there is nothing to estimate. So from now on we assume that they do not contradict each other. We give every unit of the end faces a \emph{colour} $\phi\in\{0,1\}$. It is $0$ if the unit has the label $\Bt$, either through its cell or because the face is prescribed, and $1$ if it has the label $\Tp$; for units without label it is arbitrary. Define
\begin{itemize}
\item the \emph{flux} $k_i=\sum\phi-\sum\phi$, where the first sum extends over the units of the end face with larger $i$-th coordinate and the second one over those of the other end face;
\item $q_i$, the number of lateral cells with symbol $\free$ plus the number of units of the end faces without label;
\item $u_i$, the number of rows of lateral cells in the direction $i$ whose two end units have different colours.
\end{itemize}

\begin{lemma}[Flux]\label{lem:flux}
Suppose that $\Pi$ has at least two cells in the directions $j$ and $k$. Then for every $H$ with $\max(H_i,4R)\le H\le\infty$, where $\tau(\infty)=\tau$,
\begin{equation}\label{eq:flux}
\PP(\mathcal K_\Pi)\le\exp\bigl(-r_jr_k\,\tau(H)\,\abs{k_i}+C(q_i+u_i)\bigr).
\end{equation}
The constant depends on $\Lambda$.
\end{lemma}

\begin{proof}
\emph{Step 1. Reflected copies.} Take an even number of copies of $\Pi$ in each of the two tangential directions, reflected alternately, such that neighbouring copies overlap in one layer of cells, and close them up periodically. Let $n$ be the total number of copies and $\Gamma$ the resulting graph. Its base is a torus with $\beta$ points. Overlapping cells are mirror images of each other, so the labels of the copies agree on the overlaps. Let $f$ be the label on $\Gamma$ that consists only of the labels on the two end faces. We apply \cref{lem:gluing}; the overlaps have width at least $R$. The cells of the overlaps with label $\Bt$ or $\Tp$ need no repair, and there are at most $q_i$ other lateral cells per copy. Hence
\begin{equation}\label{eq:copies}
Z_\Gamma(f)\ge\PP(\mathcal K_\Pi)^n\,e^{-Cnq_i}.
\end{equation}

\emph{Step 2. Sorting.} Consider the $\beta$ translates of $f$ along the torus. They all have the same compatibility probability. We sort them by \eqref{eq:sorting}. After the sorting every label is constant on each of the two end faces. Let $\beta_\pm^{\Tp}$ and $\beta_\pm^{\Bt}$ be the numbers of vertices with label $\Tp$ and $\Bt$ on the end face with larger $(+)$ and smaller $(-)$ coordinate. The sorted label of rank $r$ is $\Tp$ on the first face if $r\le\beta_+^{\Tp}$, and $\Bt$ on the second face if $r>\beta-\beta_-^{\Bt}$. So for at least $\beta_+^{\Tp}+\beta_-^{\Bt}-\beta$ ranks the two faces have opposite labels. The same is true with the two faces interchanged. If the faces have opposite labels, the compatibility probability is at most the probability $P^\circ$ that no open path in $\Gamma$ joins the two faces. Therefore
\[
-\beta\log Z_\Gamma(f)\ge\max\bigl(\beta_+^{\Tp}+\beta_-^{\Bt}-\beta,\ \beta_-^{\Tp}+\beta_+^{\Bt}-\beta,\ 0\bigr)\,(-\log P^\circ).
\]
Let $\Phi_\pm$ be the number of vertices of the two faces that belong to units of colour $1$, and $\beta^*$ the number of vertices of both faces without label. Then $\beta_+^{\Tp}\ge\Phi_+-\beta_+^*$ and $\beta-\beta_-^{\Bt}\le\Phi_-+\beta_-^*$ with $\beta_+^*+\beta_-^*=\beta^*$, and similarly with the faces interchanged. So the maximum is at least $\abs{\Phi_+-\Phi_-}-\beta^*$.

A unit over a lateral row belongs to two or four copies. So in $\Phi_\pm$ it has the weight $\frac12$ or $\frac14$ per copy, and the other units have the weight one. If we replace all weights by one, the difference $\Phi_+-\Phi_-$ changes only by the contribution of lateral rows with different colours at their ends. Hence $\abs{\Phi_+-\Phi_-}\ge nr_jr_k(\abs{k_i}-u_i)$, and $\beta^*\le nr_jr_kq_i$.

\emph{Step 3. Conclusion.} Cutting the torus open we see that $P^\circ$ is at most the probability $P(a,b;H_i)$ for the corresponding rectangle with $ab=\beta$. So $-\log P^\circ\ge\beta(\tau(H_i)-\delta)$, where $\delta\to0$ when the numbers of copies in both directions tend to infinity. Together with \eqref{eq:copies}
\[
-\log\PP(\mathcal K_\Pi)\ge r_jr_k\,\tau(H_i)\,(\abs{k_i}-u_i-q_i)^+-Cq_i .
\]
Here we may replace $\tau(H_i)$ by $\tau(H)\le\tau(H_i)$, and $r_jr_k\tau(H)\le\Lambda R^2\tau(4R)\le C$ by \cref{lem:taubounds}.
\end{proof}

\para{Slabs of finite thickness.} Next we show that the cost of a flat surface can be computed, up to a small error, in a slab whose thickness is a large multiple of $R$.

\begin{proposition}[Finite thickness]\label{prop:thickness}
For all integers $h\ge2$
\begin{equation}\label{eq:thickness}
0\le R^2\bigl(\tau(2hR)-\tau\bigr)\le C\,\frac{\log(2+h)}h .
\end{equation}
Consequently, for every $\varepsilon>0$ there are $C_\varepsilon<\infty$ and a number $H_\varepsilon\in[4R,C_\varepsilon R]$ such that for all $a,b\ge1$
\begin{equation}\label{eq:slab}
P(a,b;H_\varepsilon)\ge\exp\Bigl(-(\sigma+\varepsilon)\frac{ab}{R^2}\Bigr).
\end{equation}
\end{proposition}

The second statement follows from the first one, because $-\log P(a,b;H)\le ab\,\tau(H)$ by \eqref{eq:tauH}. For fixed $p$ it is trivial that $\tau(H)\to\tau$. What matters here is that the rate is uniform in $p$.

\begin{proof}
Fix $h\ge2$ and $m\ge4h$. Let $L$ be a large multiple of $h$. Consider the graph $\Gamma=(\Z/LR\Z)^2\times\{1,\dots,mR\}$ with the label $\Bt$ on the lowest and $\Tp$ on the highest layer, and let $\Disc_\Gamma$ be the event that no open path joins them. We use the cubic blocks from \cref{sec:flat}, shifted such that $\Gamma$ consists of $L^2m$ blocks. Since $\Gamma$ is the quotient of a slab, the blocks near its top and its bottom have to be treated as exceptional; see the remarks after \ref{B3}. All constants below are independent of $h,m,L$. By \cref{lem:noarms}, applied to a horizontal layer in the middle,
\begin{equation}\label{eq:trivialD}
\PP(\Disc_\Gamma)\ge e^{-CL^2}.
\end{equation}

\emph{Step 1. A separating surface.} Suppose that $\Disc_\Gamma$ occurs, and choose a colouring as in \cref{lem:colouring}. Call a block exceptional if it is bad or if its distance from the top or the bottom of $\Gamma$ is at most $20R$. Two neighbouring blocks that are not exceptional have the same single colour. Let $A_0$ be the component of the set of vertices with colour $\Bt$ that contains the lowest layer, and let $A$ be the complement of that component of the complement of $A_0$ which contains the highest layer. Then $A$ and $A^{\mathrm c}$ are connected. An edge between them joins a vertex of $A_0$ to a vertex with colour $\Tp$. So it is closed. We recolour: vertices in $A$ get the colour $\Bt$ and vertices in $A^{\mathrm c}$ the colour $\Tp$. Now the edges between different colours are exactly the edges in $\partial A$, and they are closed.

Let $S$ be the set of blocks that contain an endpoint of an edge in $\partial A$. Every closed walk in $\Gamma$ is a sum of unit squares and of two closed walks around the torus, which can be chosen in the lowest layer, where they do not meet $\partial A$. So by \cref{lem:cuts} the set $\partial A$ is connected with respect to common unit squares, and $S$ is $\star$-connected. A block outside $S$ has only one colour, and two neighbouring blocks outside $S$ have the same colour. The two endpoints of an edge in $\partial A$ had different colours before the recolouring. So they lie in two blocks, equal or neighbouring, of which at least one is exceptional. Therefore at least $\abs S/7$ blocks of $S$ are exceptional.

There are at most $42L^2$ blocks near the top or the bottom. So if $\abs S=s\ge C_1L^2$ with $C_1\ge588$, then $S$ contains at least $s/14$ bad blocks. There are at most $mL^2C^s$ sets $S$ of this size, and $2^s$ ways to choose the bad blocks. By \ref{B3} the probability of $\abs S\ge C_1L^2$ is at most $mL^2\sum_{s\ge C_1L^2}(C\eta^{1/C})^s\le2mL^2e^{-C_1L^2}$, if $\eta$ is smaller than an absolute constant. We choose $C_1$ larger than the constant in \eqref{eq:trivialD}. Then
\begin{equation}\label{eq:smallS}
\PP\bigl(\abs S\le C_1L^2\bigm|\Disc_\Gamma\bigr)\to1\qquad(L\to\infty).
\end{equation}

\emph{Step 2. Cutting into boxes.} We divide $\Gamma$ into boxes of side length $h$, measured in blocks, by a grid whose offset in each of the three directions is chosen uniformly among $h$ possibilities. In the vertical direction incomplete boxes at the top and the bottom are united with their neighbours. So all boxes have side lengths between $h$ and $2h$. A box is \emph{active} if it contains a block of $S$. Walking around a spanning tree of $S$ we see that at most $C(1+\abs S/h)$ boxes are active, for every offset. We call a face of a box \emph{inner} if it is not contained in the top or the bottom of $\Gamma$. Let $\kappa$ be the number of pairs consisting of a box and a block of $S$ in this box that touches one of its inner faces. A given block is counted with probability at most $C/h$. So for every configuration in \eqref{eq:smallS} there is an offset with $\kappa\le CL^2/h$.

Fix such an offset. We put the following labels on an active box.
\begin{itemize}
\item A block of the box that touches an inner face gets its colour as a label if it does not belong to $S$, and the symbol $\free$ if it belongs to $S$.
\item All other blocks of the box get the symbol $\free$, whether they belong to $S$ or not. This concerns the blocks in the interior of the box and those blocks that touch the top or the bottom of $\Gamma$, but no inner face.
\item A face contained in the bottom or the top of $\Gamma$ is prescribed, with label $\Bt$ or $\Tp$.
\end{itemize}
So near the top and the bottom of $\Gamma$ we use only the labels of the vertices in the highest and in the lowest layer, which are given by the definition of $\Disc_\Gamma$. As the colour $\phi$ of a unit without label we use the colour of a fixed vertex of the corresponding block. We use the quantities $k_3,q_3,u_3$ of \cref{lem:flux} with cubic cells. Since a unit of a prescribed face has a label, the blocks at such a face that touch no inner face do not contribute to $q_3$, although their symbol is $\free$.

If a box is not active, it has only one colour, and its flux vanishes. Consider a vertical column of blocks. The colour of its lowest unit is $0$ and that of its highest unit is $1$. If two boxes meet in this column and the two blocks on both sides of the common face are not in $S$, they have the same colour. So the sum of $\phi(\text{top})-\phi(\text{bottom})$ over all boxes met by the column is at least one minus the number of blocks of $S$ that touch such a face. Summation over all columns gives
\begin{equation}\label{eq:totalflux}
\sum_{\text{active boxes}}k_3\ge L^2-C\kappa,\qquad\sum_{\text{active boxes}}(q_3+u_3)\le C\kappa .
\end{equation}
For the second estimate note that the lateral faces are inner faces. So a lateral block with the symbol $\free$ belongs to $S$ and is counted in $\kappa$, and the same is true for the block at a unit without label. Moreover, a lateral column of a box whose end units have different colours contains a block of $S$.

\emph{Step 3. Counting and conclusion.} The \emph{record} consists of the offset, the set of active boxes, and the following data for every inner face of an active box: the positions of the blocks of $S$ that touch this face, the colours $\phi$ of the corresponding units if it is an end face, and the labels of the other blocks that touch it. The active boxes form a $\star$-connected set of at most $CL^2/h$ boxes, if $L^2\ge h$. Let $n_{\mathrm f}\le CL^2/h$ be the number of their inner faces. A block touches at most three inner faces of its box. So the number $n_{\mathrm p}$ of the positions that are recorded is at most $3\kappa\le CL^2/h$. They can be distributed among the faces in at most $2^{n_{\mathrm f}+n_{\mathrm p}}$ ways, and each position, together with its colour, can be chosen in at most $Ch^2$ ways. If $k'$ blocks of $S$ are removed from an inner face, the remaining blocks at this face form at most $1+4k'$ connected components, and each component has one label. So there are at most $n_{\mathrm f}+4n_{\mathrm p}$ components and $2^{n_{\mathrm f}+4n_{\mathrm p}}$ possibilities for their labels. Hence the number of records is at most
\[
mL^2h^3\exp\Bigl(C\,\frac{L^2}h\log(2+h)\Bigr).
\]
It is essential here that the record does not say which of the blocks at the top and the bottom of $\Gamma$ belong to $S$. There may be of order $L^2$ blocks of $S$ that touch no other face of their boxes. They are not counted in $\kappa$, and if we recorded their positions, the number of records could be as large as $e^{cL^2}$.

For a given record the labels have to be compatible in every active box, and different boxes use different edges. By \cref{lem:flux} with $H=2hR$ and by \eqref{eq:totalflux} the probability is at most $\exp(-R^2\tau(2hR)L^2+CL^2/h)$. Together with \eqref{eq:smallS}
\[
\PP(\Disc_\Gamma)\le(1+o(1))\,mL^2h^3\exp\Bigl(-R^2\tau(2hR)L^2+CL^2\,\frac{\log(2+h)}h\Bigr)\qquad(L\to\infty).
\]
On the other hand, closing all edges along two seams of the torus costs a factor $e^{-C_{p,m}L}$, so $\PP(\Disc_\Gamma)\ge e^{-C_{p,m}L}P(LR,LR;mR-1)$ and $-\log\PP(\Disc_\Gamma)\le L^2R^2\tau(mR-1)+C_{p,m}L$. Dividing by $L^2$ and letting $L\to\infty$ we obtain $R^2\tau(mR-1)\ge R^2\tau(2hR)-C\log(2+h)/h$. Now let $m\to\infty$.
\end{proof}

\subsection{The cone condition}\label{sec:defects}

From now on we consider the conditional law $\mu=\mu_N$ in the extended box. Fix the odd integer $\Lambda=10^4+1$ and put $W=\Lambda R$. In the rest of this section the intervals \eqref{eq:blocks} are used with $w=W$; so $I_j=\{jW+1-W/2,\dots,jW+W/2\}$. Let $\mathcal Q$ be the set of all $u\in\Z^2$ for which the square $Q(u)$ in \eqref{eq:coarse} meets $Q_N$, and let $\partial\mathcal Q$ be the set of those $u\in\mathcal Q$ for which $Q(u)$ meets $\partial Q_N$ or the complement of $Q_N$. For $u\in\mathcal Q$ and $j\in\Z$ the set
\[
\mathsf C(u,j)=\bigl(Q(u)\cap Q_N\bigr)\times I_j
\]
is called a \emph{cell}, and $(u,j)\in\Z^3$ is its \emph{index}. Every cell is contained in the union of $\Lambda$ of the blocks $\mathsf B_k$ from \cref{sec:flat}, and if $Q(u)\subseteq Q_N$, it is equal to this union, because $\Lambda$ is odd. Distances between cells are distances of their indices. For a cell $v$ let $\mathcal C_a(v)$ be the union of all cells at distance at most $a$ from $v$. The \emph{cell diameter} of a set of vertices is the diameter of the set of the indices of all cells that it meets. We write $\varpi(z)=j$ if $z\in I_j$.

On $\Disc$ let
\begin{equation}\label{eq:BuTu}
B_u=\max_{x\in Q(u)\cap Q_N}\varpi(b(x)),\qquad T_u=\min_{x\in Q(u)\cap Q_N}\varpi(t(x))\qquad(u\in\mathcal Q).
\end{equation}

\begin{definition}[Defects]\label{def:defects}
Let $A_0=10^3$ and $B_0=10^5$, and let $\varepsilon_0>0$ be the constant from \cref{lem:thin} below. Let $u\in\mathcal Q$ and $d\ge1$. We say that there is a \emph{defect of size $d$ at $u$} if one of the following four conditions holds. \emph{Neutral} refers to the physical label $\alpha$.
\begin{enumerate}[label=(D\arabic*)]
\item\label{D1} $d=B_v-T_u>0$ for some $v\in\mathcal Q$ with $\abs{u-v}\le d/8$.
\item\label{D2} $d=T_u-B_u>0$.
\item\label{D3} $d=B_0D'$, where $D'\ge1$ is the cell diameter of a neutral cluster that contains a vertex of some cell $\mathsf C(u,j)$ with $\abs{j-B_u}\le A_0D'$ or $\abs{j-T_u}\le A_0D'$.
\item\label{D4} $d=B_0a$, where $a\ge1$ is an integer with the following property. One of the cells $v=\mathsf C(u,B_u)$ and $v=\mathsf C(u,T_u)$ contains a vertex whose cluster in $\mathcal C_a(v)$ meets a cell at distance $a$ from $v$, contains no vertex with a physical label, and meets fewer than $\varepsilon_0a^3$ cells.
\end{enumerate}
Define the \emph{envelope}
\begin{equation}\label{eq:envelope}
\ell_x=\max\bigl(\{1\}\cup\{d-\abs{x-u}/100:\text{there is a defect of size }d\text{ at }u\}\bigr),\qquad x\in\mathcal Q .
\end{equation}
A pair $(u,d)$ is called a \emph{maximal witness} if there is a defect of size $d$ at $u$ and $\ell_u=d$.
\end{definition}

In words: \ref{D1} says that $X$ is found far above $Y$ at a small horizontal distance, \ref{D2} that there is a large gap between $X$ and $Y$, \ref{D3} that there is a large neutral cluster near the interface, and \ref{D4} that an extreme cell contains a vertex which is connected with distance $a$ only by a thin cluster. This vertex may belong to $X$, to $Y$, or to neither of them.

What we shall use is the absence of a defect \ref{D4}, but only at places where there are no labels nearby. Let $v=\mathsf C(u,B_u)$, and suppose that $\mathcal C_a(v)$ contains no vertex with the physical label $\Bt$. The cell $v$ contains a vertex of $X$. An open path from this vertex to a vertex with the label $\Bt$ has to leave $\mathcal C_a(v)$. So the cluster of the vertex in $\mathcal C_a(v)$ meets a cell at distance $a$ from $v$, and on $\Disc$ it contains no vertex with a physical label. If there is no defect \ref{D4} of size $B_0a$ at $u$, it follows that $X$ meets at least $\varepsilon_0a^3$ cells of $\mathcal C_a(v)$. The same is true for $Y$, the cell $\mathsf C(u,T_u)$ and the label $\Tp$. Without the assumption on the labels this would be false. Suppose, for instance, that all edges are closed, that $Q(u)$ meets $\partial Q_N$, and that $a$ is small compared with $N/W$. Then $B_u=T_u=0$, and there is no defect \ref{D4} at $u$, but $X$ and $Y$ meet only of order $a^2$ cells of $\mathcal C_a(v)$. In the proof of \cref{thm:geometry}(c) the assumption is satisfied, because the lateral columns are far away, and because the cap in question is excluded by the order of the extreme heights.

\begin{theorem}[Cone condition]\label{thm:geometry}
There are constants $c,C,d_0,C_0$ such that the following holds for $N\ge C_0R$, if $R$ is larger than a constant.
\begin{enumerate}[label=(\alph*)]
\item For all $u,v\in\mathcal Q$ and $E,E'\in\{B,T\}$
\begin{equation}\label{eq:cone}
\abs{\ell_u-\ell_v}\le\frac{\abs{u-v}}{100},\qquad\abs{E_u-E'_v}\le4\ell_u+10\abs{u-v}.
\end{equation}
\item If $\ell_u>1$, there is a maximal witness $(v,d)$ with $d\ge \ell_u$ and $\abs{u-v}\le100d$.
\item If $(u_1,d_1),\dots,(u_m,d_m)$ satisfy $d_i\ge d_0$, $\dist(u_i,\partial\mathcal Q)>30d_i$ and $\abs{u_i-u_k}\ge1000(d_i+d_k)$ for $i\ne k$, then
\begin{equation}\label{eq:witnesses}
\mu\bigl(\text{all }(u_i,d_i)\text{ are maximal witnesses}\bigr)\le\exp\Bigl(-c\sum_id_i\Bigr).
\end{equation}
\item The probability that there is a defect of size at least $N/(1000R)$ is at most $Ce^{-cN/R}$. For $\abs u\le N/(2R)$ and all $d\ge0$
\begin{equation}\label{eq:envelopetail}
\mu(\ell_u\ge d)\le Ce^{-cd}.
\end{equation}
\end{enumerate}
\end{theorem}

Parts (a) and (b) are immediate. The first inequality in \eqref{eq:cone} holds by definition. For the second one note that $\abs{B_u-T_u}\le \ell_u$ by \ref{D2} and by \ref{D1} with $v=u$, and that $B_v-T_u\le\max(\ell_u,8\abs{u-v})$ by \ref{D1}. So
\[
B_v-B_u\le2\ell_u+8\abs{u-v},\qquad T_v-E_u\le \ell_v+(B_v-E_u)\le3\ell_u+9\abs{u-v},
\]
and the opposite differences are estimated by exchanging $u$ and $v$ and using the first inequality. For (b) let $\ell_u=d-\abs{u-v}/100>1$ with a defect of size $d$ at $v$. Then $d\ge \ell_u$ and $\abs{u-v}\le100d$. If $\ell_v$ were larger than $d$, then $\ell_u\ge \ell_v-\abs{u-v}/100$ would be larger than $d-\abs{u-v}/100$.

The proof of (c) and (d) takes most of the rest of this section. The defects \ref{D2}--\ref{D4} involve neutral clusters or unlabelled pieces of clusters, for which we have the exploration inequality. The essential case is \ref{D1}: here a part of $X$ lies above a part of $Y$. This alone does not force the separating surface to have a large additional area, because a thin arm of $X$ can reach the height $d$ at a cost of order $d$. But in the situation of (c) there is no larger defect \ref{D4} nearby, and the assumption on the labels in the explanation after \cref{def:defects} is satisfied. So both parts meet of order $d^3$ cells, and then we can show that the additional area is of order $d^2$.

\para{Neutral clusters and thin arms.} In the rest of this subsection $f=\alpha\sqcup f'$ is a label on $Q_N\times\Z$ with $Z(f)>0$, where $f'$ is arbitrary. All constants are independent of $f$. Two sets of cells are called \emph{separated} if their distance is at least two. Then no edge has endpoints in both of them.

\begin{lemma}[Neutral segments]\label{lem:neutralsegments}
Let $x_i\in Q_N$ and let $J_i$ be a set of $d_i$ consecutive integers, $1\le i\le m$. Let $V_1,\dots,V_m$ be pairwise separated sets of cells. Let $F_i$ be the event that all vertices of $\{x_i\}\times\bigcup_{j\in J_i}I_j$ are neutral for $f$ and that their clusters lie in $V_i$. Then
\[
\PP_f(F_1\cap\dots\cap F_m)\le\prod_iCe^{-cd_i}.
\]
For $m=1$ the condition on $V_1$ may be omitted.
\end{lemma}

\begin{proof}
Let $F$ be the event that the clusters of all these vertices contain no labelled vertex and lie in $V_i$, respectively. By \cref{lem:exploration} the probability in question is at most $\PP(F)^{1/9}$. Whether the clusters with the index $i$ lie in $V_i$ and contain no labelled vertex is decided by the edges with an endpoint in $V_i$. Since the sets $V_i$ are separated, these sets of edges are disjoint, and under the product law the conditions for different $i$ are independent. A cluster that contains no labelled vertex avoids the lateral columns and the caps; so it remains unchanged if the other edges of $\Z^3$ are added, and it is finite. By \ref{I3} the probability that a segment of length $d_iW$ meets only finite clusters is at most $\exp(-cd_iW/R)$.
\end{proof}

\begin{lemma}[Neutral clusters]\label{lem:neutralclusters}
Let $v_1,\dots,v_m$ be cells, let $V_i\supseteq\mathcal C_3(v_i)$ be pairwise separated sets of cells, and let $a_i\ge3$ and $n_i\ge0$. Let $F_i$ be the event that $v_i$ contains a vertex whose cluster is neutral for $f$, lies in $V_i$, meets a cell at distance at least $a_i$ from $v_i$, and meets at least $n_i$ cells. Then
\begin{equation}\label{eq:neutralclusters}
\PP_f(F_1\cap\dots\cap F_m)\le\prod_iC\exp\bigl(-c(a_i+n_i^{2/3})\bigr).
\end{equation}
\end{lemma}

\begin{proof}
A cell may have of order $R^3$ vertices, so we should not take a union bound over its vertices. Instead we first read all edges in $\mathcal C_3(v_i)$, for all $i$. Consider the clusters of the induced graph on $\mathcal C_3(v_i)$ that meet $v_i$ and a cell at distance two from $v_i$; let $M_i$ be their number, and choose one vertex in $v_i$ from each of them. A cluster as in $F_i$ contains one of the chosen vertices.

\emph{The number of chosen vertices.} If $M_i\ge n$, there are $n$ disjoint open paths from $v_i$ to cells at distance two. The existence of such paths is an increasing event, whereas $M_i$ itself may decrease if an edge is opened. Every such path crosses a complete layer of cells, and by \cref{lem:noarms} there is no such path with probability at least $c$. Since compatibility is decreasing, Harris' inequality and the van den Berg--Kesten inequality give
\[
\PP_f(M_1\ge n_1',\dots,M_m\ge n_m')\le\prod_i(1-c)^{n_i'} .
\]
So $\EE_f\prod_iM_i\le C^m$.

\emph{One choice.} Given the edges that have been read, choose one of the $M_i$ vertices for every $i$, and let $F$ be the event that the clusters of these $m$ vertices contain no labelled vertex and have the properties required in $F_i$. By \cref{lem:exploration}, applied conditionally on the edges that have been read, $\PP_f(F\mid\cdot)\le\PP(F\mid\cdot)^{1/9}$. As in the last proof, under the product law the conditions for different $i$ depend on different edges, and the clusters in question are finite clusters in $\Z^3$. A cell is contained in a bounded number of blocks. So \cref{lem:finiteclusters}, in the version with given edges in a cube, bounds the probability for the index $i$ by $C\exp(-c(a_i+n_i^{2/3}))$. We sum over the $\prod_iM_i$ choices and take the expectation.
\end{proof}

\begin{lemma}[Thin arms]\label{lem:thin}
There is $\varepsilon_0>0$ such that the following holds. Let $v_1,\dots,v_m$ be cells and $a_i\ge1$ integers such that the sets $\mathcal C_{a_i}(v_i)$ are pairwise separated. Let $F_i$ be the event that $v_i$ contains a vertex whose cluster in $\mathcal C_{a_i}(v_i)$ meets a cell at distance $a_i$ from $v_i$, contains no vertex labelled by $f$, and meets fewer than $\varepsilon_0a_i^3$ cells. Then $\PP_f(F_1\cap\dots\cap F_m)\le\prod_iCe^{-ca_i}$.
\end{lemma}

\begin{proof}
We may assume that all $a_i$ are large. First we describe the construction for one cell $v$ and $a=a_i$.

\emph{Step 1. A thin shell.} Let $y\in v$ be a vertex as in $F_i$, let $\mathcal C^j$ be its cluster in $\mathcal C_j(v)$, and let $\mathsf V_j$ be the number of cells that it meets. Let $0<\alpha_0\le\frac14$. If $\varepsilon_0$ is small enough, there is $j$ with $a/2\le j\le3a/4$ and
\begin{equation}\label{eq:thinshell}
\mathsf V_{j+1}-\mathsf V_{j-1}\le\frac{\alpha_0\mathsf V_{j+1}^{2/3}}{\log(e^3a^3/\mathsf V_{j+1})}.
\end{equation}
Suppose not. The function $g(s)=s^{-2/3}\log(e^3a^3/s)$ is decreasing on $(0,a^3]$. So the integral of $g$ over $[\mathsf V_{j-1},\mathsf V_{j+1}]$ is larger than $\alpha_0$ for all these $j$. Summing over the $j$ of the same parity we get $c\alpha_0a\le\int_0^{\varepsilon_0a^3}g(s)\dd s\le C\varepsilon_0^{1/3}\log(e/\varepsilon_0)\,a$, which is false for small $\varepsilon_0$.

Let $n=\mathsf V_j$, let $K$ be the set of cells at distance exactly $j$ from $v$ that $\mathcal C^{j+1}$ meets, and $k=\abs K$. These cells are not met by $\mathcal C^{j-1}$, so $k\le\mathsf V_{j+1}-\mathsf V_{j-1}$. By \eqref{eq:thinshell}, $\mathsf V_{j+1}\le2n$, and
\begin{equation}\label{eq:kbound}
k\le\frac{C\alpha_0n^{2/3}}{\log(e^3a^3/n)} .
\end{equation}

\emph{Step 2. Closing the shell.} Fix $j$, $n$ and $K$ and read all edges inside $\mathcal C_j(v)$. Let $\mathcal Y$ be the set of all $y\in v$ whose cluster $\mathcal C^j$ meets $n$ cells and a cell at distance $j$. For the other edges we keep two necessary conditions: $f$ is compatible; and for some $y\in\mathcal Y$ the cluster $\mathcal C^{j+1}$ contains no labelled vertex and meets no cell at distance $j$ outside $K$. Given the edges that have been read, both conditions are decreasing. We add a third decreasing condition: in the graph induced on the complement of $\mathcal C_j(v)$ no open path leads from a vertex that has a neighbour in a cell of $K$ to a vertex at distance at least $R/4$ from it. It is enough to look at such a path up to its first visit of a vertex at this distance. So the third condition depends only on edges in $\mathcal C_{j+1}(v)$ that have not been read. By \cref{lem:noarms} it has probability at least $e^{-Ck}$. Hence by Harris' inequality for the product law of the edges that have not been read, the probability of the first two conditions is at most $e^{Ck}$ times the probability of all three.

If all three conditions hold, the cluster of $y$ in the whole graph does not leave $\mathcal C_{j+1}(v)$. Otherwise follow an open path from $y$ to its first vertex outside $\mathcal C_{j+1}(v)$, and let $y'$ be its last vertex in $\mathcal C_j(v)$ before that. Then $y'\in\mathcal C^{j+1}$ lies in a cell of $K$, and the rest of the path runs outside $\mathcal C_j(v)$ and crosses a complete layer of cells. This contradicts the third condition. So the cluster of $y$ is $\mathcal C^{j+1}$; it is neutral for $f$, it lies in $\mathcal C_{j+1}(v)$, it meets a cell at distance $j\ge a/2$, and it meets at least $n$ cells.

\emph{Step 3. Summation.} We apply Step 2 to all cells $v_i$ simultaneously, for given $j_i,n_i,K_i$; the third conditions are imposed for all $i$. Since $j_i+1\le a_i$ and the sets $\mathcal C_{a_i}(v_i)$ are separated, the third condition for one index does not depend on the edges that have been read for the others. We average over the edges that have been read and divide by $Z(f)$; here the compatibility of $f$ is one of the conditions, and no correlation inequality for the law $\PP_f$ is needed. By \cref{lem:neutralclusters} the probability is at most
\[
\prod_i\exp(Ck_i)\,C\exp\bigl(-c(a_i/2+n_i^{2/3})\bigr).
\]
There are at most $\binom{Ca_i^2}{k_i}$ sets $K_i$. The function $s\mapsto s\log(eCa^2/s)$ is increasing for $s\le Ca^2$. Inserting \eqref{eq:kbound} we find
\[
k\log\frac{eCa^2}k\le\frac{C\alpha_0n^{2/3}}{\log(e^3a^3/n)}\Bigl(\log\frac C{\alpha_0}+\frac23\log\frac{a^3}n+\log\log\frac{e^3a^3}n\Bigr)\le C\alpha_0\log\frac C{\alpha_0}\,n^{2/3}.
\]
If $\alpha_0$ is a small constant, the factors $e^{Ck}$ and the numbers of choices of $K_i$ are absorbed by $\exp(-cn_i^{2/3}/2)$. The sums over $j_i\le a_i$, $n_i\le a_i^3$ and $k_i$ cost a polynomial in $a_i$.
\end{proof}

\begin{lemma}[Windows]\label{lem:windowsum}
Let $S\subseteq Q_N\setminus\partial Q_N$ be nonempty and $q\ge0$. Then $\sum_{l\in\Z}\PP_f(f\sqcup\omega^S_{l,q}\text{ is compatible})\le C(1+q)$.
\end{lemma}

\begin{proof}
This is \cref{lem:windows}. The hypothesis \eqref{eq:neutralblocks} holds by \cref{lem:neutralsegments} with $m=1$, applied to the label $f\sqcup\omega_{l,q}^S$ and one column over $S$.
\end{proof}

\subsection{Regions in the wrong vertical order}\label{sec:walls}

In this subsection we prepare the proof for the defects \ref{D1}. We first study what happens if a part of the interface is removed, and then the cost of a surface that separates two regions in the wrong order.

\para{Removing squares and restoring them.} For the defects \ref{D1} we shall cut out a square $U$ of coarse columns and estimate separately what happens inside and outside. The outside keeps the information about the labels on a wall around $U$. We have to sum over all possible labels on the wall and then to fill the hole again. The loss must be smaller than the gain of order $d^2$ from the inverted order inside.

Let $U_i=u_i+[-b_i,b_i]^2\cap\Z^2$, $1\le i\le m$, be squares of indices, where $b_i\ge0$ is an integer, and $S_i=u_i+\{u:\abs u=b_i+1\}$ the rings around them. We assume that the sets $U_i\cup S_i$ are contained in $\mathcal Q$ and have distance at least two from each other and from $\partial\mathcal Q$. Put $S=\bigcup_iS_i$, $A_i=\abs{U_i}$ and $d_i\ge b_i+1$. Let $\Gamma_{\mathrm{ext}}$ be the graph induced on the columns over $Q_N\setminus\bigcup_i\bigcup_{u\in U_i}Q(u)$, and let $Z_{\mathrm{ext}}$ denote compatibility probabilities in this graph. As before $Z=\PP(\Disc)$.

For $h,a\in\Z^S$ with $a_u\ge0$ let $\lambda^a(h)$ be the overlay of the windows with centre $h_u$ and half-width $a_u$ on $Q(u)$, $u\in S$: the symbol is $\Bt$ on the blocks $j<h_u-a_u$ and $\Tp$ on the blocks $j>h_u+a_u$. Put
\begin{equation}\label{eq:Zcal}
V(h)=\sum_{\{u,u'\}}\abs{h_u-h_{u'}},\qquad\mathcal Z(a)=\sum_{h\in\Z^S}e^{-V(h)}Z_{\mathrm{ext}}\bigl(\alpha\sqcup\lambda^a(h)\bigr),
\end{equation}
where the first sum extends over all pairs of neighbours that belong to the same ring $S_i$. The factor $e^{-V(h)}$ has no probabilistic meaning. It is introduced in order to make differences of neighbouring heights summable.

\begin{lemma}[Filling the holes]\label{lem:filling-holes}
For every $\varepsilon>0$ there is $C_\varepsilon$ such that, if $N\ge C_\varepsilon R$,
\begin{equation}\label{eq:holes}
\mathcal Z(a)\le Z\exp\Bigl((\sigma+\varepsilon)\sum_iA_i+C_\varepsilon\Bigl(\sum_id_i^{3/2}+\sum_{u\in S}(1+a_u)\Bigr)\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1. Fluctuations along the rings.} Let $\nu_a$ be the probability distribution on $\Z^S$ proportional to the summand in \eqref{eq:Zcal}. We apply \cref{lem:differences}. Let $u,u'$ be neighbours in the same ring, and let $\phi(j)$ be proportional to the total weight of $\{h_u-h_{u'}=j\}$, computed without the factor $e^{-\abs{h_u-h_{u'}}}$. By part (ii) of the lemma, $\phi(j)\le2\phi(j-k)$ for $j\ge k\ge0$. So
\[
\nu_a(h_u-h_{u'}\ge k)=\frac{\sum_{j\ge k}e^{-j}\phi(j)}{\sum_je^{-\abs j}\phi(j)}\le\frac{2e^{-k}\sum_{j\ge k}e^{-(j-k)}\phi(j-k)}{\sum_je^{-\abs j}\phi(j)}\le2e^{-k},
\]
and the same holds with $u$ and $u'$ exchanged. Hence $\Var_{\nu_a}(h_u-h_{u'})\le C$. In every ring $S_i$ choose $y_i$ such that $a_{y_i}=\min_{u\in S_i}a_u$. By part (i) of \cref{lem:differences} the variance of $h_u-h_{y_i}$ is at most $C$ times the length of a path along the ring, that is, at most $Cd_i$, and its mean is at most $\frac12$ in absolute value. So the quantity
\begin{equation}\label{eq:ringU}
\mathsf U(h)=\sum_i\sum_{u\in S_i}\abs{h_u-h_{y_i}}\quad\text{satisfies}\quad\EE_{\nu_a}\mathsf U\le C\sum_id_i^{3/2}.
\end{equation}

\emph{Step 2. Gluing flat slabs into the holes.} Let $H_\varepsilon$ be the number from \cref{prop:thickness}. Let $h$ be such that $Z_{\mathrm{ext}}(\alpha\sqcup\lambda^a(h))>0$. Since the window over $Q(y_i)$ is consistent with the caps, $\abs{h_{y_i}}\le N/W+1+a_{y_i}$. So there is an integer $z_i$ with $-N\le z_i\le N-H_\varepsilon$ and $\abs{z_i-Wh_{y_i}}\le W(a_{y_i}+C_\varepsilon)$. On the columns over $U_i\cup S_i$ consider the label $\chi_i$ that is $\Bt$ at heights $z\le z_i$ and $\Tp$ at heights $z\ge z_i+H_\varepsilon$; it contains the labels of the caps. By \eqref{eq:slab} it is compatible in the graph induced on these columns with probability at least $\exp(-(\sigma+\varepsilon)(A_i+\abs{S_i}))$.

We glue these graphs to $\Gamma_{\mathrm{ext}}$ by \cref{lem:gluing}. A path of diameter less than $R/2$ that meets a column over $U_i$ stays over $U_i\cup S_i$, because the squares $Q(u)$ have side length $R$. The overlaps are the columns over $S$. Let
\begin{equation}\label{eq:mu}
m_u=a_u+\abs{h_u-h_{y_i}}+a_{y_i}+C'_\varepsilon\qquad(u\in S_i).
\end{equation}
If $C'_\varepsilon$ is large enough, then on all blocks $j<h_u-m_u$ over $Q(u)$ both labels are $\Bt$, and on all blocks $j>h_u+m_u$ both are $\Tp$. So we may keep the label $\alpha\sqcup\lambda^m(h)$ on $Q_N\times\Z$, and the cells to be repaired are at most $\sum_{u\in S}(2m_u+1)$. We get
\[
Z\bigl(\alpha\sqcup\lambda^m(h)\bigr)\ge Z_{\mathrm{ext}}\bigl(\alpha\sqcup\lambda^a(h)\bigr)\exp\Bigl(-(\sigma+\varepsilon)\sum_i(A_i+\abs{S_i})-C\sum_{u\in S}(1+m_u)\Bigr).
\]
Here $\sum_{u\in S}m_u\le2\sum_{u\in S}a_u+\mathsf U(h)+C_\varepsilon\abs S$ by the choice of $y_i$.

\emph{Step 3. Summation.} We multiply the last inequality by $e^{-\mathsf U(h)-V(h)}$ and sum over $h$. On the left side we omit $e^{-V(h)}$, and we enumerate the numbers $k_u=\abs{h_u-h_{y_i}}$. For given $(k_u)$ the half-widths $m_u=a_u+k_u+a_{y_i}+C'_\varepsilon$ are fixed, and we may sum over \emph{all} $h\in\Z^S$, one coordinate after the other, by \cref{lem:windowsum}. The left side is therefore at most
\[
Z\prod_{u\in S}\sum_{k\ge0}e^{-k}\,C(1+a_u+k+a_{y_i}+C'_\varepsilon)\le Z\exp\Bigl(C_\varepsilon\sum_{u\in S}(1+a_u)\Bigr).
\]
Since $\sigma\le C$, the right side is at least
\[
\exp\Bigl(-(\sigma+\varepsilon)\sum_iA_i-C_\varepsilon\sum_{u\in S}(1+a_u)\Bigr)\,\mathcal Z(a)\,\EE_{\nu_a}e^{-C\mathsf U},
\]
and $\EE_{\nu_a}e^{-C\mathsf U}\ge\exp(-C\EE_{\nu_a}\mathsf U)\ge\exp(-C\sum_id_i^{3/2})$ by Jensen's inequality and \eqref{eq:ringU}. Comparing the two bounds we get \eqref{eq:holes}.
\end{proof}

\begin{lemma}[Sum over the labels of the walls]\label{lem:walldata}
Let $C_1\ge1$ and $\kappa_i\ge1$. Consider all pairs $(h^0,F)$, where $h^0\in\Z^m$ and $F=(F_u)_{u\in S}$ is a family of block labels $F_u$ on $Q(u)$ with the following properties for every $i$.
\begin{enumerate}[label=(\alph*)]
\item For $u\in S_i$, $F_u(j)=\Bt$ if $j<h_i^0-C_1d_i$ and $F_u(j)=\Tp$ if $j>h_i^0+C_1d_i$.
\item The number of symbols $\free$ in the $F_u$, $u\in S_i$, plus the number of pairs $(u,j)$, $u\in S_i$, with $F_u(j)\ne F_u(j+1)$, plus the number of triples $(u,u',j)$ such that $u,u'\in S_i$ are neighbours and $\{F_u(j),F_{u'}(j)\}=\{\Bt,\Tp\}$, is at most $\kappa_i$.
\end{enumerate}
Then for $\varepsilon>0$ and $N\ge C_\varepsilon R$, where $C_\varepsilon$ depends on $\varepsilon$ and $C_1$,
\begin{equation}\label{eq:walldata}
\sum_{(h^0,F)}Z_{\mathrm{ext}}(\alpha\sqcup F)\le Z\exp\Bigl((\sigma+\varepsilon)\sum_iA_i+C_\varepsilon\sum_i\bigl(d_i^{3/2}+(d_i+\kappa_i)\log(2+d_i)\bigr)\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
In this proof the constants $C$ may depend on $C_1$. Let $g_u=g(F_u)$ and $l_u=l(F_u)$ as in \eqref{eq:lg}. \Cref{lem:sorting} gives $Z_{\mathrm{ext}}(\alpha\sqcup F)\le Z_{\mathrm{ext}}(\alpha\sqcup F^\uparrow)$, and since $F_u^\uparrow$ contains the window with centre $l_u$ and half-width $g_u$, this is at most $Z_{\mathrm{ext}}(\alpha\sqcup\lambda^g(l))$. For neighbours $u,u'$ in $S_i$
\[
\abs{l_u-l_{u'}}\le\sum_j\bigl|\1\{F_u(j)=\Bt\}-\1\{F_{u'}(j)=\Bt\}\bigr|\le\#\bigl\{j:\{F_u(j),F_{u'}(j)\}=\{\Bt,\Tp\}\bigr\}+g_u+g_{u'} .
\]
So $V(l)\le3\sum_i\kappa_i$, and $Z_{\mathrm{ext}}(\alpha\sqcup F)\le e^{3\sum_i\kappa_i}\,e^{-V(l)}Z_{\mathrm{ext}}(\alpha\sqcup\lambda^g(l))$.

How many pairs $(h^0,F)$ lead to the same $(g,l)$? By (a), $\abs{l_u-h_i^0}\le C_1d_i+1$ for $u\in S_i$, so there are at most $Cd_i$ possible values of $h_i^0$. Given $h_i^0$, the labels $F_u$, $u\in S_i$, are determined by the at most $\kappa_i$ places where a symbol changes, among at most $Cd_i^2$ possible places, and by the symbols there. This gives at most $\exp(C(d_i+\kappa_i)\log(2+d_i))$ possibilities. The number of possible $(g_u)_{u\in S_i}$ is at most $2^{\abs{S_i}+\kappa_i}$. So the left side of \eqref{eq:walldata} is at most $\exp(C\sum_i(d_i+\kappa_i)\log(2+d_i))\max_g\mathcal Z(g)$, and \cref{lem:filling-holes} gives the claim, because $\sum_{u\in S_i}(1+g_u)\le Cd_i+\kappa_i$.
\end{proof}

\para{Exceptional blocks.} Good blocks have a well-defined colour, by \cref{lem:colouring}. But a fixed proportion of all blocks is bad, and for a box with side length $d$ this is too much: we need that all but about $d^2$ blocks have only one colour, with an exceptional probability that is exponentially small in $d^2$. The reason why this is true is that small islands of bad blocks do no harm.

\begin{lemma}[Islands of bad blocks]\label{lem:islands}
Let $f$ be a compatible label on $\Gamma$, and let $\Pi_1,\dots,\Pi_m\subset\Z^3$ be disjoint sets, each of them a product of three finite intervals of integers, such that for every $k\in\bigcup_i\Pi_i$ the box $B(Rk,20R)$, with all its edges, is contained in $\Gamma$ and contains no vertex with a label. Let $J_i\ge1$, and let $\mathcal K_i$ be the union of all $\star$-connected components of $\{k\in\Pi_i:\mathsf B_k\text{ is bad}\}$ with diameter at least $J_i$. There is a colouring of $\Gamma$ that is consistent with $f$ and has the following property for every $i$. Let
\[
\mathcal U_i=\{k\in\Pi_i\setminus\mathcal K_i:\dist(k,\Z^3\setminus\Pi_i)>J_i+1\}.
\]
Then every block $\mathsf B_k$ with $k\in\mathcal U_i$ has only one colour, and if $k,k'\in\mathcal U_i$ and $\abs{k-k'}\le1$, then $\mathsf B_k$ and $\mathsf B_{k'}$ have the same colour. Moreover, if $J_i\ge\log\max(1,\diam\Pi_i)$ for all $i$ and $\eta$ is smaller than an absolute constant, then for all integers $s_i\ge0$
\begin{equation}\label{eq:islands}
\PP\bigl(\abs{\mathcal K_i}\ge s_i\text{ for all }i\bigr)\le\exp\Bigl(-\sum_is_i\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The colouring.} We start with the colouring of \cref{lem:colouring}. Good blocks with index in $\Pi_i$ have only one colour, and the colours of two such blocks at distance one agree. Consider a component $K$ of bad blocks in $\Pi_i$ with diameter less than $J_i$, and let $\widehat K$ be the union of $K$ and the finite components of $\Z^3\setminus K$. Then $\diam\widehat K<J_i$. Suppose that $\widehat K$ contains a block of $\mathcal U_i$. Then $\widehat K$ and all $\star$-neighbours of $\widehat K$ belong to $\Pi_i$. Let $E$ be the set of all $k\notin\widehat K$ that have a $\star$-neighbour in $\widehat K$. Such a $k$ has a $\star$-neighbour in $K$; otherwise it could be joined inside a unit cube to a finite component of $\Z^3\setminus K$ without meeting $K$. Since $k\notin K$, the block $\mathsf B_k$ is good. Join all pairs of $\star$-neighbours in $\Z^3$ by edges. In this graph $\widehat K$ and its complement are connected, and every closed walk is a sum of triangles. So by \cref{lem:cuts} the set $E$ is $\star$-connected, and all blocks with index in $E$ have the same colour $s(K)$.

\emph{Sets without holes.} Let $K_1$ and $K_2$ be two different components of bad blocks in the same set $\Pi_i$. We claim that $\widehat K_1$ and $\widehat K_2$ are disjoint, or that one of them contains the other one. The distance of $K_1$ and $K_2$ is at least two. So if $k,k'\in K_2$ are $\star$-neighbours, a unit cube that contains both of them does not meet $K_1$, and $k$ and $k'$ can be joined inside this cube by steps to nearest neighbours. Hence $K_2$ is contained in a single component of $\Z^3\setminus K_1$. If this component is finite, then $K_2\subseteq\widehat K_1$, and the complement of $\widehat K_1$ is an infinite connected set that does not meet $K_2$. So it is contained in the infinite component of $\Z^3\setminus K_2$, that is, $\widehat K_2\subseteq\widehat K_1$. In the same way $\widehat K_1\subseteq\widehat K_2$ if $K_1$ lies in a finite component of $\Z^3\setminus K_2$. In the remaining case $K_2\cap\widehat K_1=\emptyset$ and $K_1\cap\widehat K_2=\emptyset$. Suppose that there is an element $k$ of $\widehat K_1\cap\widehat K_2$. It belongs to a finite component $A_1$ of $\Z^3\setminus K_1$ and to a finite component $A_2$ of $\Z^3\setminus K_2$. Since $A_1$ is connected and does not meet $K_2$, we have $A_1\subseteq A_2$, and by symmetry $A_1=A_2$. But then a neighbour of this set outside the set belongs to both $K_1$ and $K_2$, which is impossible. This proves the claim. If $K_1$ and $K_2$ belong to different sets $\Pi_i$, then $\widehat K_1$ and $\widehat K_2$ are disjoint as well, because $K\subseteq\Pi_i$ implies $\widehat K\subseteq\Pi_i$. Hence the maximal sets among any collection of sets $\widehat K$ are pairwise disjoint.

We give the colour $s(K)$ to all clusters that are contained in the union of the blocks in $\widehat K$, for every maximal set $\widehat K$ among those that contain a block of some $\mathcal U_i$ and belong to a component $K$ with diameter less than $J_i$. These clusters contain no labelled vertex. Any other cluster that meets a block in $\widehat K$ also meets a block in $E$ and has the colour $s(K)$ already. So now all blocks in $\widehat K$ have the single colour $s(K)$, and no other block has been changed.

Every $k\in\mathcal U_i$ belongs to one of the maximal sets $\widehat K$, or its block is good and its colour has not been changed. Two different maximal sets $\widehat K_1,\widehat K_2$ do not contain $\star$-neighbours. This is clear if they belong to different sets $\Pi_i$, because all $\star$-neighbours of $\widehat K_1$ belong to the same set $\Pi_i$ as $\widehat K_1$. If they belong to the same set $\Pi_i$, suppose that some element of $\widehat K_2$ belongs to the set $E$ of $K_1$. Then it has a $\star$-neighbour $k\in K_1$. Since $k\notin\widehat K_2$, the set $E$ of $K_2$ contains $k$, and $k$ has a $\star$-neighbour in $K_2$. This is impossible, because the distance of $K_1$ and $K_2$ is at least two. So if two elements of $\mathcal U_i$ at distance one do not belong to the same maximal set, either both belong to no such set, or one of them does and the other one lies in the corresponding set $E$. In all cases the two colours agree.

\emph{The probability.} The indices with $s_i=0$ impose no condition, and we omit them. So let $s_i\ge1$ for all $i$, and let $n_i=\diam\Pi_i$. If $n_i<J_i$, for instance if $\Pi_i$ has only one element, then $\mathcal K_i=\emptyset$, and the event does not occur. So let $n_i\ge J_i\ge1$. A possible value of $\mathcal K_i$ with $s$ elements consists of at most $s/J_i$ components. There are at most $s\,(n_i+1)^{3s/J_i}C^s\le C^s$ possibilities, because $J_i\ge\log n_i$. By \ref{B3} all blocks of given sets $K_i\subseteq\Pi_i$ are bad with probability at most $\eta^{\sum\abs{K_i}/C}$. Summing over all $K_i$ with $\abs{K_i}\ge s_i$ we get \eqref{eq:islands}, if $\eta$ is small.
\end{proof}

\para{The cost of the wrong order.} The next proposition is the reason why defects \ref{D1} are unlikely. Suppose that in a box of side length of order $d$ a region of colour $\Tp$ lies at a distance $d$ below a region of colour $\Bt$, and that both regions contain of order $d^3$ cells. Then a separating surface has to turn around, and its cost exceeds that of a flat surface by a multiple of $d^2$ (\cref{fig:wrongorder}).

\begin{figure}[t]
\centering
\includegraphics{figures/wrong-order.pdf}
\caption{Two regions in the wrong vertical order, seen from the side. The colour is $\Bt$ at the bottom and $\Tp$ at the top of the box, but there is a region with colour $\Tp$ near $x$ and a region with colour $\Bt$ near $y$, at height $d$ above $x$. Both regions have a volume of order $d^3$. So a separating surface contains, in addition to the area of the base, an area of order $d^2$. The grid of side length $l\ll d$ is used in the proof: in every small box the surface is at least as large as the flux through this box.}
\label{fig:wrongorder}
\end{figure}

\begin{proposition}[Wrong order]\label{prop:wrongorder}
Let $0<c_1\le C_1$, $C_2$ and $\varepsilon_1>0$ be fixed. There are $\gamma>0$ and $d_1$ such that the following holds for all integers $d\ge d_1$. Let $\Pi$ be a box that consists of cells, whose side lengths in cells lie between $c_1d$ and $C_1d$, and let $A$ be the number of cells in its base. Consider percolation on $\Pi$ with the label $\Bt$ on the lowest and $\Tp$ on the highest layer of cells. Let $\mathcal E$ be the event that there are a consistent colouring of $\Pi$ and a set $\mathsf E$ of \emph{exceptional} cells of $\Pi$, which contains the lowest and the highest layer, with the following properties.
\begin{enumerate}[label=(\alph*)]
\item Every cell outside $\mathsf E$ has only one colour, and two cells outside $\mathsf E$ at distance one have the same colour.
\item $\abs{\mathsf E}\le C_2d^2\log d$, and at most $C_2d\log d$ cells of $\mathsf E$ touch a vertical face of $\Pi$.
\item There are indices $x,y$ of cells of $\Pi$ with $y_3-x_3=d$ and $\abs{x_1-y_1}+\abs{x_2-y_2}\le d/3$ such that at least $\varepsilon_1d^3$ cells outside $\mathsf E$ at distance at most $d/16$ from $x$ have the colour $\Tp$, and at least $\varepsilon_1d^3$ cells outside $\mathsf E$ at distance at most $d/16$ from $y$ have the colour $\Bt$.
\end{enumerate}
Then $\PP(\mathcal E)\le\exp(-\sigma A-\gamma d^2)$.
\end{proposition}

\begin{proof}
Let $d$ be large and $l=\floor{d/\log^2d}$. On $\mathcal E$ choose a colouring and a set $\mathsf E$. For an index $z$ of a cell of $\Pi$ let $f(z)=1$ if the cell is not exceptional and has the colour $\Tp$, and $f(z)=0$ if it is not exceptional and has the colour $\Bt$. For exceptional cells $f(z)\in\{0,1\}$ is given in the same way by the colour of a fixed vertex of the cell. So $f=0$ on the lowest and $f=1$ on the highest layer. If $f(z)\ne f(z')$ for two neighbours, then one of them belongs to $\mathsf E$.

\emph{Step 1. Averages.} Let $g(z)=l^{-3}\sum_{u\in\{0,\dots,l-1\}^3}f(z+u)$, if all these cells belong to $\Pi$. For fixed $u$ we go from $z$ to $z+u$ along the three coordinate directions. Since $z$ is determined by the number of a step and the edge used in this step, $\sum_z\abs{f(z+u)-f(z)}$ is at most $3l$ times the number of pairs of neighbours with different $f$. Hence
\[
\sum_z\abs{g(z)-f(z)}\le Cl\,\abs{\mathsf E}\le C\,\frac{d^3}{\log d}.
\]
There are at most $Cld^2=o(d^3)$ cells at distance less than $4l$ from the complement of $\Pi$. So by (c), if $d$ is large, there are at least $\varepsilon_1d^3/2$ cells $z$ with $g(z)\ge\frac34$ and $\abs{z-x}\le d/16$, and at least $\varepsilon_1d^3/2$ cells $z'$ with $g(z')\le\frac14$ and $\abs{z'-y}\le d/16$, all of them at distance at least $4l$ from the complement of $\Pi$. There are at most $d^3$ possible differences $z'-z$. So there is a vector $v$ that occurs for at least $cd^3$ pairs $(z,z')$. It satisfies
\[
v_3\ge\tfrac78d,\qquad\abs{v_1}+\abs{v_2}\le\tfrac d3+\tfrac d4<v_3 .
\]
We fix a sequence of $v_3$ steps of the form $e_3+u$ with $u\in\{0,\pm e_1,\pm e_2\}$ whose sum is $v$ and in which every coordinate changes monotonically, and we use it for all these pairs.

\emph{Step 2. Flux of small cubes.} For a cube $P_a=a+\{0,\dots,l\}^3$ of cells and $i=1,2,3$ let $k_i(P_a)$ be the sum of $f$ over the face $\{z\in P_a:z_i=a_i+l\}$ minus the sum over the face $\{z\in P_a:z_i=a_i\}$. Put
\[
E(k)=\max_i\abs{k_i}-k_3\ge0 .
\]
Consider a step from $b$ to $b+e_3+u$, and let $a=b$ if $u\in\{0,e_1,e_2\}$ and $a=b+u$ if $u\in\{-e_1,-e_2\}$. Then
\begin{equation}\label{eq:onestep}
g(b+e_3+u)-g(b)=l^{-3}\bigl(u_1k_1+u_2k_2+k_3\bigr)(P_a)+O(l^{-2}).
\end{equation}
Indeed, $g(b+e_3)-g(b)$ is $l^{-3}$ times the difference of the sums of $f$ over two horizontal squares with $l\times l$ cells at the heights $b_3+l$ and $b_3$. Each of them differs from the corresponding face of $P_a$ by at most $Cl$ cells. The horizontal part of the step is treated in the same way. Since $-(u_1k_1+u_2k_2+k_3)\le E(k)$, summation along the sequence from $z$ to $z'$ gives
\[
\tfrac12\le g(z)-g(z')\le l^{-3}\sum E(k(P_a))+Cdl^{-2},
\]
and $d/l^2\to0$. So for every pair the sum of $E(k(P_a))$ along the sequence is at least $l^3/4$. For a given number of the step, different pairs have different $a$. There are at most $C_1d$ steps. Therefore
\begin{equation}\label{eq:energy}
(l+1)^{-3}\sum_aE(k(P_a))\ge c\,d^2 .
\end{equation}
Here the sum extends over all cubes $P_a$ whose distance from the complement of $\Pi$ is larger than $l+1$; only such cubes occur, because the sequences stay in the boxes spanned by $z$ and $z'$.

\emph{Step 3. A grid.} We divide $\Z^3$ into cubes of the form $P_a$, $a\in o+(l+1)\Z^3$, where the offset $o$ is uniformly distributed on $\{0,\dots,l\}^3$. This gives a partition of $\Pi$ into boxes; incomplete boxes at the faces of $\Pi$ are united with their neighbours. Let $G$ be the sum of $E(k(P))$ over all boxes $P$ of the partition whose distance from the complement of $\Pi$ is larger than $l+1$. These boxes are complete cubes. By \eqref{eq:energy} the mean of $G$ with respect to the offset is at least $cd^2$. Let $\kappa$ be the number of pairs $(P,v)$ such that $v\in\mathsf E$ is a cell of the box $P$ which touches a face of $P$ that is not contained in the bottom or the top of $\Pi$. A cell of $\mathsf E$ touches a new face with probability at most $C/l$. So by (b) the mean of $\kappa$ is at most $C\abs{\mathsf E}/l+Cd\log d\le Cd\log^3d$. Consequently, for every constant $A_*$ and $d\ge d(A_*)$ there is an offset with
\begin{equation}\label{eq:gain}
G-A_*\,\kappa\log d\ge c\,d^2 .
\end{equation}

\emph{Step 4. Cost of a record.} The \emph{record} consists of such an offset, the cells of $\mathsf E$ counted in $\kappa$ with their values of $f$, and the values of $f$ for the other cells that touch faces of the boxes. It determines all numbers $k_i(P)$. There are at most $C\log^6d$ boxes. If $k'$ exceptional cells are removed from a face, the remaining cells form at most $1+4k'$ connected components, and $f$ is constant on each of them. So the number of records with a given $\kappa$ is at most
\begin{equation}\label{eq:records}
\exp\bigl(C\log^7d+C\kappa\log d\bigr).
\end{equation}
Fix a record. For every box $P$ of the partition the labels given by the cells that are not exceptional, and by the lowest and the highest layer of $\Pi$, have to be compatible in $P$, and different boxes use different edges. We apply \cref{lem:flux} with $H=\infty$. Let $\kappa(P)$ be the number of pairs counted in $\kappa$ that belong to $P$.

Consider first a box $P$ that is counted in $G$. It does not touch the faces of $\Pi$. So every cell of $\mathsf E$ that touches one of the six faces of $P$ is counted in $\kappa(P)$. In every lateral row of $P$ whose end units have different values of $f$ there is a cell of $\mathsf E$. Hence $q_i+u_i\le C\kappa(P)$ for $i=1,2,3$, and we can use the direction $i$ for which $\abs{k_i}$ is maximal. Since $r_jr_k\tau\ge R^2\tau=\sigma$, the probability is at most $\exp(-\sigma(k_3+E(k))+C\kappa(P))$.

For all other boxes we use only the vertical direction. If such a box touches the bottom or the top of $\Pi$, the corresponding end face is prescribed, because the lowest and the highest layer of $\Pi$ carry labels. The lateral faces are not contained in the bottom or the top of $\Pi$, and so the cells of $\mathsf E$ that touch them are counted. Thus we have again $q_3+u_3\le C\kappa(P)$, and the probability is at most $\exp(-\sigma k_3+C\kappa(P))$.

Consider a vertical column of cells of $\Pi$. At the bottom $f=0$, at the top $f=1$, and where the column passes from one box to the next, $f$ can change only if one of the two cells is exceptional. So $\sum_Pk_3(P)\ge A-\kappa$. Altogether the probability that belongs to a record is at most $\exp(-\sigma(A+G)+C\kappa)$. Inserting \eqref{eq:gain} and summing over all records by \eqref{eq:records} we find
\[
\PP(\mathcal E)\le\sum_{\kappa\ge0}\exp\bigl(-\sigma A-c\sigma d^2-\sigma A_*\kappa\log d+C\kappa\log d+C\log^7d\bigr).
\]
By \cref{lem:taubounds}, $\sigma$ is bounded from below. So we can choose $A_*$ with $\sigma A_*\ge2C$, and the claim follows for large $d$.
\end{proof}

\subsection{Proof of the cone condition}\label{sec:geometryproof}

It remains to prove (c) and (d) of \cref{thm:geometry}. Let $(u_i,d_i)$, $1\le i\le m$, be as in (c). Each maximal witness has one of the four types \ref{D1}--\ref{D4}. We sum over the at most $4^m$ possible assignments of types and keep only the witnesses of the type for which $\sum d_i$ is largest. This costs a factor $4^m$ and a factor $\frac14$ in the exponent. So it is enough to prove the bound if all witnesses have the same type. By the definition of a maximal witness and by \eqref{eq:cone}, for all $y\in\mathcal Q$
\begin{equation}\label{eq:aroundwitness}
\ell_y\le d_i+\frac{\abs{y-u_i}}{100},\qquad\abs{E_y-h_i}\le4d_i+10\abs{y-u_i}\quad(E=B,T),
\end{equation}
where the \emph{reference height} $h_i$ is $T_{u_i}$ for \ref{D1}, $B_{u_i}$ for \ref{D2}, and for \ref{D3}, \ref{D4} it is the number $B_{u_i}$ or $T_{u_i}$ that occurs in the condition.

\para{Windows.} Let $x_i=R(u_i+2d_ie_1)$ and let $\omega_i(h)$ be the window on $\{x_i\}$ with the label $\Bt$ on the intervals $I_j$ with $j\le h-100d_i$ and $\Tp$ on those with $j\ge h+100d_i$. We claim: if all $(u_i,d_i)$ are maximal witnesses with reference heights $h_i$, then the label
\[
f_h=\alpha\sqcup\omega_1(h_1)\sqcup\dots\sqcup\omega_m(h_m)
\]
is compatible. Let $\bar u_i=u_i+2d_ie_1$, so $x_i=R\bar u_i$. By definition $B_{\bar u_i}$ is a maximum and $T_{\bar u_i}$ a minimum over the square $Q(\bar u_i)$, which contains $x_i$. So \eqref{eq:aroundwitness} gives
\[
\varpi(b(x_i))\le B_{\bar u_i}\le h_i+24d_i,\qquad\varpi(t(x_i))\ge T_{\bar u_i}\ge h_i-24d_i .
\]
There are no estimates in the opposite directions for the single column over $x_i$, but these two are sufficient: no new label $\Tp$ is put at a vertex of $X$, and no new label $\Bt$ at a vertex of $Y$. If $f_h$ were not compatible, a cluster $\mathcal C$ would contain a new label $\Bt$ over some $x_i$ and a new label $\Tp$ over some $x_k$; by what we have just said, $\mathcal C$ is neutral for $\alpha$. Let $D'$ be its cell diameter and let $I_j$ be the interval that contains the label $\Bt$. If $k=i$, then $D'\ge200d_i$ and $h_i+100d_i-D'\le j\le h_i-100d_i$. If $k\ne i$, then $D'\ge900(d_i+d_k)$, and \eqref{eq:aroundwitness} gives $\abs{h_i-h_k}\le11D'$; so $j\ge h_k-D'\ge h_i-12D'$. In both cases $\abs{j-B_{\bar u_i}}\le13D'\le A_0D'$, because $\abs{B_{\bar u_i}-h_i}\le24d_i$ by \eqref{eq:aroundwitness}. So by \ref{D3} there is a defect of size $B_0D'>2d_i$ at $\bar u_i$. This contradicts \eqref{eq:aroundwitness}.

By \cref{lem:windowsum}, applied to one window after the other,
\begin{equation}\label{eq:sumh}
\sum_{h\in\Z^m}\PP_\alpha(f_h\text{ is compatible})\le\prod_iCd_i .
\end{equation}
So it is enough to estimate, for fixed $h$, the conditional probability under $\PP_{f_h}$ of a necessary condition for the witnesses.

\para{The types \ref{D2}--\ref{D4}.} For \ref{D2} all vertices over $Ru_i$ in the intervals $I_j$ with $h_i<j<h_i+d_i$ are neutral for $\alpha$. By \ref{D3} the cell diameter of their clusters is less than $d_i/A_0$, since otherwise there would be a defect of size at least $B_0d_i/A_0>d_i$ at $u_i$. So these clusters do not meet the windows; they are neutral for $f_h$ and lie in $\mathcal C_{2d_i}(u_i,h_i)$. \Cref{lem:neutralsegments} bounds the conditional probability by $\prod_iCe^{-cd_i}$.

For \ref{D3} let $D'_i=d_i/B_0$. There is a neutral cluster of cell diameter $D_i'$ that contains a vertex of a cell $\mathsf C(u_i,j)$ with $\abs{j-h_i}\le A_0D_i'=d_i/100$. It does not meet the windows, so it is neutral for $f_h$. There are at most $d_i$ possibilities for $j$, and the cluster meets a cell at distance at least $D'_i/2$ from $\mathsf C(u_i,j)$. \Cref{lem:neutralclusters} gives the bound $\prod_iCd_ie^{-cd_i}$.

For \ref{D4} let $a_i=d_i/B_0$. There are no windows in $\mathcal C_{a_i}(u_i,h_i)$. \Cref{lem:thin}, applied to the cells $\mathsf C(u_i,h_i)$, gives the bound $\prod_iCe^{-cd_i}$.

Together with \eqref{eq:sumh} we obtain in all three cases the bound $\prod_iCd_i^2e^{-cd_i}$, and the factors $Cd_i^2$ are absorbed if $d_0$ is large.

\para{The type \ref{D1}: colours.} Now let $h_i=T_{u_i}$ and $h_i+d_i=B_{v_i}$ with $\abs{v_i-u_i}\le d_i/8$. Put $a_i=\floor{d_i/8}$, and let $P_i$ be the box of all cells $\mathsf C(u,j)$ with $\abs{u-u_i}\le3a_i$ and $\abs{j-h_i}\le16d_i$. We add to $\alpha$ the label $\Bt$ on all cells $\mathsf C(u,j)$ with $\abs{u-u_i}\le3a_i$ and $j\le h_i-16d_i$, and $\Tp$ if $j\ge h_i+16d_i$, for all $i$. Let $f^+$ be the resulting label. By \eqref{eq:aroundwitness} the extreme heights over the base of $P_i$ differ from $h_i$ by less than $8d_i$. So we can repeat the argument for the windows, with $32d_i$ in place of $200d_i$, and find that $f^+$ is compatible.

Let $\Pi_i$ be the set of all $k$ such that the distance of $\mathsf B_k$ from the complement of $P_i$, from the lowest and the highest layer of $P_i$ and from the two caps is at least $25R$. This is a product of three intervals. We use the colouring of \cref{lem:islands} for the label $f^+$ and with $J_i=\ceil{C\log d_i}$. Let $\mathsf E_i$ be the set of all cells of $P_i$ that are neither contained in a cap nor composed of blocks in $\mathcal U_i$, together with the lowest and the highest layer of $P_i$. Then
\begin{equation}\label{eq:sizeE}
\abs{\mathsf E_i}\le\abs{\mathcal K_i}+Cd_i^2\log d_i ,
\end{equation}
and for the cells outside $\mathsf E_i$ property (a) of \cref{prop:wrongorder} holds.

Next we verify property (c), with $x=(u_i,h_i)$ and $y=(v_i,h_i+d_i)$. Let $s_i=\floor{d_i/1000}$. The cell $\mathsf C(u_i,h_i)$ contains a vertex of $Y$. Follow an open path from it to a vertex with $\alpha=\Tp$. The lateral columns are far away, and the upper cap does not meet $\mathcal C_{s_i}(u_i,h_i)$, because $X$ has a vertex in $I_{h_i+d_i}$. So the path leaves $\mathcal C_{s_i}(u_i,h_i)$. The cluster of its first vertex in $\mathcal C_{s_i}(u_i,h_i)$ contains no labelled vertex, and it meets a cell at distance $s_i$. If it met fewer than $\varepsilon_0s_i^3$ cells, there would be a defect \ref{D4} of size $B_0s_i>2d_i$ at $u_i$, contrary to \eqref{eq:aroundwitness}. So at least $\varepsilon_0s_i^3$ cells at distance at most $s_i$ from $x$ contain a vertex of $Y$, and this vertex has the colour $\Tp$. In the same way, at least $\varepsilon_0s_i^3$ cells at distance at most $s_i$ from $y$ contain a vertex with colour $\Bt$; here the lower cap is far away because $Y$ has a vertex in $I_{h_i}$.

We call $P_i$ \emph{bad} if $\abs{\mathcal K_i}\ge C_5d_i^2$, where the constant $C_5$ will be chosen in the next paragraph. We sum over the $2^m$ possible sets of indices of bad boxes, and we keep either the bad or the other boxes, whichever have the larger sum $\sum d_i^2$. Let $I$ be the set of the indices that are kept. The conditions for the indices $i\notin I$ are omitted, and we also forget the reference heights $h_i$ with $i\notin I$. So below we sum only over the heights $h_i$ with $i\in I$.

\para{The type \ref{D1}: bad boxes.} Suppose that the boxes $P_i$, $i\in I$, are bad, and let $f_I=\alpha\sqcup\bigsqcup_{i\in I}\omega_i(h_i)$. The windows do not meet the boxes $P_i$. Let $P_i^-$ be the set of all vertices of $P_i$ whose distance from the complement of $P_i$ is larger than $2R$, and let $Z_I^-$ be the compatibility probability of $f_I$ in the graph from which all $P_i^-$, $i\in I$, have been removed. The event $\{\abs{\mathcal K_i}\ge C_5d_i^2\}$ depends only on edges inside $P_i^-$. Thus by \eqref{eq:islands}
\[
\PP\bigl(f_I\text{ is compatible and }\abs{\mathcal K_i}\ge C_5d_i^2\text{ for all }i\in I\bigr)\le Z_I^-\exp\Bigl(-C_5\sum_{i\in I}d_i^2\Bigr).
\]
On the other hand, we can glue the graph without the sets $P_i^-$ to the boxes $P_i$ by \cref{lem:gluing}. The overlap $P_i\setminus P_i^-$ is covered by at most $Cd_i^2$ blocks. On $P_i$ we use the restriction of $\alpha$. It is compatible in $P_i$ with probability at least $e^{-Cd_i^2}$: if $P_i$ meets both caps, these are separated by at least $d_i-1$ layers of cells, and by \cref{lem:noarms} it has probability at least $e^{-Cd_i^2}$ that no open path leads from the layer in the middle to distance $R$. Hence
\[
\PP(f_I\text{ is compatible})\ge Z_I^-\exp\Bigl(-C_6\sum_{i\in I}d_i^2\Bigr),
\]
where $C_6$ does not depend on $C_5$. We choose $C_5=C_6+1$. Then under $\PP_{f_I}$ all boxes $P_i$, $i\in I$, are bad with probability at most $\exp(-\sum_{i\in I}d_i^2)$, and the sum over the heights $h_i$, $i\in I$, costs only the factor $\prod_{i\in I}Cd_i$ as in \eqref{eq:sumh}.

\para{The type \ref{D1}: good boxes.} Now let $\abs{\mathcal K_i}<C_5d_i^2$ for $i\in I$. By \eqref{eq:sizeE} there is $b_i$ with $2a_i\le b_i\le\frac52a_i$ such that at most $Cd_i\log d_i$ cells of $\mathsf E_i$ lie over the two rings $\{u:\abs{u-u_i}=b_i\}$ and $S_i=\{u:\abs{u-u_i}=b_i+1\}$. Let $U_i=\{u:\abs{u-u_i}\le b_i\}$, $A_i=\abs{U_i}\le Cd_i^2$, and let $\Pi'_i$ be the part of $P_i$ over $U_i$. All cells at distance at most $d_i/16$ from $x$ and $y$ are over $U_i$. So in $\Pi_i'$ the event $\mathcal E$ of \cref{prop:wrongorder} occurs for $d=d_i$, with constants $c_1,C_1,C_2$ and $\varepsilon_1=10^{-10}\varepsilon_0$, if $d_0$ is large. This event depends on edges over $U_i$ only, and its probability is at most $\exp(-\sigma A_i-\gamma d_i^2)$.

Outside $\bigcup_{i\in I}U_i$ we keep the label $\alpha$ and the following labels on the rings. For $u\in S_i$ let $F_u(j)$ be the colour of the cell $\mathsf C(u,j)$ if $\abs{j-h_i}<16d_i$ and this cell does not belong to $\mathsf E_i$; let $F_u(j)=\free$ if $\abs{j-h_i}<16d_i$ and the cell belongs to $\mathsf E_i$; let $F_u(j)=\Bt$ for $j\le h_i-16d_i$ and $F_u(j)=\Tp$ for $j\ge h_i+16d_i$. Since the colouring is consistent with $f^+$, the label $\alpha\sqcup F$ is compatible in the graph $\Gamma_{\mathrm{ext}}$ of \cref{sec:walls}. Two cells outside $\mathsf E_i$ at distance one have the same colour. So the assumptions of \cref{lem:walldata} hold with $h^0_i=h_i$, $C_1=17$ and $\kappa_i\le Cd_i\log d_i$. The events inside and outside use different edges. We sum over $(h_i)_{i\in I}$ and $F$ with \cref{lem:walldata}, and over the at most $Cd_i^3$ possible values of $b_i$ and $v_i$. Dividing by $Z=\PP(\Disc)$ we find that the probability under $\mu$ is at most
\[
\prod_{i\in I}Cd_i^3\exp\Bigl(-\gamma d_i^2+\varepsilon A_i+C_\varepsilon\bigl(d_i^{3/2}+d_i\log^2d_i\bigr)\Bigr)\qquad(N\ge C_\varepsilon R).
\]
We choose $\varepsilon$ such that $\varepsilon A_i\le\gamma d_i^2/4$, and then $d_0$ large. The bound is at most $\exp(-\frac\gamma2\sum_{i\in I}d_i^2)$. This completes the proof of (c).

\para{Proof of (d).} Since $B_u$ and $T_u$ are indices of intervals that meet $[-N,N]$, the size of a defect \ref{D1} or \ref{D2} is at most $2N/W+1$. This is smaller than $N/(1000R)$ if $N\ge C_0R$. So let $s\ge N/(1000R)$, and consider defects \ref{D3} and \ref{D4} of size at least $s$. In both cases we can name a cell at a height between the two caps, hence one of at most $C(N/R)^3$ cells, such that the event of \cref{lem:neutralclusters} or of \cref{lem:thin} occurs for this cell with $a\ge s/(2B_0)$; in the case of \ref{D3} it is a cell that meets the cluster. Using these lemmas with $m=1$ and $f=\alpha$, and summing over the cells and over $a$, we see that the probability is at most $C(N/R)^3e^{-cs}\le Ce^{-cs/2}$. With $s=N/(1000R)$ this is the first statement.

Let $\abs u\le N/(2R)$ and $\ell_u\ge d>1$. For $d\ge N/(1000R)$ the bound \eqref{eq:envelopetail} follows from what has just been shown. So let $d<N/(1000R)$; we may assume that there is no defect of size at least $N/(1000R)$. By (b) there is a maximal witness $(v,d')$ with $d\le d'<N/(1000R)$ and $\abs{u-v}\le100d'$. Then $\dist(v,\partial\mathcal Q)>30d'$, and by (c) with $m=1$ the probability is at most $\sum_{d'\ge d}C(d')^2e^{-cd'}\le Ce^{-cd}$, if $d\ge d_0$. For $d<d_0$ we choose $C$ large. This completes the proof of \cref{thm:geometry}.\qed

\para{Heights near the caps.} In the later sections we move parts of the interface up and down, and this is possible only if the interface is not close to the caps. Let
\[
B^+=\max_{x\in Q(0)}b(x),\qquad T^-=\min_{x\in Q(0)}t(x).
\]

\begin{proposition}[Distance from the caps]\label{prop:caps}
There are $C,c,C_0$ such that for $N\ge C_0R$, $l\ge0$, $n\ge0$ and $a\ge1$
\begin{gather}
\mu(B^+\ge N-l)+\mu(T^-\le-N+l)\le C\,\frac{l+1}N,\label{eq:caps}\\
\mu\Bigl(\max_{u\in\mathcal Q,\,\abs u\le n}\max\bigl(\abs{WB_u},\abs{WT_u}\bigr)\ge N-l\Bigr)\le C\,\frac{l+1+R(n+a)}N+Ce^{-ca}.\label{eq:capsmany}
\end{gather}
\end{proposition}

\begin{proof}
For $j\in\Z$ let $\theta_j$ be the label $\Tp$ on $Q(0)\times\{z:z>j\}$ and $\free$ elsewhere. It is nondecreasing in $j$. We have $B^+\le j$ if and only if $\alpha\sqcup\theta_j$ is compatible, so
\[
F(j):=\mu(B^+\le j)=\frac{Z(\alpha\sqcup\theta_j)}{Z(\alpha)}.
\]
Let $\alpha^{(1)}$ be the label $\alpha$ shifted upwards by one. Since $\alpha\le\alpha^{(1)}$, \eqref{eq:overlay} applied to $(\alpha,\theta_{j+1})$ and $(\alpha^{(1)},\theta_j)$ gives
\[
Z(\alpha\sqcup\theta_{j+1})\,Z(\alpha^{(1)}\sqcup\theta_j)\le Z(\alpha\sqcup\theta_j)\,Z(\alpha^{(1)}\sqcup\theta_{j+1}),
\]
that is, $F(j+1)F(j-1)\le F(j)^2$, because of the invariance under shifts. So $F$ is log-concave.

Let $\alpha'$ be as in Step~4 of the proof of \cref{lem:differences}, so $\alpha\le\alpha'\le\alpha^{(1)}$. The reflection $z\mapsto1-z$ with an exchange of $\Bt$ and $\Tp$ shows that $\mu(1-T^-\le j)=Z(\alpha'\sqcup\theta_j)/Z(\alpha')$. For labels $g\le g'$ we have $Z(g\sqcup\theta_j)/Z(g)\ge Z(g'\sqcup\theta_j)/Z(g')$, by \eqref{eq:overlay} applied to $(g,\theta_\infty)$ and $(g',\theta_j)$, where $\theta_\infty\equiv\free$. Hence
\begin{equation}\label{eq:BTorder}
\mu(B^+\le j)\ge\mu(1-T^-\le j)\ge\mu(B^++1\le j)\qquad(j\in\Z).
\end{equation}

By \ref{D1} with $v=u$ we have $B_u-T_u\le\ell_u$ for all $u\in\mathcal Q$. For $u=0$ this gives $B^+-T^-\le W(\ell_0+1)$. So by \eqref{eq:envelopetail} there is $h=\ceil{CR}$ with $\mu(B^+-T^->2h-1)\le\frac12$. By \eqref{eq:BTorder}
\[
2\mu(B^+>h)\le\mu(B^+>h)+\mu(T^-<1-h)\le1+\mu(B^+-T^->2h-1)\le\tfrac32 ,
\]
so $F(h)\ge\frac14$. Moreover $F(N-1)=1$. We may assume $h<N/2$. Since $\log F$ is concave, $\log F(j)\ge-\log4\,\frac{N-1-j}{N-1-h}$ for $h\le j\le N-1$, and $1-F(j)\le C(N-1-j)/N$. With $j=N-\floor l-1$ this is the bound for $B^+$ in \eqref{eq:caps}, if $l<N/3$; for other $l$ it is trivial. The second inequality in \eqref{eq:BTorder} gives $\mu(-T^-\ge N-l)\le\mu(B^+\ge N-l)$, which is the bound for $T^-$.

If $\ell_0\le a$, then \eqref{eq:cone} shows that $WB_u$ and $WT_u$ lie between $T^--CR(n+a)$ and $B^++CR(n+a)$ for all $u\in\mathcal Q$ with $\abs u\le n$. So \eqref{eq:capsmany} follows from \eqref{eq:caps}, with $l+CR(n+a)$ in place of $l$, and from \eqref{eq:envelopetail}.
\end{proof}

\section{The shell and the gates}\label{sec:gates}

From now on $p$ is fixed and $R=R(p)$. We want to show that, given suitable partial information, large parts of the interface can still be moved up and down. In \cref{sec:shell} we define the part of the configuration that has to be looked at in order to see the interface. It is called the \emph{shell}. We divide the base into large squares that are separated by narrow corridors. The configuration over the corridors will not be revealed. In \cref{sec:candidates} we cut every corridor by a \emph{gate}, that is, a short piece of the corridor that is not crossed by long open paths. After the gates have been removed, the corridors fall into small zones, and different zones influence each other only through the squares between them. The main result of the section, \cref{prop:sparse}, says that it is very unlikely that a corridor contains no usable gate, and that the probability that this happens at several places is bounded by a product of small numbers.

\subsection{The explored shell}\label{sec:shell}

We use three integers:
\[
J=100,\qquad H\ \text{(large)},\qquad K\ \text{(odd and large, depending on $H$)},\qquad\text{and}\quad L=HR .
\]
The side length of a cell will be $L$. Recall that $R$, and hence $L$, is even. The order of the choices is important; it is summarised in \cref{sec:choices}.

\para{Columns.} For $a\in\Z^2$ let
\[
q(a)=\{x\in\Z^2:La_i-L/2<x_i\le La_i+L/2,\ i=1,2\}
\]
be the \emph{small column} with index $a$; the set $\{La\}\times\Z$ is its \emph{axis}. For $u\in\Z^2$ the \emph{large column} with index $u$ is
\[
\mathsf U(u)=\bigcup\bigl\{q(a):\abs{a-Ku}\le(K-1)/2\bigr\},
\]
a square with side length $KL$. The axis of $q(0)$ contains the origin, and $q(0)$ is the small column in the centre of $\mathsf U(0)$. The \emph{inner zone} $\mathsf Z(u)$ consists of all points of $\mathsf U(u)$ whose distance from the complement of $\mathsf U(u)$ is larger than $R$. The inner zones of two neighbouring large columns are separated by a \emph{corridor} of width $2R$; the corridors meet in \emph{crossings}, which are squares of side length $2R$ (\cref{fig:corridors}).

The boundary lines of $\mathsf Z(u)$ divide a small column $q(a)\subseteq\mathsf U(u)$ into at most four rectangles, which we call its \emph{pieces}. Each piece is contained in $\mathsf Z(u)$ or in its complement.

\begin{figure}[t]
\centering
\includegraphics{figures/corridors.pdf}
\caption{(a) The inner zones (blue) of the large columns are separated by corridors of width $2R$. The short segments across the corridors are candidate gates; the accepted gate of every corridor is drawn as a thick orange line. After the accepted gates have been removed, the corridors fall into zones, one around every crossing; one of them is green. (b) A cell $v$ over a small column with two pieces $c$ and $c'$. The upper and the lower section of every piece have independent offsets.}
\label{fig:corridors}
\end{figure}

\para{Random heights.} Let $\phi_u$, $u\in\Z^2$, be uniformly distributed on $\{0,\dots,L-1\}$, and let $\xi_{c,j}$, where $c$ is a piece and $j\in\Z$, be uniformly distributed on $\{0,\dots,\floor{L/8}\}$. All these variables and the edges are independent. We call $\phi_u$ the \emph{phase} of $\mathsf U(u)$ and $\xi_{c,j}$ the \emph{offsets}. The joint law of edges, phases and offsets is denoted by $\PP$ again, and $\mu=\PP(\cdot\mid\Disc)$; under $\mu$ the phases and offsets are still independent of the edges. For a piece $c\subseteq\mathsf U(u)$ define the \emph{sections}
\[
s_{c,j}=\phi_u+jL+\xi_{c,j},\qquad\text{so that}\qquad\tfrac78L-1\le s_{c,j+1}-s_{c,j}\le\tfrac98L+1 .
\]
For a small column $q(a)$ that meets $Q_N$ and $j\in\Z$ the \emph{cell} $v=(a,j)$ is the set of all $(x,z)\in Q_N\times\Z$ such that $x$ belongs to a piece $c$ of $q(a)$ with $s_{c,j}\le z<s_{c,j+1}$. From now on the word cell is always used in this sense. The number $z_v=\phi_u+jL$ is the \emph{base height} of $v$. Every vertex $(x,z)$ of $v$ satisfies $z_v\le z\le z_v+\frac98L$, and $v$ contains all vertices over $q(a)\cap Q_N$ with $z_v+\frac18L\le z<z_v+L$. In particular, $v$ is connected. The cells form a partition of $Q_N\times\Z$.

The reason for the phases is that the height of the interface in $\mathsf U(u)$ will be measured relative to $\phi_u$; this leaves the absolute height undetermined by the relative information. The offsets are needed only in \cref{sec:periods}.

\para{The graph of cells.} Let $\mathsf G$ be the graph whose vertices are the cells; two cells are neighbours if there is an edge of $\Z^3$ between them. We write $d_{\mathsf G}$ for the distance in this graph and $B_{\mathsf G}(v,m)$ for the closed ball. For neighbours $v=(a,j)$ and $w=(a',j')$ we have $\abs{a-a'}_1\le1$, where $\abs\cdot_1$ is the $\ell^1$-norm, and $\abs{z_v-z_w}\le\frac98L$. Conversely, let $(x,z)\in v=(a,j)$ and $(x',z')\in w=(a',j')$. Then
\begin{equation}\label{eq:celldistance}
d_{\mathsf G}(v,w)\le2\abs{a-a'}_1+\frac{2\abs{z-z'}}L+4 .
\end{equation}
To see this, go first from $x$ to $x'$ at the constant height $z$, along at most $\abs{a-a'}_1+1$ small columns. The vertices over one small column with a fixed height belong to at most two cells, which are neighbours. Then change the height.

\para{Good cells and the shell.} We assume that $N$ is large, depending on $H,K$ and $R$. Let $\mathcal A_N$ be the set of all $a$ for which $q(a)$ meets $Q_N$, and let the \emph{ring} be the set of all $a\in\mathcal A_N$ whose distance from $\Z^2\setminus\mathcal A_N$ is at most $200J$. We distinguish three kinds of cells $v=(a,j)$.
\begin{itemize}
\item If $a$ belongs to the ring and $\abs{z_v}\le2N$, then $v$ is called a \emph{seed}.
\item If $\abs{z_v}>2N$, then $v$ is called \emph{capped}. All vertices of a capped cell belong to the same cap.
\item All other cells are called \emph{ordinary}.
\end{itemize}
For an ordinary cell $v=(a,j)$ put
\[
U_v=B_{\mathsf G}(v,100J),\qquad D_v=B_{\mathsf G}(v,2),\qquad\Sigma_v=\{w:d_{\mathsf G}(v,w)=J\}.
\]
Sets of cells are identified with the sets of vertices they contain. The set $U_v$ contains no vertex of a lateral column.

\begin{definition}[Good cells]\label{def:goodcell}
An ordinary cell $v=(a,j)$ is \emph{good} if the open graph induced on $U_v$ has exactly one cluster $\mathsf K_v$ that meets both $D_v$ and $\Sigma_v$, and if $\mathsf K_v$ contains a vertex of the axis of $q(a)$ in each of the three cells $(a,j)$, $(a,j+4J)$ and $(a,j-4J)$. The cluster $\mathsf K_v$ is called the \emph{core} of $v$. Otherwise $v$ is \emph{bad}.
\end{definition}

\begin{definition}[Shell]\label{def:shell}
Let $S$ be the smallest set of cells that contains all seeds and every bad cell that has a neighbour in $S$. Put
\[
E_S=\{v\notin S:v\text{ has a neighbour in }S\},\qquad P=B_{\mathsf G}(S,100J+1).
\]
The set $S$ is called the \emph{shell} and $P$ the \emph{explored set}.
\end{definition}

The seeds form a connected set, and bad cells are ordinary; so $S$ is finite and connected. Every cell in $E_S$ is good or capped. For every ordinary cell $v\in S\cup E_S$ we have $U_v\subseteq P$. So the set $S$ can be found by an exploration which looks only at edges inside $P$.

It is convenient to add two auxiliary vertices $\mathsf b$ and $\mathsf t$ to the open graph: $\mathsf b$ is joined by open edges to all vertices with $\alpha=\Bt$, and $\mathsf t$ to all vertices with $\alpha=\Tp$. Then $\Disc$ is the event that $\mathsf b$ and $\mathsf t$ are not connected, and $X$, $Y$ are the clusters of $\mathsf b$, $\mathsf t$. Let $P^+$ be the open graph induced on $P\cup\{\mathsf b,\mathsf t\}$. If $v\in E_S$ is capped, we call $\mathsf b$ or $\mathsf t$ the core of $v$, according to the label of its vertices.

\begin{lemma}[Collars]\label{lem:collar}
Let $C$ be a connected component of the graph $\mathsf G\setminus S$. The cores of all cells in $C\cap E_S$ are connected with each other in $P^+$. If $C$ contains a vertex with label $\Bt$, they are connected with $\mathsf b$ in $P^+$; if $C$ contains a vertex with label $\Tp$, they are connected with $\mathsf t$ in $P^+$.
\end{lemma}

\begin{proof}
\emph{Step 1. Neighbouring cores.} Let $v,w\in E_S$ and $d_{\mathsf G}(v,w)\le2$. We claim that the cores of $v$ and $w$ are connected in $P^+$. Let first both cells be good, $w=(a',j')$. In $\mathsf K_w$ there is an open path from $w$ to one of the cells $(a',j'\pm4J)$, whichever is farther away in height from $v$. Since base heights change by at most $\frac98L$ in one step, this cell has a distance of at least $4J/\frac98>J$ from $v$. So the path, which starts in $w\subseteq D_v$, meets $\Sigma_v$. Its initial segment up to the first visit of $\Sigma_v$ stays in $U_v$. So it belongs to $\mathsf K_v$, and $\mathsf K_v$ meets $\mathsf K_w$. If $v$ is good and $w$ is capped, then all vertices of $v$ belong to the same cap as those of $w$, and $\mathsf K_v$ meets $v$; so the claim is true. If both are capped, they belong to the same cap.

\emph{Step 2. Collars are connected.} Every closed walk in $\mathsf G$ comes from a closed walk in $Q_N\times\Z$, because cells are connected. The latter is a sum of unit squares. So every closed walk in $\mathsf G$ is a sum of the closed walks of length at most four that arise from unit squares. The set $C$ is connected, and its complement is connected as well, because $S$ is connected and every other component of $\mathsf G\setminus S$ has a neighbour in $S$. By \cref{lem:cuts} the edges of $\mathsf G$ between $C$ and its complement are connected with respect to common walks of this kind. Two vertices of such a walk have distance at most two in $\mathsf G$. So any two cells of $C\cap E_S$ are joined by a sequence of cells of $C\cap E_S$ with successive distances at most two. Together with Step~1 this proves the first statement.

\emph{Step 3. Labels.} Let $C$ contain a vertex with label $\Bt$. The set $\{\alpha=\Bt\}$ is connected and contains a vertex of a seed. Consider a path in this set from $C$ to a seed, and let $v$ be the cell of the last vertex before the path leaves $C$ for the first time. Then $v\in C\cap E_S$, and $v$ contains a vertex with label $\Bt$. If $v$ is capped, its core is $\mathsf b$. Otherwise $v=(a,j)$ is good, and since it contains no vertex of a lateral column, it meets the lower cap. Then the cell $(a,j-4J)$ is contained in the lower cap, and the core of $v$ meets it. The proof for the label $\Tp$ is the same.
\end{proof}

\begin{lemma}[Reading the interface in the shell]\label{lem:reading}
The shell and the explored set have the following properties.
\begin{enumerate}[label=(\roman*)]
\item The event $\Disc$ occurs if and only if $\mathsf b$ and $\mathsf t$ are not connected in $P^+$.
\item On $\Disc$ every small column $q(a)$, $a\in\mathcal A_N$, contains a cell of $S$.
\item Let $\Disc$ occur and let $a\in\mathcal A_N$ not belong to the ring. Then $b(La)$ is the largest $z$ such that $(La,z)\in P$ is connected with $\mathsf b$ in $P^+$, and $t(La)$ is the smallest $z$ such that $(La,z)\in P$ is connected with $\mathsf t$ in $P^+$.
\item Let $\Disc$ occur and let $a$ be as in (iii). Then for all $x\in q(a)$
\[
b(x)\le\max\{z_w:w=(a',j')\in S,\abs{a'-a}\le J\}+2JL,
\]
and $t(x)\ge\min\{z_w:w=(a',j')\in S,\abs{a'-a}\le J\}-2JL$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first note the following. Let $\gamma$ be an open path in a component $C$ of $\mathsf G\setminus S$ that starts in a cell $v\in E_S$ and visits a cell at distance $J$ from $v$ in $\mathsf G$. Then
\begin{equation}\label{eq:capture}
\text{the first vertex of }\gamma\text{ is connected with the core of }v\text{ in }P^+ .
\end{equation}
This is clear if $v$ is capped. If $v$ is good, the initial segment of $\gamma$ up to the first visit of $\Sigma_v$ stays in $U_v$ and joins $D_v$ to $\Sigma_v$, so it is contained in $\mathsf K_v$.

(i) Suppose that $\Disc$ does not occur, and let $\gamma$ be an open path from a vertex with label $\Bt$ to a vertex with label $\Tp$. Divide it into maximal segments each of which is contained in $S$ or in one component of $\mathsf G\setminus S$. Two successive segments are joined by an edge both of whose endpoints belong to $S\cup E_S\subseteq P$. Consider a segment that is not contained in $P$. It lies in some component $C$. If it is not the first segment, its first vertex lies in a cell $v$ of $E_S$. Since the segment leaves $P$, it visits a cell at distance $J$ from $v$. So its first vertex is connected with the cores of $C\cap E_S$ in $P^+$ by \eqref{eq:capture} and \cref{lem:collar}. If it is the first segment, then $C$ contains a vertex with label $\Bt$, and these cores are connected with $\mathsf b$. At the other end we argue in the same way. So in $P^+$ we can go from $\mathsf b$ to $\mathsf t$. The converse is obvious.

(ii) Otherwise all cells over $q(a)$ belong to the same component $C$ of $\mathsf G\setminus S$, which contains vertices of both caps. By \cref{lem:collar} then $\mathsf b$ and $\mathsf t$ are connected.

(iii) Let $v_0=(La,b(La))$ and let $\gamma$ be an open path from a vertex with label $\Bt$ to $v_0$; it may consist of $v_0$ alone. If the last segment of $\gamma$ is contained in $P$, we see as in (i) that $v_0$ is connected with $\mathsf b$ in $P^+$. Otherwise this segment lies in a component $C$, and as in (i) the cores of $C\cap E_S$ are connected with $\mathsf b$ in $P^+$. Let $v=(a,j)$ be the cell of $v_0$. If $v\in E_S$, then $v_0$ is connected with the core of $v$ by \eqref{eq:capture}, applied to the reversed segment. Suppose that $v\notin E_S$. If no cell $(a,j')$ with $j'>j$ belongs to $S$, then $C$ contains vertices of the upper cap, and by \cref{lem:collar} $\mathsf b$ and $\mathsf t$ are connected. This is impossible. Otherwise let $(a,j'+1)$ be the first of these cells that belongs to $S$. Then $j'>j$ and $w=(a,j')\in C\cap E_S$. The core of $w$ contains a vertex of the axis in $w$, or $w$ is contained in the lower cap. So there is a vertex $(La,z)$ with $z>b(La)$ that is connected with $\mathsf b$. This is a contradiction. The statement for $t(La)$ follows by symmetry.

(iv) Let $v$ be the cell of $v_0=(x,b(x))$. If $z_v\le\max\{z_w:w\in S\text{ over }q(a)\}$, the claim is true. Otherwise $v$ and all higher cells over $q(a)$ belong to one component $C$ of $\mathsf G\setminus S$. It contains vertices of the upper cap, so the cores of $C\cap E_S$ are connected with $\mathsf t$. Let $\gamma$ be an open path from $v_0$ to a vertex with label $\Bt$. If it stayed in $C$, these cores would also be connected with $\mathsf b$, which is impossible. So $\gamma$ leaves $C$, and the last cell $w$ that it visits before that belongs to $E_S$. If $d_{\mathsf G}(v,w)\ge J$, then \eqref{eq:capture}, applied to the reversed path starting in $w$, would connect $v_0$ with $\mathsf t$. Hence $d_{\mathsf G}(v,w)<J$, and there is $w'=(a',j')\in S$ with $d_{\mathsf G}(v,w')\le J$. So $\abs{a'-a}\le J$ and $b(x)\le z_v+\frac98L\le z_{w'}+\frac98(J+1)L$. The estimate for $t(x)$ is symmetric.
\end{proof}

\para{Relative heights.} By \cref{lem:reading}(ii), on $\Disc$ there is a cell of $S$ over every small column that meets $Q_N$. We measure the heights in every large column relative to the lowest of these cells.

\begin{definition}[Heights]\label{def:heights}
For a large column $\mathsf U(u)$ that meets $Q_N$ let
\begin{align*}
j_u&=\min\{j:(a,j)\in S\text{ for some }a\in\mathcal A_N\text{ with }q(a)\subseteq\mathsf U(u)\},\\
h_u&=\phi_u+j_uL=\min\{z_v:v\in S\text{ over }\mathsf U(u)\}.
\end{align*}
The \emph{relative index} of a cell $v=(a,j)$ over $\mathsf U(u)$ is $j-j_u$. For neighbours $u,u'\in\Z^2$ whose large columns both meet $Q_N$ let $k_{uu'}=\floor{(h_{u'}-h_u)/L}$.
\end{definition}

The phase $\phi_u$ is the residue of $h_u$ modulo $L$. So, if the phases are known, the relative indices and the integers $j_u$ determine the absolute positions of the cells. We shall fix the relative position of the shell in every large column and regard the numbers $h_u$ as the remaining variables. By \cref{lem:reading}(iii) the differences $b(0)-h_0$ and $t(0)-h_0$ can be read from the configuration in $P$. For this it is not enough to know the configuration over $\mathsf U(0)$ relative to $h_0$. We also have to know which clusters over different large columns are connected with each other through the corridors. This information will be a part of the record in \cref{sec:record}.

\subsection{Gates}\label{sec:candidates}

We now look for places at which the corridors can be cut. Let $n=\floor{N^{1/12}}$. Only large columns with $\abs u\le n+30$ are used below.

\para{Candidate gates and tubes.} Let $e=\{u,u'\}$ be an edge of $\Z^2$ with $\abs u,\abs{u'}\le n+30$. In the middle third of the common side of $\mathsf U(u)$ and $\mathsf U(u')$ we choose points $m_{e,1},\dots,m_{e,2m_K}$, where $m_K=\floor{K/10^7}$, such that successive points have distance $3000JL$ and every $m_{e,i}$ is the midpoint of the common side of two small columns. We make the same choice, up to a translation, for all edges $e$ of the same direction. The \emph{candidate gate} $\mathsf M_{e,i}\subset\Z^2$ consists of the $100R$ consecutive rows of the corridor that are centred at $m_{e,i}$; it is a rectangle with side lengths $2R$ and $100R$. The square
\[
\Theta_{e,i}=\{x\in\Z^2:\abs{x-m_{e,i}}\le200R\}
\]
is called a \emph{tube}; we also use this word for the set $\Theta_{e,i}\times\Z$. Different tubes have distance at least $2000JL$ if $K$ is large. The axes of the small columns have distance at least $L/2-201R$ from all tubes. For an ordinary cell $v$ the set $U_v$ meets at most one tube.

Fix a candidate gate $\mathsf M=\mathsf M_{e,i}$. Let $\mathsf R$ be the rectangle that arises from $\mathsf M$ if all sides are moved outwards by $10R$. It is contained in $\Theta_{e,i}$. It consists of $\mathsf M$, of two parts of the corridor on both sides of $\mathsf M$, the \emph{wings} $\mathsf M^-$ and $\mathsf M^+$, and of parts of the two neighbouring inner zones, the \emph{walls} (\cref{fig:gate}). The two wings have a distance larger than $100R$ from each other.

\begin{figure}[t]
\centering
\includegraphics{figures/gate.pdf}
\caption{A candidate gate $\mathsf M$ with its wings $\mathsf M^\pm$, seen from above (not to scale). The walls are parts of the inner zones. The set $\Gamma_-$ lies over the region inside the dashed line; it consists of the walls, the gate and the left wing. The event $A_-$ excludes open paths in $\Gamma_-$ that lead from a starting set over the square $\mathsf q$ to a point outside the dotted line. The event $A_+$ is the same with the right wing. Within a distance of $4R$ from its starting point an open path cannot meet both wings.}
\label{fig:gate}
\end{figure}

\para{Two one-sided tests.} Let the shell $S$ and the explored set $P$ be given. (In \cref{sec:weights} the following definitions will also be used for other finite sets $S$ of cells and $P=B_{\mathsf G}(S,100J+1)$.) Let $\Gamma_-$ be the set of all vertices of $P$ over the walls, $\mathsf M$ and $\mathsf M^-$, and $\Gamma_+$ the set of all vertices of $P$ over the walls, $\mathsf M$ and $\mathsf M^+$. The gate $\mathsf M$ is the union of $200$ squares $\mathsf q$ of side length $R$, each of which belongs to one piece of a small column. For such a square and a cell $v\subseteq P$ over this small column we call $I=v\cap(\mathsf q\times\Z)$ a \emph{starting set}. Its \emph{far set} consists of all vertices $(x,z)\in P$ over $\mathsf R$ for which the distance of $x$ from $\mathsf q$ is at least $2R$, or which belong to a cell $w$ with $z_w-z_v\ge4L$ or $z_w-z_v<-4L$. Let
\begin{equation}\label{eq:Apm}
A_\pm=\{\text{no open path in }\Gamma_\pm\text{ leads from a starting set to its far set}\}.
\end{equation}
Both events are decreasing. Note that the conditions on $w$ can be expressed by the relative indices of $v$ and $w$ and, if the two cells belong to neighbouring large columns, by the number $k_{uu'}$ and the information whether $h_{u'}-h_u$ is a multiple of $L$.

\begin{lemma}[No long clusters at a gate]\label{lem:smallclusters}
If $A_-\cap A_+$ occurs, every cluster of the open graph on $P$ that contains a vertex over $\mathsf M$ has horizontal diameter less than $8R$ and vertical diameter less than $12L$. Consequently, for every ordinary cell $v\in S\cup E_S$ no cluster of the open graph on $U_v$ that contains a vertex over $\mathsf M$ meets both $D_v$ and $\Sigma_v$. In particular, $S$ and $P$ and the cores of the good cells in $E_S$ do not change if all edges with an endpoint over $\mathsf M$ are closed.
\end{lemma}

\begin{proof}
Let $(x_0,z_0)$ be a vertex over $\mathsf M$ in a starting set $I\subseteq v$. Follow an open path in $P$ from it up to the first vertex $(x,z)$ with $\abs{x-x_0}\ge4R$ or $\abs{z-z_0}\ge6L$. This part of the path stays over $\mathsf R$ and does not meet both wings. So it is contained in $\Gamma_-$ or in $\Gamma_+$. If $\abs{x-x_0}\ge4R$, the distance of $x$ from the square $\mathsf q$ of $I$ is at least $2R$. If $z-z_0\ge6L$, the cell $w$ of $(x,z)$ satisfies $z_w-z_v\ge(z-\frac98L)-z_0\ge4L$, and if $z_0-z\ge6L$, then $z_w-z_v\le z-(z_0-\frac98L)<-4L$. In all cases $(x,z)$ belongs to the far set of $I$, which is excluded by $A_-\cap A_+$. So every open path from $(x_0,z_0)$ stays at horizontal distance less than $4R$ and vertical distance less than $6L$.

For the second statement recall that $U_v\subseteq P$. By \eqref{eq:celldistance} any two cells that are met by such a cluster have distance at most $4+24+4<J-2$ in $\mathsf G$. So the cluster does not meet both $D_v$ and $\Sigma_v$. Up to this point we have not used that $S$ is the shell. If the edges at the gate are closed, the clusters of $U_v$ that meet both sets remain the same, and the new clusters are small. So every ordinary cell in $S$ is still bad and every ordinary cell in $E_S$ is still good, with the same core. This determines the shell.
\end{proof}

It is important that the gate has a positive thickness of $100R$. If we cut the corridor by a single layer and forbade long paths on each side separately, an open path could cross the layer many times and travel far along it.

\para{Acceptance.} Let $S$, and hence $P$, be a fixed finite set of cells, and let the states of all edges without endpoint over $\mathsf M$ be given. Let $\PP_{\mathsf M}$ be the product law of the states of the edges with an endpoint over $\mathsf M$, and put
\[
q_-=\PP_{\mathsf M}(A_-),\qquad q_+=\PP_{\mathsf M}(A_+),\qquad q=\PP_{\mathsf M}(A_-\cap A_+) .
\]
So $q_\pm$ and $q$ are averages for a fixed geometry: the set $P$, the starting sets and the far sets do not change if the edges over $\mathsf M$ are resampled. In the configuration we insert the explored set $P$ into these functions. We do not claim that the edges over $\mathsf M$ are still independent if this random set is given, and this is not needed; see Step~2 in the proof of \cref{prop:weights}. We have $q>0$, because $A_-\cap A_+$ occurs if the finitely many edges between vertices of $P$ that have an endpoint over $\mathsf M$ are closed. By Harris' inequality $q\ge q_-q_+$. We \emph{accept} the gate with probability
\begin{equation}\label{eq:accept}
\1_{A_-\cap A_+}\,\frac{q_-q_+}q .
\end{equation}
To be definite, let $Z^-$ and $Z^+$ be two further independent copies of the states of the edges with an endpoint over $\mathsf M$. The gate is accepted if $A_-\cap A_+$ occurs and if, in addition, $A_-$ occurs when these states are replaced by $Z^-$ and $A_+$ occurs when they are replaced by $Z^+$; the last two events occur together with conditional probability $q_-q_+$. If $A_-\cap A_+$ occurs but not both of these events, the gate is accepted with probability $(q_-q_+/q-q_-q_+)/(1-q_-q_+)$, by means of an independent random variable; if $q_-q_+=1$, this case does not occur. The copies and the additional variables for different candidates are independent.

The point of the factor $q_-q_+/q$ is that
\begin{equation}\label{eq:split}
\EE_{\mathsf M}\Bigl[\1_{A_-\cap A_+}\frac{q_-q_+}q\Bigr]=q_-\,q_+ .
\end{equation}
The right side is a product of one factor that depends on the walls and the left wing and another one that depends on the walls and the right wing. For a fixed edge $e$ we test the candidates $i=1,2,\dots,2m_K$ one after the other until the first one is accepted. If no candidate is accepted, we say that the edge $e$ \emph{fails}.

\subsection{Failures are sparse}\label{sec:sparse}

We say that the large column $u$ is \emph{wide} if there are cells $v,w\in P$ over large columns at distance at most $20$ from $u$ with $\abs{z_v-z_w}>C_0KL$, where $C_0$ is an absolute constant that will be chosen below.

\begin{proposition}[Sparse failures]\label{prop:sparse}
For every $\varrho\in(0,1)$ there is $H_0$, and for every $H\ge H_0$ there is $K_0$, such that for every odd $K\ge K_0$ and all sufficiently large $N$ (depending on $p,H,K$) the following holds. On an extension of the probability space there is a random set $\mathfrak D$ of pairs $(u,d)$ with $u\in\Z^2$ and integers $d\ge1$ such that
\begin{enumerate}[label=(\alph*)]
\item for any distinct pairs $(u_1,d_1),\dots,(u_k,d_k)$
\[
\mu\bigl((u_i,d_i)\in\mathfrak D\text{ for }1\le i\le k\bigr)\le\varrho^{\,d_1+\dots+d_k};
\]
\item except on an event of probability at most $C_{p,H,K}\,e^{-c_{p,H,K}N}$, every $u$ with $\abs u\le n$ that is wide, or whose distance from an endpoint of a failed edge is at most $100$, satisfies $\abs{u-u_0}\le d$ for some $(u_0,d)\in\mathfrak D$.
\end{enumerate}
The numbers $H_0,K_0$ do not depend on $p$.
\end{proposition}

The difficulty is the following. Every corridor contains about $K$ candidates, and at a given height each of them is free of long open paths with a probability that is bounded from below. But the height of the explored set is random, it is not independent of the configuration in the tubes, and the explored set may be very large at some places. We therefore compare the explored set with a larger one which is independent of a family of coins, and each successful coin guarantees an empty tube. The proof occupies the rest of this section.

\para{Thin tubes do not matter.} Let $v=(a,j)$ be an ordinary cell, and let $\Theta$ be the tube that is met by $U_v$; if there is none, let $\Theta=\emptyset$. Edges with both endpoints over $\Theta$ are called \emph{edges of the tube}.

\begin{definition}\label{def:robust}
The cell $v$ is \emph{robustly good} if the following two conditions hold.
\begin{enumerate}[label=(\alph*)]
\item The open graph on $U_v\setminus\Theta$ has exactly one cluster $\mathsf K_v'$ that meets $D_v$ and $\Sigma_v$, and $\mathsf K_v'$ contains a vertex of the axis of $q(a)$ in each of the cells $(a,j)$, $(a,j\pm4J)$.
\item No open path in $U_v\setminus\mathsf K_v'$ joins $D_v$ to $\Sigma_v$.
\end{enumerate}
\end{definition}

A robustly good cell is good: the cluster in $U_v$ that contains $\mathsf K'_v$ is the only one that meets $D_v$ and $\Sigma_v$. Condition (a) does not depend on the edges of the tube, and condition (b) remains true if edges of the tube are closed. So
\begin{equation}\label{eq:robustmonotone}
\text{the event that }v\text{ is not robustly good is increasing in the edges of the tube.}
\end{equation}

\begin{lemma}[Thin tubes]\label{lem:tubes}
Let $\delta_H$ be the supremum of the conditional probability, given the phases and offsets, that an ordinary cell is not robustly good, over all cells, all values of the phases and offsets, and all $p$ that are sufficiently close to $p_{\mathrm c}$. Then $\delta_H\to0$ as $H\to\infty$.
\end{lemma}

\begin{proof}
Let $o=(La,z_v)$, $\mathbb B=B(o,5JL)$ and $\mathbb B'=B(o,10JL)$. By \eqref{eq:celldistance} we have $B_{\mathsf G}(v,J)\subseteq\mathbb B$ and $\mathbb B'\subseteq U_v$. For a vertex $w=(x,z)$ let $\rho(w)$ be the distance of $x$ from the centre of the tube $\Theta$. We have $\rho(o)\ge L/2-1$. We first treat the case $\Theta\ne\emptyset$.

\emph{Step 1. Blocks outside the tube.} We use the blocks $\mathsf B_k$ of \cref{sec:flat}. Let $\mathcal K$ be the set of all $k$ with $Rk\in B(o,9JL)$ and $\rho(Rk)\ge250R$ for which $\mathsf B_k$ is bad. The state of these blocks does not depend on the edges of the tube. For $k\in\mathcal K$ let $m(k)$ be the number of elements of the $\star$-connected component of $\mathcal K$ that contains $k$, and $m(k)=0$ for $k\notin\mathcal K$. By counting $\star$-connected sets and by \ref{B3}, $\PP(m(k)\ge m)\le e^{-m}$ for $m\ge1$, if $\eta$ is small. Let $c_1$ be a small absolute constant, let $l\ge1000$, and for $z\in\Z$ consider the events
\begin{align*}
\mathcal Z_{\mathrm{far}}&=\{m(k)\le c_1H\text{ for all }k\text{ with }\rho(Rk)\ge L/200\},\\
\mathcal Z_z&=\{m(k)\le c_1\rho(Rk)/R\text{ for all }k\text{ with }\rho(Rk)\ge lR/2\text{ and }\abs{Rk_3-z}\le\rho(Rk)\}.
\end{align*}
For $r\ge1$ there are at most $Cr^2$ indices $k$ with $r\le\rho(Rk)/R<r+1$ and $\abs{Rk_3-z}\le\rho(Rk)$. Hence
\begin{equation}\label{eq:Zfar}
\PP(\mathcal Z_{\mathrm{far}}^{\mathrm c})\le CH^3e^{-c_1H},\qquad\PP(\mathcal Z_z^{\mathrm c})\le Ce^{-c_1l/4}.
\end{equation}

\emph{Step 2. The main cluster.} We claim that on $\mathcal Z_{\mathrm{far}}$ there is a cluster $\mathcal C_*$ of the open graph on $\mathbb B'\setminus\Theta$ such that
\begin{enumerate}[label=(F\arabic*)]
\item\label{F1} every open path in $\mathbb B\cap\{\rho\ge L/100\}$ of diameter at least $L/100$ meets $\mathcal C_*$;
\item\label{F2} if $\mathcal Z_z$ occurs as well, every open path in $\mathbb B$ of diameter at least $L/16$ that contains a vertex $w=(x,z)$ with $\rho(w)\ge lR$ meets $\mathcal C_*$.
\end{enumerate}
Here open paths may use edges of the tube. Let $K'$ be a $\star$-connected component of $\mathcal K$, and let $\widehat K'$ and $E'$ be defined as $\widehat K$ and $E$ in the proof of \cref{lem:islands}. So $\widehat K'$ is the union of $K'$ and the finite components of its complement, and $E'$ is the $\star$-connected set of the outer $\star$-neighbours of $\widehat K'$. The set $E'$ consists of good blocks if all its elements satisfy $\rho(Rk)\ge250R$ and $Rk\in B(o,9JL)$. As we have seen in that proof, the maximal ones among the sets $\widehat K'$ are pairwise disjoint, and they do not contain $\star$-neighbours of each other.

We need a bound for the diameter of a set $\widehat K'$ in terms of any of its elements $k$, which may lie in a hole of $K'$. Move from $k$ horizontally away from the centre of the tube, in the coordinate direction in which the distance $\rho$ is attained. Before we leave $\widehat K'$ we meet an element $k'$ of $K'$; if $k\in K'$, let $k'=k$. Then $k'_3=k_3$, $\rho(Rk')\ge\rho(Rk)$ and $\diam\widehat K'\le m(k')$.
\begin{itemize}
\item If $\mathcal Z_{\mathrm{far}}$ occurs and $\rho(Rk)\ge L/200$, then $m(k')\le c_1H$.
\item If $\mathcal Z_z$ occurs, $\rho(Rk)\ge lR/2$ and $\abs{Rk_3-z}\le\rho(Rk)$, then $k'$ satisfies these two conditions as well. So $m(k')\le c_1\rho(Rk')/R\le c_1\rho(Rk)/R+c_1m(k')$, and hence $m(k')\le2c_1\rho(Rk)/R$.
\end{itemize}
Let $c_1$ be small and $H$ large. Then in both cases, for $Rk\in B(o,8JL)$, the set $\widehat K'\cup E'$ is contained in $\{\rho\ge250R\}\cap B(o,9JL)$, if we identify $k$ with $Rk$; here we use that $l\ge1000$ and that $\rho\le CJL$ on $B(o,9JL)$. So $E'$ consists of good blocks.

Consider a path of neighbouring indices $k$ for which one of the two cases applies to every $k$. If it enters one of the sets $\widehat K'$, we can go around the maximal set that contains it, inside the corresponding set $E'$. In this way we obtain a sequence of good blocks with successive $\star$-neighbours, and by \ref{B1} their cores are connected by open paths that stay at distance at most $20R$ from these blocks. In particular, these open paths do not use edges of the tube.

Apply this first to paths in the set of all $k$ with $Rk\in B(o,8JL)$ and $\rho(Rk)\ge L/150$. This set is connected, and on $\mathcal Z_{\mathrm{far}}$ the sets $\widehat K'$ that meet it have diameter at most $c_1H$. So the cores of all good blocks in this set that are not contained in one of the sets $\widehat K'$ belong to the same cluster $\mathcal C_*$ of the open graph on $\mathbb B'\setminus\Theta$. A path as in \ref{F1} visits blocks that form a connected set of diameter at least $H/100-1$. So it is not contained in the blocks of one set $\widehat K'$, and it meets a good block that does not belong to such a set. By \ref{B2} it meets $\mathcal C_*$.

Now let $w=(x,z)$ be as in \ref{F2}. If $\rho(w)\ge L/40$, we apply \ref{F1} to the part of the path from $w$ up to the first vertex at distance $\ceil{L/100}$ from $w$; it stays in $\{\rho\ge L/100\}$. If $\rho(w)<L/40$, consider the part of the path from $w$ up to the first vertex at distance at least $\rho(w)/10$ from $w$. The blocks that it meets satisfy the conditions in the definition of $\mathcal Z_z$. They form a connected set whose diameter is at least $\rho(w)/(10R)-1$, and this is larger than the diameter of all sets $\widehat K'$ that contain one of them, which is at most $3c_1\rho(w)/R$. So the path meets a good block $k_0$ outside all these sets. From $k_0$ we move horizontally away from the centre of the tube, in the coordinate direction in which the distance $\rho$ is attained, until $\rho\ge L/100$. All blocks on this way satisfy the conditions in the definition of $\mathcal Z_z$. If the last one of them lies in one of the sets $\widehat K'$, we go on in the same direction until we leave the maximal set that contains it. On $\mathcal Z_{\mathrm{far}}$ this requires at most $c_1H+1$ further blocks, and $\rho$ does not decrease. So the way ends at a good block that is contained in none of the sets $\widehat K'$, and its core belongs to $\mathcal C_*$. Going around the sets $\widehat K'$ as above, we see that the core of $k_0$ is contained in $\mathcal C_*$ as well. This proves \ref{F2}.

\emph{Step 3. Candidates for the main cluster.} Let $l_0\ge1$. We call a cluster of the open graph on $\mathbb B'\setminus\Theta$ a \emph{candidate} if it meets $B(o,l_0R)$ and contains a vertex at distance at least $L/16$ from $o$. Let $\mathcal N$ be the number of candidates. Candidates contain disjoint open paths from $B(o,l_0R)$ to $\partial B(o,2l_0R)$. So \cref{lem:noarms} and the van den Berg--Kesten inequality give $\PP(\mathcal N\ge i)\le(1-c(l_0))^i$ and $\EE\mathcal N^2\le C(l_0)$. On $\mathcal Z_{\mathrm{far}}$ the only possible candidate is $\mathcal C_*$, by \ref{F1}. By \ref{I3}, applied to a vertical segment of length $l_0R$ in $B(o,l_0R)$, there is a candidate with probability at least $1-e^{-cl_0}$.

Let $\mathcal C$ be a set of vertices of $\mathbb B'\setminus\Theta$. Consider the following events for the open graph on $\mathbb B\setminus\mathcal C$.
\begin{itemize}
\item $\mathsf A_z(\mathcal C)$: no open path of diameter at least $L/16$ contains a vertex $(x,z)$ with $\rho\ge lR$.
\item $\mathsf B_z(\mathcal C)$: no open path leads from a vertex $(x,z)$ with $\rho<lR$ to a vertex at distance at least $lR$ from it.
\end{itemize}
If both events occur and $L\ge100lR$, then no open path in $\mathbb B\setminus\mathcal C$ of diameter at least $L/16$ contains a vertex at the height $z$. By \ref{F2}, $\mathsf A_z(\mathcal C_*)$ occurs on $\mathcal Z_{\mathrm{far}}\cap\mathcal Z_z$. Hence, by the Cauchy--Schwarz inequality and \eqref{eq:Zfar},
\begin{equation}\label{eq:Afails}
\begin{split}
\EE\,\#\{\text{candidates }\mathcal C\text{ for which }\mathsf A_z(\mathcal C)\text{ fails}\}&\le\EE\bigl[\mathcal N\1_{\mathcal Z_{\mathrm{far}}^{\mathrm c}\cup\mathcal Z_z^{\mathrm c}}\bigr]\\
&\le C(l_0)\bigl(e^{-cl}+H^3e^{-cH}\bigr)^{1/2} .
\end{split}
\end{equation}

\emph{Step 4. Blocked levels.} Divide the heights of $\mathbb B$ into intervals of length about $L/64$. In each of them choose $q=\floor{H/(1000l)}$ heights with mutual distance at least $3lR$. Fix one interval and a set $\mathcal C$, and condition on the event that $\mathcal C$ is a cluster of the open graph on $\mathbb B'\setminus\Theta$. This event depends only on edges with an endpoint in $\mathcal C$. So the edges of the graph on $\mathbb B\setminus\mathcal C$ are still independent. The events $\mathsf A_z(\mathcal C)$ and $\mathsf B_z(\mathcal C)$ are decreasing. By \cref{lem:noarms}, $\mathsf B_z(\mathcal C)$ has probability at least $c_l>0$, where $c_l$ depends only on $l$, and these events are independent for the chosen heights. Using additional independent random variables we choose independent events $\mathsf B_z'\subseteq\mathsf B_z(\mathcal C)$ with probability exactly $c_l$. By Harris' inequality
\[
\PP(\mathsf B_z'\setminus\mathsf A_z(\mathcal C)\mid\mathcal C)\le c_l\,\PP(\mathsf A_z(\mathcal C)\text{ fails}\mid\mathcal C).
\]
The number of chosen heights for which $\mathsf B'_z$ occurs is at least $qc_l/2$ with probability at least $1-4/(qc_l)$, by Chebyshev's inequality. So by Markov's inequality
\[
\PP\bigl(\mathsf A_z(\mathcal C)\cap\mathsf B_z(\mathcal C)\text{ occurs for no chosen }z\bigm|\mathcal C\bigr)\le\frac4{qc_l}+\frac2q\sum_z\PP(\mathsf A_z(\mathcal C)\text{ fails}\mid\mathcal C).
\]
We sum over all $\mathcal C$, multiplied by the probability that $\mathcal C$ is a candidate. By \eqref{eq:Afails} the probability that for some candidate $\mathcal C$ there is no such height in the interval is at most $C(l_0)/(qc_l)+C(l_0)(e^{-cl}+H^3e^{-cH})^{1/2}$.

\emph{Step 5. Conclusion.} We choose $l_0$ large, then $l$ large depending on $l_0$, and then let $H\to\infty$. All exceptional probabilities, for the bounded number of intervals, are as small as we like. Outside the exceptional events there is a candidate, it is $\mathcal C_*$, and every interval contains a height that is not visited by open paths of diameter at least $L/16$ in $\mathbb B\setminus\mathcal C_*$. Then
\begin{equation}\label{eq:nootherpath}
\text{there is no open path of diameter at least }L/8\text{ in }\mathbb B\setminus\mathcal C_* .
\end{equation}
Indeed, if the vertical extension of such a path were at least $L/16$, it would visit all heights of one interval. Otherwise its horizontal extension is at least $L/8$. So it contains a vertex with $\rho\ge L/16$, and a part of it would contradict \ref{F1}.

The axis of $q(a)$ contains a segment of length $\frac34L$ in each of the cells $(a,j)$, $(a,j\pm4J)$. By \ref{I3}, each of these segments meets an infinite cluster, except with probability at most $3e^{-cH}$. Then an open path of diameter at least $L/100$ starts there and stays in $\mathbb B\cap\{\rho\ge L/100\}$, and by \ref{F1} the cluster $\mathcal C_*$ contains a vertex of the segment. Let $\mathsf K'_v$ be the cluster of the open graph on $U_v\setminus\Theta$ that contains $\mathcal C_*$. It connects $v$ with $(a,j+4J)$; so it meets $D_v$ and $\Sigma_v$. An open path in $U_v$ from $D_v$ to $\Sigma_v$ contains such a path in $B_{\mathsf G}(v,J)\subseteq\mathbb B$, whose diameter is at least $L/8$ by \eqref{eq:celldistance}. By \eqref{eq:nootherpath} it meets $\mathcal C_*$. So $v$ is robustly good.

If $\Theta=\emptyset$, then all blocks with $Rk\in B(o,9JL)$ can be used as in the first part of Step~2. So \ref{F1} holds without the restriction to $\{\rho\ge L/100\}$, and Steps~3 and~4 are not needed.
\end{proof}

\para{An independent family of coins.} The coins are constructed with the help of the following lemma.

\begin{lemma}[Lowering]\label{lem:lowering}
Let $\pi$ be the law of finitely many independent edges, $G$ a decreasing event and $0<\alpha\le\min(\pi(G),\frac12)$. On some probability space there are configurations $Y\le\widetilde Y$ and a random variable $\xi\in\{0,1\}$ such that $Y$ has the law $\pi$, the variables $\widetilde Y$ and $\xi$ are independent, $\xi=1$ has probability $\alpha$, the event $G$ occurs for $Y$ if $\xi=1$, and the law of $\widetilde Y$ has a density of at most $2$ with respect to $\pi$.
\end{lemma}

\begin{proof}
Let $\pi_G=\pi(\cdot\mid G)$. Since $\alpha\le\pi(G)$, the measure $\widetilde\pi=(\pi-\alpha\pi_G)/(1-\alpha)$ is a probability distribution with density at most $1/(1-\alpha)\le2$. By Harris' inequality $\pi_G(f)\le\pi(f)$ for every increasing function $f$, and hence $\pi_G(f)\le\pi(f)\le\widetilde\pi(f)$. By Strassen's theorem \cite{Strassen65} there is a coupling of $\widetilde Y$ with law $\widetilde\pi$ and $Y_G\le\widetilde Y$ with law $\pi_G$. Let $\xi$ be independent of this pair, and put $Y=Y_G$ if $\xi=1$ and $Y=\widetilde Y$ if $\xi=0$.
\end{proof}

Let $\theta=(e,i)$ denote a tube $\Theta_\theta=\Theta_{e,i}$. Let $\Lambda_*$ be a large even integer, which will be an absolute constant. We divide the heights into the \emph{windows}
\[
I_{\theta,m}=\bigl\{z:\bigl(m+\tfrac i2\bigr)\Lambda_*L\le z<\bigl(m+1+\tfrac i2\bigr)\Lambda_*L\bigr\},\qquad m\in\Z .
\]
So the boundaries of the windows lie at multiples of $\Lambda_*L$ if $i$ is even, and in the middle between them if $i$ is odd. Let $\pi_{\theta,m}$ be the law of the states of the edges with both endpoints in $\Theta_\theta\times I_{\theta,m}$ and of the copies $Z^\pm$ of those among them that have an endpoint over the gate. Let $G_{\theta,m}$ be the following event: in none of the three graphs that are given by the edges themselves, or by replacing the edges at the gate by $Z^-$ or by $Z^+$, is there an open path of diameter at least $R$ in $\Theta_\theta\times I_{\theta,m}$. This is a decreasing event. By \cref{lem:noarms} and Harris' inequality its probability is at least some $\alpha_*\in(0,\frac12]$ that depends only on $H$ and $\Lambda_*$.

Let $\omega_{\mathrm{in}}$ denote the family of all these states and copies, for all $\theta$ and $m$, and $\omega_{\mathrm{out}}$ the states of all other edges together with the remaining copies $Z^\pm$. Under $\mu$ and given $\omega_{\mathrm{out}}$ the law of $\omega_{\mathrm{in}}$ is the product measure $\bigotimes\pi_{\theta,m}$ conditioned on a decreasing event. So it is stochastically smaller than the product measure. We construct all variables on one probability space as follows.
\begin{itemize}
\item Let $\omega_{\mathrm{out}}$ have its law under $\mu$. Independently of it, and independently for all $(\theta,m)$, let $(Y_{\theta,m},\widetilde Y_{\theta,m},\xi_{\theta,m})$ be as in \cref{lem:lowering}, for $\pi_{\theta,m}$, $G_{\theta,m}$ and $\alpha_*$.
\item Given these variables, choose $\omega_{\mathrm{in}}\le Y$ with the correct conditional law given $\omega_{\mathrm{out}}$. This is possible by Strassen's theorem; in windows that lie inside the caps the event $\Disc$ imposes no condition, and we take $\omega_{\mathrm{in}}=Y$ there. Then $\omega=(\omega_{\mathrm{out}},\omega_{\mathrm{in}})$ is a sample of $\mu$.
\item Let $\omega'_{\mathrm{in}}$ have the same conditional law given $\omega_{\mathrm{out}}$, and let it be independent of all other variables given $\omega_{\mathrm{out}}$. Then $\omega'=(\omega_{\mathrm{out}},\omega_{\mathrm{in}}')$ is another sample of $\mu$.
\end{itemize}
The phases, the offsets and the additional random variables in the last step of the test at a gate are independent of everything else. (The copies $Z^\pm$ are not among them; they have been treated together with the edges.) The \emph{coins} $\xi_{\theta,m}$ are independent of $\omega_{\mathrm{out}}$, $\omega'$, $\widetilde Y$, the phases and the offsets.

Let $\widehat S$ be the smallest set of cells that contains all seeds and every ordinary cell which has a neighbour in $\widehat S$ and is not robustly good in the configuration $(\omega_{\mathrm{out}},\widetilde Y)$. Put $\widehat P=B_{\mathsf G}(\widehat S,100J+1)$. Since $\omega_{\mathrm{in}}\le Y\le\widetilde Y$, \eqref{eq:robustmonotone} shows that the shell $S$ and the explored set $P$ of $\omega$ satisfy
\begin{equation}\label{eq:Phat}
S\subseteq\widehat S,\qquad P\subseteq\widehat P .
\end{equation}
The set $\widehat P$ is determined by $\omega_{\mathrm{out}}$, $\widetilde Y$, the phases and the offsets. So it is independent of the coins.

\para{The range of the explored set.} Let $B'_u$, $T'_u$, $\ell'_u$, $u\in\mathcal Q$, be the extreme heights and the envelope of \cref{sec:defects} for the configuration $\omega'$. We want to compare them with the small columns. Since $La=R\cdot Ha$, the axis of $q(a)$ lies over the square $Q(Ha)$. But if $q(a)$ is a small column at the boundary of the box, it may happen that $q(a)$ meets $Q_N$ and $Q(Ha)$ does not. Therefore we choose for every $a\in\mathcal A_N$ an index $u(a)\in\mathcal Q$ for which $Q(u(a))$ meets $q(a)\cap Q_N$, and we take $u(a)=Ha$ whenever this is possible. Thus
\begin{equation}\label{eq:indexua}
u(a)=Ha\ \text{ if }Q(Ha)\cap Q_N\ne\emptyset,\qquad\abs{u(a)-Ha}\le H\ \text{ for all }a\in\mathcal A_N .
\end{equation}
In particular $u(a)=Ha$ for $\abs a\le(n+100)K$, if $N$ is large. For $a\in\mathcal A_N$ let
\[
h'_a=\frac WL\,B'_{u(a)}=\frac\Lambda H\,B'_{u(a)} .
\]
This is, in units of $L$, the height of the interface of $\omega'$ over a place in or near $q(a)$.

\begin{lemma}[Marks]\label{lem:marks}
There is an absolute constant $C_1$ such that for all sufficiently large $H$ and all $N\ge N(p,H,K)$ there is a random set $\mathfrak m$ of \emph{marks} $(a,s)$, $a\in\mathcal A_N$, $s\in\{1,2,\dots\}$, with the following properties. It is independent of the coins.
\begin{enumerate}[label=(\alph*)]
\item For distinct marks, $\PP((a_i,s_i)\in\mathfrak m\text{ for }1\le i\le k)\le e^{-(s_1+\dots+s_k)}$.
\item Outside an event of probability at most $C_{p,H,K}e^{-c_{p,H,K}N}$ the following is true. Let $\abs a\le(n+60)K$, let $s\ge1$ be an integer, and suppose that there is no mark $(a',s')$ with $s'\ge s$ and $\abs{a-a'}\le C_1s'$. Then
\begin{align*}
\Bigl|\frac{z_v}L-h_a'\Bigr|&\le C_1s&&\text{for all cells }v\in\widehat P\text{ over }q(a),\\
\abs{h'_a-h'_{a'}}&\le C_1(s+\abs{a-a'})&&\text{for all }a'\in\mathcal A_N .
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1. Envelopes.} Let $b',t'$ and $X',Y'$ be the extreme heights and the clusters for $\omega'$, and let $A_1=10\Lambda$. For $a\in\mathcal A_N$ put
\begin{align*}
h^-(a)&=\min_{a'\in\mathcal A_N}\Bigl(\min_{x\in q(a')\cap Q_N}\frac{t'(x)}L+A_1\abs{a-a'}\Bigr),\\
h^+(a)&=\max_{a'\in\mathcal A_N}\Bigl(\max_{x\in q(a')\cap Q_N}\frac{b'(x)}L-A_1\abs{a-a'}\Bigr).
\end{align*}
If $x\in q(a')\cap Q(u)$, then $\abs{u-u(a)}\le H\abs{a-a'}+2H$ by \eqref{eq:indexua}. So by \eqref{eq:cone} the height $\varpi(t'(x))$ differs from $B'_{u(a)}$ downwards by at most $4\ell'_{u(a)}+10H\abs{a-a'}+20H$, and $\varpi(b'(x))$ differs from it upwards by at most the same number. We multiply by $W/L=\Lambda/H$. Since $10\Lambda=A_1$, we get for all $a\in\mathcal A_N$
\begin{equation}\label{eq:envelopes}
h^-(a)\ge h_a'-C\Bigl(1+\frac{\ell'_{u(a)}}H\Bigr),\qquad h^+(a)\le h'_a+C\Bigl(1+\frac{\ell'_{u(a)}}H\Bigr).
\end{equation}
In the same way $\abs{h'_a-h'_{a'}}\le C(1+\ell'_{u(a)}/H+\abs{a-a'})$ for $a,a'\in\mathcal A_N$.

\emph{Step 2. Low cells.} Let $B_1=101J(A_1+2)$. We call an ordinary cell $v=(a,j)$ \emph{low} if $z_v/L<h^-(a)-B_1$. Then $U_v$ contains no vertex of $Y'$: for a vertex $(x,z)\in U_v$ over $q(a')$ we have $z/L\le z_v/L+\frac98(100J+1)<h^-(a')\le t'(x)/L$. Condition on the set $Y'$, on the phases and the offsets. As in Step~1 of the proof of \cref{lem:lattice}, the edges of $\omega'$ without endpoint in $Y'$ are still independent with their original probabilities. They are also independent of $\widetilde Y$. Let $v_1,\dots,v_j$ be low cells for which the sets $U_{v_i}$ are disjoint. If $\Lambda_*\ge300J$, each of these sets meets at most two windows. So the law of $\widetilde Y$ in all these windows has a density of at most $2^{2j}$ with respect to the product measure, and by \cref{lem:tubes} the conditional probability that none of the cells $v_1,\dots,v_j$ is robustly good is at most $(4\delta_H)^j$. From any $j$ cells we can choose at least $j/C_2$ cells for which the sets $U_v$ are disjoint, with an absolute constant $C_2$. So any $j$ given low cells all fail to be robustly good with conditional probability at most $(4\delta_H)^{j/C_2}$.

\emph{Step 3. Components of low cells.} Consider a connected component $\mathcal J$ of the set of low cells in $\widehat S$. Recall that $\widehat S$ is connected and contains the seeds. Suppose first that some $w=(a',j')\in\mathcal J$ has a neighbour in $\widehat S$ that is an ordinary cell, but not low. We choose such a cell $w$ by a fixed rule and call it the \emph{root} of $\mathcal J$. Then
\begin{equation}\label{eq:root}
h^-(a')-B_1-A_1-2\le z_w/L<h^-(a')-B_1 .
\end{equation}
So, given $Y'$ and the phases, there are at most $A_1+4$ possible roots over $q(a')$. We mark $(a',s)$ with $s=\abs{\mathcal J}$. There are at most $C^s$ connected sets with $s$ elements that contain a given cell. Different components are disjoint, and their cells are not robustly good. So distinct pairs $(a_i,s_i)$ are all marked with probability at most $\prod_iC^{s_i}(4\delta_H)^{s_i/C_2}$. This is at most $e^{-9\sum s_i}$ if $H$ is large.

Suppose now that all cells outside $\mathcal J$ that belong to $\widehat S$ and have a neighbour in $\mathcal J$ are seeds. If $\mathcal J$ contains a cell over $q(a)$ with $\abs a\le(n+100)K$, it contains a connected set of at least $cN/L$ low cells that are not robustly good, starting at one of at most $C(N/L)^3$ cells near the ring. The probability of this is at most $C(N/L)^3e^{-cN/L}$. We put this into the exceptional event.

Cells with $z_v/L>h^+(a)+B_1$ are called \emph{high}; for them we argue in the same way, conditioning on $X'$. We mark their components by a second family of marks.

\emph{Step 4. Defects.} The third family of marks comes from the defects of $\omega'$. We consider only the maximal witnesses $(u,d)$ with
\begin{equation}\label{eq:witnessrange}
H\le d<\frac N{1000R}\qquad\text{and}\qquad\abs u\le\frac N{2R}.
\end{equation}
If $N$ is large, they satisfy $\dist(u,\partial\mathcal Q)>30d$. Among them we select some, in the order of decreasing $d$: a witness $(u,d)$ is selected if $\abs{u-u'}\ge1000(d+d')$ for all witnesses $(u',d')$ that have been selected before. For every selected witness we choose $a$ with $\abs{u-Ha}\le H$ and mark $(a,s)$ with $s=\floor{d/H}$. By \eqref{eq:witnesses} distinct pairs $(a_i,s_i)$ are all marked with probability at most $\prod_i(CH^3e^{-cs_iH})\le e^{-9\sum s_i}$, if $H$ is large. This is true without any exceptional event, because of the restriction \eqref{eq:witnessrange}.

The existence of a defect of size at least $N/(1000R)$ is put into the exceptional event; see \cref{thm:geometry}(d). Suppose that there is no such defect and that $\ell'_{Ha}\ge sH$ for some integer $s\ge1$ and $\abs a\le(n+60)K$. By \cref{thm:geometry}(b) there is a maximal witness $(u,d)$ with $d\ge sH$ and $\abs{u-Ha}\le100d$. It satisfies \eqref{eq:witnessrange} if $N$ is large. So there is a selected witness $(u',d')$ with $d'\ge d$ and $\abs{u-u'}\le2000d'$; it may be $(u,d)$ itself. For the corresponding mark $(a',s')$ we have $s'\ge s$ and $\abs{a-a'}\le C_1s'$.

Let $\mathfrak m$ be the union of the three families. Given $k$ distinct marks, there are $3^k$ ways to distribute them among the families, and for each of them the probability is at most $e^{-3\sum s_i}$, by the three bounds and H\"older's inequality. This proves (a).

\emph{Step 5. Proof of (b).} Let $a$ and $s$ be as in (b). Then $\ell'_{Ha}<sH$ by Step~4. So the second inequality in (b) follows from Step~1. Let $v\in\widehat P$ be a cell over $q(a)$ and $w=(a_w,j_w)\in\widehat S$ with $d_{\mathsf G}(v,w)\le100J+1$. If $w$ is not low, then $z_w/L\ge h^-(a_w)-B_1$. If $w$ is low, it belongs to a component $\mathcal J$ with a root $w_0$ over some $q(a_0)$, and $\abs{a-a_0}\le100J+1+\abs{\mathcal J}$. So $\abs{\mathcal J}<s$, because otherwise the mark $(a_0,\abs{\mathcal J})$ would contradict the assumption on $a$. Since one step in $\mathsf G$ changes $z/L$ by at most $\frac98$ and $h^-$ by at most $A_1$, \eqref{eq:root} gives $z_w/L\ge h^-(a_w)-C s$. In both cases $z_v/L\ge h^-(a)-Cs\ge h_a'-C_1s$, by \eqref{eq:envelopes}. The upper bound is proved in the same way with high cells.
\end{proof}

\begin{proof}[Proof of \cref{prop:sparse}]
We work outside the exceptional event of \cref{lem:marks}(b); if it occurs, we put $\mathfrak D=\emptyset$. Like the marks, this event is independent of the coins.

\emph{Step 1. Large marks.} For every mark $(a,s)$ with $s\ge K$ let $\mathsf U(u)$ be the large column over which $q(a)$ lies, and put the pair $(u,d)$ with $d=\ceil{C_3s/K}+100$ into $\mathfrak D$. Distinct pairs $(u_1,d_1),\dots,(u_k,d_k)$ all arise in this way with a probability of at most
\begin{equation}\label{eq:largemarks}
\prod_iK^2\sum_{s\ge\max(K,\,K(d_i-101)/C_3)}e^{-s}\le\prod_ie^{-c\,Kd_i},
\end{equation}
if $K$ is large. If $C_3$ is large, we have the following: if $\abs u\le n$ and $\abs{u-u_0}>d$ for all these pairs $(u_0,d)$, then no small column $q(a)$ over a large column at distance at most $21$ from $u$ is covered by a large mark, that is, $\abs{a-a'}>C_1s'$ for all marks $(a',s')$ with $s'\ge K$. Then \cref{lem:marks}(b) with $s=K$ shows that the base heights of all cells of $\widehat P$ over large columns at distance at most $20$ from $u$ differ by at most $C_0KL$ for some absolute constant $C_0$. So $u$ is not wide.

\emph{Step 2. Failed edges.} For an edge $e$ let $\mathsf N_e$ be the set of all small columns that lie next to one of the points $m_{e,i}$, $1\le i\le2m_K$; for every $i$ there are two of them, one on each side of the common side. Let $e$ be an edge such that no small column in $\mathsf N_e$ is covered by a large mark. Let $s_0\ge1$ be an integer, and consider all marks $(a,s)\in\mathfrak m$ with $s_0\le s<K$ for which $q(a)$ has distance at most $(C_1+1)sL$ from the common side. We call $e$ \emph{crowded} if the sum of the numbers $s$ of these marks is at least $c_2K$.

Let $e_1,\dots,e_k$ be distinct edges. We choose at least $k/C$ of them with such large mutual distances that the sums for different edges involve different marks. Expanding the product and using \cref{lem:marks}(a) we get
\[
\EE\prod_{(a,s)}\bigl(1+(e^{s/2}-1)\1\{(a,s)\in\mathfrak m\}\bigr)\le\prod_{(a,s)}\bigl(1+e^{-s/2}\bigr),
\]
where the products extend over the pairs $(a,s)$ that occur in the sums for the chosen edges. For a given edge and given $s<K$ there are at most $CKs$ such $a$. So the right side is at most $\exp(CKs_0e^{-s_0/2})$ for every chosen edge. Hence all edges $e_1,\dots,e_k$ are crowded with probability at most $\exp(-\frac kC(\frac{c_2}2K-CKs_0e^{-s_0/2}))\le e^{-cKk}$, if $s_0$ is a sufficiently large constant that depends only on $c_2$.

Now let $e$ be not crowded. We say that the tube $(e,i)$ is covered if $\abs{a-a'}\le C_1s'$ for one of the two small columns $q(a)$ next to $m_{e,i}$ and some mark $(a',s')$ with $s'\ge s_0$. By assumption all these marks satisfy $s'<K$. One mark covers at most $2C_1s'$ tubes of $e$. So at most $2C_1c_2K\le m_K/2$ tubes are covered, if $c_2$ is small. Thus there are at least $m_K/2$ numbers $i$ for which the tubes $(e,2i-1)$ and $(e,2i)$ are both not covered. Consider such a pair, and let $q(a)$ be one of the small columns next to $m_{e,2i}$. By \cref{lem:marks}(b) with $s=s_0$ all vertices of $\widehat P$ over the two tubes have heights $z$ with $\abs{z/L-h'_a}\le C_4s_0$, where $C_4\ge300J$ is an absolute integer. Let $\Lambda_*=100C_4s_0$. Then this interval of heights cannot contain both a multiple of $\Lambda_*$ and a number in the middle between two successive multiples. So for at least one of the two tubes, $\theta$ say, all these heights belong to a single window $I_{\theta,m}$. If there are two possibilities, we choose the first one.

We claim that the gate of this tube passes the test if $\xi_{\theta,m}=1$. In this case $G_{\theta,m}$ occurs for $Y_{\theta,m}$ and hence for $\omega_{\mathrm{in}}\le Y$. By \eqref{eq:Phat} the sets $\Gamma_\pm$ are contained in $\Theta_\theta\times I_{\theta,m}$. An open path from a starting set to its far set has diameter at least $R$. So $A_-$ and $A_+$ occur for $\omega$, and they also occur if the edges at the gate are replaced by $Z^-$ or by $Z^+$. So by definition the gate is accepted if it is tested. It is not tested only if an earlier candidate for the same edge has been accepted. In both cases the edge $e$ does not fail.

The choice of $\theta$ and $m$ for the at least $m_K/2$ pairs depends on variables that are independent of the coins. Hence, if $e_1,\dots,e_k$ are distinct edges, the probability that all of them fail, that they are not crowded, and that no small column in the sets $\mathsf N_{e_1},\dots,\mathsf N_{e_k}$ is covered by a large mark is at most $(1-\alpha_*)^{km_K/2}$.

\emph{Step 3. Conclusion.} For every failed edge $e$ such that no small column in $\mathsf N_e$ is covered by a large mark we put the pair $(u,101)$ into $\mathfrak D$, where $u$ is one of its endpoints, chosen by a fixed rule. By Step~2 any $k$ distinct pairs of this kind occur with probability at most $4^k2^k\max(e^{-cKk/2},(1-\alpha_*)^{km_K/4})$, since at least half of the edges are crowded or at least half of them are not. Together with \eqref{eq:largemarks} and the Cauchy--Schwarz inequality we obtain (a), if $K$ is sufficiently large, depending on $H$ and $\varrho$. Property (b) holds by construction. For wide columns we have seen this in Step~1. Let $u$ have distance at most $100$ from an endpoint of a failed edge $e$. If a small column in $\mathsf N_e$ is covered by a large mark $(a',s')$, and $(u_0,d)$ is the pair that belongs to this mark in Step~1, then $\abs{u-u_0}\le102+C_1s'/K\le d$, if $C_3\ge C_1+2$. Otherwise the pair from Step~3 covers $u$.
\end{proof}

\begin{remark}\label{rem:orderofconstants}
The order in which the constants are chosen is $c_2$, $s_0$, $\Lambda_*$ (absolute constants), then $H$, then $\alpha_*$ (which depends on $H$), then $K$. Here it is essential that the number of candidate gates can be taken large after the height of the windows has been fixed.
\end{remark}

\section{Local weights for the heights}\label{sec:weights}

We now describe partial information $\sigma$ about the configuration, the \emph{record}, with two properties. First, given $\sigma$, the heights $h_u$ of the large columns near the origin have a law that is a product of local weights, and each weight depends only on the differences of four neighbouring heights. Secondly, if one of the heights is moved by a suitable number $t$, the weights hardly change, except at rare places. The first property is an identity and is proved in \cref{sec:record}. The second one is proved in \cref{sec:exceptions}. The number $t$ is obtained from a general theorem about the configuration near a single crossing, \cref{thm:period}, with which we begin. In \cref{sec:choices} we discuss the order in which the constants are chosen and the role of $p$.

\subsection{Common approximate periods}\label{sec:periods}

Consider the four large columns around a crossing. Suppose that the configuration in their inner zones is given, and that we ask a bounded number of connectivity questions about the corridors between them. The conditional probabilities of the answers depend on the heights at which the four given configurations are placed. In this subsection we show that, on average over the four configurations, they hardly change if one of these is moved up by a suitable number $t$ of lattice units, where $t$ is bounded independently of $R$. We do not know whether $t=1$ is possible. The result requires that $R=R(p)$ is large, and this is the place in the proof where it is essential that $p$ is close to $p_{\mathrm c}$; see \cref{sec:ideapclose,sec:choices}.

\para{Local experiments.} Fix $H$ and $K$, and let $u_1,\dots,u_4$ be the indices of the large columns around a crossing. A \emph{horizontal set} is a subset of $\mathsf U(u_1)\cup\dots\cup\mathsf U(u_4)$.

\begin{definition}[Templates]\label{def:template}
A \emph{template} $\mathsf A_i$, $1\le i\le4$, consists of the states of all edges with both endpoints over $\mathsf Z(u_i)$, of a \emph{starting height} $h_i$ that is uniformly distributed on an interval $[j_i^*L,(j_i^*+1)L)\cap\Z$ with an integer $j_i^*$, and of offsets $\xi_{c,j}$ for all pieces $c$ of small columns in $\mathsf U(u_i)$ and $j\in\Z$, with the distribution from \cref{sec:shell}. All these variables are independent, also for different $i$. The \emph{relative cell} $(a,j)$ over $\mathsf U(u_i)$ is the cell that is given as there by the sections $s_{c,j}=h_i+jL+\xi_{c,j}$.

For $t\in\Z$ let $\tau_t\mathsf A_i$ be the template that arises if the states of the edges over $\mathsf Z(u_i)$ are moved upwards by $t$, the offsets are unchanged, and $h_i$ is replaced by $h_i+t$, reduced modulo $L$ to the interval $[j_i^*L,(j_i^*+1)L)$.
\end{definition}

The map $\tau_t$ preserves the law of the template. The edges that do not have both endpoints over the same inner zone are called \emph{unread}. Let $\omega^{(1)},\dots,\omega^{(m)}$ be independent copies of the family of states of the unread edges; they are independent of the templates.

\begin{definition}[Experiments]\label{def:experiment}
Let $B\ge1$ be an integer and $0<c_0\le1$. An \emph{experiment} is a finite list of graphs, each of which is described by the following data.
\begin{itemize}
\item A finite set of relative cells and a horizontal set $\mathsf X$. The vertices of the graph are the vertices of these cells with horizontal position in $\mathsf X$. Its edges are the edges of $\Z^3$ between them.
\item A rule that assigns to every unread edge the number of one of the $m$ copies. It depends only on the horizontal positions of the two endpoints. An unread edge has the state that is given by this copy; the other edges have the state that is given by the templates.
\item A finite number of \emph{marks}. A mark is a set of vertices of the graph which is given by a set of relative cells and a horizontal set.
\item A list of pairs of marks, called \emph{distant pairs}. We require that two marks of a distant pair have distance at least $c_0R$ for \emph{all} values of the starting heights and offsets that are possible in \cref{def:template}.
\end{itemize}
The clusters of the open graph that is induced on the vertices over one inner zone $\mathsf Z(u_i)$ are called \emph{inner clusters}. Those of diameter at least $R$ are \emph{numbered}. The order of the numbers is given by a rule with two properties.
\begin{enumerate}[label=(N\arabic*)]
\item\label{N1} The order of the numbered clusters over $\mathsf Z(u_i)$ depends only on these clusters, regarded as sets of vertices, and not on the other inner zones or on the corridors.
\item\label{N2} The order does not change if all these clusters are shifted vertically by the same amount.
\end{enumerate}
If some inner zone contains more than $B$ numbered clusters of the graph, the \emph{output} of the graph is the symbol ``overflow''. Otherwise the output consists of
\begin{enumerate}[label=(\roman*)]
\item the partition of the set of numbered clusters into classes that belong to the same open cluster of the graph, and for every class the set of marks that are met by this cluster;
\item for every distant pair and every set $\Xi$ of marks the number, truncated at $2$, of open clusters of the graph that contain no numbered cluster and at least one vertex outside the inner zones, that meet both marks of the pair, and for which $\Xi$ is the set of all marks they meet.
\end{enumerate}
The output $\mathfrak a$ of the experiment is the list of the outputs of its graphs.

We say that the experiment has \emph{size} at most $\mathfrak s$ if the numbers $m$, $B$, $1/c_0$ and $\abs{j_i^*}$, the number of graphs, the number of marks of every graph, and the numbers $\abs j$ for all relative cells $(a,j)$ that occur are at most $\mathfrak s$.
\end{definition}

For example, we can number the inner clusters in the order of the heights of their lowest vertices and, if two of these heights are equal, in the lexicographic order of the horizontal positions of the lowest vertices. This is the rule that will be used in \cref{sec:record}.

In this subsection we call a quantity \emph{bounded} if it is bounded by a constant that depends only on $H$, $K$ and $\mathfrak s$, but not on $R$ and $p$. The number of possible outputs of an experiment is bounded. Let $\kappa_{\mathfrak a}(\mathsf A_1,\dots,\mathsf A_4)$ be the conditional probability of the output $\mathfrak a$ given the templates.

\begin{theorem}[Common period]\label{thm:period}
For every $\mathfrak s\ge1$ and every $\eta>0$ there are $T$ and $R_0$, which depend only on $H$, $K$, $\mathfrak s$ and $\eta$, such that the following holds whenever $R=R(p)\ge R_0$. For every family of at most $\mathfrak s$ experiments of size at most $\mathfrak s$ there is an integer $t$ with $1\le t\le T$ such that for every experiment of the family and $i=1,\dots,4$
\begin{equation}\label{eq:period}
\EE\sum_{\mathfrak a}\bigl|\kappa_{\mathfrak a}(\dots,\tau_{\pm t}\mathsf A_i,\dots)-\kappa_{\mathfrak a}(\dots,\mathsf A_i,\dots)\bigr|\le\eta .
\end{equation}
\end{theorem}

The expectation in \eqref{eq:period} refers to the product law of the templates in \cref{def:template}. Near the interface of a configuration in $\Disc$ the templates have another law, and \eqref{eq:period} cannot be applied to them directly. How one can pass from one law to the other is explained in \cref{sec:exceptions}.

The idea of the proof is as follows. Regard $\kappa_{\mathfrak a}$ as a function of two variables, the template $\mathsf A_i$ and the three others. We show that up to a small error it is a sum of a bounded number of products of functions of the two variables. If both variables are moved by the same amount $j\ge0$, then $\kappa_{\mathfrak a}$ does not change, unless one of the four starting heights is reduced modulo $L$. This happens with probability at most $4j/L$. Let $T$ be a number that is small compared with $L$. From these two facts we shall deduce that the functions which arise from $\kappa_{\mathfrak a}$ by the shifts of $\mathsf A_i$ by $0,1,\dots,T$ are all close to one and the same space of bounded dimension. They need not belong to this space, but their projections onto it lie in a ball. If $T$ is larger than a certain bound, which does not depend on $R$, then two of these projections are close to each other. So the two functions are close to each other as well, and the difference of the two shifts is the number $t$. Since $T$ has to be small compared with $L=HR$, this requires that $R$ is large.

\begin{remark}[Why the numbering has to be local]\label{rem:localnumbering}
It would not be sufficient to require only that the order of the numbers does not change if all four templates are shifted by the same amount. Suppose, for instance, that for certain templates the numbered clusters over $\mathsf Z(u_1)$ are two vertical lines $\mathcal C_1,\mathcal C_2$ over two fixed points $x_1,x_2$, that there is one numbered cluster $\mathcal C_3$ over $\mathsf Z(u_2)$, and that the heights of the lowest vertices of $\mathcal C_1,\mathcal C_2,\mathcal C_3$ are $h_1$, $h_1$ and $h_2$. Consider the rule that $\mathcal C_1$ gets the number $1$ if the lowest vertices of $\mathcal C_1$ and $\mathcal C_3$ have the same height, and the number $2$ otherwise. It commutes with common shifts of all templates. Let all relative cells of the graph together with the horizontal set $\{x_1\}$ define a mark, and suppose that the graph contains no unread edges. Then the event that the cluster with the number $1$ meets this mark has the conditional probability $\1\{h_1=h_2\}$. As a function of $h_1$ and $h_2$, with $j_1^*=j_2^*$, this is the identity matrix with $L$ rows. If a matrix of rank $r$ differs from it by at most $\frac14$ in every entry, its rows are $L$ points with maximum norm at most $\frac54$ and mutual distances at least $\frac12$ in a space of dimension $r$, and a comparison of volumes gives $L\le6^r$. So no approximation by a sum of a bounded number of products is possible in this case. Property \ref{N1} excludes such rules.
\end{remark}

\para{Rounding the sections.} Consider an experiment of size at most $\mathfrak s$. Let $0<\zeta\le c_0/(8H)$, suppose that $\zeta L\ge1$, and put $\ell=\ceil{\zeta L}$. Then
\begin{equation}\label{eq:roundingstep}
\ell\le2\zeta L\le\tfrac14c_0R\le\tfrac14L .
\end{equation}
For every piece $c$ outside the inner zones we replace the sections $s_{c,j}$ by the largest multiples of $\ell$ that are not larger than $s_{c,j}$. The sections of the pieces in the inner zones are not changed.

More generally, let $s_{c,j}$ be values of the sections that are possible in \cref{def:template}, and suppose that the sections of the pieces outside the inner zones are replaced by numbers $s_{c,j}'\in[s_{c,j}-\ell,s_{c,j}]$. We say that such sections are \emph{lowered by at most $\ell$}. Every cell still has a positive height over each piece. Every vertex of a cell has distance at most $\ell$ from a vertex, over the same point, that belongs to the cell with the same index for the sections $s_{c,j}$. So by \eqref{eq:roundingstep} the marks of a distant pair still have distance at least $c_0R-2\ell\ge c_0R/2$.

\begin{lemma}[Rounding]\label{lem:rounding}
With the same states of all edges, the output of an experiment changes with probability at most $C\zeta$ when the sections are rounded, where $C$ is bounded.
\end{lemma}

\begin{proof}
We round the sections one after the other. Consider one graph and one section $s=s_{c,j}$ of a piece $c$ outside the inner zones. We fix the starting heights, the states of all edges and all other sections; some of them may have been rounded already. Then $s$ is uniformly distributed on a set $\{s_0,\dots,s_0+\floor{L/8}\}$, and rounding replaces $s$ by a number in $(s-\ell,s]$. We follow the output as $s$ runs through the integers from $s_0-\ell$ to $s_0+\floor{L/8}$. For all these values the sections are lowered by at most $\ell$. So the marks of a distant pair always have distance at least $c_0R/2$.

When $s$ increases by one, one layer of vertices over $c$ passes from the cell above $s$ to the cell below. If neither of these two cells belongs to the graph, nothing changes. If only the lower one belongs to the graph, the graph and all its marks increase with $s$. If only the upper one belongs to it, they decrease, and we reverse the order. If both belong to it, the graph does not change, and each mark either increases or decreases.

Let $\lambda=\frac12\min(1,c_0)$. We call a cluster of the graph \emph{relevant} if its diameter is at least $\lambda R$. Numbered clusters are contained in relevant clusters, and a cluster that meets both marks of a distant pair is relevant. So the output is determined by the relevant clusters, the numbered clusters they contain, the marks they meet and the information whether they contain a vertex outside the inner zones. The numbered clusters themselves do not depend on $s$. Suppose that the graph increases with $s$. Then the relevant clusters grow. At certain values of $s$ a new relevant cluster appears that contains no former relevant cluster, or several relevant clusters merge. If a new one appears, it contains an open path of diameter at least $\lambda R/2$. This path is disjoint from all former relevant clusters, and it will belong to a relevant cluster for all larger values of $s$. So the paths that are chosen at different appearances are disjoint, and the number of appearances, including the relevant clusters at the beginning, is at most the maximal number $M$ of disjoint open paths of diameter at least $\lambda R/2$ in a region that contains all vertices under consideration. The number of mergers is not larger. Between its appearance and a merger a relevant cluster changes the set of marks that it meets at most once for every mark, and it contains a vertex outside the inner zones from some moment on. So the output changes at most $C(M+1)$ times. The same is true, for a simpler reason, if the graph does not change with $s$.

By \cref{lem:noarms}, for a covering of the region by a bounded number of cubes, and by the van den Berg--Kesten inequality, $\PP(M\ge i)\le(1-c)^i$, and so $\EE M\le C$. The number $M$ and the places where the output changes do not depend on the value of $s$ that actually occurs. The output changes by rounding only if one of the at most $C(M+1)$ places of change lies in $(s-\ell,s]$. Since $s$ is uniformly distributed on $\floor{L/8}+1$ integers, this has conditional probability at most $C(M+1)\ell/L\le C(M+1)\zeta$. We take the expectation and sum over the bounded number of sections and graphs.
\end{proof}

\para{Approximation by bounded rank.} Fix $i$, write $\mathsf A=\mathsf A_i$ and let $\mathsf A'$ be the family of the other three templates. Let $f_{\mathfrak a}(\mathsf A,\mathsf A')$ be the conditional probability of the output $\mathfrak a$ with rounded sections.

\begin{lemma}[Bounded rank]\label{lem:rank}
For every $\delta>0$ there is a number $r$, which depends only on $H,K,\mathfrak s,\zeta$ and $\delta$, such that for all $R$ larger than a constant there are functions $f_{\mathfrak a,j}$ and $g_{\mathfrak a,j}$ with
\[
\Bigl|f_{\mathfrak a}(\mathsf A,\mathsf A')-\sum_{j=1}^rf_{\mathfrak a,j}(\mathsf A)\,g_{\mathfrak a,j}(\mathsf A')\Bigr|\le\delta\qquad\text{for all }\mathsf A,\mathsf A',\mathfrak a .
\]
\end{lemma}

\begin{proof}
\emph{Step 1. Fixing the sections.} The templates contain the offsets of infinitely many sections. But only the lower and the upper sections of the relative cells that occur in the experiment matter, and the number of these sections is bounded. In this proof we consider only them. After the rounding each of those that belong to pieces outside the inner zones has a bounded number of possible values, where the bound depends on $\zeta$. Those of the pieces in $\mathsf U(u_i)$ are functions of $\mathsf A$, and the others are functions of $\mathsf A'$. Suppose that for each of the boundedly many possible families $\mathsf g$ of values we have found a sum of boundedly many products that differs from $f_{\mathfrak a}$ by at most $\delta$ for all pairs $(\mathsf A,\mathsf A')$ with these sections. We multiply it by the indicator functions of the two conditions on $\mathsf A$ and on $\mathsf A'$ and sum over $\mathsf g$. For every pair $(\mathsf A,\mathsf A')$ only one term is different from zero. So the errors do not add up, and the lemma follows. From now on $\mathsf g$ is fixed. Then the sets of vertices outside the inner zones, and the parts of the marks outside the inner zones, are fixed for all graphs.

\emph{Step 2. Two bands.} For a horizontal position $x$ let $\mathrm d(x)$ be its distance from $\mathsf Z(u_i)$. The other inner zones are contained in $\{\mathrm d>2R\}$. Let
\[
\mathsf b_1=\{\tfrac R4<\mathrm d\le\tfrac R2\},\qquad\mathsf b_2=\{R<\mathrm d\le\tfrac54R\}.
\]
Every path from $\mathsf Z(u_i)$ to one of the other inner zones crosses both bands. They separate the regions $\{\mathrm d\le R/4\}$, $\{R/2<\mathrm d\le R\}$ and $\{\mathrm d>\frac54R\}$, which we call the \emph{inside}, the \emph{middle} and the \emph{outside} region. Let $s_1$ and $s_2$ be the families of the states, in all $m$ copies, of the edges with both endpoints over $\mathsf b_1$ and over $\mathsf b_2$. If $R\ge8$, every other unread edge has an endpoint over exactly one of the three regions, and we say that it belongs to this region. Given the templates, the families $s_1$, $s_2$ and the three families of the states of the unread edges that belong to the three regions are independent.

\emph{Step 3. Clusters in the bands.} Consider a graph of the experiment. The clusters of the open graph that it induces on its vertices over $\mathsf b_k$ are called \emph{band clusters}. We say that a band cluster \emph{touches} one of the three regions if some edge of the graph, \emph{open or closed}, joins it to a vertex over this region. A band cluster over $\mathsf b_1$ can only touch the inside and the middle region, and one over $\mathsf b_2$ only the middle and the outside region. The bands and the layers of vertices next to them lie outside the inner zones. So the band clusters and the regions that they touch are determined by $s_k$. We distinguish two kinds of band clusters (\cref{fig:bands}).
\begin{itemize}
\item A band cluster that touches two regions is called a \emph{crossing cluster}.
\item A band cluster that touches exactly one region is \emph{assigned} to this region. A band cluster that touches no region is assigned to the middle region.
\end{itemize}
The crossing clusters contain disjoint open paths of diameter at least $R/4-2$. By \cref{lem:noarms} and the van den Berg--Kesten inequality their number is larger than $i$ with probability at most $C(1-c)^i$. So we can choose a bounded number $l_0$, which depends on $\delta$, such that with probability at least $1-\delta/2$ there are at most $l_0$ crossing clusters for every graph and $k=1,2$. We number the crossing clusters of every graph by a fixed rule that depends only on $s_k$.

\begin{figure}[t]
\centering
\includegraphics{figures/bands.pdf}
\caption{Clusters in the two bands (not to scale). The clusters 1 and 5 touch the regions on both sides of their band; they are crossing clusters. The cluster 2 touches only the inside region and is assigned to it. Whether it is joined to a numbered cluster over $\mathsf Z(u_i)$, or is a cluster of its own, depends on the edges that belong to the inside region (dotted). The clusters 3, 4 and 6 are assigned to the middle region, and the cluster 7 to the outside region. Different regions communicate only through crossing clusters.}
\label{fig:bands}
\end{figure}

\emph{Step 4. Three local graphs.} In the open graph we contract every band cluster to a single vertex. It counts as a vertex outside the inner zones, and it belongs to all marks that the band cluster meets. For each of the three regions let the \emph{local graph} consist of the vertices over this region, of the band clusters that are assigned to it, of the crossing clusters that touch it, and of all open edges, read or unread, with an endpoint over this region. If such an edge leads to a band cluster, then this band cluster touches the region, and so it is assigned to it or it is a crossing cluster. Hence the three local graphs together form the whole contracted graph, and two of them have only crossing clusters in common. We draw two conclusions.
\begin{enumerate}[label=(\alph*)]
\item A cluster of the whole graph that contains no crossing cluster is a cluster of exactly one of the local graphs.
\item Two numbered or crossing clusters belong to the same cluster of the whole graph if and only if they are joined by a chain of numbered or crossing clusters in which two successive members always belong to the same cluster of one of the local graphs.
\end{enumerate}

\emph{Step 5. Tables.} The \emph{table} $\alpha$ of the inside region contains the following information for every graph.
\begin{itemize}
\item Whether there is an overflow in $\mathsf Z(u_i)$.
\item If there is none: the partition of the set of the numbered clusters over $\mathsf Z(u_i)$ and of the crossing clusters over $\mathsf b_1$ into classes that belong to the same cluster of the local graph of the inside region, and for every class the set of marks that are met by this cluster.
\item For every distant pair and every set $\Xi$ of marks the number, truncated at $2$, of clusters of this local graph which contain neither a numbered cluster nor a crossing cluster and which satisfy the conditions in (ii) of \cref{def:experiment}.
\end{itemize}
The table $\alpha$ is determined by $\mathsf A$, by $s_1$ and by the unread edges that belong to the inside region. Here we use \ref{N1}: the numbers of the clusters over $\mathsf Z(u_i)$ are determined by $\mathsf A$. In the same way we define the table $\beta$ of the outside region with the numbered clusters over the three other inner zones and the crossing clusters over $\mathsf b_2$. It is determined by $\mathsf A'$, by $s_2$ and by the unread edges that belong to the outside region. As long as there are at most $l_0$ crossing clusters, the number of possible tables is at most a number $j_0$ that depends only on $H$, $K$, $\mathfrak s$ and $l_0$.

We claim that the output $\mathfrak a$ is determined by $s_1,\alpha,s_2,\beta$ and the unread edges that belong to the middle region. Consider one graph. If there is an overflow in some inner zone, we see this in $\alpha$ or in $\beta$. Suppose that there is none. The families $s_1$, $s_2$ and the unread edges that belong to the middle region determine the local graph of this region. By (b) we therefore know which numbered clusters belong to the same cluster of the whole graph, and the set of marks that this cluster meets is the union of the corresponding sets in the three local graphs. This gives (i) in \cref{def:experiment}. In (ii) we have to count clusters without numbered clusters. If such a cluster contains a crossing cluster, it contains a vertex outside the inner zones, and by (b) we know the marks that it meets. If it does not, then by (a) it belongs to exactly one of the local graphs, and it has been counted there. Since $\min(2,\sum_jn_j)=\min(2,\sum_j\min(2,n_j))$ for integers $n_j\ge0$, the truncated numbers in (ii) are determined.

It is important that the band clusters which touch only one region have been assigned to it. Suppose that we had recorded in $\alpha$ only clusters with a vertex over the inside region. For a band cluster that touches only this region, such as the cluster 2 in \cref{fig:bands}, we would not know whether it is joined to a numbered cluster or has to be counted in (ii), and the conditional probability of these two cases depends on $\mathsf A$.

\emph{Step 6. A bilinear formula.} Let $M_{\mathfrak a}(s_1,\alpha;s_2,\beta)\in[0,1]$ be the probability, with respect to the unread edges that belong to the middle region, that the rule of Step~5 gives the output $\mathfrak a$. We put $M_{\mathfrak a}=0$ if for some graph there are more than $l_0$ crossing clusters over $\mathsf b_1$ or $\mathsf b_2$, or if $\alpha$ or $\beta$ is not a possible table for the given $s_1$ or $s_2$. Thus $M_{\mathfrak a}$ does not depend on the templates. Let
\[
F_{\mathsf A}(s_1,\alpha),\qquad G_{\mathsf A'}(s_2,\beta)
\]
be the conditional probabilities of the tables, given $\mathsf A,s_1$ and given $\mathsf A',s_2$, respectively. By the independence in Step~2 we have for all templates $\mathsf A,\mathsf A'$ with the fixed sections, up to an error of at most $\delta/2$,
\begin{equation}\label{eq:bilinear}
f_{\mathfrak a}(\mathsf A,\mathsf A')=\EE_{s_1,s_2}\sum_{\alpha,\beta}F_{\mathsf A}(s_1,\alpha)\,M_{\mathfrak a}(s_1,\alpha;s_2,\beta)\,G_{\mathsf A'}(s_2,\beta).
\end{equation}

\emph{Step 7. Singular values.} Consider the $L^2$-spaces of functions of $(s_1,\alpha)$ and $(s_2,\beta)$, with respect to the product of the law of $s_k$ and the counting measure on tables. The norms of $F_{\mathsf A}$ and $G_{\mathsf A'}$ are at most one, since $\sum_\alpha F_{\mathsf A}(s_1,\alpha)\le1$. The kernel $M_{\mathfrak a}$ defines a Hilbert--Schmidt operator with norm at most $j_0$. If its singular values are $\lambda_1\ge\lambda_2\ge\dots$, then $\lambda_{r+1}\le j_0/\sqrt{r+1}$. So if we replace the operator by its part that belongs to the $r$ largest singular values, the right side of \eqref{eq:bilinear} changes by at most $j_0/\sqrt{r+1}$, for all $\mathsf A,\mathsf A'$, and it becomes a sum of $r$ products. We choose $r$ with $j_0/\sqrt{r+1}\le\delta/2$.
\end{proof}

It is important that no lower bound for the probabilities $\kappa_{\mathfrak a}$ is used here; some of them may be extremely small.

\begin{proof}[Proof of \cref{thm:period}]
Let $\mathcal H$ and $\mathcal H'$ be the real $L^2$-spaces of functions of $\mathsf A$ and of $\mathsf A'$. We regard $\kappa_{\mathfrak a}$ as an element of $\mathcal H\otimes\mathcal H'$. Let $\zeta_0>0$. By \cref{lem:rounding} the functions $\kappa_{\mathfrak a}$ and $f_{\mathfrak a}$ differ by at most $C\zeta$ in $L^1$; since both have values in $[0,1]$, they differ by at most $(C\zeta)^{1/2}$ in $L^2$. Together with \cref{lem:rank} we see that there are subspaces $\mathcal E\subset\mathcal H$ and $\mathcal F\subset\mathcal H'$ of dimension at most $r$ with
\begin{equation}\label{eq:lowrank}
\dist(\kappa_{\mathfrak a},\mathcal E\otimes\mathcal F)\le\zeta_0 .
\end{equation}
The subspaces may depend on $\mathfrak a$, on $p$ and on the experiment, but $r$ depends only on $H$, $K$, $\mathfrak s$ and $\zeta_0$.

Let $S_j$ be the unitary operator on $\mathcal H$ that maps $f$ to $f(\tau_j\,\cdot)$, and $S_j'$ the corresponding operator on $\mathcal H'$, where all three templates are moved. The law of the unread edges is invariant under vertical shifts, and by \ref{N2} the numbering does not change. So for $j\ge0$ we have $\kappa_{\mathfrak a}(\tau_j\mathsf A,\tau_j\mathsf A')=\kappa_{\mathfrak a}(\mathsf A,\mathsf A')$, unless one of the four starting heights is reduced modulo $L$; this happens with probability at most $4j/L$. Hence
\begin{equation}\label{eq:jointshift}
\bigl\|(S_j\otimes1)\kappa_{\mathfrak a}-(1\otimes S'_{-j})\kappa_{\mathfrak a}\bigr\|\le2\sqrt{j/L}.
\end{equation}
This would not be true for $f_{\mathfrak a}$, because the rounding of the sections does not commute with shifts. That is why we have returned from $f_{\mathfrak a}$ to $\kappa_{\mathfrak a}$ in \eqref{eq:lowrank}.

Consider the points $(S_j\otimes1)\kappa_{\mathfrak a}$, $0\le j\le T$. By \eqref{eq:lowrank} their distance from $\mathcal H\otimes\mathcal F$ is at most $\zeta_0$, because $S_j\otimes1$ maps this space to itself. By \eqref{eq:lowrank} and \eqref{eq:jointshift} their distance from $\mathcal E\otimes\mathcal H'$ is at most $\zeta_0+2\sqrt{T/L}$. The orthogonal projections onto these two spaces commute, and their product is the projection onto $\mathcal E\otimes\mathcal F$. So the distance from $\mathcal E\otimes\mathcal F$ is at most $2\zeta_0+2\sqrt{T/L}$.

The projections of these points onto $\mathcal E\otimes\mathcal F$ lie in the unit ball of a space of dimension at most $r^2$. This ball can be covered by $(1+4/\zeta_0)^{r^2}$ balls of radius $\zeta_0/2$. We do this for all experiments of the family, all $\mathfrak a$ and all $i$ simultaneously, and we let $T$ be the product of these numbers of balls. Then $T$ is bounded by a number that depends only on $H$, $K$, $\mathfrak s$ and $\zeta_0$; we may use this upper bound instead. Among the times $0,1,\dots,T$ there are two, $j_1<j_2$, for which all these projections differ by at most $\zeta_0$. Now let $R_0$ be so large that $2\sqrt{T/L}\le\zeta_0$ for $R\ge R_0$. Then
\[
\bigl\|(S_{j_2}\otimes1)\kappa_{\mathfrak a}-(S_{j_1}\otimes1)\kappa_{\mathfrak a}\bigr\|\le7\zeta_0
\]
in all cases. Since $S_{j_1}$ is unitary, $\|(S_t\otimes1)\kappa_{\mathfrak a}-\kappa_{\mathfrak a}\|\le7\zeta_0$ for $t=j_2-j_1$. The $L^1$-norm is not larger than the $L^2$-norm. We sum over the bounded number of outputs and choose $\zeta_0$ small. The statement for $-t$ follows because $\tau_t$ preserves the law.
\end{proof}

\subsection{The record and the conditional law of the heights}\label{sec:record}

From now on the constants $J,H,K$ are fixed, $n=\floor{N^{1/12}}$, and $N$ is large, depending on $p,H,K$. All large columns, pieces and sections that are mentioned are supposed to meet $Q_N$.

\para{Zones and tables.} Let $\mathcal E_n$ be the set of all edges $e=\{u,u'\}$ of $\Z^2$ with $\abs u,\abs{u'}\le n+30$. For $e\in\mathcal E_n$ let $g(e)$ be the number of the first accepted candidate gate, or $g(e)=\infty$ if $e$ fails. We call the candidates $\mathsf M_{e,i}$ with $i<g(e)$ \emph{rejected} gates; if $e$ fails, these are all $2m_K$ candidates of $e$. If $g(e)<\infty$, we write $\mathsf M_e=\mathsf M_{e,g(e)}$ for the accepted gate. Failures may also occur for safe records, as they are defined in \cref{def:safe}. The inner zones $\mathsf Z(u)$ with $\abs u\le n+30$ are called \emph{read} inner zones. An edge of $Q_N\times\Z$ is \emph{read} if both endpoints lie over the same read inner zone; otherwise it is \emph{unread}.

Let $\mathsf W$ be the set of all $x\in Q_N$ that do not belong to a read inner zone. The connected components of
\[
\mathsf W\setminus\bigcup_{e\in\mathcal E_n,\,g(e)<\infty}\mathsf M_e
\]
are called \emph{zones}. An unread edge either has an endpoint over an accepted gate, or it has an endpoint over exactly one zone; in the second case we say that it belongs to this zone. For a zone $C$ let $\mathcal V(C)$ be the set of all $u$ for which $C$ has a point in $\mathsf U(u)$, and let $\mathsf X_C$ be the union of $C$ and of the read inner zones $\mathsf Z(u)$ with $u\in\mathcal V(C)$. The points next to $\mathsf Z(u)$ belong to $\mathsf U(u)$. So $\mathsf X_C$ contains all read inner zones that have a neighbour in $C$. A zone is \emph{ordinary} if it contains exactly one crossing and if the four edges of $\Z^2$ that belong to this crossing are in $\mathcal E_n$ and do not fail. Then the zone consists of the crossing and of four pieces of corridors up to the accepted gates, and $\mathcal V(C)$ consists of the four large columns around the crossing.

Since the gates have length $100R$ and lie in the middle thirds of the sides of the large columns, two points of different zones that are neighbours of the same inner zone have distance at least $100R$. Hence
\begin{equation}\label{eq:shortinner}
\text{a cluster of read edges of diameter}<R\text{ has neighbours in at most one zone.}
\end{equation}

Let $V$ be one of the sets $P$ and $U_v$, where $v=(a,j)\in S\cup E_S$ is an ordinary cell. For a zone $C$ let $\mathsf G_V(C)$ be the open graph that is induced on the vertices of $V$ over $\mathsf X_C$. Each of its edges is read or belongs to $C$. A cluster of read edges in $V$ over one read inner zone is \emph{numbered} if its diameter is at least $R$. The order of the numbers is given by the heights of the lowest vertices and, if two of these heights are equal, by the lexicographic order of their horizontal positions. This rule has the properties \ref{N1} and \ref{N2}; compare \cref{rem:localnumbering}. As \emph{marks} we use, for $V=U_v$, the sets of vertices of $\mathsf G_V(C)$ that belong to $D_v$, to $\Sigma_v$, and to the intersections of the axis of $q(a)$ with the three cells in \cref{def:goodcell}; for $V=P$ we use the sets $\{\alpha=\Bt\}$ and $\{\alpha=\Tp\}$. The first two marks are the pair that is used in (ii) of \cref{def:experiment}. The \emph{table} $T_C(V)$ is the output of the graph $\mathsf G_V(C)$ in the sense of this definition, but without a bound for the number of numbered clusters.

At this point we use only the format of the output. We do not claim that the two marks of the pair are distant; for $V=P$ this is not true near the boundary of $Q_N$. Distances will be discussed in \cref{sec:exceptions}, where the tables near a given place are regarded as experiments. If $V$ contains no vertex over $C$, then the table $T_C(V)$ is determined by the read edges.

In the following lemma $S$ may be any finite set of cells that contains the seeds; the sets $E_S$ and $P$ are defined by $S$ as in \cref{def:shell}, and the tests at the gates are carried out with this set $P$. In the proof of \cref{prop:weights} we shall apply the lemma to a set of which we do not yet know that it is the shell.

\begin{lemma}[Tables are sufficient]\label{lem:tables}
Suppose that $A_-\cap A_+$ occurs for all accepted gates, and that no vertex of $P$ at distance at most $20L$ from an accepted gate, or over $\mathsf U(0)$, has a label. Then the following is determined by the sets $S$ and $P$, the graph $\mathsf G$ on $P$, the states of the read edges in $P$ and the tables $T_C(V)$ for all zones $C$ and all $V$:
\begin{enumerate}[label=(\roman*)]
\item which of the ordinary cells in $S\cup E_S$ are good;
\item whether $\mathsf b$ and $\mathsf t$ are connected in $P^+$;
\item the vertices of the axis of $q(0)$ in $P$ that are connected with $\mathsf b$, and with $\mathsf t$, in $P^+$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:smallclusters}, no cluster on $U_v$ that contains a vertex over an accepted gate meets both $D_v$ and $\Sigma_v$, and no cluster on $P$ that contains such a vertex contains a label or a vertex over $\mathsf U(0)$ at distance less than $L$ from the axis of $q(0)$. So for all questions in (i)--(iii) we may remove the accepted gates from the graph.

In (i) and (ii) we have to know, for $V=U_v$ and for $V=P$, whether there is no cluster, exactly one cluster or more than one cluster that meets both marks of the pair, and which marks are met by this cluster if it is unique. So we need the number of these clusters only if it is truncated at $2$; the exact number is not determined by the tables. Consider a cluster $\mathcal C$ of the open graph on $V$ after the removal of the accepted gates.

Suppose first that $\mathcal C$ contains no numbered cluster. Then by \eqref{eq:shortinner} it is a cluster of a single graph $\mathsf G_V(C)$ and contains a vertex over $C$, or it consists of read edges over one inner zone. In the first case it is counted in (ii) of \cref{def:experiment}, for the table $T_C(V)$, if it meets both marks of the pair. In the second case it cannot meet both marks, because its diameter is smaller than $R$: the distance of $D_v$ and $\Sigma_v$ is at least $15L$ by \eqref{eq:celldistance}, and there are no labels over a read inner zone except those of the two caps. So the tables determine the number, truncated at $2$, of the clusters without numbered cluster that meet both marks, and also the set of marks that is met if this number is one.

Suppose now that $\mathcal C$ contains numbered clusters. Two numbered clusters are connected in the graph on $V$ if and only if they are connected by a chain of numbered clusters in which successive members belong to the same class of a table $T_C(V)$; this again follows from \eqref{eq:shortinner}, because an open path that passes from one zone to another one visits a numbered cluster in between. The set of marks met by $\mathcal C$ is the union of the sets of marks for these classes and for the numbered clusters themselves. So for the clusters of this kind we know their number and the marks that they meet.

Both statements together prove (i) and (ii). Finally, a vertex of the axis of $q(0)$ that is connected with $\mathsf b$ or $\mathsf t$ in $P^+$ belongs to a cluster of read edges of diameter at least $R$, because there are no labels over $\mathsf U(0)$ and the axis has distance at least $R$ from the corridors. So (iii) follows from the classes for $V=P$.
\end{proof}

\para{The record.} Let the \emph{listed cells} be the cells in $B_{\mathsf G}(S,100J+3)$. The \emph{record} $\sigma$ of a configuration in $\Disc$ consists of the following data.
\begin{enumerate}[label=(R\arabic*)]
\item\label{R1} The heights $h_u$ for all $u$ with $\abs u>n$.
\item\label{R2} For all $u$: the relative indices of the cells of $S$ and of the listed cells over $\mathsf U(u)$, and the offsets $\xi_{c,j}$ that belong to the lower and the upper sections of the listed cells, as functions of the relative index.
\item\label{R3} For all pairs of neighbours $u,u'$: the number $k_{uu'}$; the information whether $h_{u'}-h_u$ is a multiple of $L$; and for every pair of adjacent pieces $c\subseteq\mathsf U(u)$, $c'\subseteq\mathsf U(u')$ the order relations ($<$, $=$ or $>$) between all sections of $c$ and all sections of $c'$ that occur in \ref{R2}.
\item\label{R4} The numbers $g(e)$, $e\in\mathcal E_n$.
\item\label{R5} The states of all read edges in $P$, where the height of an edge over $\mathsf Z(u)$ is measured relative to $h_u$.
\item\label{R6} The tables $T_C(P)$ and $T_C(U_v)$ for all zones $C$ and all ordinary cells $v\in S\cup E_S$, where the cells $v$ are described by their relative indices.
\item\label{R7} The differences $h_u-h_{u'}$ for all $u,u'\in\mathcal V(C)$, for every zone $C$ that is not ordinary and for every ordinary zone with an \emph{overflow}; this means that for some $V$ that contains vertices over $C$, the graph $\mathsf G_V(C)$ has more than $B_*$ numbered clusters over some inner zone.
\end{enumerate}
The number $B_*$ will be chosen later. The heights in \ref{R1} determine the phases $\phi_u$ for $\abs u>n$. For $\abs u\le n$ the record contains no information about $h_u$ except differences and order relations.

Let $\sigma$ be a record that occurs with positive probability. Let $\mathsf H(\sigma)$ be the set of all $h=(h_u)_{\abs u\le n}$ in $\Z^{\{\abs u\le n\}}$ which, together with the fixed heights in \ref{R1}, satisfy the conditions \ref{R3} and \ref{R7}. For $h\in\mathsf H(\sigma)$ we place the cells of $S$ and the listed cells according to the relative indices and the offsets in \ref{R2}: over a piece $c\subseteq\mathsf U(u)$ the cell with the relative index $i$ lies between the heights $h_u+iL+\xi$ and $h_u+(i+1)L+\xi'$, where $\xi$ and $\xi'$ are the recorded offsets. Let $S(\sigma,h)$ be the resulting set of cells of the shell, and put $P(\sigma,h)=B_{\mathsf G}(S(\sigma,h),100J+1)$. So there are two different radii: the list contains two more layers of cells than the explored set. We have to make sure that the relations between the cells are the same for all $h$.

\begin{lemma}[Relative geometry]\label{lem:relative}
Let $h^*\in\mathsf H(\sigma)$ be the family of the heights of a configuration with the record $\sigma$, and let $h\in\mathsf H(\sigma)$. Let the cells be placed according to $h$.
\begin{enumerate}[label=(\alph*)]
\item A listed cell at distance at most $100J+2$ from $S$ has the same neighbours, in terms of relative indices, for $h$ as for $h^*$, regardless of the offsets that are not recorded. So the listed cells are the cells of $B_{\mathsf G}(S(\sigma,h),100J+3)$.
\item For two listed cells $v,w$ over the same or over neighbouring large columns the conditions $z_w-z_v\ge4L$ and $z_w-z_v<-4L$ are satisfied for $h$ if and only if they are satisfied for $h^*$.
\end{enumerate}
Consequently the sets $E_S$ and $P$, the sets $U_v$, $D_v$, $\Sigma_v$ for $v\in S\cup E_S$, and the starting sets and far sets of the gates are described by the same relative indices for $h$ and for $h^*$.
\end{lemma}

\begin{proof}
(a) Let $v$ be a listed cell that, for $h^*$, has distance at most $100J+2$ from $S$. Let $c$ be one of its pieces and $c'$ a piece adjacent to $c$. Let $w_1,\dots,w_r$ be the cells over $c'$, from bottom to top, whose intervals of heights intersect the interval of $v$ over $c$, for $h^*$. Each of them is a neighbour of $v$ or, if $c$ and $c'$ belong to the same small column, possibly equal to $v$. So they are listed, and they have successive indices. Since the intervals over $c'$ cover all heights, we have the following relations for $h^*$.
\begin{itemize}
\item The lower section of $w_1$ is not above the lower section of $v$, and the upper section of $w_r$ is not below the upper section of $v$.
\item The upper section of $w_1$ is above the lower section of $v$, and the lower section of $w_r$ is below the upper section of $v$.
\end{itemize}
All these sections are recorded in \ref{R2}. If $c$ and $c'$ belong to the same large column, the relations do not depend on $h$. Otherwise they are contained in \ref{R3}. So they are true for $h$ as well. The upper section of $w_i$ is the lower section of $w_{i+1}$. Hence for $h$, too, the interval of $v$ is contained in the union of the intervals of $w_1,\dots,w_r$ and meets each of them. So exactly these cells over $c'$ are equal to $v$ or neighbours of $v$ through $c$ and $c'$. Cells over the same piece are neighbours if their indices differ by one. This proves the first statement. The second one follows by induction on the distance from $S$.

(b) We have $z_w-z_v=h_{u'}-h_u+(i'-i)L$, where $u,u'$ are the indices of the large columns and $i,i'$ the relative indices of $v,w$. So the two conditions compare $h_{u'}-h_u$ with multiples of $L$, and the result is determined by $k_{uu'}$ and the information whether $h_{u'}-h_u$ is a multiple of $L$.
\end{proof}

Two elements of $\mathsf H(\sigma)$ differ in each coordinate by less than $(n+1)L$. Indeed, every $u$ with $\abs u\le n$ can be joined to some $u'$ with $\abs{u'}=n+1$ by a path of length at most $n+1$, the height $h_{u'}$ is fixed, and along every edge of the path the difference of the heights can change by less than $L$, because the numbers $k_{uu'}$ are fixed.

\begin{definition}[Safe records]\label{def:safe}
Let $C_*$ be a constant that depends on $H$ and $K$ and will be chosen in the proof of \cref{prop:exceptions}. A record $\sigma$ is \emph{safe} if for every $h\in\mathsf H(\sigma)$ all listed cells $v$ over large columns $\mathsf U(u)$ with $\abs u\le n+50$ satisfy $\abs{z_v}\le N-C_*L$.
\end{definition}

So if $\sigma$ is safe, the listed cells over these large columns are ordinary for every $h\in\mathsf H(\sigma)$, and they contain no labels.

\begin{lemma}\label{lem:safe}
For fixed $p,H,K$ the record is safe with $\mu$-probability at least $1-C_{p,H,K}N^{-1/2}$.
\end{lemma}

\begin{proof}
It is enough to show that $\abs{z_v}\le N-(C_*+2n+2)L$ for the cells in question and the actual heights. They lie over small columns $q(a)$ with $\abs a\le(n+51)K$. Let $s=\ceil{\log^2N}$. By \cref{lem:marks}(a) and a sum over all marks that are possible, with probability at least $1-N^{-1}$ there is no mark $(a',s')$ with $s'\ge s$ which covers, in the sense of (b) of this lemma, one of these small columns or one at distance at most $2$ from them. Outside the exceptional event in (b), whose probability is exponentially small in $N$, we then have $\abs{z_v}\le W\abs{B'_{Ha}}+C_{p,H,K}\log^2N$ for all listed cells over these $q(a)$; here we use that listed cells have distance at most $2$ in $\mathsf G$ from $P\subseteq\widehat P$. The indices $Ha$ that occur here satisfy $\abs{Ha}\le HK(n+51)$. So we apply \eqref{eq:capsmany} to $\omega'$ with $HK(n+51)$ in the place of $n$, and with $l=\ceil{N^{1/3}}$ and $a=\ceil{\log^2N}$. We find that $W\abs{B'_{Ha}}\le N-N^{1/3}$ for all these indices, except with probability at most
\[
C\,\frac{N^{1/3}+2+R\,(HK(n+51)+\log^2N+1)}N+Ce^{-c\log^2N}\le C_{p,H,K}N^{-1/2},
\]
because $n\le N^{1/12}$.
\end{proof}

\para{The conditional law of the heights.} Let $\sigma$ be a safe record with $\mu(\sigma)>0$, let $h\in\mathsf H(\sigma)$, and let $C$ be a zone. The sets $P$ and $U_v$ are those that belong to $\sigma$ and $h$, and the read edges in $P$ have the states that are prescribed by $\sigma$ and $h$. Given the read edges, let $\EE_C$ be the average over the unread edges that belong to $C$. Define
\begin{equation}\label{eq:WC}
\begin{split}
W_C(h)=\EE_C\Bigl[&\1\{\text{the tables }T_C(V)\text{ are as in }\sigma\}\\
&\times\prod_{\mathsf M}\Bigl(1-\1_{A_-\cap A_+}\frac{q_-q_+}q\Bigr)(\mathsf M)\,\prod_{e,\pm}q_\pm(\mathsf M_e)\Bigr].
\end{split}
\end{equation}
The first product extends over all rejected gates $\mathsf M$ in $C$. The second one extends over the accepted gates $\mathsf M_e$ and the signs for which the wing $\mathsf M_e^\pm$ is contained in $C$. The events $A_\pm$ and the numbers $q_\pm,q$ are those of \cref{sec:candidates} for the gate in brackets. They are functions of the read edges and the edges that belong to $C$; for a rejected gate $\mathsf M\subseteq C$ also the edges with an endpoint over $\mathsf M$ belong to $C$, and for an accepted gate these edges have been averaged.

\begin{proposition}[Product of local weights]\label{prop:weights}
Let $\sigma$ be a safe record with $\mu(\sigma)>0$, and let $\mathcal Z_0(\sigma)$ be the set of all ordinary zones $C$ without overflow for which $\mathcal V(C)$ contains some $u$ with $\abs u\le n$. Then there is a constant $c_\sigma>0$ with
\begin{equation}\label{eq:productweights}
\mu\bigl((h_u)_{\abs u\le n}=h\mid\sigma\bigr)=c_\sigma\,\1\{h\in\mathsf H(\sigma)\}\prod_{C\in\mathcal Z_0(\sigma)}W_C(h).
\end{equation}
The weight $W_C(h)$ of a zone $C\in\mathcal Z_0(\sigma)$ depends only on the differences of the four numbers $h_u$, $u\in\mathcal V(C)$. The numbers $b(0)-h_0$ and $t(0)-h_0$ are functions of $\sigma$.
\end{proposition}

\begin{proof}
Fix $h\in\mathsf H(\sigma)$. Consider the event $\mathcal Q$ that the following holds: the phases, the offsets in \ref{R2} and the read edges in $P(\sigma,h)$ have the values that are prescribed by $\sigma$ and $h$; for every $e\in\mathcal E_n$ all candidates $\mathsf M_{e,i}$ with $1\le i\le2m_K$ and $i<g(e)$ are rejected, and, if $g(e)<\infty$, the candidate $\mathsf M_{e,g(e)}$ is accepted, where the tests are carried out with $P(\sigma,h)$ in the place of $P$; and the tables, computed with the sets $P(\sigma,h)$ and $U_v$, are as prescribed.

\emph{Step 1. $\mathcal Q$ is the event that the record is $\sigma$ and the heights are $h$.} One direction is clear. Let $\mathcal Q$ occur. There is a configuration with the record $\sigma$ and some heights $h^*\in\mathsf H(\sigma)$. For this configuration every ordinary cell in $S$ is bad, every ordinary cell in $E_S$ is good, and $\mathsf b$ and $\mathsf t$ are not connected in $P^+$. By \cref{lem:relative} the sets $S$, $E_S$, $P$ and $U_v$ and the graph $\mathsf G$ on $P$ are the same for $h$ and $h^*$ in terms of relative indices. Since $\sigma$ is safe, we can apply \cref{lem:tables} to the configuration with the heights $h^*$ and to the given one with the sets $S(\sigma,h)$ and $P(\sigma,h)$. So for a configuration in $\mathcal Q$, too, every ordinary cell in $S(\sigma,h)$ is bad, all other neighbours of cells in $S(\sigma,h)$ are good or capped, and $\mathsf b$ and $\mathsf t$ are not connected in the open graph on $P(\sigma,h)\cup\{\mathsf b,\mathsf t\}$. Moreover $S(\sigma,h)$ contains the seeds and is connected. Hence it is the smallest set in \cref{def:shell}, that is, the shell of this configuration. So $P(\sigma,h)$ is the explored set, and $\Disc$ occurs by \cref{lem:reading}(i). Since the smallest relative index in every large column is $0$, the heights are $h$. So the record is $\sigma$.

\emph{Step 2. The probability of $\mathcal Q$.} The sets $S(\sigma,h)$ and $P(\sigma,h)$ are fixed sets. So we can compute the probability of $\mathcal Q$ under the product law $\PP$; no statement about the law of the unread edges given the shell of the configuration is needed. The probabilities for the phases, the offsets and the read edges do not depend on $h$. Indeed, if $h$ is replaced by another element of $\mathsf H(\sigma)$, then in every large column the indices of the prescribed offsets and the heights of the prescribed read edges are only shifted, and their numbers remain the same. Given the read edges, the unread edges are independent. Given all edges, the acceptance variables of different gates are independent, and a gate is accepted with probability $\1_{A_-\cap A_+}q_-q_+/q$. The tables and the tests for the rejected gates do not use edges with an endpoint over an accepted gate. So we can average over these edges first. By \eqref{eq:split} every accepted gate contributes the factor $q_-(\mathsf M_e)\,q_+(\mathsf M_e)$. The first factor depends on read edges and on the edges over the wing $\mathsf M_e^-$, which belong to one zone, and the second one on the edges over $\mathsf M_e^+$. A rejected gate and its two wings are contained in a single zone. Edges that belong to different zones are independent. So the probability of $\mathcal Q$ is a constant, which does not depend on $h$, times the product of $W_C(h)$ over all zones $C$. Dividing by $\PP(\Disc)$ and $\mu(\sigma)$ we obtain \eqref{eq:productweights} with a product over all zones.

\emph{Step 3. Constant factors.} Let $C$ be a zone that does not belong to $\mathcal Z_0(\sigma)$. If $C$ is ordinary without overflow, then all heights $h_u$, $u\in\mathcal V(C)$, are fixed. In the other cases the differences of the heights $h_u$, $u\in\mathcal V(C)$, are fixed by \ref{R7}. If one of these heights is fixed, all of them are. Otherwise $\abs u\le n$ for all $u\in\mathcal V(C)$; since $\sigma$ is safe, there are no labels near $C$, and a common shift of the heights does not change $W_C$. So in all cases $W_C$ is constant on $\mathsf H(\sigma)$. For the same reason the weights of the zones in $\mathcal Z_0(\sigma)$ depend only on differences.

The last statement follows from \cref{lem:tables}(iii) and \cref{lem:reading}(iii), since $0$ is the index of the small column whose axis contains the origin.
\end{proof}

The conditions in $\mathsf H(\sigma)$ are conditions on the differences of two neighbouring heights and of heights in the same set $\mathcal V(C)$ with a zone $C$ as in \ref{R7}. So \eqref{eq:productweights} is a product of local functions, except that a zone that is not ordinary may be very large.

\subsection{Exceptional places}\label{sec:exceptions}

For a safe record let $\mathcal B(\sigma)$ be the set of all $x\in\Z^2$ with $\abs x\le n/2$ for which one of the following is true.
\begin{itemize}
\item The distance of $x$ from an endpoint of a failed edge is at most $100$.
\item For some $h\in\mathsf H(\sigma)$ there are two cells of $P(\sigma,h)$ over large columns at distance at most $20$ from $x$ whose base heights differ by more than $2C_0KL$.
\end{itemize}
If $x\notin\mathcal B(\sigma)$ and $\abs x\le n/2$, then there are exactly four zones $C$ with $x\in\mathcal V(C)$, one at every corner of $\mathsf U(x)$, and they are ordinary. We call them the \emph{zones at $x$}. For two elements of $\mathsf H(\sigma)$ the differences $h_u-h_{u'}$ with $\abs{u-u'}\le40$ differ by at most $80L$. So in the second case $x$ is wide in the sense of \cref{sec:sparse}, if $K$ is large, and \cref{prop:sparse} can be applied to all elements of $\mathcal B(\sigma)$.

\begin{definition}\label{def:exceptional}
Let $t\ge1$ be an integer and $\delta>0$. Let $\sigma$ be safe, $\mu(h\mid\sigma)>0$, $\abs x\le n/2$ and $x\notin\mathcal B(\sigma)$. We call $(\sigma,h)$ \emph{exceptional at $x$} if for at least one of the two arrays $h'=h\pm t\1_x$
\[
\Bigl|\Bigl(\frac{\mu(h'\mid\sigma)}{\mu(h\mid\sigma)}\Bigr)^{1/2}-1\Bigr|>\delta .
\]
\end{definition}

\begin{proposition}[Exceptions are rare]\label{prop:exceptions}
Let $H$ and $K$ be given. For all $\delta,q\in(0,1)$ there are $B_*$, $T$ and $R_0$ such that the following holds if $R(p)\ge R_0$. There is $t\in\{1,\dots,T\}$ such that for all sufficiently large $N$ and every set $F$ of points $x$ with $\abs x\le n/2$ and mutual distances larger than $40$
\begin{equation}\label{eq:exceptions}
\mu\bigl(\sigma\text{ is safe, and for all }x\in F:\ x\notin\mathcal B(\sigma)\text{ and }(\sigma,h)\text{ is exceptional at }x\bigr)\le q^{\abs F}.
\end{equation}
\end{proposition}

The number $t$ may depend on $p$, but not on $N$, $F$ and $\sigma$. Note that \eqref{eq:exceptions} is a statement about the joint law of $\sigma$ and $h$. We do not claim that exceptions are rare for every single record.

The proof has three parts. \Cref{lem:firstapproach} shows how estimates for the unconditioned law $\PP$ can be applied at places whose height is random and depends on the configuration. Then we describe the situation near a given place by a bounded number of possibilities, which we call types, and apply \cref{thm:period} to each of them; the result is \cref{lem:weightshift}. Finally we put these parts together and choose the constants.

\para{Estimates at random heights.} In the following lemma an event near a given place is considered at the height at which the exploration of the shell arrives there.

\begin{lemma}[First approach]\label{lem:firstapproach}
Let $C_*\ge1$. There is $\alpha_0>0$, which depends on $H,K,C_*$, such that the following holds. Let $F$ be a set of points with $\abs x\le n/2$ and mutual distances larger than $40$. For $x\in F$ and $z\in\Z$ let $\mathsf F_x(z)$ be an event that depends only on the edges whose endpoints $(y,z')$ lie over large columns at distance at most $10$ from $x$ and satisfy $\abs{z'-z}\le C_*L/3$, on the phases and offsets of these large columns, and on the auxiliary variables of the gates between them. Suppose that $\PP(\mathsf F_x(z))\le\eta_0$ for all $x$ and $z$. Explore the shell $S$ step by step, starting from the seeds, and let $z_x$ be the base height of the first cell of $S$ that is found over a large column at distance at most $17$ from $x$. Then
\[
\mu\bigl(\abs{z_x}\le N-C_*L\text{ and }\mathsf F_x(z_x)\text{ occurs, for all }x\in F\bigr)\le(\eta_0/\alpha_0)^{\abs F}.
\]
\end{lemma}

\begin{proof}
By \cref{lem:reading}(ii) a cell as in the definition of $z_x$ is found on $\Disc$. We explore $S$ by examining, in a fixed order, the cells that have a neighbour in the part of $S$ that is already known. To decide whether a cell $v$ is such a neighbour and whether it is bad, we look at the edges in $U_v$ and at the phases and offsets that are needed to determine $U_v$. All this happens at horizontal distance at most $KL/2$ from $v$. Before the first cell over a large column at distance at most $17$ from $x$ is found, all known cells of $S$ lie over large columns at distance at least $18$, and so all examined cells lie over large columns at distance at least $17$. So, when this first cell is found, no edge, phase or offset over the large columns at distance at most $12$ from $x$ has been looked at. At this moment we interrupt the exploration, decide whether $\mathsf F_x(z_x)$ occurs, reveal all variables on which this event depends, and continue the exploration. For different points of $F$ these regions are disjoint.

Let $x_1,x_2,\dots$ be the points of $F$ in the order in which they are reached. Let $\mathcal F_j$ be the information that is available when $x_j$ is reached, before the variables near $x_j$ are revealed. It determines $x_j$, $z_{x_j}$ and the events $G_1,\dots,G_{j-1}$, where
\[
G_j=\{\abs{z_{x_j}}\le N-C_*L\text{ and }\mathsf F_{x_j}(z_{x_j})\text{ occurs}\}.
\]
We claim that
\begin{equation}\label{eq:onewindow}
\mu(G_j\mid\mathcal F_j)\le\eta_0/\alpha_0 .
\end{equation}
The lemma follows from this, because $\mu(G_1\cap\dots\cap G_j)=\EE_\mu\bigl[\1_{G_1\cap\dots\cap G_{j-1}}\,\mu(G_j\mid\mathcal F_j)\bigr]$.

To prove the claim let $x=x_j$ and $\abs{z_x}\le N-C_*L$. Let $\mathsf w$ be the set of all vertices $(y,z')$ over large columns at distance at most $10$ from $x$ with $\abs{z'-z_x}\le C_*L/3$, and $\widetilde{\mathsf w}$ the set of all vertices over large columns at distance at most $12$ with $\abs{z'-z_x}\le C_*L/2$. There are no labels in $\widetilde{\mathsf w}$, and the distance of $\mathsf w$ from the complement of $\widetilde{\mathsf w}$ is at least $5R$, if $H$ is large. Condition on $\mathcal F_j$ and on the states of all edges that do not have both endpoints in $\widetilde{\mathsf w}$. Under $\PP$ the edges in $\widetilde{\mathsf w}$ and the variables on which $\mathsf F_x(z_x)$ depends are still independent with their original law.

Let $\Disc'$ be the event that $\mathsf b$ and $\mathsf t$ are not connected if all edges with both endpoints in $\mathsf w$ are closed. Let $\mathcal N$ be the event that no vertex whose distance from $\mathsf w$ lies between $2R$ and $3R$ is joined by an open path to a vertex at distance at least $R/2$ from it. This event depends only on edges in $\widetilde{\mathsf w}$. If $\Disc'$ and $\mathcal N$ occur, then $\Disc$ occurs. Indeed, otherwise there is an open path between two different labels, and it uses an edge with both endpoints in $\mathsf w$. It starts outside $\widetilde{\mathsf w}$. Before it reaches $\mathsf w$ it visits a vertex whose distance from $\mathsf w$ lies between $2R$ and $3R$, and this contradicts $\mathcal N$. Both events are decreasing. By Harris' inequality and \cref{lem:noarms}, with a constant $\alpha_0$ as above,
\[
\PP(\Disc\mid\cdot)\ge\alpha_0\,\PP(\Disc'\mid\cdot).
\]
On the other hand $\Disc\subseteq\Disc'$, and $\Disc'$ is independent of $\mathsf F_x(z_x)$ under this conditional law, because it does not depend on the edges in $\mathsf w$. So
\[
\PP(\mathsf F_x(z_x)\cap\Disc\mid\cdot)\le\PP(\mathsf F_x(z_x)\mid\cdot)\,\PP(\Disc'\mid\cdot)\le\alpha_0^{-1}\eta_0\,\PP(\Disc\mid\cdot).
\]
We take the average over the edges that do not have both endpoints in $\widetilde{\mathsf w}$, given $\mathcal F_j$, and divide by $\PP(\Disc\mid\mathcal F_j)$. This gives \eqref{eq:onewindow}.
\end{proof}

\para{Types.} We want to compare the weights at $x$ with the experiments of \cref{sec:periods}. There the sets of cells and the marks have to be given in advance, and the marks of a distant pair must be far from each other for \emph{all} phases and offsets. The shell, however, is random, and the far sets in \eqref{eq:Apm} depend on the phases. So we proceed as follows. We describe the sets of cells near $x$, relative to a reference height, by a bounded number of lists, and for every list we define tables and tests for all values of the phases and offsets, also for those for which the actual sets would be different.

\emph{Definition of the types.} Let $\abs x\le n/2$, $\mathcal N_x=\{u:\abs{u-x}\le1\}$, and let $\mathcal E_x$ be the set of the $12$ edges of $\Z^2$ between elements of $\mathcal N_x$. Consider a configuration in $\Disc$ with a safe record $\sigma$ and $x\notin\mathcal B(\sigma)$. Let $z$ be the base height of a cell of $S$ over a large column at distance at most $17$ from $x$, and let $b=\floor{z/L}$. The \emph{type} of the configuration at $x$ with the reference height $z$ consists of the following data.
\begin{enumerate}[label=(Y\arabic*)]
\item\label{Y1} The integers $m_u=j_u-b$ for $u\in\mathcal N_x$.
\item\label{Y2} The numbers $g(e)$ for $e\in\mathcal E_x$. They determine the four zones at $x$.
\item\label{Y3} The relative indices of the listed cells and of the cells of $P$ over the large columns $\mathsf U(u)$, $u\in\mathcal N_x$. Moreover, for every ordinary cell $v=(a,j)\in S\cup E_S$ for which $U_v$ contains a vertex over one of the four zones at $x$, the relative indices of the cells in $U_v$, with the information which of them belong to $D_v$, which belong to $\Sigma_v$, and which are the cells $(a,j)$ and $(a,j\pm4J)$.
\item\label{Y4} For every $\{u,u'\}\in\mathcal E_x$ the order relation ($<$, $=$ or $>$) between the phases $\phi_u$ and $\phi_{u'}$.
\end{enumerate}
Horizontal positions are described relative to $x$, and the index $j$ of a cell $v$ in \ref{Y3} relative to $b$. If $U_v$ contains a vertex over one of the zones $C$ at $x$, then the whole set $U_v$ lies over the four large columns $\mathsf U(u)$, $u\in\mathcal V(C)$, and so it is completely described by \ref{Y3}. To see this, let $y$ be the centre of the crossing in $C$. The accepted gates at the ends of $C$ lie in the middle thirds of the sides of the large columns. So $C\subseteq\{x':\abs{x'-y}\le\frac23KL\}$. The four large columns cover the square $\{x':\abs{x'-y}\le KL-1\}$. One step in $\mathsf G$ changes the index of the small column by at most one in the norm $\abs\cdot_1$. So the horizontal projection of $U_v=B_{\mathsf G}(v,100J)$ has diameter at most $(200J+1)L$, and this is smaller than $\frac13KL-1$, because $K$ is large.

Since $x\notin\mathcal B(\sigma)$, the base heights of all cells of $P$ over large columns at distance at most $20$ from $x$ differ from $z$ by at most $2C_0KL$. The sets $U_v$ are contained in $P$, and a listed cell has distance at most $2$ from $P$ in $\mathsf G$. Moreover the candidate gates are placed in the same way for all edges of the same direction. So for given $p$ there is a finite set $\mathcal T$, which does not depend on $N$, $x$ and $z$, that contains all types that occur, and the number of its elements is at most a number $\mathfrak n$ that depends only on $H$ and $K$. We may assume that every $\mathfrak t\in\mathcal T$ occurs for some $N$, $x$, $z$ and some configuration.

\emph{The sets of a type.} Let $\mathfrak t\in\mathcal T$, $x\in\Z^2$ with $\abs x\le n/2$, $z\in\Z$ and $b=\floor{z/L}$ be given. Let the phases, offsets, edges and auxiliary variables be arbitrary; under $\PP$ they have their original law, that is, we do not condition on the event that $\mathfrak t$ is the type of the configuration. Put
\[
h_u=\phi_u+(b+m_u)L\qquad(u\in\mathcal N_x).
\]
Let $P^{\mathfrak t}$, $U_v^{\mathfrak t}$, $D_v^{\mathfrak t}$, $\Sigma_v^{\mathfrak t}$ be the sets of vertices over the large columns $\mathsf U(u)$, $u\in\mathcal N_x$, that consist of the cells with the relative indices in \ref{Y3}. The zones $C$ at $x$ and the sets $\mathsf X_C$ are defined by \ref{Y2}, and the graphs $\mathsf G_V^{\mathfrak t}(C)$ and their marks are defined as in \cref{sec:record}, for $V=P^{\mathfrak t}$ and for $V=U_v^{\mathfrak t}$. For $V=P^{\mathfrak t}$ we take empty marks, because no cell near $x$ contains a label if $\sigma$ is safe. If $\mathfrak t$ is the type of the configuration with the reference height $z$, these are the actual sets, graphs and marks.

It remains to define the far sets at the gates. Let $\mathsf M$ be one of the gates $\mathsf M_{e,i}$ with $e=\{u,u'\}\in\mathcal E_x$ and $i\le g(e)$. Let $\Gamma_\pm^{\mathfrak t}$ be the set of the vertices of $P^{\mathfrak t}$ over the walls, $\mathsf M$ and $\mathsf M^\pm$, and let $I=v\cap(\mathsf q\times\Z)$ with $v\subseteq P^{\mathfrak t}$ be a starting set. Its far set in \eqref{eq:Apm} is the union of two parts. The first part consists of the vertices of $P^{\mathfrak t}$ over $\mathsf R$ whose horizontal position has distance at least $2R$ from $\mathsf q$. The second part consists of the vertices over $\mathsf R$ of all cells $w\subseteq P^{\mathfrak t}$ with $z_w-z_v\ge4L$ or $z_w-z_v<-4L$. If $z_v=\phi_u+(b+i_v)L$ and $z_w=\phi_{u'}+(b+i_w)L$, then
\begin{equation}\label{eq:baseheights}
z_w-z_v=(i_w-i_v)L+\phi_{u'}-\phi_u,\qquad\abs{\phi_{u'}-\phi_u}<L .
\end{equation}
So $z_w-z_v\ge4L$ if and only if $i_w-i_v\ge5$, or $i_w-i_v=4$ and $\phi_{u'}\ge\phi_u$; and $z_w-z_v<-4L$ if and only if $i_w-i_v\le-5$, or $i_w-i_v=-4$ and $\phi_{u'}<\phi_u$. Therefore the set of these cells $w$ is determined by \ref{Y1}, \ref{Y3} and the order relations in \ref{Y4}. We define the second part of the far set by \emph{this list of cells}, and we keep the list also for phases that satisfy other order relations. The events $A_\pm$ for a type, and the numbers $q_\pm$ and $q$, are understood with these far sets.

\begin{lemma}[Distances]\label{lem:typedistances}
Let $\mathfrak t\in\mathcal T$. For all values of the phases and offsets the distance between $D_v^{\mathfrak t}$ and $\Sigma_v^{\mathfrak t}$ is at least $12L$, and the distance of a starting set from each of the two parts of its far set is at least $R$.
\end{lemma}

\begin{proof}
First consider a configuration for which $\mathfrak t$ is the type. Let $(y,z')\in D_v$ and $(y',z'')\in\Sigma_v$ have distance $r$, and let $a,a'$ be the indices of their small columns. Then $\abs{a-a'}_1\le2(r/L+1)$, and \eqref{eq:celldistance} gives
\[
J-2\le2\abs{a-a'}_1+\frac{2r}L+4\le\frac{6r}L+8 .
\]
So $r\ge15L$. For other values of the phases and offsets every section is moved by less than $\frac98L$. So every vertex of a cell has distance at most $\frac98L$ from a vertex, over the same point, that belonged to the cell with the same relative index for the first configuration. Hence the distance is at least $15L-\frac94L\ge12L$.

The distance of $I$ from the first part of its far set is at least $2R$. If $w$ is a cell in the second part, then $\abs{i_w-i_v}\ge4$, and by \eqref{eq:baseheights} we have $\abs{z_w-z_v}>3L$ for all values of the phases. Since a cell $v$ has heights between $z_v$ and $z_v+\frac98L$, the distance of $v$ and $w$ is larger than $3L-\frac98L>R$.
\end{proof}

\emph{Experiments for a type.} Let $C$ be one of the four zones at $x$. The large columns in $\mathcal V(C)$ give four templates $\mathsf A_1,\dots,\mathsf A_4$ as in \cref{def:template}. If we subtract $bL$ from all heights, the starting heights are uniformly distributed on the intervals $[m_uL,(m_u+1)L)$. So the reference height does not play any role. By \cref{lem:typedistances} the following graphs can be used in experiments, with $c_0=1$.
\begin{itemize}
\item The graphs $\mathsf G_V^{\mathfrak t}(C)$ for $V=P^{\mathfrak t}$ and for $V=U_v^{\mathfrak t}$, with the marks of \cref{sec:record}. For $V=U_v^{\mathfrak t}$ the first two marks are a distant pair.
\item The graphs on $\Gamma_\pm^{\mathfrak t}$ for the gates $\mathsf M_{e,i}$ with $i\le g(e)$ that are contained in $C$ or that bound $C$. The marks are the starting sets and the two parts of their far sets, and every starting set forms distant pairs with the two parts of its far set.
\end{itemize}
If there is no overflow in the graph on $\Gamma_\pm^{\mathfrak t}$, its output determines whether $A_\pm$ occurs. Indeed, $A_\pm$ does not occur if and only if some open cluster of this graph meets both marks of one of these pairs. If this cluster contains a numbered cluster, we can see this in (i) of \cref{def:experiment}. Otherwise it is counted in (ii), because a starting set lies over the gate and hence outside the inner zones.

\para{The weights of a type.} Fix $\mathfrak t\in\mathcal T$ and one of the four zones $C$ at $x$, and let $\mathsf A=(\mathsf A_1,\dots,\mathsf A_4)$ be the templates. Let $\lambda$ denote a family of possible tables for $V=P^{\mathfrak t}$ and for all $V=U_v^{\mathfrak t}$ that contain a vertex over $C$, such that each table belongs to a graph with at most $B_*$ numbered clusters over every inner zone. Let $E_\lambda$ be the event that the tables of the graphs $\mathsf G^{\mathfrak t}_V(C)$ are given by $\lambda$. These events are disjoint for different $\lambda$. Let $\mathcal M_C$ be the set of the rejected gates in $C$, that is, of the gates $\mathsf M_{e,i}\subseteq C$ with $i<g(e)$, and let $\mathcal M_C'$ be the set of all pairs $(\mathsf M_e,\pm)$ of an accepted gate and a sign for which $\mathsf M_e^\pm\subseteq C$. Put
\begin{equation}\label{eq:typeweight}
W_\lambda(\mathsf A)=\EE_C\Bigl[\1_{E_\lambda}\prod_{\mathsf M\in\mathcal M_C}F_{\mathsf M}\prod_{(\mathsf M,\pm)\in\mathcal M_C'}q_\pm(\mathsf M)\Bigr],\qquad F_{\mathsf M}=1-\1_{A_-\cap A_+}\frac{q_-q_+}q\,(\mathsf M).
\end{equation}
If $\mathfrak t$ is the type of the configuration at $x$, $h$ the family of its heights and $\lambda$ the family of its tables, then $W_\lambda(\mathsf A)=W_C(h)$ by \eqref{eq:WC}; the tables $T_C(V)$ of the sets $V$ without vertices over $C$ are determined by the read edges and impose no further condition.

\begin{lemma}[Weights under shifts]\label{lem:weightshift}
For every $B_*\ge1$ and every $\varepsilon>0$ there are $T$ and $R_0$, which depend only on $H$, $K$, $B_*$ and $\varepsilon$, such that for $R(p)\ge R_0$ there is $t\in\{1,\dots,T\}$ with
\begin{equation}\label{eq:weightshift}
\EE\sum_\lambda\bigl|W_\lambda(\dots,\tau_{\pm t}\mathsf A_i,\dots)-W_\lambda(\dots,\mathsf A_i,\dots)\bigr|\le\varepsilon
\end{equation}
for all $\mathfrak t\in\mathcal T$, all four zones and $i=1,\dots,4$.
\end{lemma}

This does not follow directly from \cref{thm:period}, because the weights are not the probabilities of outputs of an experiment; they contain the quotients $1/q$. We show that they are close to linear combinations of such probabilities.

\begin{proof}
\emph{Step 1. Removing the quotients.} We have $q>0$, because $A_-\cap A_+$ occurs if all edges between vertices of $P^{\mathfrak t}$ that have an endpoint over the gate are closed, and there are only finitely many such edges. So $1/q=\sum_{j\ge0}(1-q)^j$. For an integer $k\ge1$ let
\[
F_{\mathsf M}^{(k)}=1-\1_{A_-\cap A_+}\,q_-q_+\sum_{j=0}^{k-1}(1-q)^j\ (\mathsf M).
\]
By Harris' inequality $q_-q_+\le q$, and so $0\le F_{\mathsf M}\le F_{\mathsf M}^{(k)}\le1$. Let $\EE_{\mathsf M}$ be the average over the edges with an endpoint over $\mathsf M$. The numbers $q_\pm$ and $q$ do not depend on these edges. Hence
\[
\EE_{\mathsf M}\bigl[F_{\mathsf M}^{(k)}-F_{\mathsf M}\bigr]=q\cdot q_-q_+\frac{(1-q)^k}q\le q(1-q)^k\le\frac1{k+1};
\]
for the last step note that $(k+1)q(1-q)^k$ is the probability of exactly one success in $k+1$ trials. Let $W_\lambda^{(k)}$ be defined by \eqref{eq:typeweight} with $F_{\mathsf M}^{(k)}$ in the place of $F_{\mathsf M}$. We replace the factors one after the other. All other factors lie in $[0,1]$, and $\sum_\lambda\1_{E_\lambda}\le1$. So for all templates
\begin{equation}\label{eq:quotients}
\sum_\lambda\bigl|W_\lambda^{(k)}(\mathsf A)-W_\lambda(\mathsf A)\bigr|\le\frac{r_*}{k+1},
\end{equation}
where $r_*$ is the maximal number of elements of $\mathcal M_C$; it depends only on $K$.

\emph{Step 2. Overflows at the gates.} Let $B'\ge B_*$, and let $O$ be the event that in one of the graphs on $\Gamma_\pm^{\mathfrak t}$, for the gates that occur in \eqref{eq:typeweight}, there are more than $B'$ numbered clusters over some inner zone. This event depends only on the templates. Numbered clusters contain disjoint open paths of diameter at least $R$. So by \cref{lem:noarms} and the van den Berg--Kesten inequality $\PP(O)\le C(1-c)^{B'}$, where $C$ and $c$ depend on $H$ and $K$. Put
\[
\widetilde W_\lambda=\1_{O^{\mathrm c}}W_\lambda^{(k)} .
\]
Since $\sum_\lambda W_\lambda\le1$, \eqref{eq:quotients} gives
\begin{equation}\label{eq:truncatedweights}
\EE\sum_\lambda\bigl|\widetilde W_\lambda-W_\lambda\bigr|\le\frac{r_*}{k+1}+C(1-c)^{B'} .
\end{equation}
The number $B'$ and the event $O$ are used only for this approximation. The record, the overflows in \ref{R7} and the weights $W_\lambda$ are not changed.

\emph{Step 3. Linear combinations of output probabilities.} Expanding the product over $\mathcal M_C$ we see that $W_\lambda^{(k)}$ is a sum, with signs, of at most $(k+1)^{r_*}$ terms of the form
\[
\EE_C\Bigl[\1_{E_\lambda}\prod_{\mathsf M\in\mathcal M}\bigl(\1_{A_-\cap A_+}\,q_-\,q_+\,(1-q)^{j_{\mathsf M}}\bigr)(\mathsf M)\prod_{(\mathsf M,\pm)\in\mathcal M_C'}q_\pm(\mathsf M)\Bigr]
\]
with $\mathcal M\subseteq\mathcal M_C$ and $0\le j_{\mathsf M}<k$. We represent such a term with the help of independent copies of the unread edges. The first copy is used for the tables and for the events $A_\pm$ in the indicator functions $\1_{A_-\cap A_+}$. For every factor $q_-$ or $q_+$ of a gate we use a new copy for the edges with an endpoint over this gate, and the first copy for all other edges, and we require that $A_-$ or $A_+$ occurs. For every factor $1-q$ we use another new copy in the same way, and we require that $A_-$ and $A_+$ do not both occur; for these two tests the \emph{same} copy has to be used. Given the templates and the first copy, the requirements for different new copies are independent and have the probabilities $q_-$, $q_+$ and $1-q$. So the term is the conditional probability, given the templates, that all requirements are satisfied.

Consider the experiment whose graphs are the graphs $\mathsf G_V^{\mathfrak t}(C)$ and all graphs on $\Gamma_\pm^{\mathfrak t}$ that are needed here, with the corresponding copies, and with $B'$ as the bound for the number of numbered clusters. We include the graphs on $\Gamma_\pm^{\mathfrak t}$ for all gates that occur in \eqref{eq:typeweight}. Then the output determines whether $O$ occurs. If $O$ does not occur, it also determines whether the requirements are satisfied. For $E_\lambda$ this is seen as follows. If there is no overflow in the graph $\mathsf G_V^{\mathfrak t}(C)$, its output contains the exact numbers of its numbered clusters and the whole table. If there is an overflow, we only know that some inner zone contains more than $B'$ numbered clusters. Since $B'\ge B_*$, this is sufficient to see that $E_\lambda$ does not occur. So the term, multiplied by $\1_{O^{\mathrm c}}$, is the conditional probability that the output belongs to a certain set, and for different $\lambda$ these sets are disjoint. The number of all these experiments, for all types, all four zones and all terms, and their sizes are bounded by a constant that depends only on $H$, $K$, $k$ and $B'$.

\emph{Step 4. Conclusion.} We apply \cref{thm:period} to these experiments, with a number $\eta'>0$. Since $\tau_{\pm t}$ preserves the law of the templates, \eqref{eq:truncatedweights} holds for the shifted templates as well. So the left side of \eqref{eq:weightshift} is at most
\[
\frac{2r_*}{k+1}+2C(1-c)^{B'}+(k+1)^{r_*}\eta' .
\]
We choose first $k$, then $B'$ and finally $\eta'$ such that this is at most $\varepsilon$.
\end{proof}

\begin{proof}[Proof of \cref{prop:exceptions}]
\emph{Step 1. Reasons for an exception.} Let $\alpha=\delta/3$. Then the square root of a product of four numbers in $[1-\alpha,1+\alpha]$ differs from $1$ by at most $\delta$. Let $\sigma$ be safe, $x\notin\mathcal B(\sigma)$ and $h'=h\pm t\1_x$ with $1\le t\le T$. If $(\sigma,h)$ is exceptional at $x$, one of the following is true.
\begin{enumerate}[label=(X\arabic*)]
\item\label{X1} One of the four zones at $x$ has an overflow.
\item\label{X2} There is a neighbour $u$ of $x$ such that $\abs{h_u-h_x-kL}\le T$ for some $k\in\Z$, or $\abs{s-s'}\le T$ for two sections $s,s'$ of listed cells over adjacent pieces $c\subseteq\mathsf U(x)$ and $c'\subseteq\mathsf U(u)$; or the distance of $h_x$ from $L\Z$ is at most $T$.
\item\label{X3} Neither \ref{X1} nor \ref{X2} is true, and $\abs{W_C(h')/W_C(h)-1}>\alpha$ for one of the four zones $C$ at $x$ and one of the two signs.
\end{enumerate}
Indeed, suppose that neither \ref{X1} nor \ref{X2} is true. Then the conditions in \ref{R7} do not involve $h_x$, and the conditions in \ref{R3} are the same for $h$ and $h'$. So $h'\in\mathsf H(\sigma)$, and in \eqref{eq:productweights} only the weights of the four zones at $x$ change.

\emph{Step 2. Events near a given place.} Let $x\in F$ and $z\in\Z$. For every type $\mathfrak t\in\mathcal T$ we consider the sets that were defined above for the reference height $z$, and the following events.
\begin{enumerate}[label=(Z\arabic*)]
\item\label{Z1} For one of the four zones $C$ at $x$ and some $V$ that contains a vertex over $C$, the graph $\mathsf G_V^{\mathfrak t}(C)$ has more than $B_*$ numbered clusters over some inner zone.
\item\label{Z2} The condition in \ref{X2} is satisfied for the heights $h_u=\phi_u+(b+m_u)L$ and the listed cells of the type.
\item\label{Z3} For one of the four zones $C$ at $x$ and one of the two signs the following is true. All gates in $\mathcal M_C$ are rejected, and $A_\pm(\mathsf M)$ occurs for all $(\mathsf M,\pm)\in\mathcal M_C'$. Moreover there is $\lambda$ such that $E_\lambda$ occurs and
\[
\bigl|W_\lambda(\mathsf A')-W_\lambda(\mathsf A)\bigr|>\alpha W_\lambda(\mathsf A),
\]
where $\mathsf A'$ arises from $\mathsf A$ if the template of the large column $\mathsf U(x)$ is shifted by $t$ or $-t$, according to the sign.
\end{enumerate}
Let $\mathsf F_x(z)$ be the union of these events over all $\mathfrak t\in\mathcal T$. We do not require that $\mathfrak t$ is the type of the configuration. We choose $C_*$ so large, depending on $H$ and $K$, that all edges on which these events depend satisfy the condition in \cref{lem:firstapproach}; here we use that $T<L$.

Now let $\sigma$ be safe and $x\notin\mathcal B(\sigma)$, let $(\sigma,h)$ be exceptional at $x$, and let $z=z_x$ be the height in \cref{lem:firstapproach}. We claim that $\mathsf F_x(z_x)$ occurs. Let $\mathfrak t$ be the type of the configuration at $x$ with the reference height $z_x$. In the cases \ref{X1} and \ref{X2} the events \ref{Z1} and \ref{Z2} occur for $\mathfrak t$. Consider the case \ref{X3}, and let $\lambda$ be the family of the actual tables for the zone $C$. Then $W_C(h)=W_\lambda(\mathsf A)$. Since \ref{X2} is not true, the starting height $h_x\pm t$ is not reduced modulo $L$, and the order relations in \ref{Y4} do not change. So the same type $\mathfrak t$, with the same far sets, describes the situation for $h'$. The read edges and the offsets are prescribed relative to $h_x$. Hence $W_C(h')=W_\lambda(\mathsf A')$. Moreover the gates in $\mathcal M_C$ are rejected, and both events $A_-$ and $A_+$ occur for the accepted gates. So \ref{Z3} occurs for $\mathfrak t$.

\emph{Step 3. Probabilities.} Under $\PP$ and for a fixed type $\mathfrak t$ we estimate the three events. For \ref{Z1} we use again that the number of disjoint open paths of diameter at least $R/2$ in a region of bounded size is at least $i$ with probability at most $(1-c)^i$. So \ref{Z1} has probability at most $C(1-c)^{B_*}$, with constants that depend only on $H$ and $K$. For \ref{Z2} we use that, given the offsets and all other phases, $h_x$ is uniformly distributed on $L$ consecutive integers, and that only a bounded number of comparisons occurs. So the probability is at most $C(T+1)/L$.

For \ref{Z3} we fix $C$ and the sign. Let $\mathcal L$ be the event that all gates in $\mathcal M_C$ are rejected and that $A_\pm(\mathsf M)$ occurs for all $(\mathsf M,\pm)\in\mathcal M_C'$. Then
\begin{equation}\label{eq:exactweight}
\PP(\mathcal L\cap E_\lambda\mid\mathsf A)=W_\lambda(\mathsf A).
\end{equation}
Indeed, if we first average over the acceptance variables, every gate in $\mathcal M_C$ contributes the factor $F_{\mathsf M}$. The tables and the numbers $F_{\mathsf M}$ do not depend on the edges with an endpoint over an accepted gate. If we average over these edges next, every pair in $\mathcal M_C'$ contributes the factor $q_\pm$, since for a given accepted gate only one sign occurs in $C$. What remains is \eqref{eq:typeweight}. Whether the inequality in \ref{Z3} is true depends only on $\mathsf A$ and $\lambda$. So by \eqref{eq:exactweight} and \eqref{eq:weightshift} the event in \ref{Z3}, for given $C$ and a given sign, has the probability
\begin{equation}\label{eq:ratiobound}
\EE\sum_\lambda W_\lambda(\mathsf A)\,\1\bigl\{\abs{W_\lambda(\mathsf A')-W_\lambda(\mathsf A)}>\alpha W_\lambda(\mathsf A)\bigr\}\le\frac1\alpha\,\EE\sum_\lambda\bigl|W_\lambda(\mathsf A')-W_\lambda(\mathsf A)\bigr|\le\frac\varepsilon\alpha .
\end{equation}
There may be families $\lambda$ for which the quotient $W_\lambda(\mathsf A')/W_\lambda(\mathsf A)$ is not close to $1$, because $W_\lambda(\mathsf A)$ is extremely small. But such a family occurs only with the probability $W_\lambda(\mathsf A)$, and this is exactly what is needed in \eqref{eq:ratiobound}.

Altogether we have
\begin{equation}\label{eq:threeerrors}
\PP\bigl(\mathsf F_x(z)\bigr)\le\mathfrak n\Bigl(C(1-c)^{B_*}+C\,\frac{T+1}{HR(p)}+\frac{8\varepsilon}\alpha\Bigr),
\end{equation}
where $\mathfrak n$, $C$ and $c$ depend only on $H$ and $K$. The first term comes from the overflows \ref{Z1}, the second one from the changes \ref{Z2} in the order of the sections, and the third one from the weights \ref{Z3} of the four zones, for two signs.

\emph{Step 4. The choice of the parameters.} The number $C_*$, and hence $\alpha_0$ in \cref{lem:firstapproach}, depend only on $H$ and $K$. We first choose $B_*$ and $\varepsilon$ such that the first and the third term in \eqref{eq:threeerrors}, including the factor $\mathfrak n$, are at most $q\alpha_0/3$. Then \cref{lem:weightshift} gives numbers $T$ and $R_0$, and for $R(p)\ge R_0$ a number $t\le T$. Finally we enlarge $R_0$ such that $T<L$ and such that the second term is at most $q\alpha_0/3$ for $R(p)\ge R_0$. Then $\PP(\mathsf F_x(z))\le q\alpha_0$ for all $x$ and $z$. If $\sigma$ is safe, $\abs{z_x}\le N-C_*L$ for all $x\in F$. So by Step~2 the event in \eqref{eq:exceptions} is contained in the event of \cref{lem:firstapproach}, and its probability is at most $q^{\abs F}$.
\end{proof}

\subsection{The order of the constants and the role of \texorpdfstring{$p$}{p}}\label{sec:choices}

We collect the order in which the parameters are chosen.
\begin{enumerate}[label=\arabic*.]
\item $J=100$, $\Lambda=10^4+1$ and the other absolute constants of \cref{sec:geometry,sec:gates}.
\item The numbers $\varepsilon_1$ and $\rho$ that are required by the reconstruction theorem, \cref{thm:reconstruction}, for $a=100$.
\item The number $\varrho$ in \cref{prop:sparse}, then $H$, then $K$.
\item The numbers $\delta$ and $q$ in \cref{prop:exceptions}.
\item $C_*$, $\alpha_0$, $\alpha$, then $B_*$ and $\varepsilon$, then the numbers $k$, $B'$ and $\eta'$ in the proof of \cref{lem:weightshift}, and then $T$.
\item The lower bound $R_0$ for $R$. Since $R(p)\to\infty$ as $p\downarrow p_{\mathrm c}$, it determines the number $p_1$ in \cref{thm:main}.
\item For given $p\in(p_{\mathrm c},p_1)$, the number $t\le T$, and then the lower bound for $N$.
\end{enumerate}

\para{Where it is used that $p$ is close to $p_{\mathrm c}$.} The numbers in items 1 to 5 do not depend on $p$, because all estimates that are used for their choice are uniform in $p\in(p_{\mathrm c},\bar p]$ if lengths are measured in units of $R(p)$. Only after $T$ has been found do we choose $p$, so close to $p_{\mathrm c}$ that $R(p)\ge R_0$. This is essential at two places, and both times $T$ is compared with the side length $L=HR(p)$ of a cell. In \eqref{eq:jointshift} a starting height that is shifted by at most $T$ must not leave its interval of length $L$, except with a small probability. The second term in \eqref{eq:threeerrors} bounds the probability that a shift by $t\le T$ changes the order of the sections. In all other places it is enough that $R(p)$ is larger than a constant, for simple reasons like rounding.

\para{What happens for $p$ close to one.} Then $R(p)=1$ by \cref{rem:pbar}, and there is no room for a step $t$ that is small compared with $R(p)$. So \cref{prop:exceptions} says nothing, because its assumption $R(p)\ge R_0$ is not satisfied. The argument cannot be saved by another choice of the scale, because its conclusion would be wrong. It is instructive to see which statement is missing. The definitions in \cref{sec:gates,sec:weights} make sense, and \cref{prop:weights} is true, for every $p$ and with every even integer in the place of $R(p)$, if $H$ and $K$ are large and then $N$ is large. \Cref{sec:reconstruction} does not contain $p$ at all. What is needed in between is a joint property: with a probability close to one the record $\sigma$ is safe, the origin does not belong to $\mathcal B(\sigma)$, \emph{and} the height at the origin can be moved by $t$ and by $-t$ at a small price, that is, $(\sigma,h)$ is not exceptional at the origin. Close to $p_{\mathrm c}$ this follows from \cref{prop:sparse,lem:safe,prop:exceptions}, for a suitable $t$. For $p$ close to one the same joint event has a small probability, whatever $t$ and the scale are. This can be deduced directly from the rigidity of the interface, by the following inequality.

\begin{proposition}[Cheap steps and localisation]\label{prop:nocheapstep}
Let $p_{\mathrm c}<p<1$, let an even integer be used in the place of $R(p)$, and let $H$, $K$ and $N$ be so large that \cref{prop:weights} holds. Let $\delta\in(0,1)$, and let $\mathcal G_0$ be the event that $\sigma$ is safe and $0\notin\mathcal B(\sigma)$. Then for all integers $t\ge1$
\begin{equation}\label{eq:nocheapstep}
\mu\bigl(\mathcal G_0\text{ occurs and }(\sigma,h)\text{ is not exceptional at }0\bigr)\le\frac{\mu(\abs{b(0)}\ge t)}{(1-\delta)^2},
\end{equation}
where the exceptions are those of \cref{def:exceptional} for the step $t$. Moreover, with probability at least $\mu(\mathcal G_0)-\EE_\mu\abs{b(0)}/(1-\delta)^2$ the event $\mathcal G_0$ occurs and $(\sigma,h)$ is exceptional at $0$ for \emph{all} steps $t\ge1$ at the same time.
\end{proposition}

\begin{proof}
Let $\mathcal M$ be the set of all pairs $(\sigma,h)$ with $\mu(\sigma,h)>0$ for which the event in \eqref{eq:nocheapstep} occurs. By \cref{prop:weights} the number $b(0)-h_0$ is a function of $\sigma$ if $\sigma$ is safe. So $b(0)$ is a function $b(\sigma,h)$ of such a pair. We map $(\sigma,h)\in\mathcal M$ to $(\sigma,h')$, where $h'=h+t\1_0$ if $b(\sigma,h)\ge0$ and $h'=h-t\1_0$ if $b(\sigma,h)<0$. Since $(\sigma,h)$ is not exceptional at $0$,
\[
\mu(h'\mid\sigma)\ge(1-\delta)^2\mu(h\mid\sigma)>0 .
\]
In particular $(\sigma,h')$ occurs with positive probability, and $b(\sigma,h')=b(\sigma,h)\pm t$. In the first case $b(\sigma,h')\ge t$, and in the second case $b(\sigma,h')\le-1-t$. So the sign of $b(\sigma,h')$ tells us which of the two cases we have, and then $h$ is determined by $h'$. Hence the map is injective, and
\[
(1-\delta)^2\mu(\mathcal M)\le\sum_{(\sigma,h)\in\mathcal M}\mu(\sigma,h')\le\mu\bigl(\abs{b(0)}\ge t\bigr).
\]
For the second statement we sum \eqref{eq:nocheapstep} over $t$ and use $\sum_{t\ge1}\mu(\abs{b(0)}\ge t)=\EE_\mu\abs{b(0)}$.
\end{proof}

For $F=\{0\}$ the event in \eqref{eq:exceptions} is that $\mathcal G_0$ occurs and $(\sigma,h)$ is exceptional at $0$. By \eqref{eq:nocheapstep} its probability is at least
\[
\mu(\mathcal G_0)-\frac{\mu(\abs{b(0)}\ge t)}{(1-\delta)^2},
\]
and by \cref{thm:known} the second term is small if $p$ is close to one. So, for $p$ close to one, \eqref{eq:exceptions} can be true with small numbers $\delta$ and $q$ only if $\mu(\mathcal G_0)$ is small as well, and then it says nothing about typical configurations. Suppose, on the other hand, that for some $p$ close to one and with some even integer in the place of $R(p)$ the statements of \cref{prop:sparse,lem:safe} were true with a small number $\varrho$. Then $\mu(\mathcal G_0)\ge1-\sum_{d\ge1}(2d+1)^2\varrho^d-o(1)$ as $N\to\infty$, and this is close to one. So for every $t\ge1$ a typical pair $(\sigma,h)$ would be exceptional at the origin, and \eqref{eq:exceptions} would be false if $\delta$ and $q$ are small. This is the precise meaning of the statement that for $p$ close to one no step is cheap. It concerns typical configurations. For special configurations a step may be cheap; see the example for the solid-on-solid model in \cref{sec:ideapclose}.

\section{Charges and the proof of the main results}\label{sec:conclusion}

In this section we study the conditional law of the heights given a safe record with the help of the unitary operators that move a single height by $t$. Their joint spectral distribution defines a random field of \emph{charges} on $\Z^2$ with values in the circle. For every safe record the product structure of the weights gives this field an exact symmetry. \Cref{prop:exceptions} shows that large charges are rare; this is true on average over the records, and not for every single record. An abstract theorem, \cref{thm:reconstruction}, then says that the charge at the origin, multiplied by two, can be predicted from the charges at other places. This implies that the law of the height at the origin is spread out, and we can deduce \cref{thm:main,thm:local} and \cref{cor:order}. The proof of \cref{thm:reconstruction} contains no percolation and is given in \cref{sec:reconstruction}.

\subsection{The charges of the interface}\label{sec:charges}

Let $\TT=\R/\Z$ and let $\norm u_{\TT}$ be the distance of $u\in\TT$ from $0$. Let $\sigma$ be a safe record. Consider the finite set $\mathsf V_n=\{x\in\Z^2:\abs x\le n\}$ and the Hilbert space $\ell^2(\Z^{\mathsf V_n})$ of complex functions of $h=(h_x)_{x\in\mathsf V_n}$. Let
\[
\psi(h)=\psi_\sigma(h)=\mu(h\mid\sigma)^{1/2}.
\]
This is a unit vector with finite support. Let $t$ be the integer from \cref{prop:exceptions}. For $x\in\mathsf V_n$ define the unitary operator $T_x$ by $(T_x\varphi)(h)=\varphi(h-t\1_x)$. These operators commute. Their joint spectral measure with respect to $\psi$ is the law of a random element $Q=(Q_x)_{x\in\mathsf V_n}$ of $\TT^{\mathsf V_n}$, which is determined by its characteristic function
\begin{equation}\label{eq:charge}
\begin{split}
\chi(f)&=\EE_\sigma\exp\Bigl(2\pi i\sum_xf(x)Q_x\Bigr)\\
&=\Bigl\langle\psi,\prod_xT_x^{f(x)}\psi\Bigr\rangle=\sum_h\psi(h)\,\psi(h+tf),\qquad f\in\Z^{\mathsf V_n};
\end{split}
\end{equation}
the last sum does not change if $f$ is replaced by $-f$. More generally $\norm{G(T)\psi}^2=\EE_\sigma\abs{G(Q)}^2$ for bounded functions $G$ on $\TT^{\mathsf V_n}$, where $G(T)$ is defined by the spectral theorem. We call $Q_x$ the \emph{charge} at $x$. We extend functions $f$ by $0$ to $\Z^2$.

\begin{definition}[Separated families]\label{def:separated}
Let $a\ge1$ be an integer. Functions $f_1,\dots,f_r:\Z^2\to\Z$ with finite support are \emph{$a$-separated} if for every square $\{x:\abs{x-y}\le a\}$, $y\in\Z^2$, at most one of them is not constant on this square.
\end{definition}

\begin{lemma}[Exact sign changes]\label{lem:signs}
Let $f_1,\dots,f_r$ be $a$-separated functions, $a\ge1$, that vanish outside $\mathsf V_n$. Then for all $\epsilon_i\in\{-1,1\}$ the random vectors $\bigl(\sum_xf_i(x)Q_x\bigr)_{1\le i\le r}$ and $\bigl(\epsilon_i\sum_xf_i(x)Q_x\bigr)_{1\le i\le r}$ have the same law in $\TT^r$.
\end{lemma}

\begin{proof}
It is enough to show $\chi(g+l)=\chi(g-l)$ if $g$ and $l$ are integer combinations of disjoint subfamilies of $f_1,\dots,f_r$; then the characteristic functions of the two random vectors agree. Replacing $h$ by $h+tg$ in \eqref{eq:charge} and using $\chi(f)=\chi(-f)$ we have
\[
\chi(g-l)=\chi(l-g)=\sum_h\psi(h+tg)\,\psi(h+tl).
\]
By \cref{prop:weights}, $\psi(h)^2$ is a constant times a product of functions $\mathsf w_V(h|_V)\ge0$ of the following kinds: the weights of zones in $\mathcal Z_0(\sigma)$, where $V=\mathcal V(C)$ consists of four points around a crossing; indicator functions for the conditions \ref{R3}, where $V$ consists of two neighbours; and indicator functions for the conditions \ref{R7}. The latter prescribe all differences of the heights in a set $\mathcal V(C)$. Since $C$ is connected, $\mathcal V(C)$ is a connected subset of $\Z^2$. So it is equivalent to prescribe the differences $h_u-h_{u'}$ for all pairs of neighbours $u,u'\in\mathcal V(C)$, and we can choose indicator functions for which $V$ consists of two neighbours. Thus all sets $V$ are contained in squares of radius one, although the zone $C$ may be large. The weight $W_C(h)$ has been defined only for $h\in\mathsf H(\sigma)$, and there it is a function of the differences of the four heights. We extend this function by zero to those differences that do not occur in $\mathsf H(\sigma)$. This does not change the product, because the indicator functions vanish outside $\mathsf H(\sigma)$.

Each function $\mathsf w_V$ is invariant if the same integer is added to all coordinates. This is also true if $V$ contains points outside $\mathsf V_n$, where the heights are fixed: there we regard $\mathsf w_V$ first as a function of all coordinates in $V$, and we use that $g$ and $l$ vanish outside $\mathsf V_n$, so that they vanish on all of $V$ if they are constant on $V$. By separation at least one of the functions $g,l$ is constant on $V$. If $g$ is constant on $V$, then
\[
\mathsf w_V(h)\,\mathsf w_V(h+tg+tl)=\mathsf w_V(h+tg)\,\mathsf w_V(h+tl),
\]
because both sides are equal to $\mathsf w_V(h)\,\mathsf w_V(h+tl)$; the same is true if $l$ is constant on $V$. Multiplying over all $V$, taking square roots and summing over $h$ we obtain $\chi(g+l)=\chi(l-g)$.
\end{proof}

\para{Large charges are rare.} The charge at $x$ is close to zero if the law of the heights hardly changes when $h_x$ is moved by $t$. So the following lemma is a consequence of \cref{prop:exceptions}.

\begin{lemma}\label{lem:largecharges}
Let $\delta,q\in(0,1)$ be as in \cref{prop:exceptions} and $\varepsilon_1>0$. For every set $F$ of points $x$ with $\abs x\le n/2$ and mutual distances larger than $40$
\begin{equation}\label{eq:largecharges}
\EE_\mu\Bigl[\1\{\sigma\text{ safe},\ F\cap\mathcal B(\sigma)=\emptyset\}\,\PP_\sigma\bigl(\norm{Q_x}_{\TT}>\varepsilon_1\text{ for all }x\in F\bigr)\Bigr]\le\Bigl(\frac{\delta^2+q}{8\varepsilon_1^2}\Bigr)^{\abs F}.
\end{equation}
\end{lemma}

\begin{proof}
Since $\abs{1-e^{2\pi iu}}\ge4\norm u_{\TT}$, the conditional probability in \eqref{eq:largecharges} is at most
\[
(16\varepsilon_1^2)^{-\abs F}\,\EE_\sigma\prod_{x\in F}\abs{1-e^{2\pi iQ_x}}^2=(16\varepsilon_1^2)^{-\abs F}\Bigl\|\prod_{x\in F}(1-T_x)\psi\Bigr\|^2 .
\]
Let $F\cap\mathcal B(\sigma)=\emptyset$. Then every factor in \eqref{eq:productweights} depends on at most one of the coordinates $h_x$, $x\in F$. So, if all other coordinates are fixed, $\psi(h)$ is a product $\prod_{x\in F}\psi_x(h_x)$ of nonnegative functions. If $\psi$ vanishes for all values of the coordinates in $F$, there is nothing to estimate. Otherwise the sum over the coordinates in $F$ of the square of $\prod_{x\in F}(1-T_x)\psi$ is the product of the sums
\begin{equation}\label{eq:onecoordinate}
\sum_l\bigl(\psi_x(l)-\psi_x(l-t)\bigr)^2 .
\end{equation}
Pairs $\{l,l-t\}$ for which both values are zero do not contribute. For all other pairs we estimate the difference by means of the larger one of the two values, which is positive; note that \cref{def:exceptional} refers only to heights $h$ with positive probability. If $\psi_x(l)$ is the larger one, then
\[
(\psi_x(l)-\psi_x(l-t))^2\le\psi_x(l)^2\bigl(\delta^2+\1\{(\sigma,h)\text{ with }h_x=l\text{ is exceptional at }x\}\bigr),
\]
and similarly in the other case. Every $l$ is used at most twice. If $\psi(h)>0$, then it depends only on the function $\psi_x$ and on $h_x$ whether $(\sigma,h)$ is exceptional at $x$. So \eqref{eq:onecoordinate} is at most $2\sum_l\psi_x(l)^2(\delta^2+\1\{\text{exceptional}\})$, and altogether
\[
\Bigl\|\prod_{x\in F}(1-T_x)\psi\Bigr\|^2\le2^{\abs F}\,\EE_\mu\Bigl[\prod_{x\in F}\bigl(\delta^2+\1\{(\sigma,h)\text{ is exceptional at }x\}\bigr)\Bigm|\sigma\Bigr].
\]
We take the expectation over $\sigma$, expand the product, and apply \eqref{eq:exceptions} to subsets of $F$. This gives $2^{\abs F}(\delta^2+q)^{\abs F}$.
\end{proof}

The bound \eqref{eq:largecharges} is an estimate for the mean over $\sigma$. For a single record it need not be true, even if $\sigma$ is safe and $\mathcal B(\sigma)=\emptyset$. Suppose, for instance, that all phases $\phi_u$ have the same value. Then the differences of neighbouring heights are multiples of $L$, and by \ref{R3} they are determined by $\sigma$. Together with \ref{R1} this fixes all heights. So $\mathsf H(\sigma)$ has only one element, $\psi_\sigma$ is concentrated in one point, and $\chi(f)=0$ for all $f\ne0$. This means that the charges are independent and uniformly distributed on $\TT$.

Such a record can indeed be safe with $\mathcal B(\sigma)=\emptyset$. To see this, let all phases be equal to $L/2$, and let the offsets that matter be zero. Let all edges between the heights $0$ and $1$ be closed, and for every $e\in\mathcal E_n$ also all edges with an endpoint over the first candidate $\mathsf M_{e,1}$, both in the configuration and in the copies $Z^\pm$ for this gate; let all other edges be open. Then $\Disc$ occurs, and the first candidate of every $e\in\mathcal E_n$ is accepted. Every ordinary cell $v$ for which $U_v$ lies entirely above or entirely below the height $\frac12$ is good, because $U_v$ meets at most one tube, the axes of the small columns do not meet the tubes, and after the removal of the isolated vertices over the gate the graph on $U_v$ is connected. So, away from the ring, all cells of the shell and all listed cells have base heights of absolute value at most $CJL$. Hence $\sigma$ is safe, and $\mathcal B(\sigma)=\emptyset$ if $K$ is large. Since only finitely many variables matter, the record $\sigma$ has a positive probability.

It is sufficient to have the bound for the mean, because the record will be a part of the data $\mathcal A$ in the following theorem, and the theorem is applied to the law of the charges that is averaged over the records.

\para{The reconstruction theorem.} The following theorem contains no reference to percolation. Let $a\ge1$ be an integer. Let $Q=(Q_x)_{x\in\Z^2}$ be a random field with values in $\TT$, and let $\mathcal A$ be further random data on the same probability space. Assume the following.
\begin{enumerate}[label=(Q\arabic*)]
\item\label{Q1} \emph{Exact sign changes.} Conditionally on $\mathcal A$, for all $a$-separated functions $f_1,\dots,f_r:\Z^2\to\Z$ with finite support and all $\epsilon_i\in\{-1,1\}$ the vectors $(\sum_xf_i(x)Q_x)_{i\le r}$ and $(\epsilon_i\sum_xf_i(x)Q_x)_{i\le r}$ have the same law in $\TT^r$.
\item\label{Q2} \emph{Sparse exceptions.} There is a random set $\mathfrak D$ of pairs $(z,d)$, $z\in\Z^2$, $d\in\{1,2,\dots\}$, which is a function of $\mathcal A$, such that with $E=\bigcup_{(z,d)\in\mathfrak D}\{x:\abs{x-z}\le d\}$ we have
\begin{equation}\label{eq:sparse}
\PP\bigl((z_i,d_i)\in\mathfrak D\ (i\le k),\ x_l\notin E\text{ and }\norm{Q_{x_l}}_{\TT}>\varepsilon_1\ (l\le j)\bigr)\le\rho^{\,j+d_1+\dots+d_k}
\end{equation}
for all distinct pairs $(z_i,d_i)$ and all points $x_1,\dots,x_j$ with mutual distances larger than $a$; $j=0$ and $k=0$ are allowed.
\end{enumerate}

\begin{theorem}[Reconstruction of a missing charge]\label{thm:reconstruction}
For every $a\ge1$ there are $\varepsilon_1,\rho>0$ and $C_a<\infty$ such that the following holds if \ref{Q1} and \ref{Q2} are satisfied. For every $n\ge1$ there is a measurable function $g_n$ with $\abs{g_n}=1$ of the charges $Q_x$, $0<\abs x\le n$, such that
\begin{equation}\label{eq:reconstruction}
\EE\,\bigl|g_n-e^{4\pi iQ_0}\bigr|^2\le\frac{C_a}{\log(2+n)} .
\end{equation}
\end{theorem}

\begin{remark}\label{rem:finite}
In the proof, \ref{Q1} and \ref{Q2} are used only for functions with support in $\{\abs x\le n\}$ and for points $x_l$ and squares that meet this set. So it is enough that the charges $Q_x$ are defined for $\abs x\le n$ and that the assumptions hold there. In the construction one can then put $Q_x=0$ for $\abs x>n$. We do not claim that the field which is extended in this way satisfies \ref{Q1} in the whole plane. But this is not needed: in \cref{sec:reconstruction} only those local estimates are used whose regions are contained in $\{\abs x\le n\}$, and the region of a local estimate contains the regions of all estimates from which it is derived.
\end{remark}

The following consideration explains the statement. Suppose for a moment that the charges are real numbers, and that they are the divergence of a family of independent symmetric random currents on the edges of $\Z^2$, all with the same finite positive variance. Then \ref{Q1} holds for real functions $f_i$ as well, and the variance of $\sum_xf(x)Q_x$ is the variance of a current times the sum of $\abs{f(x)-f(y)}^2$ over all edges. Choose a function $f$ with $f(0)=1$ and $f(x)=0$ for $\abs x\ge n$ for which this sum is of order $1/\log n$. Then $-\sum_{x\ne0}f(x)Q_x$ is a good prediction of $Q_0$. For charges with values in the circle the product $f(x)Q_x$ has no meaning, unless $f(x)$ is an integer. So one has to choose real representatives of the charges. Where all charges are small, there is an obvious choice. But large charges do occur, although they are rare, and the sum of many small charges may be large. Then the representatives have to be corrected. This is done by an induction over a rapidly increasing sequence of scales. In this construction we can control the representatives only up to multiples of $\frac12$, and this is the reason why we predict $2Q_0$ and not $Q_0$.

\para{Consequences for the heights.} We now apply the theorem to the charges of the interface.

\begin{proposition}\label{prop:chargefield}
Let $H$ and $K$ be chosen as in \cref{sec:choices}, and let $p_{\mathrm c}<p<p_1$. There is a constant $C$ that depends on $p,H,K$ such that for all large $N$ the following holds. For every safe record $\sigma$ there is a number $\epsilon(\sigma)\ge0$ with
\begin{equation}\label{eq:epsilonsigma}
\EE_\mu\bigl[\epsilon(\sigma)\1\{\sigma\text{ safe}\}\bigr]\le\frac C{\log N}
\end{equation}
and
\begin{equation}\label{eq:atomsigma}
\mu(l-2t<h_0\le l\mid\sigma)\le2\,\epsilon(\sigma)^{1/2}\qquad\text{for all }l\in\Z .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1. The data.} Let $n'=\floor{n/4}$. Choose $\sigma$ according to its law under $\mu(\cdot\mid\sigma\text{ safe})$. Given $\sigma$, choose $\mathfrak D$ according to the conditional law, given $\sigma$, of the set $\mathfrak D$ in \cref{prop:sparse}, and choose $Q=(Q_x)_{x\in\mathsf V_n}$ according to the spectral measure of $\psi_\sigma$, independently of $\mathfrak D$ given $\sigma$. Let $\mathcal X$ be the event that some $x\in\mathcal B(\sigma)$ with $\abs x\le n'$ is not covered by the squares $\{y:\abs{y-u}\le d\}$, $(u,d)\in\mathfrak D$. By \cref{prop:sparse}(b) it has probability at most $\varrho^{6n}$ for large $N$, since $n\le N^{1/12}$. If $\mathcal X$ occurs, we add the pair $(0,3n)$ to $\mathfrak D$. Let $\mathcal A=(\sigma,\mathfrak D)$.

\emph{Step 2. Assumption \ref{Q1}} holds for functions with support in $\mathsf V_n$ by \cref{lem:signs}, for every $a\ge1$; here we may condition on $\mathcal A$ instead of $\sigma$, because $Q$ and $\mathfrak D$ are independent given $\sigma$. We use $a=100$.

\emph{Step 3. Assumption \ref{Q2}.} Let $(z_i,d_i)$, $i\le k$, and $x_1,\dots,x_j$ be as in \ref{Q2}, $\abs{x_l}\le n'$. By construction $\mathcal B(\sigma)\cap\{\abs x\le n'\}\subseteq E$. So by the Cauchy--Schwarz inequality the probability in \eqref{eq:sparse} is at most
\[
\PP\bigl((z_i,d_i)\in\mathfrak D\text{ for all }i\bigr)^{1/2}\,\PP\bigl(x_l\notin\mathcal B(\sigma)\text{ and }\norm{Q_{x_l}}_{\TT}>\varepsilon_1\text{ for all }l\bigr)^{1/2}.
\]
Let $d_1+\dots+d_k=s$ and $\beta=(\delta^2+q)/(8\varepsilon_1^2)$. The record is safe with probability at least $\frac12$. So by \cref{lem:largecharges} the second probability is at most $2\beta^j$. We claim that the first one is at most $4\varrho^{s/2}$. By \cref{prop:sparse}(a) the original set $\mathfrak D$ contains all pairs with probability at most $2\varrho^s$. If this is not the case, one of the pairs, say $(z_1,d_1)$, is the pair $(0,3n)$ that has been added. Then $\mathcal X$ occurs and the original set contains the other pairs, and by the Cauchy--Schwarz inequality this has probability at most $(\varrho^{6n}\cdot2\varrho^{s-3n})^{1/2}\le2\varrho^{s/2}$. So the probability in \eqref{eq:sparse} is at most
\[
(4\varrho^{s/2})^{1/2}(2\beta^j)^{1/2}=\sqrt8\,\varrho^{s/4}\beta^{j/2}.
\]
If $\varrho$ is so small that $\varrho^{1/4}\le\rho/4$, and $\delta$ and $q$ are so small that $\beta^{1/2}\le\rho/4$, this is at most $\rho^{\,j+s}$, except in the trivial case $j=k=0$.

\emph{Step 4. Conclusion.} By \cref{thm:reconstruction} and \cref{rem:finite}, applied with $n'$ instead of $n$, there is a function $g$ of the charges $Q_x$, $0<\abs x\le n'$, with $\abs g=1$ and
\[
\EE\abs{g(Q)-e^{4\pi iQ_0}}^2\le\frac{C}{\log(2+n')}\le\frac{C'}{\log N},
\]
because $n'\ge cN^{1/12}$. Put $\epsilon(\sigma)=\EE_\sigma\abs{g(Q)-e^{4\pi iQ_0}}^2$. Then \eqref{eq:epsilonsigma} holds. Let $U=g(T)$ be the corresponding unitary operator, a function of the operators $T_x$ with $x\ne0$. By the spectral theorem
\[
\norm{U\psi-T_0^2\psi}^2=\epsilon(\sigma).
\]
For $l\in\Z$ let $\Pi_l$ be the multiplication with $\1\{h_0\le l\}$, which is an orthogonal projection. It commutes with $T_x$ for $x\ne0$ and hence with $U$. So
\[
\norm{\Pi_lU\psi}=\norm{\Pi_l\psi}=\mu(h_0\le l\mid\sigma)^{1/2},\qquad\norm{\Pi_lT_0^2\psi}=\mu(h_0+2t\le l\mid\sigma)^{1/2}.
\]
The difference of these two norms is at most $\epsilon(\sigma)^{1/2}$ in absolute value, and the sum is at most $2$. Therefore
\[
\mu(h_0\le l\mid\sigma)-\mu(h_0\le l-2t\mid\sigma)\le2\,\epsilon(\sigma)^{1/2}.\qedhere
\]
\end{proof}

\subsection{Proof of the main results}\label{sec:mainproof}

\begin{proof}[Proof of \cref{thm:main}]
Let $H$, $K$, $T$ and $R_0$ be chosen as in \cref{sec:choices}. They do not depend on $p$. By \cref{thm:scale} we have $R(p)\to\infty$ as $p\downarrow p_{\mathrm c}$. So there is $p_1\in(p_{\mathrm c},\bar p]$ such that $R(p)\ge R_0$ for $p_{\mathrm c}<p<p_1$. This is the number $p_1$ of the theorem. Fix a $p$ in this interval. Only now \cref{prop:exceptions} gives the step $t=t(p)\in\{1,\dots,T\}$. In the rest of the proof constants may depend on $p$.

Let $N$ be large. If the record $\sigma$ is safe, then $b(0)-h_0$ is a function of $\sigma$ by \cref{prop:weights}. So for every $j\in\Z$, by \eqref{eq:atomsigma}, \cref{lem:safe}, the Cauchy--Schwarz inequality and \eqref{eq:epsilonsigma},
\[
\mu(b(0)=j)\le\mu(\sigma\text{ is not safe})+\EE_\mu\bigl[\1\{\sigma\text{ safe}\}\,2\epsilon(\sigma)^{1/2}\bigr]\le CN^{-1/2}+\frac C{\sqrt{\log N}}\le\frac{C'}{\sqrt{\log N}} .
\]
For the remaining finitely many $N\ge2$ we enlarge the constant. This is the first statement in \eqref{eq:mainrough}. An interval of length $2c\sqrt{\log N}$ contains at most $2c\sqrt{\log N}+1$ integers. So we can choose $c>0$ so small that the probability that $b(0)$ lies in such an interval is at most $\frac12$ for all large $N$. Taking the interval whose centre is the mean of $b(0)$, we see that $b(0)$ differs from its mean by at least $c\sqrt{\log N}$ with probability at least $\frac12$. So the variance is at least $\frac{c^2}2\log N$. For the remaining finitely many $N\ge2$ the variance is positive, because $b(0)=-N$ if all edges of $\Lambda_N$ are closed, and $b(0)=0$ if exactly the edges between points of height at most $0$ are open; so \eqref{eq:mainrough} holds for these $N$ with a smaller constant. The same proof applies to $t(0)$, because $t(0)-h_0$ is a function of $\sigma$ as well; for the finitely many small $N$ note that $t(0)=N$ if all edges are closed, and $t(0)=1$ if exactly the edges between points of height at least $1$ are open.
\end{proof}

\begin{proof}[Proof of \cref{thm:local}]
Let $p_{\mathrm c}<p<p_1$. Constants may depend on $p$, $H$ and $K$. The total variation distance is at most one. So, if $C_p$ is large, \eqref{eq:local} is true for $M\ge\sqrt{\log N}$ and for bounded $N$. Hence we may assume that $N$ is large and $M\le\sqrt{\log N}$.

\emph{Step 1. Outer connections.} We reveal the states of all edges that do not belong to $\mathsf E_M$; let $\mathcal G$ be the $\sigma$-algebra generated by them. Let $\mathcal H_M$ be the event that, by open paths without edges of $\mathsf E_M$, some vertex of $[-M,M]^3$ is connected with a vertex with label $\Bt$, and some vertex of $[-M,M]^3$ is connected with a vertex with label $\Tp$. The two vertices may be different. Suppose that $\Disc$ occurs, but $\mathcal H_M$ does not. Then no states of the edges in $\mathsf E_M$ can produce an open path between two different labels: such a path would use an edge of $\mathsf E_M$, and its parts before the first and after the last visit of $[-M,M]^3$ would show that $\mathcal H_M$ occurs. So on the complement of $\mathcal H_M$ the conditional law under $\mu$, given $\mathcal G$, of the edges in $\mathsf E_M$ is the product law. Consequently
\begin{equation}\label{eq:outer}
\bigl\|\mu|_{\mathsf E_M}-\PP_p|_{\mathsf E_M}\bigr\|_{\mathrm{TV}}\le\mu(\mathcal H_M)\le\mu\Bigl(\max_{\abs x\le M}b(x)\ge-M\text{ and }\min_{\abs x\le M}t(x)\le M\Bigr).
\end{equation}

\emph{Step 2. The height $h_0$ lies in a short interval.} Let $m=M/L+2J+1$, and let $\sigma$ be a safe record. Define
\[
\varrho(\sigma)=\max\bigl\{\abs{z_w-h_0}:h\in\mathsf H(\sigma),\ w\in S(\sigma,h)\text{ over some }q(a)\text{ with }\abs a\le m\bigr\}.
\]
Suppose that the event on the right side of \eqref{eq:outer} occurs. By \cref{lem:reading}(iv) there are cells $w,w'\in S$ over small columns $q(a)$ with $\abs a\le m$ and
\[
z_w\ge-M-2JL,\qquad z_{w'}\le M+2JL .
\]
Hence $\abs{h_0}\le M+2JL+\varrho(\sigma)$. Given $\sigma$, every value of $h_0$ has a probability of at most $2\epsilon(\sigma)^{1/2}$, by \eqref{eq:atomsigma}. So
\begin{align*}
\mu(\mathcal H_M)&\le\mu(\sigma\text{ is not safe})+\EE_\mu\Bigl[\1\{\sigma\text{ safe}\}\,\bigl(2M+4JL+2\varrho(\sigma)+1\bigr)\,2\epsilon(\sigma)^{1/2}\Bigr]\\
&\le CN^{-1/2}+C\,\EE_\mu\bigl[\1\{\sigma\text{ safe}\}(M+1+\varrho(\sigma))^2\bigr]^{1/2}\,\EE_\mu\bigl[\1\{\sigma\text{ safe}\}\,\epsilon(\sigma)\bigr]^{1/2}.
\end{align*}
By \eqref{eq:epsilonsigma} the last factor is at most $C/\sqrt{\log N}$. It remains to show
\begin{equation}\label{eq:rhomoment}
\EE_\mu\bigl[\1\{\sigma\text{ safe}\}\,\varrho(\sigma)^2\bigr]\le C(M+1)^2 .
\end{equation}

\emph{Step 3. The second moment of $\varrho$.} If $h,h'\in\mathsf H(\sigma)$, the differences $h_u-h_0$ and $h_u'-h'_0$ differ by at most $2\abs uL$, because the numbers $k_{uu'}$ are fixed. So $\varrho(\sigma)$ is at most $C(M+1)$ larger than the maximum of $\abs{z_w-h_0}$ for the actual heights. The number $h_0$ is the base height of a cell of $S$ over $\mathsf U(0)$. Let $s$ be the largest number for which there is a mark $(a',s)\in\mathfrak m$ that covers, in the sense of \cref{lem:marks}(b), some $a$ with $\abs a\le m+K$; if there is none, let $s=0$. Outside the exceptional event in \cref{lem:marks}(b) we can apply this lemma with $s+1$ in place of $s$. Since $S\subseteq\widehat P$, we get
\[
\abs{z_w-h_0}\le CL(s+1+m+K)\le C(s+M+1)
\]
for all $w\in S$ over $q(a)$ with $\abs a\le m$. By \cref{lem:marks}(a)
\[
\EE[s^2]\le\sum_{s'\ge1}s'^2\,C(m+K+C_1s')^2e^{-s'}\le C(M+1)^2 .
\]
On the exceptional event, whose probability is at most $Ce^{-cN}$, we use $\abs{z_w-h_0}\le4N$. This proves \eqref{eq:rhomoment}, and \eqref{eq:local} follows.

\emph{Step 4. Consequences.} Every finite set of edges is contained in $\mathsf E_M$ for some $M$. So the finite-dimensional distributions of $\mu_N$ converge to those of $\PP_p$.
\end{proof}

The factor $M+1$ in \eqref{eq:local} comes from the number of possible positions of the interface for which both clusters reach the window. The length of this interval of positions depends on the record, and it need not be independent of $\epsilon(\sigma)$. This is why we use the Cauchy--Schwarz inequality in Step~2; the bound \eqref{eq:epsilonsigma} for the mean of $\epsilon(\sigma)$ fits to it, since the atoms are bounded by multiples of $\epsilon(\sigma)^{1/2}$.

\begin{proof}[Proof of \cref{cor:order}]
Fix $p\in(p_{\mathrm c},p_1)$ and $y\in\Z^2$. For large $N$ and $z\in\Z$ let $u_N(z)=\mu_N((y,z)\in X)$ and $v_N(z)=\mu_N((y,z)\in Y)$.

\emph{Step 1. Monotonicity.} Let $\alpha'$ be the label in Step~4 of the proof of \cref{lem:differences}, and let $\alpha''$ be the label $\alpha$ shifted upwards by one. Then $\alpha\le\alpha'\le\alpha''$, and the reflection $z\mapsto1-z$ with an exchange of $\Bt$ and $\Tp$ maps $\alpha'$ to $\alpha$. So the probabilities that $(y,z)$ is joined to a vertex with the label $\Bt$, under the conditional laws that belong to $\alpha$, $\alpha'$ and $\alpha''$, are $u_N(z)$, $v_N(1-z)$ and $u_N(z-1)$, respectively. By Step~2 in the proof of \cref{lem:lattice} such a probability does not decrease if the label is replaced by a larger one. Hence
\begin{equation}\label{eq:shift}
u_N(z)\le v_N(1-z)\le u_N(z-1)\qquad(z\in\Z).
\end{equation}
In particular $u_N$ is nonincreasing.

\emph{Step 2. Neighbouring heights.} We claim that $u_N(z-1)-u_N(z)\to0$ as $N\to\infty$, for every $z$. Let $\varepsilon>0$. For $n\ge1$ let
\[
S^-=\{(y,z-k):1\le k\le n\},\qquad S^+=\{(y,z+k):0\le k<n\}.
\]
For large $M$ let $\mathcal U$ be the event that the configuration inside the cube $[-M,M]^3$ has the following two properties. First, all points of $S^-\cup S^+$ that are connected with the boundary of the cube are connected with each other. Secondly, in each of the sets $S^-$ and $S^+$ the proportion of the points that are connected with the boundary of the cube differs from $\theta(p)$ by at most $\varepsilon$. By the ergodic theorem for vertical shifts and by the uniqueness of the infinite cluster we have $\PP_p(\mathcal U)\ge1-\varepsilon$, if first $n$ and then $M$ is chosen large. So $\mu_N(\mathcal U)\ge1-2\varepsilon$ for all large $N$, by \cref{thm:local}.

Let $N>M$, and suppose that $\Disc$ and $\mathcal U$ occur. Every point of $S^-\cup S^+$ that belongs to $X$ is connected with the boundary of the cube inside the cube. So, if $X$ contains a point of $S^-\cup S^+$ at all, it contains exactly those that are connected with the boundary of the cube. In both cases the proportions of the points of $S^-$ and of $S^+$ that belong to $X$ differ by at most $2\varepsilon$. Taking expectations we see that the mean of $u_N$ over the heights in $S^-$ exceeds its mean over the heights in $S^+$ by at most $4\varepsilon$. Since $u_N$ is nonincreasing, $u_N(z-1)$ is at most the first mean, and $u_N(z)$ is at least the second one. This proves the claim.

\emph{Step 3. Conclusion.} By \eqref{eq:shift} and Step~2 the differences $v_N(1-z)-u_N(z)$ and $u_N(1-z)-u_N(z)$ tend to zero. So $v_N(1-z)-u_N(1-z)\to0$, and since $z$ is arbitrary, $v_N-u_N\to0$ at every height. It remains to show that $u_N(z)+v_N(z)\to\theta(p)$. Let $x=(y,z)$ and $\abs x<M<N$, and let $\mathcal V_M$ be the event that $x$ is connected with the boundary of $[-M,M]^3$ inside this cube. If $x\in X\cup Y$, then $\mathcal V_M$ occurs. If $\mathcal V_M$ occurs and $x\notin X\cup Y$, then $x$ belongs to a neutral cluster whose diameter is at least $M-\abs x$. By \cref{lem:neutralclusters}, applied to $\alpha$ with $m=1$ and to the set of all cells, this has probability at most $Ce^{-cM}$, where $C$ and $c$ may depend on $p$ and $x$, but not on $M$ and $N$. With \cref{thm:local} we obtain
\[
\PP_p(\mathcal V_M)-Ce^{-cM}\le\liminf_{N\to\infty}\bigl(u_N(z)+v_N(z)\bigr)\le\limsup_{N\to\infty}\bigl(u_N(z)+v_N(z)\bigr)\le\PP_p(\mathcal V_M).
\]
Since $\PP_p(\mathcal V_M)\to\theta(p)$ as $M\to\infty$, the claim follows.
\end{proof}

\section{Proof of the reconstruction theorem}\label{sec:reconstruction}

In this section we prove \cref{thm:reconstruction}. Apart from the notions that were introduced before this theorem in \cref{sec:charges}, the section can be read independently of the rest of the paper. The field $Q$, the data $\mathcal A$, the random set $\mathfrak D$ and the union $E$ of the squares are as in \ref{Q1} and \ref{Q2}. We call the squares $B(z,d)=\{x\in\Z^2:\abs{x-z}\le d\}$ with $(z,d)\in\mathfrak D$ \emph{discs}.

\para{Plan of the proof.} We choose real numbers $Y_x$ that represent the charges $Q_x$ modulo $\frac12$. If $f$ is a real function that is equal to $1$ on a large square around $0$ and decreases slowly to $0$, then $Y(f)=\sum_xf(x)Y_x$ contains the charge at the origin with weight one. Suppose that $Y(f)$ is small with high probability. Then $2Q_0$ is close, modulo $1$, to $-2$ times the sum of the other terms, and these can be computed from the charges at $x\ne0$. This is the prediction that we are looking for.

If we choose for $Y_x$ the representatives of smallest absolute value, then $Y(f)$ need not be small. There are rare places where the charge is not small, and it may also happen that many small charges add up. We therefore correct $Y$ step by step on the scales $L_1<L_2<\dots$, where $L_{i+1}$ is about $L_i^{1.9}$. At step $i$ we use two kinds of functions on scales slightly smaller than $L_{i+1}$. The functions $S_y$ in \eqref{eq:TxSx} and the functions $G_y$ in \eqref{eq:Gy} are equal to $1$ on a square with centre $y$ and decrease slowly to $0$ around it; $G_y$ belongs to a slightly larger scale than $S_y$. Where $Y(S_y)$ is not small, the number $Y(G_y)$ turns out to be close to a multiple of $\frac12$, except for events that are much rarer. We subtract this multiple at one point. Two things have to be shown: that the places where $Y(S_y)$ is not small become rarer and rarer, and that the numbers $Y(G_y)$ at these places are indeed close to multiples of $\frac12$.

It is essential here that the functions decrease slowly. The sum of $Y_x$ over all points of a square is in general not close to a multiple of $\frac12$. For example, let the charges be the divergence, modulo $1$, of a family of independent symmetric random currents on the edges of $\Z^2$ with the values $\pm s$, where $0<4s<\varepsilon_1$. Then \ref{Q1} and \ref{Q2} are satisfied with $\mathfrak D=\emptyset$. The sum of the charges in a square is the sum of the currents through its boundary. These are many independent random variables, and so the sum is spread out over the circle if the square is large. If, however, the sum is replaced by $Y(f)$ with a slowly decreasing function $f$, every current $\pm s$ is multiplied by a small difference $f(x)-f(y)$, and the result is small with a high probability.

The main tool is the exact symmetry \ref{Q1}. It allows us to change the sign of the charges in a square without changing anything outside a slightly larger square, not even the total charge of this square modulo $1$.

\Cref{sec:moments} contains a calculus for local estimates and a bound for high moments of $Y(f)$. In \cref{sec:probes} we show that $\abs{Y(f)}$ exceeds a fixed small threshold only with a probability that is a large negative power of the scale. \Cref{sec:parity} deals with the effect of the corrections by $\frac12$ on the symmetry \ref{Q1}. The induction over the scales and the conclusion are in \cref{sec:induction}.

\subsection{Local estimates and moments}\label{sec:moments}

We fix the numbers
\[
b=10^{-2},\qquad\gamma=10^{-5},\qquad A=10^4,\qquad k=10^{10}.
\]
Let $L_1$ be a large integer and $L_{i+1}=\ceil{L_i^{1.9}}$ for $i\ge1$. The constants are chosen in the following order. First an auxiliary number $\varepsilon>0$ is chosen small, then $L_1$ is chosen large, and finally $\varepsilon_1$ and $\rho$ are chosen small. Constants $C,c$ may depend on $a$ and on the numbers above, but not on $L_1$, on the index $i$ of the scale and on $\varepsilon,\varepsilon_1,\rho$; $C_k$ indicates that the dependence on $k$ matters. We say that a quantity is \emph{negligible} (at the scale $L$) if it is at most $L^{-B}$ for every fixed $B$, if $L_1$ is large enough, depending on $B$.

For a set $D\subset\Z^2$ and $u\ge0$ let $D^{+u}=\{x:\dist(x,D)\le u\}$. For finite $D$ we write $Q(D)=\sum_{x\in D}Q_x\in\TT$, and $Q_D=(Q_x)_{x\in D}$.

\begin{lemma}[Changing signs in a square]\label{lem:flip}
Let $U\subset D\subset\Z^2$ be finite sets with $U^{+2a}\subseteq D$, and let $V$ be a finite set that is disjoint from $D$. Then, conditionally on $\mathcal A$, the random vectors $(Q_U,Q_V,Q(D))$ and $(-Q_U,Q_V,Q(D))$ have the same law.
\end{lemma}

\begin{proof}
It is enough to compare characteristic functions. Let $f_1:\Z^2\to\Z$ vanish outside $U$ and let $f_2=m\1_D+f'$, where $m\in\Z$ and $f'$ vanishes outside $V$. If $f_1$ is not constant on a square $B(y,a)$, this square meets $U$ and is contained in $D$, and $f_2$ is constant on it. So $f_1,f_2$ are $a$-separated, and by \ref{Q1} the sums $\sum_x(f_1+f_2)(x)Q_x$ and $\sum_x(-f_1+f_2)(x)Q_x$ have the same conditional law.
\end{proof}

We say that a function of the charges $Q_x$, $x\in U$, is \emph{odd} or \emph{even} if it changes its sign or does not change, respectively, when all these charges are replaced by their negatives.

\para{Local estimates.} Our estimates have to be stable under multiplication, if they concern disjoint regions. The following calculus takes care of this. All random variables below are functions of $\mathcal A$ and of finitely many charges, and they are bounded.

\begin{definition}[Local estimates]\label{def:cost}
A \emph{local estimate} $U\cost_Dc$ consists of a finite set $D\subset\Z^2$, its \emph{region}, a number $c\ge0$, its \emph{cost}, and a random variable $U\ge0$ that is a function of $\mathcal A$ and $Q_D$. The valid local estimates are those that can be obtained by finitely many applications of the following rules.
\begin{enumerate}[label=(C\arabic*)]
\item\label{C1} $\1\{(z,d)\in\mathfrak D\}\cost_{B(z,d)}\rho^d$, and $\1\{x\notin E,\ \norm{Q_x}_{\TT}>\varepsilon_1\}\cost_{B(x,a)}\rho$. Moreover $c\cost_\emptyset c$ for constants $c\ge0$.
\item\label{C2} If $U_i\cost_{D_i}c_i$ and $\lambda_i\ge0$ for $i\le m$, then $\sum\lambda_iU_i\cost_D\sum\lambda_ic_i$ for every $D\supseteq\bigcup D_i$.
\item\label{C3} If $U_i\cost_{D_i}c_i$ for $i\le m$ and the sets $D_i$ are pairwise disjoint, then $\prod U_i\cost_{\bigcup D_i}\prod c_i$.
\item\label{C4} Let $V\cost_Dc$, and let $U\ge0$ be a function of $\mathcal A$ and $Q_D$ such that $\EE[UW]\le\EE[VW]$ for every bounded $W\ge0$ that is a function of $\mathcal A$ and of charges outside $D$. Then $U\cost_Dc$.
\end{enumerate}
\end{definition}

In particular $U\cost_Dc$ if $V\cost_Dc$ and $0\le U\le V$, \emph{provided that $U$ is a function of $\mathcal A$ and $Q_D$}. This condition has to be checked every time the rule is used. It does not follow from $U\le V$, and it may be necessary to enlarge the region by \ref{C2} before the rule can be applied.

\begin{lemma}\label{lem:cost}
If $U_i\cost_{D_i}c_i$, $1\le i\le m$, and the sets $D_i$ are pairwise disjoint, then $\EE\prod_iU_i\le\prod_ic_i$.
\end{lemma}

\begin{proof}
We use induction on the total number of steps in the derivations of the $m$ estimates. Consider the last step in the derivation of one of them, say the first one. If \ref{C2} was used, we expand the sum. If \ref{C3} was used, we replace $U_1$ by its factors, whose regions are disjoint from each other and from the other regions. If \ref{C4} was used, we may replace $U_1$ by $V$, because $W=\prod_{i\ge2}U_i$ is a function of $\mathcal A$ and of charges outside $D_1$. If all estimates are given by \ref{C1}, the claim follows from \eqref{eq:sparse}: discs with disjoint regions are different, and points $x_l$ with disjoint regions have distance larger than $a$.
\end{proof}

If $U\cost_D0$, then $U=0$ almost surely by this lemma. Two simple consequences will be used all the time. Let $U\cost_Dc$, $V\cost_Dc'$ and $0<\theta<1$. Then $U^\theta V^{1-\theta}\cost_Dc^\theta c'^{1-\theta}$. If $c,c'>0$, this follows from the inequality between the weighted arithmetic and geometric means of $U/c$ and $V/c'$; if $c=0$ or $c'=0$, then $U^\theta V^{1-\theta}=0$ almost surely. Secondly, let $U_i$ be real random variables that are functions of $\mathcal A$ and $Q_D$, and suppose that $\abs{U_i}^s\cost_{D}c_i^s$ for some $s\ge1$. Then
\begin{equation}\label{eq:minkowski}
\Bigl|\sum_iU_i\Bigr|^s\cost_D\Bigl(\sum_ic_i\Bigr)^s,
\end{equation}
by the convexity of $u\mapsto\abs u^s$; the terms with $c_i=0$ vanish almost surely. So the $s$-th roots of costs behave like norms. Here it is important that the variables $U_i$ themselves, with their signs, are functions of $\mathcal A$ and $Q_D$, and not only their absolute values.

\para{Truncation.} A large disc may make many places exceptional at the same time. We therefore estimate most quantities only in the absence of large discs. For $h\ge0$ and $D\subset\Z^2$ let
\[
\vartheta_h(D)=\1\{\text{there is no }(z,d)\in\mathfrak D\text{ with }d>h\text{ and }B(z,d)\cap D\ne\emptyset\}.
\]
This is a function of $\mathcal A$. It is nonincreasing in $D$ and nondecreasing in $h$. Let $D,D'$ be finite, $0\le U\le M$, $U\vartheta_h(D)\cost_{D'}c$ and $h'\ge h$. If
\begin{equation}\label{eq:relaxmeasurable}
U\,\vartheta_{h'}(D)\text{ is a function of }\mathcal A\text{ and of the charges in }D'\cup D^{+2h'},
\end{equation}
then
\begin{equation}\label{eq:relax}
U\,\vartheta_{h'}(D)\cost_{D'\cup D^{+2h'}}c+M\sum_{h<d\le h'}\abs{D^{+d}}\,\rho^d .
\end{equation}
Indeed, a disc $B(z,d)$ with $h<d\le h'$ that meets $D$ has its centre in $D^{+d}$ and is contained in $D^{+2h'}$, and
\[
U\,\vartheta_{h'}(D)\le U\,\vartheta_h(D)+M\sum_{h<d\le h'}\ \sum_{z\in D^{+d}}\1\{(z,d)\in\mathfrak D\}.
\]
So \eqref{eq:relax} follows from \ref{C1}, \ref{C2} and \ref{C4}. The condition \eqref{eq:relaxmeasurable} cannot be omitted. If $\vartheta_h(D)=0$ and $\vartheta_{h'}(D)=1$, the hypothesis does not tell us on which charges $U$ depends. In all applications below $U$ itself is a function of $\mathcal A$ and of the charges in $D'\cup D^{+2h'}$. If $h$ is at least a small power of $L$ and $M$, $\abs D$, $h'$ are at most a fixed power of $L$, the additional cost is negligible.

\para{Lifts.} For $u\in\TT$ let $[u]$ be the representative of $u$ in $(-\frac12,\frac12)$ if $u\ne\frac12$, and $[\frac12]=0$. Put $c_{0,x}=[Q_x]$ and $h_0=a+2$. For $i\ge1$ a \emph{lift} of level $i$ is a family
\[
Y^{(i)}_x=\sum_{j=0}^ic_{j,x},\qquad c_{1,x}=0,\quad c_{j,x}\in\tfrac12\Z\ \ (2\le j\le i).
\]
The numbers $c_{j,x}$ with $j\ge2$ are called \emph{corrections} of level $j$, and we put $h_j=L_j$ for $j\ge1$. Since $[Q_x]\equiv Q_x$ modulo $\frac12$, we have
\begin{equation}\label{eq:congruence}
Y_x^{(i)}\equiv Q_x\pmod{\tfrac12}.
\end{equation}
For a function $f$ with finite support let $Y^{(i)}(f)=\sum_xf(x)Y^{(i)}_x$.

For $0<r_1<r_2$ let the \emph{plateau function} $\mathsf P_x[r_1,r_2]$ be equal to $1$ on $B(x,r_1)$, equal to $0$ outside $B(x,r_2)$, and equal to $(\log r_2-\log\abs{y-x})/(\log r_2-\log r_1)$ at points $y$ with $r_1\le\abs{y-x}\le r_2$. At the level $i$ we use in particular
\begin{equation}\label{eq:gx}
g_x=g_x^{(i)}=\mathsf P_x[100L_i,L_i^{1+\gamma}].
\end{equation}

The lifts will be constructed inductively, such that the following statements hold. In (P2)--(P4) let $B_j(x)=B(x,100L_j^{1+\gamma})$ and $B_j^+(x)=B(x,110L_j^{1+\gamma})$.
\begin{enumerate}[label=(P\arabic*)]
\item\label{P1} For $2\le j\le i$ the correction $c_{j,x}$ is an odd function of the charges in $B(x,L_j)$; it satisfies $\abs{c_{j,x}}\le L_j^{3b/4}$; and the points $x$ with $c_{j,x}\ne0$ have mutual distances larger than $L_j/20$.
\item\label{P2} $\1\{c_{j,x}\ne0\}\,\vartheta_{L_j}(B_j(x))\cost_{B_j^+(x)}L_j^{-100}$ for $2\le j\le i$.
\item\label{P3} Let $1\le j\le i$, and let $g$ be a function with support in $B(x,10L_j^{1+\gamma})$, $\abs g\le1$ and Lipschitz constant at most $10/L_j$. Then
\[
\abs{Y^{(j)}(g)}^k\,\vartheta_{L_j}(B_j(x))\cost_{B_j^+(x)}L_j^{(b+3\gamma)k}.
\]
\item\label{P4} $\1\{\abs{Y^{(i)}(g_x^{(i)})}\ge\frac14\}\,\vartheta_{L_i}(B_i(x))\cost_{B_i^+(x)}L_i^{-A}$.
\end{enumerate}
Lipschitz constants refer to the maximum norm. Property \ref{P3} says that typical values of $Y^{(j)}(g)$ on the scale $L_j$ are at most a small power of $L_j$. Property \ref{P4} is the decisive one. It says that for a function on a slightly larger scale the value is below $\frac14$, except with a very small probability. We shall see in \cref{sec:induction} that all statements hold for $i=1$ if $\varepsilon_1$ and $\rho$ are small.

Assume now that the statements hold for some $i$, and write $L=L_i$, $Y=Y^{(i)}$. By \ref{P1} we have $\abs{Y_x}\le L$, and $Y_x$ is an odd function of the charges in $B(x,L)$. Let $s\mapsto[s]_{1/2}$ be the function on $\R$ with period $\frac12$ that is equal to $s$ for $\abs s<\frac14$ and equal to $0$ for $s=\frac14$. It has the following properties.
\begin{itemize}
\item $[s]_{1/2}$ depends only on $s$ modulo $\frac12$, and it is an odd function of $s$.
\item $\abs{[s]_{1/2}}\le\min(\frac14,\abs s)$, and $[s]_{1/2}=s$ if $\abs s<\frac14$.
\end{itemize}
If $s$ is not congruent to $\frac14$ modulo $\frac12$, then $[s]_{1/2}$ is the representative of $s$ modulo $\frac12$ in $(-\frac14,\frac14)$. For $s\equiv\frac14$ it is not a representative of $s$; the value $0$ has been chosen in order to have an odd function. We shall use only the two properties above.

For a point $x$ let $\bar g_x$ be a function with finite support and $\bar g_x=1$ on $B(x,100L)$, for instance $\bar g_x=g_x$. We call
\begin{equation}\label{eq:nx}
n_x=Y(\bar g_x)-[Y(\bar g_x)]_{1/2}
\end{equation}
the \emph{winding} at $x$. It vanishes if $\abs{Y(\bar g_x)}<\frac14$, and $\abs{n_x}\le2\abs{Y(\bar g_x)}$. For $\bar g_x=g_x$, \ref{P4} gives
\begin{equation}\label{eq:windingcost}
\1\{n_x\ne0\}\,\vartheta_L(B_i(x))\cost_{B_i^+(x)}L^{-A}.
\end{equation}
The truncation is a part of this estimate. Without it there is in general no local estimate with a small cost, whatever the region is: given that the support of $g_x$ is contained in a disc, the charges there need not be small, and the event $n_x\ne0$ may have a probability of order one.

The importance of these definitions comes from the following fact. Modulo $\frac12$, the number $Y(\bar g_x)$ is a function of $Q(B(x,50L))$ and of charges outside $B(x,49L)$, by \eqref{eq:congruence}. Hence
\begin{equation}\label{eq:readwinding}
[Y(\bar g_x)]_{1/2}\text{ is a function of }Q(B(x,50L))\text{ and of the charges outside }B(x,49L).
\end{equation}
So it does not change if the signs of all charges in a square $B(x,r)$ with $r\le48L$ are changed in the sense of \cref{lem:flip}.

\para{Moments on larger scales.} The next proposition extends the bound in \ref{P3} to larger scales.

\begin{proposition}[Moments]\label{prop:momentlemma}
Let \ref{P1}--\ref{P4} hold for $i$ and let $L=L_i$. Let $L^{1.1}\le r\le2L^2$, and let $f$ be a function with support in $B(z,r)$, $\abs f\le1$ and Lipschitz constant at most $1/r$. Then
\begin{equation}\label{eq:momentlemma}
\abs{Y(f)}^k\,\vartheta_L(B(z,2r))\cost_{B(z,3r)}\bigl(C_kL^{b+4\gamma+2/k}\bigr)^k\le r^{bk}.
\end{equation}
\end{proposition}

The bound is much smaller than what one would get by adding absolute values. It is almost the same on the scale $r$ as on the scale $L$. This is possible because of cancellations, which come from the symmetry. The difficulty is that we can use the symmetry only if the winding vanishes, and this is not always the case.

\begin{proof}
Let $\vartheta=\vartheta_L(B(z,2r))$ and $M=L^{b+3\gamma}$. In what follows $W\ge0$ is a function of $\mathcal A$ and of charges outside $B(z,3r)$. All squares that occur below are contained in $B(z,2r)$, and $\vartheta\le\vartheta_L(D)$ for $D\subseteq B(z,2r)$.

\emph{Step 1. A coarse grid.} For $x\in L\Z^2$ let $\varphi_x(y)=\prod_{m=1,2}(1-\abs{y_m-x_m}/L)^+$. Then $\sum_x\varphi_x=1$. Put $U_x=Y(\varphi_x)$ and $V_x=Y((f-f(x))\varphi_x)$. We have
\[
Y(f)=X+X',\qquad X=\sum_xf(x)U_x,\qquad X'=\sum_xV_x .
\]
Only $n\le C(r/L)^2\le CL^2$ points $x$ matter. By \ref{P3}, applied to multiples of $\varphi_x$ and $(f-f(x))\varphi_x$,
\begin{equation}\label{eq:UV}
\abs{U_x}^k\vartheta\cost C_kM^k,\qquad\abs{V_x}^k\vartheta\cost C_k(L/r)^kM^k ,
\end{equation}
with regions $B(x,110L^{1+\gamma})$. The variables $U_x$ and $V_x$ are odd functions of the charges in $B(x,2L)$.

Divide the points of $L\Z^2$ into a bounded number of classes such that the points of one class have mutual distances larger than $10L$. By \cref{lem:flip} the joint law of the variables $V_x$ for one class, of $W$ and of $\vartheta$ does not change if the signs of the $V_x$ are changed independently. So by Khintchine's inequality and convexity
\[
\EE\Bigl[W\vartheta\,\Bigl|\sum_xV_x\Bigr|^k\Bigr]\le C_k\EE\Bigl[W\vartheta\Bigl(\sum_xV_x^2\Bigr)^{k/2}\Bigr]\le C_kn^{k/2-1}\sum_x\EE\bigl[W\vartheta\abs{V_x}^k\bigr],
\]
where $x$ runs through one class. By \ref{C4}, \eqref{eq:UV} and $n(L/r)^2\le C$ we get $\abs{X'}^k\vartheta\cost C_kM^k$.

\emph{Step 2. An identity.} Write $y\sim x$ if $x,y\in L\Z^2$ and $\abs{x-y}\le6L$; this includes $y=x$. Let $x\in L\Z^2\cap\operatorname{supp}f$, let
\[
\Delta_x=\sum_{y\sim x}(f(y)-f(x))U_y ,
\]
and let $n_x$ be the winding for $\bar g_x=g_x$. We claim that for every bounded measurable function $F$
\begin{equation}\label{eq:coarseidentity}
\EE\bigl[W\vartheta\,U_x\,F(X-\Delta_x-f(x)n_x)\bigr]=0 .
\end{equation}
Indeed,
\[
X-\Delta_x-f(x)n_x=\sum_{y\not\sim x}f(y)U_y-f(x)\,Y\Bigl(g_x-\sum_{y\sim x}\varphi_y\Bigr)+f(x)\,[Y(g_x)]_{1/2} .
\]
The first sum is a function of charges outside $B(x,4L)$. The function $g_x-\sum_{y\sim x}\varphi_y$ vanishes on $B(x,5L)$, so the second term depends only on charges outside $B(x,4L)$ as well. For the third term we use \eqref{eq:readwinding}. Since $U_x$ is an odd function of the charges in $B(x,2L)$, \cref{lem:flip} with $U=B(x,2L)$ and $D=B(x,3L)$ shows that the left side of \eqref{eq:coarseidentity} is equal to its negative. Here we use that $x\in\operatorname{supp}f\subseteq B(z,r)$; so $W$ does not depend on the charges in $B(x,3L)$. We do not claim \eqref{eq:coarseidentity} for points $x$ far away from the support of $f$.

\emph{Step 3. Expansion.} We take $F(s)=s^{k-1}$ in \eqref{eq:coarseidentity}, multiply by $f(x)$, sum over $x\in L\Z^2\cap\operatorname{supp}f$ and expand; since all arguments of $F$ that occur are bounded, it does not matter that $F$ is not bounded. The terms that are linear in $\Delta_x$ are
\[
(k-1)X^{k-2}\sum_xf(x)U_x\Delta_x=-\frac{k-1}2X^{k-2}\sum_{x\sim y}(f(x)-f(y))^2U_xU_y ,
\]
where we have exchanged $x$ and $y$. In the last sum both orders of a pair occur, and only pairs with at least one point in $\operatorname{supp}f$ contribute. So, if we put
\begin{align*}
A_1&=\sum_{x\sim y}(f(x)-f(y))^2\abs{U_xU_y},\\
A_s&=\sum_x\abs{U_x}\abs{\Delta_x}^s\quad(s\ge2),\qquad B_s=\sum_x\abs{U_x}\abs{n_x}^s\quad(s\ge1),
\end{align*}
where $x$ runs through $L\Z^2\cap\operatorname{supp}f$ in $B_s$ and in $A_s$ for $s\ge2$, we obtain
\[
\EE[W\vartheta\abs X^k]\le C_k\,\EE\Bigl[W\vartheta\Bigl(A_1\abs X^{k-2}+\sum_{s=2}^{k-1}A_s\abs X^{k-1-s}+\sum_{s=1}^{k-1}B_s\abs X^{k-1-s}\Bigr)\Bigr].
\]
By Young's inequality one half of the left side absorbs the powers of $\abs X$, and
\begin{equation}\label{eq:young}
\EE[W\vartheta\abs X^k]\le C_k\sum_{s=1}^{k-1}\EE\bigl[W\vartheta\bigl(A_s^{k/(s+1)}+B_s^{k/(s+1)}\bigr)\bigr].
\end{equation}

\emph{Step 4. The regular terms.} By \eqref{eq:UV} and \eqref{eq:minkowski}, $\abs{\Delta_x}^k\vartheta\cost C_k(L/r)^kM^k$. The sum in $A_s$ has at most $Cn$ terms. By the rules in \cref{def:cost}, $A_s^{k/(s+1)}\vartheta$ has a cost of at most $C_k\bigl(n(L/r)^{\max(s,2)}M^{s+1}\bigr)^{k/(s+1)}\le C_kM^k$.

\emph{Step 5. The terms with winding.} Let $Z_x=(\abs{U_x}+\abs{n_x})\1\{n_x\ne0\}$ for $x\in L\Z^2\cap\operatorname{supp}f$; all sums in this step extend over these at most $n$ points. Since $s+1\ge2$, we have
\[
B_s^{k/(s+1)}\le\Bigl(\sum_xZ_x^{s+1}\Bigr)^{k/(s+1)}\le\Bigl(\sum_xZ_x^2\Bigr)^{k/2}.
\]
Here a direct application of H\"older's inequality would lose a power of $n$. Instead we use that the winding is sparse. From $\abs{n_x}\le2\abs{Y(g_x)}$, \ref{P3}, \eqref{eq:windingcost} and the rule for products of powers we get for integers $1\le m\le k/2$
\[
Z_x^{2m}\vartheta\cost C_kM^{2m}L^{-A(1-2m/k)}
\]
with region $B(x,110L^{1+\gamma})$. Divide these points into at most $CL^{2\gamma}$ classes such that the regions for points of the same class are disjoint. We expand $(\sum Z_x^2)^{k/2}$ for one class. A term with $q$ different points and exponents $2m_1,\dots,2m_q$ has a cost of at most $C_kM^kL^{-A(q-1)}$, because $\sum_l(1-2m_l/k)=q-1$. There are at most $C_kn^q$ such terms. Since $n\le CL^2$, the sum over $q$ is at most $C_knM^k$. By convexity, for the sum over all classes,
\[
\Bigl(\sum_xZ_x^2\Bigr)^{k/2}\vartheta\cost C_kL^{\gamma k}\,n\,M^k .
\]

\emph{Step 6. Conclusion.} By \eqref{eq:young} and \ref{C4}, and together with Step~1, the $k$-th root of the cost of $\abs{Y(f)}^k\vartheta$ is at most $C_kL^\gamma n^{1/k}M\le C_kL^{b+4\gamma+2/k}$. This is at most $r^b$ for large $L$, since $r\ge L^{1.1}$ and $4\gamma+2/k<b/10$.
\end{proof}

\begin{corollary}[The next scale]\label{cor:nextmoment}
Let \ref{P1}--\ref{P4} hold for $i$, and let $Y^{(i+1)}=Y^{(i)}+c_{i+1}$ with corrections $c_{i+1,x}$ that satisfy \ref{P1}. Then \ref{P3} holds for $j=i+1$.
\end{corollary}

\begin{proof}
Let $H=L_{i+1}$ and let $g$ be as in \ref{P3} for $j=i+1$. We apply \cref{prop:momentlemma} with $r=10H^{1+\gamma}\le2L^2$ to the function $g/(100H^\gamma)$. So the \emph{$k$-th root} of the cost of $\abs{Y^{(i)}(g)}^k\,\vartheta_L(B(x,20H^{1+\gamma}))$, with region $B(x,30H^{1+\gamma})$, is at most $100H^\gamma(10H^{1+\gamma})^b\le CH^{b+(1+b)\gamma}$. The corrections contribute at most $CH^{2\gamma+3b/4}$ to $\abs{Y^{(i+1)}(g)}$, since there are at most $CH^{2\gamma}$ of them in $B(x,10H^{1+\gamma})$. Since $b+(1+b)\gamma$ and $2\gamma+\frac{3b}4$ are smaller than $b+3\gamma$, both numbers are at most $\frac13H^{b+3\gamma}$. By \eqref{eq:minkowski} with $s=k$ we have the required estimate with the truncation $\vartheta_L(B(x,100H^{1+\gamma}))$ in place of $\vartheta_H(B(x,100H^{1+\gamma}))$. Finally we use \eqref{eq:relax} with $D=B(x,100H^{1+\gamma})$. The condition \eqref{eq:relaxmeasurable} is satisfied, because $Y^{(i+1)}(g)$ is a function of the charges in $B(x,11H^{1+\gamma})$. The additional cost is negligible, and the region is contained in $B(x,110H^{1+\gamma})$.
\end{proof}

\subsection{Small thresholds}\label{sec:probes}

In this subsection we assume that \ref{P1}--\ref{P4} hold for some $i$, and we write $L=L_i$, $Y=Y^{(i)}$. We consider functions whose gradient is so small that $Y(f)$ is typically close to zero, and we estimate the probability that $\abs{Y(f)}$ exceeds a fixed threshold. By \cref{prop:momentlemma} alone we cannot do this, because its bound grows with the scale. Instead we use exponential test functions, and the symmetry \ref{Q1} gives a differential inequality for their expectation.

\begin{definition}[Probes]\label{def:probe}
Let $K_0\ge1/\gamma$ be a sufficiently large absolute constant. A \emph{probe} (at the scale $L$) is a function $f:\Z^2\to\R$ with $\abs f\le1$ and with support in a square of radius $2L^2$ for which there are at least one and at most four points $z_m$, the \emph{centres} of $f$, such that
\begin{equation}\label{eq:probe}
\abs{f(x)-f(y)}\le\sum_m\frac{K_0}{(L^{1.78}+\abs{x-z_m})\,\log L}
\end{equation}
for all pairs of neighbours $x,y\in\Z^2$.
\end{definition}

For example, $\mathsf P_x[r_1,r_2]$ is a probe with centre $x$ if $L^{1.78}\le r_1$, $r_2\le2L^2$ and $\log(r_2/r_1)\ge10^{-3}\log L$, and so is the function $g_x^{(i+1)}$, because $K_0$ is large compared with $1/\gamma$. A function for which \eqref{eq:probe} holds with a larger constant is a multiple of a probe, if its support lies in a square of radius $2L^2$. We apply the results below to such functions after multiplication by a constant, which changes only the threshold. The condition on the support has to be checked separately each time; it is not a consequence of \eqref{eq:probe}.

For a set $D$ let $\widehat D=D^{+200L^{1+\gamma}}$.

\begin{proposition}[Many probes]\label{prop:manyprobes}
Let $\theta>0$. If $\varepsilon$ is small, depending on $\theta$, and $L_1$ is large, the following holds. Let $f_1,\dots,f_m$ be probes, $m\le L^{10A}$, with supports in a common square of radius $5L^2$, and let $D$ be the union of their supports. Then
\begin{equation}\label{eq:manyprobes}
\1\bigl\{\max_jY(f_j)\ge\theta\bigr\}\,\vartheta_L(\widehat D)\cost_{\widehat D^{+2L}}L^{-A+50}.
\end{equation}
\end{proposition}

It is important that the number $m$ of probes does not appear on the right side. The second result says that the probability is much smaller if we know in addition that there is no signal on a smaller scale. For $x\in\Z^2$ let
\begin{equation}\label{eq:TxSx}
T_x=\mathsf P_x[L^{1.78},L^{1.79}],\qquad S_x=\mathsf P_x[L^{1.81},L^{1.82}] .
\end{equation}

\begin{proposition}[No signal from small probes]\label{prop:nosignal}
Let $0<\theta<\frac18$ and $\eta=\theta/100$. If $\varepsilon$ is small, depending on $\theta$, and $L_1$ is large, the following holds. Let $f$ be a probe with one centre whose support lies in a square of radius $L^2$, and suppose that $\abs{f(x)-f(y)}\le K_0L^{-1.89}$ for all neighbours $x,y$. Let $\mathsf J$ be a set that contains $(\operatorname{supp}f)^{+100L}$ and lies in a square of radius $4L^2$, $\abs{\mathsf J}\le L^5$, and let $D$ be the union of the supports of $f$ and of all $S_x$, $x\in\mathsf J$. Then
\begin{equation}\label{eq:nosignal}
\1\bigl\{\abs{Y(f)}\ge\theta\text{ and }\abs{Y(S_x)}\le\eta\text{ for all }x\in\mathsf J\bigr\}\,\vartheta_L(\widehat D)\cost_{\widehat D^{+2L}}L^{-2A+200}.
\end{equation}
\end{proposition}

The improvement from $A$ to $2A$ is essential for the induction, because the next scale is $L^{1.9}$ and $2A-200>1.9A$.

\para{Identities.} We write $\alpha=(j,x)$ and $\beta=(j',y)$ for pairs of a level in $\{0,\dots,i\}$ and a point, and $h_\alpha=h_j$, $c_\alpha=c_{j,x}$, $f(\alpha)=f(x)$. So $Y(f)=\sum_\alpha f(\alpha)c_\alpha$, and $c_\alpha$ is an odd function of the charges in $B(x,h_\alpha)$. Let $\kappa,\tilde\kappa:\R^2\to[0,1]$ be even Lipschitz functions with $\kappa=1$ on $\{\abs u\le4\}$, $\kappa=0$ on $\{\abs u\ge6\}$, $\tilde\kappa=1$ on $\{\abs u\le12\}$ and $\tilde\kappa=0$ on $\{\abs u\ge16\}$. Put
\begin{equation}\label{eq:Deltaalpha}
\Delta_\alpha(f)=\sum_\beta\kappa_{\alpha\beta}\,(f(\beta)-f(\alpha))\,c_\beta,\qquad\kappa_{\alpha\beta}=\kappa\Bigl(\frac{x-y}{\max(h_\alpha,h_\beta)}\Bigr).
\end{equation}
For a scale $h\in\{h_0,h_1,\dots,h_i\}$ let $\Delta_{\alpha,\le h}(f)$ and $\Delta_{\alpha,<h}(f)$ be the sums over those $\beta$ with $h_\beta\le h$ and $h_\beta<h$. For $h\ge h_\alpha$ let
\[
O_{\alpha,h}(f,f')=c_\alpha\bigl(\Delta_{\alpha,\le h}(f)\,\Delta_{\alpha,\le h}(f')-\Delta_{\alpha,<h}(f)\,\Delta_{\alpha,<h}(f')\bigr),
\]
where the second product is replaced by $0$ if $h=h_\alpha$. So $\sum_{h\ge h_\alpha}O_{\alpha,h}(f,f')=c_\alpha\Delta_\alpha(f)\Delta_\alpha(f')$. Finally let
\[
\tilde\Delta_{\alpha,h}(f)=\sum_\beta\tilde\kappa\Bigl(\frac{x-y}{\max(h,h_\beta)}\Bigr)(f(\beta)-f(\alpha))\,c_\beta .
\]

\begin{lemma}[Identities]\label{lem:identities}
Let $f_1,\dots,f_m$ be functions with finite support, and write
\[
\mathbf X=(Y(f_j))_j,\qquad\Delta_\alpha=(\Delta_\alpha(f_j))_j,\qquad\tilde\Delta_{\alpha,h}=(\tilde\Delta_{\alpha,h}(f_j))_j,\qquad\mathbf f(\alpha)=(f_j(\alpha))_j .
\] Let $n_x$ be the winding \eqref{eq:nx} for some function $\bar g_x$ with $\bar g_x=1$ on $B(x,100L)$. Let $\alpha=(j,x)$, let $W$ be a bounded function of $\mathcal A$ and of charges outside $B(x,50L)$, and let $F:\R^m\to\R$ be bounded and measurable. Then
\begin{align}
\EE\bigl[W\,c_\alpha\,F\bigl(\mathbf X-\Delta_\alpha-\mathbf f(\alpha)n_x\bigr)\bigr]&=0,\label{eq:firstidentity}\\
\EE\bigl[W\,O_{\alpha,h}(f_j,f_{j'})\,F\bigl(\mathbf X-\tilde\Delta_{\alpha,h}-\mathbf f(\alpha)n_x\bigr)\bigr]&=0\qquad(h\ge h_\alpha).\label{eq:secondidentity}
\end{align}
\end{lemma}

\begin{proof}
In the coordinate that belongs to $f=f_j$ we have
\[
Y(f)-\Delta_\alpha(f)-f(\alpha)n_x=\sum_\beta\bigl[f(\beta)-\kappa_{\alpha\beta}(f(\beta)-f(\alpha))-f(\alpha)\bar g_x(y)\bigr]c_\beta+f(\alpha)\,[Y(\bar g_x)]_{1/2}.
\]
If $\abs{x-y}\le4\max(h_\alpha,h_\beta)$, then $\kappa_{\alpha\beta}=1$ and $\bar g_x(y)=1$, and the coefficient vanishes. All other $c_\beta$ depend on charges outside $B(x,3h_\alpha)$. The last term is described by \eqref{eq:readwinding}. Since $c_\alpha$ is an odd function of the charges in $B(x,h_\alpha)$ and $3h_\alpha\ge h_\alpha+2a$, \eqref{eq:firstidentity} follows from \cref{lem:flip} with $U=B(x,h_\alpha)$ and $D=B(x,3h_\alpha)$.

The product $O_{\alpha,h}(f_j,f_{j'})$ is an odd function of the charges in $B(x,7h)$. With $\tilde\kappa$ instead of $\kappa$ the coefficients vanish if $\abs{x-y}\le12\max(h,h_\beta)$, and the remaining $c_\beta$ depend on charges outside $B(x,11h)$. So we can argue in the same way.
\end{proof}

\para{Counting corrections.} Below we also have to consider the sums and the differences of two probes whose supports lie in a common square of radius $5L^2$. Such a function has at most eight centres, and its support need not lie in a square of radius $2L^2$. Therefore we call a function $f$ an \emph{extended probe} if $\abs f\le2$, if the support of $f$ lies in a square of radius $5L^2$, and if \eqref{eq:probe} holds with at least one and at most eight centres $z_m$. Probes are extended probes. For the function $f=0$ we may take any point as the centre; so the numbers $\omega_f(x)$ that are defined below are always positive.

Consider an extended probe $f$ with centres $z_1,z_2,\dots$ and let $r=L^{1.78}$. For a centre $z$ we divide the plane into the \emph{shells} $\{x:t\le r+\abs{x-z}<2t\}$ with $t=r,2r,4r,\dots$; only $O(\log L)$ of them come close to the supports of the functions considered. Let
\[
\omega(t)=\frac{C}{t\log L} .
\]
This is a bound for the contribution of the centre $z$ to the right side of \eqref{eq:probe} in the shell and at distance at most $50L$ from it, if $C$ is large. For a point $x$ we write $\omega_f(x)$ for the sum of these numbers over all centres of $f$. Two points at distance at most $20L$ lie in the same shell or in two neighbouring shells, if $L_1$ is large, because $t\ge L^{1.78}$.

\begin{lemma}[Number of corrections]\label{lem:counting}
Let $m\le L^{30A}$ extended probes with supports in a common square of radius $5L^2$ be given, and let $D$ be the union of their supports. There is an event $\Gamma_1$ with $\1_{\Gamma_1}\vartheta_L(\widehat D)\cost L^{-4A}$, region $\widehat D^{+2L}$, such that the following holds outside $\Gamma_1$ if $\vartheta_L(\widehat D)=1$. For every centre $z$ of one of these functions and every shell, the part of the shell in $D^{+70L}$ contains at most $C\varepsilon^2t^2$ points $x$ with $\abs{c_{0,x}}>\varepsilon$, and for $2\le j\le i$ and $h=L_j$ at most
\begin{equation}\label{eq:Nh}
N_h(t)=C\bigl(t^2h^{-40}+h^{2\gamma}\log^2L\bigr)
\end{equation}
points $x$ with $c_{j,x}\ne0$.
\end{lemma}

\begin{proof}
There are at most $L^{30A+1}$ pairs of a centre and a shell, and at most $C\log L$ levels. So it is enough to prove that the cost for one of them is negligible. Fix a shell and $h=L_j$ with $2\le j\le i$; the level $0$ is treated at the end. Let $x$ be a point of the shell in $D^{+70L}$, and let $B_j(x)=B(x,100h^{1+\gamma})$ and $B_j^+(x)=B(x,110h^{1+\gamma})$ as in \ref{P2}. Then $B_j^+(x)\subseteq D^{+70L+110L^{1+\gamma}}\subseteq\widehat D$. The estimate in \ref{P2} contains the truncation $\vartheta_h(B_j(x))$. This truncation is \emph{not} implied by $\vartheta_L(\widehat D)=1$, because a disc whose radius lies between $h$ and $L$ may meet $B_j(x)$. But if $\vartheta_L(\widehat D)=1$ and $\vartheta_h(B_j(x))=0$, then there is such a disc $B(z',d)$, and $\abs{x-z'}\le100h^{1+\gamma}+d$. Hence
\[
\1\{c_{j,x}\ne0\}\,\vartheta_L(\widehat D)\le\1\{c_{j,x}\ne0\}\,\vartheta_h(B_j(x))+\sum_{h<d\le L}\ \sum_{\abs{z'-x}\le100h^{1+\gamma}+d}\1\{(z',d)\in\mathfrak D\}.
\]
We count separately the points $x$ for which the first term on the right side is not zero and those for which the second one is not zero. The truncation $\vartheta_L(\widehat D)$ is used only for this classification. The discs $B(z',d)$ that occur are contained in $\widehat D^{+2L}$.

\emph{Points that are not close to a disc.} Consider first the points $x$ with $c_{j,x}\ne0$ and $\vartheta_h(B_j(x))=1$. Divide the plane into squares of side length $h$. Each of them contains a bounded number of corrections of level $j$. Call a square \emph{active} if it contains a point of the kind considered. By \ref{P2} the indicator function of this event has a cost of at most $Ch^{-98}$. Divide the squares into $J\le Ch^{2\gamma}$ classes such that the regions for the squares in one class are disjoint. In one class there are at most $C(1+t^2/(h^2J))$ squares, and for the number $\mathsf n$ of active ones
\[
e^{\mathsf n}=\prod\bigl(1+(e-1)\1\{\text{active}\}\bigr)\cost\exp\Bigl(C\Bigl(1+\frac{t^2}{h^2J}\Bigr)h^{-98}\Bigr).
\]
So the event $\mathsf n\ge C't^2h^{-40}/J+\log^2L$ has a cost of at most $C\exp(-\log^2L)$, which is negligible. Summation over the classes gives at most $\frac12N_h(t)$ points.

\emph{Points that are close to a disc.} For the other points $x$ there is a disc $B(z',d)$ with $h<d\le L$ and $\abs{x-z'}\le100h^{1+\gamma}+d$. One disc may affect many points. So we do not treat the points as if they were independent, but we count the discs and multiply by the number of points that a disc can affect. We group the discs according to $u\le d<2u$, $u=2^s$, $u\ge h/2$. A disc of this group affects at most $Cu^3$ points, since $h\le2u$ and $2+2\gamma<3$. Divide the plane into squares of side length $u$. Each square contains the centres of at most $2u\cdot u^2$ discs of the group, and all of them together affect at most $Cu^6$ points. By \ref{C1} the event that there is at least one such disc with centre in a given square has a cost of at most $Cu^3\rho^u$. At most $Ct^2$ squares matter. As above we see that the number of squares with such a disc is at most $C(t^2u^3\rho^u+\log^2L)$, except for an event of negligible cost; here a bounded number of classes is sufficient. We use this for $u\le\log^2L$. The event that there is a disc with $\log^2L\le d\le L$ near $D$ has a negligible cost, by \ref{C1} and a sum over all such discs. So, except for an event of negligible cost, the number of points close to discs is at most
\begin{equation}\label{eq:neardiscs}
Ct^2\sum_{u\ge h/2}u^9\rho^u+C\log^{16}L ,
\end{equation}
and it is zero if $h>2\log^2L$. For $h\le2\log^2L$ this is at most $\frac12N_h(t)$, if $\rho$ is small and $L_1$ is large, because $t\ge L^{1.78}$.

\emph{Level $0$.} If $\abs{c_{0,x}}>\varepsilon$, then $\norm{Q_x}_{\TT}>\varepsilon_1$, provided $\varepsilon_1\le\varepsilon$. For $x\notin E$ we use \ref{C1} with cost $\rho$ and a bounded number of classes. For points in discs we argue as before with all $u\ge1$. This gives at most $C(\rho+\sum_{u\ge1}u^9\rho^u)t^2+C\log^{16}L\le C\varepsilon^2t^2$ points, if $\rho$ is small, depending on $\varepsilon$, and $L_1$ is large.
\end{proof}

For a point $x$ let $h^*(x)$ be the largest scale $h_j$, $2\le j\le i$, for which there is a point $y$ with $\abs{x-y}\le20h_j$ and $c_{j,y}\ne0$; if there is none, let $h^*(x)=h_0$. Let
\begin{equation}\label{eq:Bh}
\mathsf B(h)=C\bigl(\min(h^3,L^{3/100})+h^{1+2b}\bigr),\qquad\mathsf H_f(x)=\mathsf B(h^*(x))\,\omega_f(x).
\end{equation}

\begin{lemma}[Bounds for the differences]\label{lem:differencebounds}
Let $m\le L^{10A}$ probes be given as in \cref{prop:manyprobes}, and let $\Gamma_1$ be the event of \cref{lem:counting} for these probes and for the sums and differences of two of them. There is an event $\Gamma\supseteq\Gamma_1$ with $\1_\Gamma\vartheta_L(\widehat D)\cost L^{-3A}$, region $\widehat D^{+2L}$, such that outside $\Gamma$, if $\vartheta_L(\widehat D)=1$, the following holds for all these probes $f,f'$ and all $\alpha=(j,x)$ with $x\in D^{+50L}$.
\begin{enumerate}[label=(\roman*)]
\item If $c_\alpha\ne0$, then $h_\alpha\le h^*(x)$ and $\abs{\Delta_\alpha(f)}\le\mathsf H_f(x)$. If $h_\alpha\le h\le h^*(x)$, then $\abs{\tilde\Delta_{\alpha,h}(f)}\le\mathsf H_f(x)$. If $O_{\alpha,h}(f,f')\ne0$, then $h_\alpha\le h\le h^*(x)$ and $\abs{O_{\alpha,h}(f,f')}\le2\abs{c_\alpha}\mathsf H_f(x)\mathsf H_{f'}(x)$. Moreover $\mathsf H_f(x)\le L^{-1/2}$.
\item $\displaystyle\Bigl|\sum_{\alpha,\beta}\kappa_{\alpha\beta}(f(\beta)-f(\alpha))(f'(\beta)-f'(\alpha))\,c_\alpha c_\beta\Bigr|\le\frac{C\varepsilon^2}{\log L}$.
\item $\displaystyle\sum_\alpha\abs{c_\alpha}\,\mathsf H_f(x)^3\,\log^2L\le L^{-1/10}$, where the sum extends over $x\in D^{+50L}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1. Local sums.} Let $\lambda\in\{\kappa,\tilde\kappa\}$, $d\in\{1,2\}$, $h=h_j$ with $1\le j\le i$, and $x\in D^{+50L}$. We claim that outside an event $\Gamma$ as in the lemma
\begin{equation}\label{eq:localsums}
\Bigl|\sum_y\lambda\Bigl(\frac{x-y}h\Bigr)(f(y)-f(x))^d\,Y^{(j)}_y\Bigr|\le C\bigl(\min(h^{d+2},L^{(d+2)/100})+h^{d+2b}\bigr)\omega_f(x)^d
\end{equation}
for all these choices, and for the sums and differences of two of the probes in place of $f$. For $h\le L^{1/100}$ this is true without exception: on the support of $\lambda$ we have $\abs{f(y)-f(x)}\le Ch\,\omega_f(x)$, and by \ref{P1} the sum of $\abs{Y_y^{(j)}}$ over a square of radius $16h$ is at most $Ch^2$. For $h\ge L^{1/100}$ we apply \ref{P3}. The function $y\mapsto\lambda((x-y)/h)(f(y)-f(x))^d/(Ch\omega_f(x))^d$ is bounded by one and has a Lipschitz constant of at most $10/h$. So by Markov's inequality the opposite of \eqref{eq:localsums} has, together with the truncation $\vartheta_h(B_j(x))$, a cost of at most $C_kh^{-k(b-3\gamma)}\le L^{-5\cdot10^5}$, since $k(b-3\gamma)/100>9\cdot10^5$. By \eqref{eq:relax} we can replace the truncation by $\vartheta_L$ with negligible additional cost; the condition \eqref{eq:relaxmeasurable} holds, because the sum in \eqref{eq:localsums} is a function of the charges in $B(x,17h)$. There are at most $L^{21A}$ choices of $x$, $j$, $\lambda$, $d$ and the functions. This proves the claim. We add $\Gamma_1$ to this event.

\emph{Step 2. Proof of (i).} Let $h_\alpha\le h$. In $\Delta_{\alpha,\le h}(f)$ we first collect all terms with $h_\beta\le h_\alpha$. This is the sum in \eqref{eq:localsums} with $d=1$ at the scale $h_\alpha$. If $h_\alpha=h_0$, only the corrections of level $0$ at a bounded number of points occur, and the sum is bounded by $C\omega_f(x)$. For every larger scale $h_\beta\le h$ there is a bounded number of nonzero terms with $\abs{x-y}\le6h_\beta$, and each of them is at most $Ch_\beta\omega_f(x)h_\beta^{3b/4}$. So $\abs{\Delta_{\alpha,\le h}(f)}\le\mathsf B(h)\omega_f(x)$. If $c_\alpha\ne0$, then $h_\alpha\le h^*(x)$, and all nonzero terms with $h_\beta>h_\alpha$ have $h_\beta\le h^*(x)$, by the definition of $h^*(x)$. This gives the first statement.

For the second statement let $h_\alpha\le h\le h^*(x)$. In $\tilde\Delta_{\alpha,h}(f)$ the terms with $h_\beta\le h$ give the sum in \eqref{eq:localsums} at the scale $h$; for $h=h_0$ we estimate them directly as before. For the nonzero terms with $h_\beta>h$ we have $\abs{x-y}\le16h_\beta$, and so again $h_\beta\le h^*(x)$. This bound holds for every one of the given probes, whether $O_{\alpha,h}$ vanishes or not. In the proof of \cref{prop:differential} we need it for three probes at the same time.

If $O_{\alpha,h}(f,f')\ne0$, then $c_\alpha\ne0$, and $h=h_\alpha$ or there is a nonzero term with $h_\beta=h$ and $\abs{x-y}\le6h$. So $h\le h^*(x)$, and the third statement follows from the bound for $\Delta_{\alpha,\le h}$. Finally $\mathsf B(h)\omega_f(x)\le CL^{1+2b-1.78}$.

\emph{Step 3. Proof of (ii).} By polarisation it is enough to consider $f=f'$, if we allow the sums and differences of two probes, which are extended probes. Since $\omega_f(x)^2$ is at most a constant times the sum of the squares of its terms, we can consider one centre at a time. Consider first the pairs $\alpha,\beta$ of level $0$. In a shell there are at most $Ct^2$ such pairs with $\kappa_{\alpha\beta}\ne0$, and each contributes at most $C\omega(t)^2\abs{c_\alpha c_\beta}$. We have $\abs{c_\alpha c_\beta}\le\varepsilon^2$ except for at most $C\varepsilon^2t^2$ pairs. So the sum over all shells is at most $C\varepsilon^2\sum_tt^2\omega(t)^2\le C\varepsilon^2/\log L$.

For the other pairs let $h\ge L_2$ be the larger one of the two scales, and let $\alpha$ be the corresponding index. If we sum over all $\beta$ with $h_\beta\le h$ first, we get a sum as in \eqref{eq:localsums} with $d=2$, and pairs with $h_\alpha=h_\beta$ that have been counted twice are bounded by $Ch^{2+3b/4}\omega(t)^2$ for every $\alpha$. Since $\abs{c_\alpha}\le h^{3b/4}$, the total contribution is at most
\[
C\sum_{t,h}N_h(t)\,h^{3b/4}\bigl(\min(h^4,L^{4/100})+h^{2+2b}\bigr)\,\omega(t)^2 .
\]
The part with $t^2h^{-40}$ in \eqref{eq:Nh} is at most $CL_1^{-30}/\log L$. The other part is at most $CL^{2+2b+3b/4+2\gamma+0.04}L^{-2\cdot1.78}$. Both are smaller than $\varepsilon^2/\log L$ for large $L_1$.

\emph{Step 4. Proof of (iii).} Again we consider one centre at a time. For a given $x$ we have $\sum_j\abs{c_{j,x}}\le Ch^*(x)^{3b/4}$. The points with $h^*(x)=h_0$ contribute at most $C\sum_tt^2\omega(t)^3\le CL^{-1.78}$. Now let $x\in D^{+50L}$ be a point of the shell with the number $t$, and let $h^*(x)=h=h_j\ge L_2$. By definition there is a point $y$ with $\abs{x-y}\le20h$ and $c_{j,y}\ne0$. This point need not belong to $D^{+50L}$ or to the same shell. But since $h\le L$, it belongs to $D^{+70L}$ and to one of the shells with the numbers $t/2$, $t$ and $2t$, where $t/2$ is omitted if $t=r$. That is why \cref{lem:counting} counts the corrections in $D^{+70L}$. Every $y$ is used for at most $Ch^2$ points $x$. Since $N_h(t/2)\le N_h(t)$ and $N_h(2t)\le4N_h(t)$, the shell contains at most $Ch^2N_h(t)$ points $x\in D^{+50L}$ with $h^*(x)=h$. They contribute at most
\[
C\sum_{t,h}h^{2+3b/4}N_h(t)\bigl(\min(h^9,L^{9/100})+h^{3+6b}\bigr)\omega(t)^3 .
\]
The part with $t^2h^{-40}$ is at most $CL^{-1.78}$. The other part is at most
\[
CL^{5+6b+3b/4+2\gamma}\,L^{-3\cdot1.78}\log^2L\le L^{-1/5},
\]
because $5+6b+\frac{3b}4+2\gamma<5.07$ and $3\cdot1.78=5.34$.
\end{proof}

The number $1.78$ in the definition of a probe is determined by this calculation. If we had estimated the sums $\Delta_\alpha(f)$ by absolute values, the exponent would not be sufficient.

\para{A differential inequality.} Let $\mathbf X=(X_j)=(Y(f_j))$ for given probes. We shall use two families of test functions. Let $v$ be a smooth function with $v(s)=0$ for $s\le\theta/4$, $v(s)=\theta/2$ for $s\ge3\theta/4$ and $0\le v\le\theta/2$, and put $b_0(s)=v(s)/s$ for $s>0$ and $b_0(s)=0$ for $s\le0$. Let $0\le t\le t_1=(8A/\theta)\log L$.
\begin{enumerate}[label=(T\arabic*)]
\item\label{T1} For \cref{prop:manyprobes} let $\lambda=C_*\log L$ with $C_*$ so large that $\log m\le\lambda\theta/4$, and
\[
\ell(\mathbf X)=\frac1\lambda\log\Bigl(\frac1m\sum_je^{\lambda X_j}\Bigr),\quad w_j=\frac{e^{\lambda X_j}}{\sum_se^{\lambda X_s}},\quad M=e^{tv(\ell)},\quad F_j=w_j\,b_0(\ell)\,M .
\]
\item\label{T2} For \cref{prop:nosignal} we assume $f\ne0$, which is no restriction; then $\mathsf J\ne\emptyset$. The components are $X_0=Y(f)$ and $X_x=Y(S_x)$, $x\in\mathsf J$. Let $\chi$ be a smooth function with $0\le\chi\le1$, $\chi(s)=0$ for $\abs s\le\eta$ and $\chi(s)=1$ for $\abs s\ge2\eta$, let $\lambda=20A\log L$ and
\[
\mathsf p=\frac{\abs{\mathsf J}}{\sum_{x\in\mathsf J}e^{\lambda\chi(X_x)}},\quad w_x=\frac{e^{\lambda\chi(X_x)}}{\sum_ye^{\lambda\chi(X_y)}},\quad M=\mathsf p\,e^{tv(X_0)},\quad F_0=b_0(X_0)\,M,\quad F_x=0 .
\]
\end{enumerate}
In both cases
\begin{equation}\label{eq:dtM}
\partial_tM\le\sum_jX_jF_j,\qquad0\le M\big|_{t=0}\le1,\qquad M\le e^{t\theta/2}.
\end{equation}
For \ref{T2} this is clear, since $v(s)=s\,b_0(s)$. For \ref{T1} we use $\sum_jw_jX_j\ge\ell$, which is equivalent to $\sum_jw_j\log(mw_j)\ge0$. In the case \ref{T1}, $\max_jX_j\ge\theta$ implies $\ell\ge\theta-\lambda^{-1}\log m\ge\frac34\theta$ and $M=e^{t\theta/2}$. In the case \ref{T2}, $M=e^{t\theta/2}$ if $X_0\ge\theta$ and $\abs{X_x}\le\eta$ for all $x\in\mathsf J$.

\begin{lemma}[Derivatives]\label{lem:derivatives}
In the case \ref{T1} let $\bar w_j=w_j$, and in the case \ref{T2} let $\bar w_0=1$ and $\bar w_x=w_x$. For $0\le r\le3$ and all numbers $\phi_s\ge0$
\begin{gather}
\sum_{j,s_1,\dots,s_r}\bigl|\partial_{s_1}\cdots\partial_{s_r}F_j\bigr|\le C(1+t+\lambda)^rM,\label{eq:derivatives}\\
\sum_{j,s_1,\dots,s_r}\bigl|\partial_{s_1}\cdots\partial_{s_r}F_j\bigr|\,(\phi_{s_1}+\dots+\phi_{s_r})\le C(1+t+\lambda)^rM\sum_s\bar w_s\phi_s .\label{eq:weightedderivatives}
\end{gather}
The constants depend on $\theta$, but not on the number of components.
\end{lemma}

\begin{proof}
In the case \ref{T1} we have $\partial_s\ell=w_s$ and $\partial_sw_j=\lambda w_j(\1\{j=s\}-w_s)$. So a derivative of order $r$ of $F_j=w_jb_0(\ell)e^{tv(\ell)}$ is a sum of a bounded number of products. Each of them contains $M$, a bounded function of $\ell$, at most $r$ factors $t$ or $\lambda$, and for every index $j,s_1,\dots,s_r$ either a weight $w$ with this index or the condition that the index is equal to one of the others. Summing over all indices we obtain \eqref{eq:derivatives}, and if one of the indices carries the factor $\phi_s$, we obtain \eqref{eq:weightedderivatives}. In the case \ref{T2} we have $j=0$. Derivatives with respect to $X_0$ give a factor of at most $C(1+t)$, and $\partial_x\mathsf p=-\lambda\chi'(X_x)w_x\mathsf p$, $\partial_xw_y=\lambda\chi'(X_x)w_y(\1\{x=y\}-w_x)$. So the same argument applies.
\end{proof}

\begin{proposition}[Differential inequality]\label{prop:differential}
In the cases \ref{T1} and \ref{T2} let $D$ be the union of the supports of all probes and $\vartheta=\vartheta_L(\widehat D)$. Let $D_{\mathrm w}=D$ in the case \ref{T1} and $D_{\mathrm w}=\operatorname{supp}f$ in the case \ref{T2}. For $x\in D_{\mathrm w}$ let $n_x$ be the winding for some function $\bar g_x$ with $\bar g_x=1$ on $B(x,100L)$ whose support is contained in $\widehat D$. For every bounded $W\ge0$ that is a function of $\mathcal A$ and of charges outside $\widehat D^{+2L}$ and for $0\le t\le t_1$
\begin{equation}\label{eq:differential}
\begin{aligned}
\partial_t\EE[W\vartheta M]\le{}&C\Bigl(\frac{(1+t+\lambda)\varepsilon^2}{\log L}+(1+t+\lambda)^3L^{-1/10}\Bigr)\EE[W\vartheta M]\\
&+L^{35}e^{t\theta/2}\,\EE\bigl[W\vartheta(\1_\Gamma+\mathsf N)\bigr].
\end{aligned}
\end{equation}
Here one can take $\mathsf N=\sum_{x\in D_{\mathrm w}}\1\{n_x\ne0\}$.
\end{proposition}

\begin{proof}
By \eqref{eq:dtM}
\begin{equation}\label{eq:startdiff}
\partial_t\EE[W\vartheta M]\le\EE\Bigl[W\vartheta\sum_\alpha c_\alpha\sum_jf_j(\alpha)F_j(\mathbf X)\Bigr].
\end{equation}
Only points $x\in D_{\mathrm w}$ occur on the right side with a nonzero coefficient. In the case \ref{T2} this is true because $F_x=0$ for $x\in\mathsf J$, so that only the terms with the coefficient $f(\alpha)$ remain. By \eqref{eq:firstidentity} we may subtract $\sum_{\alpha,j}f_j(\alpha)c_\alpha F_j(\mathbf X-\Delta_\alpha-\mathbf f(\alpha)n_x)$ inside the expectation. We first replace this term by $F_j(\mathbf X-\Delta_\alpha)$. The error vanishes unless $n_x\ne0$ for some $x\in D_{\mathrm w}$. For an upper bound of the error we use that there are at most $CL^5$ indices $\alpha$, that $\abs{c_\alpha}\le L$, and \eqref{eq:derivatives} with $r=0$ and $M\le e^{t\theta/2}$. So the error is at most $L^{10}e^{t\theta/2}\,\EE[W\vartheta\mathsf N]$.

Now we expand $F_j(\mathbf X)-F_j(\mathbf X-\Delta_\alpha)$ at the point $\mathbf X$ up to second order, by Taylor's formula with the integral form of the remainder:
\begin{equation}\label{eq:taylor}
\begin{aligned}
F_j(\mathbf X)-{}&F_j(\mathbf X-\Delta_\alpha)=\sum_s\partial_sF_j(\mathbf X)\,\Delta_\alpha(f_s)-\frac12\sum_{s,s'}\partial_s\partial_{s'}F_j(\mathbf X)\,\Delta_\alpha(f_s)\Delta_\alpha(f_{s'})\\
&+\int_0^1\frac{(1-u)^2}2\sum_{s,s',s''}\partial_s\partial_{s'}\partial_{s''}F_j(\mathbf X-u\Delta_\alpha)\,\Delta_\alpha(f_s)\Delta_\alpha(f_{s'})\Delta_\alpha(f_{s''})\dd u .
\end{aligned}
\end{equation}
Here it is important that for given $\alpha$ and $u$ all derivatives are taken at the same point. Then we can use \cref{lem:derivatives}, which estimates the sum over all indices at a single point. If we took a separate intermediate point for every term, this would not be possible.

\emph{First order.} Exchanging $\alpha$ and $\beta$ we see that
\[
\sum_\alpha c_\alpha f_j(\alpha)\Delta_\alpha(f_s)=-\frac12\sum_{\alpha,\beta}\kappa_{\alpha\beta}(f_j(\beta)-f_j(\alpha))(f_s(\beta)-f_s(\alpha))\,c_\alpha c_\beta .
\]
Outside $\Gamma$ this is at most $C\varepsilon^2/\log L$ by \cref{lem:differencebounds}(ii). We multiply by $\partial_sF_j(\mathbf X)$, sum over $j,s$ and use \eqref{eq:derivatives} with $r=1$. This gives the first term on the right side of \eqref{eq:differential}.

\emph{Second order.} Up to the factor $-\frac12$ the terms of second order are
\[
\sum_\alpha\sum_{j,s,s'}f_j(\alpha)\,c_\alpha\,\Delta_\alpha(f_s)\Delta_\alpha(f_{s'})\,\partial_s\partial_{s'}F_j(\mathbf X)=\sum_{\alpha,h}\sum_{j,s,s'}f_j(\alpha)\,O_{\alpha,h}(f_s,f_{s'})\,\partial_s\partial_{s'}F_j(\mathbf X).
\]
By \eqref{eq:secondidentity} we may subtract the same expression with $\mathbf X-\tilde\Delta_{\alpha,h}-\mathbf f(\alpha)n_x$ instead of $\mathbf X$ in the last factor, and again we remove $\mathbf f(\alpha)n_x$ with an error that vanishes unless $n_x\ne0$. What remains is the difference of the values of $\partial_s\partial_{s'}F_j$ at the points $\mathbf X$ and $\mathbf X-\tilde\Delta_{\alpha,h}$, that is,
\[
\int_0^1\sum_{s''}\partial_s\partial_{s'}\partial_{s''}F_j(\mathbf X-u\tilde\Delta_{\alpha,h})\,\tilde\Delta_{\alpha,h}(f_{s''})\dd u .
\]
The terms with $h>h^*(x)$ vanish, because then $O_{\alpha,h}=0$. For $h\le h^*(x)$ and outside $\Gamma$ we have $\abs{\tilde\Delta_{\alpha,h}(f_{s''})}\le\mathsf H_{f_{s''}}(x)$ for all indices $s''$, by \cref{lem:differencebounds}(i). So the terms are bounded by sums of third derivatives, for every $u$ at a single point, multiplied by $2\abs{c_\alpha}\mathsf H_{f_s}(x)\mathsf H_{f_{s'}}(x)\mathsf H_{f_{s''}}(x)$.

\emph{Third order.} The integral in \eqref{eq:taylor} has the same form, by the bound for $\Delta_\alpha$ in \cref{lem:differencebounds}(i). In all these terms the derivatives are taken at points $\mathbf X-u\Delta_\alpha$ or $\mathbf X-u\tilde\Delta_{\alpha,h}$, whose distance from $\mathbf X$ in the coordinate $s$ is at most $\mathsf H_{f_s}(x)\le L^{-1/2}$. Since $t+\lambda\le C\log L$, the quantities $M$ and $w_s$ change at most by a factor $2$ on the whole segment between this point and $\mathbf X$. Since a product of three nonnegative numbers is at most the sum of their cubes, \eqref{eq:weightedderivatives} with $\phi_s=\mathsf H_{f_s}(x)^3$ and \cref{lem:differencebounds}(iii) show that the sum of all these terms is at most
\[
C(1+t+\lambda)^3M\sum_s\bar w_s\sum_{\alpha=(j,x):\,x\in D_{\mathrm w}}\abs{c_\alpha}\mathsf H_{f_s}(x)^3\log L\le C(1+t+\lambda)^3L^{-1/10}M ,
\]
because there are at most $\log L$ scales $h$ and $\sum_s\bar w_s\le2$. Here we have used that only indices $\alpha=(j,x)$ with $x\in D_{\mathrm w}\subseteq D^{+50L}$ have nonzero coefficients.

\emph{On $\Gamma$.} Here we estimate all terms by their maximal size. We have $\abs{\Delta_\alpha(f)},\abs{\tilde\Delta_{\alpha,h}(f)}\le CL^6$. By \eqref{eq:derivatives} the sums over $j,s,s',s''$ do not depend on the number of probes. So all terms together are at most $L^{35}e^{t\theta/2}$. The errors from the terms of second order with $n_x\ne0$ are estimated in the same way.
\end{proof}

\begin{proof}[Proof of \cref{prop:manyprobes}]
Let $W$ and $\vartheta$ be as in \cref{prop:differential}, and use $\bar g_x=g_x$. Since $\lambda$ and $t_1$ are at most $C\log L$, where $C$ depends on $\theta$, the integral over $[0,t_1]$ of the factor of $\EE[W\vartheta M]$ in \eqref{eq:differential} is at most $C\varepsilon^2\log L+1\le\log L$, if first $\varepsilon$ is chosen small and then $L_1$ large. Gronwall's inequality gives
\[
\EE[W\vartheta M]\Big|_{t=t_1}\le L\,\EE[W\vartheta]+L^{37}e^{t_1\theta/2}\,\EE[W\vartheta(\1_\Gamma+\mathsf N)].
\]
On the event $\max_jY(f_j)\ge\theta$ we have $M=e^{t_1\theta/2}=L^{4A}$ at $t=t_1$. Hence
\begin{equation}\label{eq:comparison}
\EE\bigl[W\vartheta\1\{\max_jY(f_j)\ge\theta\}\bigr]\le L^{1-4A}\,\EE[W]+L^{37}\,\EE\bigl[W\vartheta(\1_\Gamma+\mathsf N)\bigr].
\end{equation}
By \ref{C4} the cost of the left side is at most the cost of the right side. By \cref{lem:differencebounds} and \eqref{eq:windingcost}, whose truncation is implied by $\vartheta$, this is at most $L^{1-4A}+L^{37}(L^{-3A}+CL^4L^{-A})\le L^{-A+50}$.
\end{proof}

\begin{proof}[Proof of \cref{prop:nosignal}]
We may assume $f\ne0$, because otherwise the event in \eqref{eq:nosignal} is empty. So $\mathsf J\ne\emptyset$, as required in \ref{T2}. We first estimate the event with $Y(f)\ge\theta$ in the place of $\abs{Y(f)}\ge\theta$. The same estimate for $-f$ gives the other half.

All probabilities in this proof are estimated \emph{together with the truncation} $\vartheta=\vartheta_L(\widehat D)$: when we say that an event has a certain cost, we mean the indicator function of this event multiplied by $\vartheta$. Since $\vartheta$ is a function of $\mathcal A$, this does not change the sets of charges on which the variables depend. If the estimates of two events have disjoint regions, and if the truncations in these estimates are implied by $\vartheta$, then \ref{C3} and \ref{C4} show that the cost of the intersection of the two events is at most the product of the two costs.

In this proof windings are needed only for $x\in\operatorname{supp}f$. For these $x$ we use the functions $\bar g_x=T_x$ and denote the corresponding windings by $n_x'$. Since $x\in\operatorname{supp}f\subseteq\mathsf J$, we have
\begin{equation}\label{eq:supportTx}
\operatorname{supp}T_x\subseteq\operatorname{supp}S_x\subseteq D\qquad(x\in\operatorname{supp}f),
\end{equation}
and so $\vartheta$ excludes large discs near the support of $T_x$. By \cref{prop:manyprobes}, applied to the two probes $T_x$ and $-T_x$ with the threshold $\frac14$,
\begin{equation}\label{eq:nprime}
\1\{n_x'\ne0\}\,\vartheta\cost L^{-A+50}\qquad\text{with region }B(x,2L^{1.79})\qquad(x\in\operatorname{supp}f).
\end{equation}
For other points $x\in D$ the support of $T_x$ need not be contained in $D$. Then a large disc outside $\widehat D$ may meet it, and \eqref{eq:nprime} may be false.

The estimate \eqref{eq:nprime} alone would give only the exponent $-A$ again. But now we can see that an error occurs only if in addition a second exceptional event takes place, at some distance from the first one.

\emph{Step 1. When does the winding matter?} In the proof of \cref{prop:differential} the winding was removed from expressions of the form $\partial_s\partial_{s'}F_0$, or $F_0$, at a point $\mathbf X-\Delta-\mathbf f(\alpha)n_x'$, where $\Delta$ stands for $\Delta_\alpha$ or $\tilde\Delta_{\alpha,h}$. In all these terms there is the factor $f(\alpha)=f(x)$, because $F_y=0$ for $y\in\mathsf J$. So only points $x\in\operatorname{supp}f\subseteq\mathsf J$ matter, and $Y(S_x)$ is one of the components of $\mathbf X$. Outside $\Gamma$ the components of $\Delta$ are smaller than $\eta$. Let $c$ be one of the two numbers $0$ and $n_x'$, and consider the point $\mathbf X-\Delta-\mathbf f(\alpha)c$. Its component with the index $x$ differs from $Y(S_x)-c$ by less than $\eta$, and its component with the index $0$ differs from $Y(f)-f(x)c$ by less than $\eta$.
\begin{itemize}
\item If $\abs{Y(S_x)-c}\ge3\eta$, then $\chi=1$ for the component $x$, and $\mathsf p\le\abs{\mathsf J}e^{-\lambda}\le L^{5-20A}$. So $M$ is smaller than $e^{t\theta/2}$ by this factor.
\item If $Y(f)-f(x)c\le\theta/4-\eta$, then $b_0$ and its derivatives vanish for the component $0$.
\item Otherwise $Y(f)-f(x)Y(S_x)>\theta/4-\eta-3\eta>\theta/8$.
\end{itemize}
So \eqref{eq:differential} holds with
\begin{equation}\label{eq:newN}
\mathsf N=L^{5-20A}+\sum_{x\in\operatorname{supp}f}\1\bigl\{n_x'\ne0\text{ and }Y(f)-f(x)Y(S_x)>\theta/8\bigr\}.
\end{equation}

\emph{Step 2. The second event.} We estimate the sum in \eqref{eq:newN}, multiplied by $\vartheta$. Fix $x\in\operatorname{supp}f$. Let $\psi$ be equal to $1$ on $B(x,L^{1.80})$ and $0$ outside $B(x,2L^{1.80})$, with Lipschitz constant $L^{-1.80}$, and let
\[
f^\flat=f-\psi\,(f-f(x)).
\]
Then $f^\flat=f(x)$ on $B(x,L^{1.80})$. The function $f-f^\flat$ is bounded by $CL^{1.80-1.89}$ and has a Lipschitz constant of at most $CL^{-1.89}$. We apply \cref{prop:momentlemma} with $r=2L^{1.80}$. The squares $B(x,2r)$ and $B(x,3r)$ are contained in the support of $S_x$ and hence in $D$. So the truncation is implied by $\vartheta$, the $k$-th root of the cost of $\abs{Y(f-f^\flat)}^k\vartheta$ is at most $CL^{-0.09+1.8b}\le L^{-0.07}$, and by Markov's inequality the event $\abs{Y(f-f^\flat)}\ge\theta/16$ has a cost of at most $L^{-3A}$.

The function $f^\flat-f(x)S_x$ vanishes on $B(x,L^{1.80})$. It is a multiple of a probe with two centres, the centre of $f$ and $x$. To see this we have to check two conditions. First, its support is contained in $\operatorname{supp}f\cup B(x,L^{1.82})$. Since $x\in\operatorname{supp}f$ and the support of $f$ lies in a square of radius $L^2$, this set lies in a square of radius $2L^2$. This is the place where we use the assumption on the support of $f$. Secondly, the differences that come from $\psi$ are at most $CL^{-1.89}$ and occur only at distance at most $2L^{1.80}+1$ from $x$, where the right side of \eqref{eq:probe} is at least $cL^{-1.80}/\log L$.

We apply \cref{prop:manyprobes} to the two functions $\pm(f^\flat-f(x)S_x)$, divided by a constant. So the event $\abs{Y(f^\flat-f(x)S_x)}\ge\theta/16$ has a cost of at most $L^{-A+50}$; its truncation is implied by $\vartheta$, because the support is contained in $D$. Its region consists of points at distance at most $200L^{1+\gamma}+2L$ from the support. So it does not meet $B(x,2L^{1.79})$, because
\[
L^{1.80}-200L^{1+\gamma}-2L>2L^{1.79}
\]
for large $L$. Hence by \eqref{eq:nprime} and \ref{C3} the event that $n'_x\ne0$ and $\abs{Y(f^\flat-f(x)S_x)}\ge\theta/16$ has a cost of at most $L^{-2A+100}$.

If $Y(f)-f(x)Y(S_x)>\theta/8$, one of the two events for $f-f^\flat$ and $f^\flat-f(x)S_x$ occurs. Summing over the at most $CL^4$ points $x\in\operatorname{supp}f$ we see that $\mathsf N\vartheta$ has a cost of at most $L^{-2A+110}$.

\emph{Step 3. Conclusion.} As in the proof of \cref{prop:manyprobes} we integrate \eqref{eq:differential} and find, in place of \eqref{eq:comparison}, that the event
\[
Y(f)\ge\theta\quad\text{and}\quad\abs{Y(S_x)}\le\eta\text{ for all }x\in\mathsf J
\]
has a cost of at most
\[
L^{1-4A}+L^{37}\bigl(L^{-3A}+L^{-2A+110}\bigr)\le\tfrac12L^{-2A+200}.
\]
The same is true with $-f$ in the place of $f$. The sum of the two estimates is \eqref{eq:nosignal}.
\end{proof}

\subsection{Symmetry after the corrections}\label{sec:parity}

By the corrections we change some charges by $\frac12$. This destroys the exact symmetry of \cref{lem:flip} for the corrected total charge of a square: if the signs of all charges in $U$ are changed, the numbers $c_{j,x}$ for $x\in U$ change their signs, and this does not matter modulo $1$; but for points $x$ near the boundary of $U$ the number $c_{j,x}$ may depend on charges inside and outside $U$. In this subsection we show that the symmetry still holds up to an extremely small error, if there is enough space between $U$ and the complement of the square. The reason is that an error can only be caused by a chain of corrections that crosses this space.

We keep the assumptions of \cref{sec:probes}: \ref{P1}--\ref{P4} hold for some $i$, and $L=L_i$, $Y=Y^{(i)}$.

For $2\le j\le i$ let $m_{j,x}\in\{0,1\}$ be the parity of the integer $2c_{j,x}$, and let $m_{1,x}=\1\{Q_x=\frac12\}$. Since $[Q_x]\equiv Q_x+\frac12m_{1,x}$ modulo $1$,
\begin{equation}\label{eq:modone}
Y_x\equiv Q_x+\frac12\sum_{j=1}^im_{j,x}\pmod1 .
\end{equation}
The parity $m_{j,x}$ is an even function of the charges in $B(x,L_j)$. Let finite sets $\mathsf a_1,\dots,\mathsf a_i\subset\Z^2$ and a finite set $G\subset\Z^2$ be given, and consider
\begin{equation}\label{eq:defZ}
\mathcal Z=Q(G)+\frac12\sum_{j=1}^i\sum_{x\in\mathsf a_j}m_{j,x}\in\TT .
\end{equation}

\begin{proposition}[Symmetry with corrections]\label{prop:parity}
Let $U\subset G$ be such that $\dist(U,\Z^2\setminus G)\ge L^{1.5}$, and let $V$ be a finite set that is disjoint from $G$. Suppose that $G$, $V$ and all sets $\mathsf a_j$ are contained in a square of radius $L^3$, and let $D_*$ be the union of these sets, enlarged by $200L^{1+\gamma}$. If $L_1$ is large, there is a random variable $\mathsf E_*\ge0$, which we put equal to $0$ if $\vartheta_L(D_*)=0$, with
\begin{equation}\label{eq:Estar}
\mathsf E_*\,\vartheta_L(D_*)\cost_{D_*^{+2L}}\exp\bigl(-L^{1/50}\bigr)
\end{equation}
such that the following holds. Let $F(Q_U,Q_V,\mathcal Z)$ be a measurable function with $\abs F\le1$ which changes its sign if $Q_U$ is replaced by $-Q_U$. Then for every bounded $W\ge0$ that is a function of $\mathcal A$ and of charges outside $D_*^{+2L}$
\begin{equation}\label{eq:parity}
\bigl|\EE[W\,\vartheta_L(D_*)\,F(Q_U,Q_V,\mathcal Z)]\bigr|\le\EE[W\,\vartheta_L(D_*)\,\mathsf E_*].
\end{equation}
The random variable $\mathsf E_*$ does not depend on $F$ and $W$.
\end{proposition}

The proof occupies the rest of this subsection. We write $\vartheta=\vartheta_L(D_*)$.

\para{Parities and discs.} If there is a disc near $x$ that is larger than $L_j$, we have no good estimate for the probability that $m_{j,x}=1$. We treat such a parity as if it belonged to a larger scale. Let $\vartheta=1$. For $x\in\mathsf a_j$ let $l(j,x)$ be the smallest $l\ge j$ such that no disc of radius larger than $L_l$ meets $B(x,100L_j^{1+\gamma})$. Then $l(j,x)\le i$. Let $\tilde m_{l,x}\in\{0,1\}$ be the parity of the sum of all $m_{j,x}$ with $x\in\mathsf a_j$ and $l(j,x)=l$. Given $\mathcal A$, this is an even function of the charges in $B(x,L_l)$, and $\sum_{j}\sum_{x\in\mathsf a_j}m_{j,x}\equiv\sum_{l,x}\tilde m_{l,x}$ modulo $2$. We claim that
\begin{equation}\label{eq:tildem}
\1\{\tilde m_{l,x}=1\}\,\vartheta\cost_{B(x,120L_l^{1+\gamma})}2L_l^{-100}\qquad(1\le l\le i).
\end{equation}
For $l\ge2$ the contribution of $j=l$ is estimated by \ref{P2}. If $l(j,x)=l$ for some $j<l$, there is a disc with radius $L_{l-1}<d\le L_l$ that meets $B(x,100L_j^{1+\gamma})$. By \ref{C1} the sum of the costs of all these discs is at most $CL_l^4\rho^{L_{l-1}}$, which is negligible at the scale $L_l$. For $l=1$ only $j=1$ contributes, because $l(j,x)\ge j$. So, if $\vartheta=1$ and $\tilde m_{1,x}=1$, then $x\in\mathsf a_1$, $Q_x=\frac12$ and $l(1,x)=1$. Hence every disc that contains $x$ has a radius of at most $L_1$. It follows that $x\notin E$ and $\norm{Q_x}_{\TT}>\varepsilon_1$, or that $x$ belongs to a disc of radius at most $L_1$. The cost of this is at most $\rho+\sum_{1\le d\le L_1}(2d+1)^2\rho^d\le C\rho\le L_1^{-100}$, if $\rho$ is small, depending on $L_1$. (The event $Q_x=\frac12$ alone would not be sufficient: if $x$ belongs to a disc whose radius is larger than $L_1$, the parity $m_{1,x}$ has been assigned to a level $l\ge2$.)

\para{Expansion.} Let $s_n=2^{10n}$. For $1\le l\le i$ let $n(l)$ be the smallest $n$ with $s_n\ge2^{10}\cdot120L_l^{1+\gamma}$. If $L_1$ is large, $n(1)<n(2)<\dots<n(i)$. For every $l$ we divide the plane into squares of side length $s_{n(l)}$ with lower left corners in $s_{n(l)}\Z^2$. A pair $\alpha$ consisting of a level $l$ and such a square is called a \emph{tile}; we write $n(\alpha)=n(l)$ and denote the lower left corner by $z_\alpha$. Let $b_\alpha\in\{0,1\}$ be the parity of the sum of $\tilde m_{l,x}$ over all $x$ in the square. Only finitely many tiles matter, namely those whose square contains a point of $\mathsf a=\mathsf a_1\cup\dots\cup\mathsf a_i$. Let $\mathsf D_\alpha$ be the union of the squares $B(x,120L_l^{1+\gamma})$ over all points $x\in\mathsf a$ in the square of the tile $\alpha$. By \eqref{eq:tildem}
\begin{equation}\label{eq:tilecost}
b_\alpha\vartheta\cost_{\mathsf D_\alpha}Cs_{n(l)}^2L_l^{-100}\le L_l^{-90},\qquad \mathsf D_\alpha\subseteq B(z_\alpha,2s_{n(l)})\cap D_* .
\end{equation}
The larger square $B(z_\alpha,2s_{n(l)})$ need not be contained in $D_*$. We use it only in order to see that the regions of two tiles are disjoint; the region in the local estimate is always $\mathsf D_\alpha$. The number $b_\alpha$ is an even function of the charges in $\mathsf D_\alpha$.

We have $\mathcal Z=Q(G)+\frac12\sum_\alpha b_\alpha$ if $\vartheta=1$. Write $F=F_{\mathrm e}+F_{\mathrm o}$, where $F_{\mathrm e}$ does not change and $F_{\mathrm o}$ changes its sign if the last variable is increased by $\frac12$. Then
\[
F(Q_U,Q_V,\mathcal Z)=F_{\mathrm e}(Q_U,Q_V,Q(G))+F_{\mathrm o}(Q_U,Q_V,Q(G))\prod_\alpha(1+t_\alpha),\qquad t_\alpha=-2b_\alpha .
\]
Both functions are still odd with respect to $Q_U$. By \cref{lem:flip} the first term does not contribute to the left side of \eqref{eq:parity}. We expand the product in the second term. For a finite set $\mathsf S$ of tiles let
\[
\Omega(\mathsf S)=\bigcup_{\alpha\in\mathsf S}\bigl(z_\alpha+[-8s_{n(\alpha)},8s_{n(\alpha)}]^2\bigr)\subset\R^2 .
\]
We say that $\mathsf S$ \emph{connects} if some connected component of $\Omega(\mathsf S)$ meets both $U$ and $\Z^2\setminus G$.

\begin{lemma}\label{lem:connects}
If $\mathsf S$ does not connect, then $\EE\bigl[W\vartheta F_{\mathrm o}(Q_U,Q_V,Q(G))\prod_{\alpha\in\mathsf S}t_\alpha\bigr]=0$.
\end{lemma}

\begin{proof}
Let $U'$ be the union of $U$ and of all squares $B(z_\alpha,2s_{n(\alpha)})$, $\alpha\in\mathsf S$, for which $z_\alpha+[-8s_{n(\alpha)},8s_{n(\alpha)}]^2$ belongs to a component of $\Omega(\mathsf S)$ that meets $U$. The numbers $t_\alpha$ for these $\alpha$ are even functions of the charges in $U'$. The numbers $t_\alpha$ for the other $\alpha\in\mathsf S$ depend on charges in squares $B(z_\alpha,2s_{n(\alpha)})$ that have distance larger than $2a$ from $U'$. Moreover $(U')^{+2a}\subseteq G$, because the components of $\Omega(\mathsf S)$ that meet $U$ do not meet $\Z^2\setminus G$, and $2s_{n(\alpha)}+2a<8s_{n(\alpha)}$. So we can apply \cref{lem:flip} to $U'$ and $(U')^{+2a}$. If the signs of the charges in $U'$ are changed in this way, the total charge of $(U')^{+2a}$ and all charges outside this set are kept. Hence $Q(G)$, which is the sum of this total charge and of charges outside $(U')^{+2a}$, remains the same, and so do $Q_V$, $W$ and all $t_\alpha$, while $F_{\mathrm o}$ changes its sign.
\end{proof}

If we estimated the remaining terms one by one, we would get a factor that is exponential in the number of all tiles, because the tiles of $\mathsf S$ that are not needed for the connection can be chosen arbitrarily. We avoid this by an inversion formula. Let $h(\mathsf S)\in\{0,1\}$ be a function of finite sets of tiles such that
\begin{equation}\label{eq:hconnects}
h(\mathsf S)=1\quad\text{if }\mathsf S\text{ connects.}
\end{equation}
By \cref{lem:connects} we may multiply every term of the expansion by $h(\mathsf S)$. Put
\[
\mathsf c_{\mathsf T}=\sum_{\mathsf B\subseteq\mathsf T}(-1)^{\abs{\mathsf T\setminus\mathsf B}}h(\mathsf B),\qquad\text{so that}\qquad h(\mathsf S)=\sum_{\mathsf T\subseteq\mathsf S}\mathsf c_{\mathsf T}.
\]
Then
\[
\sum_{\mathsf S}h(\mathsf S)\prod_{\alpha\in\mathsf S}t_\alpha=\sum_{\mathsf T}\mathsf c_{\mathsf T}\prod_{\alpha\in\mathsf T}t_\alpha\prod_{\alpha\notin\mathsf T}(1+t_\alpha).
\]
The point is that $\abs{1+t_\alpha}=1$. Since $\abs{\mathsf c_{\mathsf T}}\le2^{\abs{\mathsf T}}$ and $\abs{F_{\mathrm o}}\le1$, \eqref{eq:parity} holds with
\begin{equation}\label{eq:defEstar}
\mathsf E_*=\vartheta\sum_{\mathsf T:\ \mathsf c_{\mathsf T}\ne0}4^{\abs{\mathsf T}}\prod_{\alpha\in\mathsf T}b_\alpha .
\end{equation}
It remains to choose $h$ such that there are not too many sets $\mathsf T$ with $\mathsf c_{\mathsf T}\ne0$, and such that all of them are large.

\para{Trees instead of paths.} Connecting sets of tiles may be complicated, since a large tile can be surrounded by many small ones. We replace the property of being connected by a weaker property that is described by binary trees (\cref{fig:trees}).

\begin{figure}[t]
\centering
\includegraphics{figures/trees.pdf}
\caption{A path through tiles of different sizes that travels a distance $s_n$ either meets a tile of the size $s_n$, or contains two pieces at distance at least $s_n/4$ which travel a distance $s_{n-1}$. Repeating this we find a binary tree, whose leaves are tiles that are far from each other.}
\label{fig:trees}
\end{figure}

Let $n_{\min}=n(1)$, $n_*=n(i)$, and let $n_{\mathrm{top}}$ be the largest $n$ with $s_n\le L^{1.5}/4$. For a set $\mathsf S$ of tiles we define \emph{bad} points of the grids $s_n\Z^2$, $n_{\min}\le n\le n_{\mathrm{top}}$, by induction on $n$. A point $z\in s_n\Z^2$ is bad if
\begin{enumerate}[label=(B\arabic*$'$),leftmargin=3.2em]
\item\label{Ba} there is $\alpha\in\mathsf S$ with $n(\alpha)=n$ and $\abs{z_\alpha-z}\le20s_n$; or
\item\label{Bb} $n>n_{\min}$, and there are bad points $z',z''\in s_{n-1}\Z^2$ with $\abs{z'-z}\le20s_n$, $\abs{z''-z}\le20s_n$ and $\abs{z'-z''}\ge s_n/4$.
\end{enumerate}
Let $h(\mathsf S)=1$ if there is a bad point $z\in s_{n_{\mathrm{top}}}\Z^2$ with $\dist(z,U)\le s_{n_{\mathrm{top}}}$, and $h(\mathsf S)=0$ otherwise.

\begin{lemma}\label{lem:badpoints}
Let $\mathsf S$ be a set of tiles $\alpha$ with $n(\alpha)\le n$. Suppose that $\Omega(\mathsf S)$ contains a path that starts at a point $y$ and reaches a point at distance at least $s_n$ from $y$. Then every $z\in s_n\Z^2$ with $\abs{z-y}\le s_n$ is bad. In particular, \eqref{eq:hconnects} holds.
\end{lemma}

\begin{proof}
We use induction on $n$ and stop the path when it has reached the distance $s_n$ from $y$. If it meets a square $z_\alpha+[-8s_n,8s_n]^2$ with $\alpha\in\mathsf S$, $n(\alpha)=n$, then $\abs{z_\alpha-z}\le10s_n$, and \ref{Ba} holds. This is always the case if $n=n_{\min}$. Otherwise the path is contained in $\Omega(\mathsf S')$, where $\mathsf S'$ consists of the tiles with $n(\alpha)\le n-1$. Let $y'=y$ and let $y''$ be the first point of the path at distance $s_n/2$ from $y$. From each of these points the path goes on to a distance of at least $s_n/2\ge s_{n-1}$. Let $z',z''\in s_{n-1}\Z^2$ with $\abs{z'-y'}\le s_{n-1}$ and $\abs{z''-y''}\le s_{n-1}$. By the induction hypothesis they are bad, and they satisfy the conditions in \ref{Bb}.

If $\mathsf S$ connects, $\Omega(\mathsf S)$ contains a path from a point of $U$ to distance at least $L^{1.5}-1\ge s_{n_{\mathrm{top}}}$. All tiles satisfy $n(\alpha)\le n_*\le n_{\mathrm{top}}$ for large $L_1$. So $h(\mathsf S)=1$.
\end{proof}

If $z$ is bad for $\mathsf S$, we obtain a \emph{witness tree} with root $z$: each vertex of the tree is a bad point, for which we choose either a tile of $\mathsf S$ as in \ref{Ba}, which becomes a leaf of the tree, or two bad points as in \ref{Bb}, which become its children. All leaves below a point of $s_n\Z^2$ have corners $z_\alpha$ at distance at most $\sum_{m\le n}20s_m<21s_n$ from it. The leaves below two children $z',z''$ as in \ref{Bb} have corners at distance at least $s_n/4-42s_{n-1}>s_n/8$. So different leaves of a tree are different tiles. Since tiles have $n(\alpha)\le n_*$, a tree with its root in $s_{n_{\mathrm{top}}}\Z^2$ has at least
\begin{equation}\label{eq:leaves}
2^{n_{\mathrm{top}}-n_*}=\Bigl(\frac{s_{n_{\mathrm{top}}}}{s_{n_*}}\Bigr)^{1/10}\ge c\,\bigl(L^{1.5-1-\gamma}\bigr)^{1/10}\ge L^{1/25}
\end{equation}
leaves, if $L_1$ is large.

Now let $\mathsf c_{\mathsf T}\ne0$. Then every tile $\alpha\in\mathsf T$ is a leaf of a witness tree for some subset of $\mathsf T$ whose root is at distance at most $s_{n_{\mathrm{top}}}$ from $U$. Otherwise $h(\mathsf B)=h(\mathsf B\setminus\{\alpha\})$ for all $\mathsf B\subseteq\mathsf T$, and the terms in the definition of $\mathsf c_{\mathsf T}$ cancel. So $\mathsf T$ is the union of the sets of leaves of some witness trees. In particular $\abs{\mathsf T}\ge L^{1/25}$.

\begin{lemma}[Number of sets of tiles]\label{lem:tilecount}
There is an absolute constant $C$ such that for every $m$ there are at most $C^m$ sets $\mathsf T$ with $\mathsf c_{\mathsf T}\ne0$ and $\abs{\mathsf T}=m$, if $L_1$ is large.
\end{lemma}

\begin{proof}
For every $\alpha\in\mathsf T$ choose a witness tree that contains it, and consider the union of these trees as a graph. Its vertices are tiles and pairs $(n,z)$ with $z\in s_n\Z^2$. All edges are of the form that is allowed in \ref{Ba} and \ref{Bb}. The graph of all possible edges has a bounded degree.

\emph{Number of vertices.} We claim that the union of the trees has at most $Cm$ vertices. There are $m$ tiles, and at most $Cm$ pairs $(n,z)$ that are connected with a tile as in \ref{Ba}. For all other pairs $(n,z)$ there are two corners of tiles of $\mathsf T$ in $B(z,21s_n)$ whose distance is larger than $s_n/8$. Let $\pi_n$ be the number of such $z$ for a given $n$, and let $\mathsf C$ be the set of all corners of tiles of $\mathsf T$. For $r>0$ let $\nu(r)\le m$ be the maximal number of points of $\mathsf C$ with mutual distances at least $r$. We claim
\begin{equation}\label{eq:telescope}
\nu(s_n/16)\ge\nu(100s_n)+c\,\pi_n .
\end{equation}
To see this, let $\mathsf C'\subseteq\mathsf C$ be a set of $\nu(100s_n)$ points with mutual distances at least $100s_n$, and select at least $c\pi_n$ of the points $z$ in question with mutual distances at least $200s_n$. For each of them the square $B(z,22s_n)$ contains at most one point of $\mathsf C'$. So at least one of the two corners in $B(z,21s_n)$ has distance at least $s_n/16$ from all points of $\mathsf C'$. We add this corner to $\mathsf C'$, for all selected $z$, and obtain a set of points with mutual distances at least $s_n/16$. This proves \eqref{eq:telescope}. Since $s_{n+2}/16>100s_n$ and $\nu$ is nonincreasing, the sum of \eqref{eq:telescope} over all $n$ of the same parity telescopes. Hence $\sum_n\pi_n\le Cm$.

\emph{Number of graphs.} The union of the trees has at most $Cm$ vertices, and each of its connected components contains a complete witness tree. So by \eqref{eq:leaves} there are at most $mL^{-1/25}$ components. Each of them contains a root. There are at most $CL^6$ possible roots. Thus the number of choices for the roots is at most $(CL^6)^{mL^{-1/25}}\le C^m$. Given one root in every component and the number of vertices of each component, there are at most $C^m$ possibilities for the components, because the degrees are bounded. The graph determines $\mathsf T$.
\end{proof}

\begin{proof}[Proof of \cref{prop:parity}]
Let $\mathsf E_*$ be given by \eqref{eq:defEstar}. We have to show \eqref{eq:Estar}. Consider a set $\mathsf T$ with $\mathsf c_{\mathsf T}\ne0$ and $\abs{\mathsf T}=m$, and let $m_l$ be the number of its tiles of level $l$. Since $\log L_{l+1}\ge1.9\log L_l$, we have $\sum_l1/\log L_l\le3/\log L_1$. So there is $l$ with $m_l\log L_l\ge\frac m3\log L_1$. The tiles of level $l$ can be divided into a bounded number of classes such that the squares $B(z_\alpha,2s_{n(l)})$, and hence the regions $\mathsf D_\alpha$, are disjoint for the tiles of one class. Using \ref{C3} for the tiles of $\mathsf T$ in the largest class, and $b_\alpha\le1$ for the others, we get with the region $D_*$
\[
\prod_{\alpha\in\mathsf T}b_\alpha\,\vartheta\cost L_l^{-90m_l/C}\le L_1^{-cm}.
\]
By \cref{lem:tilecount} the cost of $\mathsf E_*\vartheta$ is at most $\sum_{m\ge L^{1/25}}(4CL_1^{-c})^m\le\exp(-L^{1/50})$, if $L_1$ is large.
\end{proof}

\subsection{Induction over the scales}\label{sec:induction}

We now construct the corrections, prove \ref{P1}--\ref{P4} by induction, and complete the proof of \cref{thm:reconstruction}. Throughout this subsection
\[
\theta=\tfrac1{50},\qquad\eta=\tfrac\theta{100}.
\]
The results of \cref{sec:probes} are used for finitely many thresholds, which are all larger than a fixed multiple of $\eta$. This determines $\varepsilon$.

\para{The first scale.} Let $i=1$, $L=L_1$ and $Y^{(1)}_x=[Q_x]$. Statements \ref{P1} and \ref{P2} are empty. Consider a function $g$ as in \ref{P3}, or $g=g_x^{(1)}$. Its support contains at most $CL_1^{2+2\gamma}$ points. If $\abs{[Q_y]}\le\varepsilon_1$ for all these points, then $\abs{Y^{(1)}(g)}\le CL_1^{2+2\gamma}\varepsilon_1<\frac18$, provided $\varepsilon_1$ is small, depending on $L_1$. Otherwise there is a point $y$ in the support with $\norm{Q_y}_{\TT}>\varepsilon_1$. If no disc of radius larger than $L_1$ is near, then $y\notin E$ or $y$ lies in a disc of radius at most $L_1$. By \ref{C1} this has a cost of at most $CL_1^{2+2\gamma}(\rho+\sum_{d\ge1}(2d+1)^2\rho^d)\le CL_1^3\rho$. In any case $\abs{Y^{(1)}(g)}\le CL_1^3$. So \ref{P3} and \ref{P4} hold if $\rho$ is small, depending on $L_1$ and $k$.

\para{Values at exceptional places are close to half-integers.} Let \ref{P1}--\ref{P4} hold for some $i$, and let $L=L_i$, $Y=Y^{(i)}$. Let $S_y=\mathsf P_y[L^{1.81},L^{1.82}]$ be the small probes from \eqref{eq:TxSx}. We say that $y\in\Z^2$ is a \emph{candidate} if $\abs{Y(S_y)}>\eta$. This event is determined by the charges in $B(y,L^{1.82}+L)$. By \cref{prop:manyprobes}, applied to $S_y$ and $-S_y$,
\begin{equation}\label{eq:candidate}
\1\{y\text{ is a candidate}\}\,\vartheta_L(B(y,2L^{1.82}))\cost_{B(y,3L^{1.82})}2L^{-A+50} .
\end{equation}

Let $m=\ceil{10A\log L}$. We divide the interval $[1.84\log L,1.841\log L]$ into $m$ intervals of equal length. Each of them is divided into three equal parts. Let $[\log r_j,\log r_j']$, $1\le j\le m$, be the middle parts, and define
\begin{equation}\label{eq:Gy}
G_{y,j}=\mathsf P_y[r_j,r_j'],\qquad G_y=\frac1m\sum_{j=1}^mG_{y,j}.
\end{equation}
The ratios $r_j'/r_j$ and $r_{j+1}/r_j'$ are larger than $1$ by at least a constant that depends only on $A$. So the differences of $G_{y,j}$ between neighbours $x,x'$ are at most $C/\abs{x-y}$, and they vanish unless $\abs{x-y}$ is close to $[r_j,r_j']$. These intervals are disjoint, and $m$ is of order $\log L$. So $G_y$ is a multiple of a probe, with a bounded factor.

\begin{lemma}[Half-integers]\label{lem:halfintegers}
If $L_1$ is large, then for every $y$
\[
\1\bigl\{y\text{ is a candidate and }\dist\bigl(Y(G_y),\tfrac12\Z\bigr)>\theta\bigr\}\,\vartheta_L(B(y,L^{1.85}))\cost_{B(y,2L^{1.85})}L^{-2A+110}.
\]
\end{lemma}

\begin{proof}
\emph{Step 1. The values $Y(G_{y,j})$ are close to each other.} For $\varsigma\in\{-1,1\}^m$ let $F_\varsigma=\frac1m\sum_j\varsigma_j(G_{y,j}-G_y)$. Each of these functions vanishes on $B(y,L^{1.84})$, and it is a multiple of a probe with centre $y$, with a factor that does not depend on $\varsigma$, since at every point at most one of the functions $G_{y,j}$ has a nonzero gradient. Their number is $2^m\le L^{10A}$ for large $L$. Since $\max_\varsigma Y(F_\varsigma)=\frac1m\sum_j\abs{Y(G_{y,j})-Y(G_y)}$, \cref{prop:manyprobes} shows that the event
\begin{equation}\label{eq:spread}
\frac1m\sum_{j=1}^m\abs{Y(G_{y,j})-Y(G_y)}>\frac\theta{100}
\end{equation}
has, together with the truncation, a cost of at most $L^{-A+50}$, and its region does not meet $B(y,3L^{1.82})$.

\emph{Step 2. Signs.} Let $\Theta_j$ be the class of $Y(G_{y,j})$ in $\TT$. We claim that
\begin{equation}\label{eq:samesign}
\1_{\mathcal S}\,\vartheta\cost L^{-3A}\qquad\text{with region }B(y,2L^{1.85}),
\end{equation}
where $\vartheta=\vartheta_L(B(y,L^{1.85}))$ and $\mathcal S$ is the event that at least $0.98\,m$ of the numbers $\sin(2\pi\Theta_j)$ are positive or at least $0.98\,m$ of them are negative. For this we show that the signs of $\Theta_1,\dots,\Theta_l$ can be changed simultaneously with a very small error, while $\Theta_{l+1},\dots,\Theta_m$ are kept. Let $1\le l<m$. The functions $G_{y,j}$ with $j\le l$ vanish outside $B(y,r_l')$, and those with $j>l$ are equal to $1$ on $B(y,r_{l+1})$, where $r_{l+1}-r_l'\ge cL^{1.84}$. Put
\[
U=B(y,r_l'+L),\qquad G=U^{+2L^{1.5}},\qquad\mathsf a=G^{+L}.
\]
Then $\mathsf a^{+L}\subseteq B(y,r_{l+1})$. Let $V$ be the union of $\mathsf a\setminus G$ and of the squares $B(x,L)$ over all $x\notin\mathsf a$ with $G_{y,j}(x)\ne0$ for some $j$. These squares do not meet $G$, because $\dist(x,G)>L$. So $V$ is disjoint from $G$. For $j\le l$ the number $Y(G_{y,j})$ is an odd function of the charges in $U$. For $j>l$, by \eqref{eq:modone},
\[
Y(G_{y,j})\equiv Q(G)+\frac12\sum_{j'=1}^i\sum_{x\in\mathsf a}m_{j',x}+Q(\mathsf a\setminus G)+\sum_{x\notin\mathsf a}G_{y,j}(x)\,Y_x\pmod1 .
\]
The sum of the first two terms is the variable $\mathcal Z$ in \eqref{eq:defZ}, with $\mathsf a_{j'}=\mathsf a$ for all $j'$, and the last two terms are functions of the charges in $V$. Let $\Psi$ be a measurable function on $\TT^m$ with values in $[0,1]$, and let $\Psi^{(l)}(\Theta)=\Psi(-\Theta_1,\dots,-\Theta_l,\Theta_{l+1},\dots,\Theta_m)$. Then $\Psi(\Theta)-\Psi^{(l)}(\Theta)$ changes its sign if the charges in $U$ are replaced by their negatives and $\mathcal Z$ and the charges outside $G$ are fixed. The set $D_*$ in \cref{prop:parity} satisfies $D_*^{+2L}\subseteq B(y,L^{1.85})$, and so $\vartheta\le\vartheta_L(D_*)$. We apply \eqref{eq:parity} with $W\vartheta$ in the place of $W$ and obtain
\[
\bigl|\EE[W\vartheta\,\Psi(\Theta)]-\EE[W\vartheta\,\Psi^{(l)}(\Theta)]\bigr|\le\EE[W\vartheta\,\mathsf E_*^{(l)}]
\]
for $W$ as in \ref{C4}, with the region $B(y,2L^{1.85})$. Here $\mathsf E_*^{(l)}$ is the variable $\mathsf E_*$ that belongs to $l$. It does not depend on $\Psi$, and $\mathsf E_*^{(l)}\vartheta$ has a cost of at most $\exp(-L^{1/50})$ by \eqref{eq:Estar}. For $l=m$ the same is true without an error by \cref{lem:flip}. A change of signs by an arbitrary vector $\varsigma\in\{-1,1\}^m$ is a composition of at most $m$ changes of this kind, with different $l$. Since the error is the same for all functions $\Psi$, we may apply the inequality successively to the functions that arise. So
\[
\EE[W\vartheta\,\Psi(\Theta)]\le\EE\Bigl[W\vartheta\,\frac1{2^m}\sum_\varsigma\Psi(\varsigma_1\Theta_1,\dots,\varsigma_m\Theta_m)\Bigr]+m\sum_l\EE[W\vartheta\,\mathsf E_*^{(l)}].
\]
Let $\Psi(\Theta)$ be the indicator function of $\mathcal S$. Then, whatever the values of $\Theta_j$ are, the average over $\varsigma$ is at most $2\cdot2^{-m}\sum_{s\le0.02m}\binom ms\le2e^{-0.55m}\le L^{-5A}$. This proves \eqref{eq:samesign}.

\emph{Step 3. Conclusion.} Suppose that $\dist(Y(G_y),\frac12\Z)>\theta$ and that \eqref{eq:spread} is not true. Then $\abs{Y(G_{y,j})-Y(G_y)}\le\theta/2$ for at least $0.98\,m$ of the indices $j$. For these $j$ the numbers $\sin(2\pi\Theta_j)$ are not zero and have the same sign as $\sin(2\pi Y(G_y))$. So $\mathcal S$ occurs. Hence the event in the lemma is contained in the union of this event and of the event that $y$ is a candidate and \eqref{eq:spread} is true. The regions for the two conditions in the latter are disjoint. So its cost is at most $2L^{-2A+100}$.
\end{proof}

In this argument we do not use any information about the joint law of the numbers $\Theta_j$ except the symmetry. The idea is the following. If the signs of $m$ numbers on the circle can be changed independently without changing the joint law, then all these numbers are close to one and the same number that is not close to $0$ or $\frac12$ only with a probability that is exponentially small in $m$.

\para{The corrections.} Let $H=L_{i+1}=\ceil{L^{1.9}}$. We say that a candidate $y$ is \emph{selected} if it is the first one, in the lexicographic order, among all candidates $y'$ with $\abs{y-y'}\le H/20$. If $y$ is selected, let $q_y$ be the element of $\frac12\Z$ that is closest to $Y(G_y)$, where in the case of two such numbers we take the one with the smaller absolute value, and if $\abs{q_y}>H^{3b/4}$, we replace it by the closest element of $\frac12\Z\cap[-H^{3b/4},H^{3b/4}]$. Put
\begin{equation}\label{eq:newcorrection}
c_{i+1,y}=\begin{cases}-q_y&\text{if }y\text{ is selected},\\0&\text{otherwise.}\end{cases}
\end{equation}

\begin{proposition}[Induction step]\label{prop:inductionstep}
If $L_1$ is large, then \ref{P1}--\ref{P4} hold for $i+1$.
\end{proposition}

\begin{proof}
\emph{\ref{P1}.} The number $c_{i+1,y}$ is an odd function of the charges at distance at most $H/20+L^{1.841}+2L\le H$ from $y$. Two selected points cannot have a distance of at most $H/20$.

\emph{\ref{P2}.} Whether $c_{i+1,y}\ne0$ depends on the charges in $B(y,H)$, because we have to know all candidates at distance at most $H/20$ from $y$. So we first enlarge the region in \eqref{eq:candidate} to $B(y,H)$ by \ref{C2}. Since only candidates are selected, \ref{C4} then gives
\[
\1\{c_{i+1,y}\ne0\}\,\vartheta_L(B(y,100H^{1+\gamma}))\cost_{B(y,H)}2L^{-A+50}\le\tfrac12H^{-100} .
\]
The truncation $\vartheta_L$ is replaced by $\vartheta_H$ with the help of \eqref{eq:relax}, where $D=B(y,100H^{1+\gamma})$ and $D'=B(y,H)$; the new region is contained in $B(y,110H^{1+\gamma})$.

\emph{\ref{P3}} was proved in \cref{cor:nextmoment}.

\emph{\ref{P4}.} Fix $x$ and let $f=g_x^{(i+1)}=\mathsf P_x[100H,H^{1+\gamma}]$. We have to estimate the probability that $\abs{Y^{(i+1)}(f)}\ge\frac14$. The function $f$ is a probe with the single centre $x$; it is not only a multiple of a probe, because $K_0$ has been chosen large compared with $1/\gamma$. Its support lies in a square of radius $H^{1+\gamma}\le L^2$, since $1.9(1+\gamma)<2$. The differences of $f$ between neighbours are at most $C/(\gamma H\log H)\le L^{-1.89}$. Let
\[
\mathsf J'=B(x,H^{1+\gamma}+H),\qquad\mathsf J=B(x,H^{1+\gamma}+2H).
\]
Let $\vartheta=\vartheta_L(B(x,H^{1+\gamma}+3H))$. All costs below are understood together with this truncation. In the end we use \eqref{eq:relax} to pass to $\vartheta_H(B(x,100H^{1+\gamma}))$; this is possible, because $Y^{(i+1)}(f)$ is a function of the charges in $B(x,2H^{1+\gamma})$. We distinguish three cases.

\emph{Case 1: there is no candidate in $\mathsf J'$.} Then there are no corrections of level $i+1$ on the support of $f$, and $Y^{(i+1)}(f)=Y(f)$. We apply \cref{prop:nosignal} to $f$ with the set $\mathsf J'$ in the place of $\mathsf J$. It contains $(\operatorname{supp}f)^{+100L}$, and $\abs{Y(S_{y'})}\le\eta$ for all $y'\in\mathsf J'$. Since $f$ itself is a probe, no multiple is needed, and the thresholds $\theta$ and $\eta=\theta/100$ are those of the proposition. So the event that in addition $\abs{Y(f)}\ge\theta$ has a cost of at most $L^{-2A+200}$.

\emph{Case 2: there are two candidates in $\mathsf J$ with distance larger than $7L^{1.82}$.} Then the regions in \eqref{eq:candidate} are disjoint, and by \ref{C3} the cost of this event is at most $4\abs{\mathsf J}^2L^{-2A+100}\le L^{-2A+110}$.

\emph{Case 3: there is a candidate in $\mathsf J'$, and all candidates in $\mathsf J$ have mutual distances of at most $7L^{1.82}$.} Then all candidates in $\mathsf J$ have distance at least $H/2$ from the complement of $\mathsf J$. So exactly one of them is selected, namely the first one. We call it $y$. All corrections of level $i+1$ on the support of $f$ vanish except possibly the one at $y$, and
\[
Y^{(i+1)}(f)=Y(f)-f(y)\,q_y .
\]
We show that up to events of small cost
\begin{equation}\label{eq:twoapprox}
\abs{Y(G_y)-q_y}\le\theta\qquad\text{and}\qquad\abs{Y(f)-f(y)Y(G_y)}\le\theta .
\end{equation}
These inequalities imply $\abs{Y^{(i+1)}(f)}\le2\theta<\frac14$.

The first inequality in \eqref{eq:twoapprox} holds if $\dist(Y(G_y),\frac12\Z)\le\theta$ and $\abs{Y(G_y)}\le H^{3b/4}-1$. By \cref{lem:halfintegers} the first condition is violated for some candidate $y\in\mathsf J$ with a cost of at most $\abs{\mathsf J}L^{-2A+110}\le L^{-2A+115}$. For the second condition we use the middle term in \eqref{eq:momentlemma}: the function $G_y$ has its support in $B(y,L^{1.841})$ and a Lipschitz constant of at most $CL^{-1.84}$. So the $k$-th root of the cost of $\abs{Y(G_y)}^k$ is at most $C_kL^{b+4\gamma+2/k+0.001}$. The exponent is smaller than $0.0111$, and $H^{3b/4}\ge L^{0.0142}$. By Markov's inequality the second condition is violated with a cost of at most $L^{-4A}$ for given $y$.

For the second inequality in \eqref{eq:twoapprox} we argue as in Step~2 of the proof of \cref{prop:nosignal}. Let $\psi$ be equal to $1$ on $B(y,L^{1.83})$ and $0$ outside $B(y,2L^{1.83})$, with Lipschitz constant $L^{-1.83}$, and $f'=f-\psi(f-f(y))$. The function $f-f'$ is bounded by $CL^{1.83-1.89}$ and has a Lipschitz constant of at most $CL^{-1.89}$. By \cref{prop:momentlemma} the event $\abs{Y(f-f')}>\theta/2$ has a cost of at most $L^{-4A}$, since $1.83(1+b)<1.89$. The function $f'-f(y)G_y$ vanishes on $B(y,L^{1.83})$. Its support is contained in $B(x,H^{1+\gamma}+2H+L^{1.841})$ and hence in a square of radius $2L^2$, and it is a multiple of a probe with the centres $x$ and $y$. So we can apply \cref{prop:manyprobes} to this function and to its negative, and the truncation there is implied by $\vartheta$. The event $\abs{Y(f'-f(y)G_y)}>\theta/2$ has a cost of at most $2L^{-A+50}$, and its region does not meet the region $B(y,3L^{1.82})$ in \eqref{eq:candidate}. So the cost of the event that $y$ is a candidate and that the second inequality in \eqref{eq:twoapprox} is violated is at most $L^{-2A+105}$ for given $y$. We sum over $y\in\mathsf J$.

Altogether the event $\abs{Y^{(i+1)}(f)}\ge\frac14$ has a cost of at most
\[
L^{-2A+200}+L^{-2A+110}+L^{-2A+115}+L^{-2A+110}+L^{-3A}\le L^{-2A+201}\le\tfrac12H^{-A},
\]
because $1.9A<2A-201$. The change of the truncation adds a negligible cost.
\end{proof}

\begin{proof}[Proof of \cref{thm:reconstruction}]
We have seen that the statements \ref{P1}--\ref{P4} hold for $i=1$. So by \cref{prop:inductionstep} they hold for all $i$. If $n<10L_1^2$, we put $g_n=1$, and \eqref{eq:reconstruction} is true if $C_a$ is large. Otherwise let $i$ be the largest index with $10L_i^2\le n$, and let $L=L_i$, $Y=Y^{(i)}$. Since $10L_{i+1}^2>n$, we have $\log n\le C\log L$.

Let $f=\mathsf P_0[L^{1.78},L^{1.82}]$; this is a probe with centre $0$. Let $\vartheta=\vartheta_L(B(0,3L^2))$. We claim
\begin{equation}\label{eq:finalmoment}
\EE\,Y(f)^2\le\frac C{\log L}.
\end{equation}
By \eqref{eq:firstidentity}, for one function $f$, with $\bar g_x=g_x$ and $F(s)=s$, multiplied by $f(\alpha)$ and summed over $\alpha$,
\begin{align*}
\EE[\vartheta Y(f)^2]&=\EE\Bigl[\vartheta\sum_\alpha f(\alpha)c_\alpha\Delta_\alpha(f)\Bigr]+\EE\Bigl[\vartheta\sum_\alpha f(\alpha)^2c_\alpha n_x\Bigr]\\
&=-\frac12\EE\Bigl[\vartheta\sum_{\alpha,\beta}\kappa_{\alpha\beta}(f(\beta)-f(\alpha))^2c_\alpha c_\beta\Bigr]+\EE\Bigl[\vartheta\sum_\alpha f(\alpha)^2c_\alpha n_x\Bigr].
\end{align*}
Here $\vartheta$ plays the role of $W$, and all arguments of $F$ that occur are bounded, so that $F$ may be replaced by a bounded function. By \cref{lem:differencebounds}(ii) the first sum is at most $C\varepsilon^2/\log L$ in absolute value, except on the event $\Gamma$, which has a probability of at most $L^{-3A}$ together with $\vartheta=1$; there the sum is at most $L^{20}$. The second sum vanishes unless $n_x\ne0$ for some $x\in B(0,L^{1.82})$, and it is at most $L^{20}$. By \eqref{eq:windingcost} and a sum over $x$
\[
\PP\bigl(\vartheta=1\text{ and }n_x\ne0\text{ for some }x\in B(0,L^{1.82})\bigr)\le L^{4-A} .
\]
So $\EE[\vartheta Y(f)^2]\le C/\log L$. Finally $\vartheta=0$ has a probability of at most $\sum_{d>L}C(L^2+d)^2\rho^d$, which is negligible, and $\abs{Y(f)}\le L^5$. This proves \eqref{eq:finalmoment}.

Let $D=B(0,L^{1.78})$. Since $f=1$ on $D$ and $2Y_x\equiv2Q_x$ modulo $1$,
\[
e^{4\pi iY(f)}=e^{4\pi iQ_0}\,\overline{g_n},\qquad g_n=\exp\Bigl(-4\pi i\Bigl[Q(D\setminus\{0\})+\sum_{x\notin D}f(x)Y_x\Bigr]\Bigr).
\]
For $x\notin D$ the number $Y_x$ is a function of the charges in $B(x,L)$, which does not contain $0$. So $g_n$ is a function of the charges $Q_x$ with $0<\abs x\le L^{1.82}+L\le n$, and $\abs{g_n}=1$. Since $\abs{g_n-e^{4\pi iQ_0}}=\abs{e^{4\pi iY(f)}-1}\le4\pi\abs{Y(f)}$, \eqref{eq:finalmoment} gives
\[
\EE\,\bigl|g_n-e^{4\pi iQ_0}\bigr|^2\le\frac{16\pi^2C}{\log L}\le\frac{C_a}{\log(2+n)} .
\]
The regions of all local estimates that were used in this proof are contained in $B(0,4L^2)\subseteq\{\abs x\le n\}$. The large discs that are excluded by $\vartheta=1$ may leave this square; for them it only matters whether they meet $B(0,3L^2)$. So the charges with $\abs x>n$ are not needed; see \cref{rem:finite}.
\end{proof}

\end{document}